\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Charles Hermite}
\newcommand{\DestPrefix}{Hermite-1885-}
\newcommand{\PdfTitle}{Charles Hermite, Sur quelques applications des fonctions elliptiques, 1885. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Hermite's book on Lamé's equation and its applications to mechanics, in French and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{fr}
\newcommand{\OrigName}{French}
\newcommand{\OrigBabel}{french}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}

\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\DeclareMathOperator{\sn}{sn}
\DeclareMathOperator{\cn}{cn}
\DeclareMathOperator{\dn}{dn}
\DeclareMathOperator{\am}{am}
\DeclareMathOperator{\Al}{Al}
\DeclareMathOperator{\arctang}{arc\,tang}
\newcommand{\cntrdot}{\mathbin{.}}
\newcommand{\dotfillalign}{\multispan{2}{\dotfill}}
\newcommand{\dotfillalignat}{\multispan{4}{\dotfill}}
\newcommand{\dotfillgather}{\makebox[15em]{\dotfill}}
\AtBeginDocument{\def\primo{1\textsuperscript{o}}\def\secundo{2\textsuperscript{o}}\def\tertio{3\textsuperscript{o}}}
\newcommand{\TitleOfPrint}[9]{\par\vskip 20pt{\centering\color{Ink}{\large #1\par}\vskip 5pt{\small #2\par}\vskip 5pt{\LARGE #3\par}\vskip 12pt{\large #4\par}\vskip 18pt{\small #5\par}\vskip 2pt{\small #6\par\footnotesize #7\par #8\par}\vskip 6pt{\small #9\par}}\vskip 20pt}
\newcommand{\Dedication}[1]{{\centering\large #1\par}\vskip 4pt}
\newcommand{\LastLine}[1]{\par\vskip 14pt{\centering\small #1\par}}
\let\OpenFirst\PaperStart
\makeatletter
\renewcommand{\PaperStart}[2]{\ifnum#1=1 \OpenFirst{#1}{#2}\else
 \par\addvspace{19pt plus 4pt minus 2pt}\needspace{6\baselineskip}\marks\PaperMarks{#1}\nobreak\gdef\SectionNumber{#1}\Drop{\Here-#1}{1}{#2}\nobreak\ignorespaces\fi}
\newcommand{\SectionHead}[1]{\noindent\hbox to\linewidth{\hbox to 0pt{\color{Ink}\normalfont\large\bfseries\hbox to\linewidth{\hfil#1\hfil}\hss}\hfil{\small\sffamily\Go{\Other-\SectionNumber}{\OtherName\enspace\PageFor{\Other-\SectionNumber}\enspace\(\rightarrow\)}}}\par\nobreak\vskip 7pt\nobreak\@afterindentfalse\@afterheading}
\makeatother
\allowdisplaybreaks[3]
\let\ContentsFootOfStyle\ContentsFoot
\renewcommand{\ContentsFoot}{\ContentsFootOfStyle\vfill}

\UnitName{fr}{1}{Introduction}
\UnitName{fr}{2}{§~I}
\UnitName{fr}{3}{§~II}
\UnitName{fr}{4}{§~III}
\UnitName{fr}{5}{§~IV}
\UnitName{fr}{6}{§~V}
\UnitName{fr}{7}{§~VI}
\UnitName{fr}{8}{§~VII}
\UnitName{fr}{9}{§~VIII}
\UnitName{fr}{10}{§~IX}
\UnitName{fr}{11}{§~X}
\UnitName{fr}{12}{§~XI}
\UnitName{fr}{13}{§~XII}
\UnitName{fr}{14}{§~XIII}
\UnitName{fr}{15}{§~XIV}
\UnitName{fr}{16}{§~XV}
\UnitName{fr}{17}{§~XVI}
\UnitName{fr}{18}{§~XVII}
\UnitName{fr}{19}{§~XVIII}
\UnitName{fr}{20}{§~XIX}
\UnitName{fr}{21}{§~XX}
\UnitName{fr}{22}{§~XXI}
\UnitName{fr}{23}{§~XXII}
\UnitName{fr}{24}{§~XXIII}
\UnitName{fr}{25}{§~XXIV}
\UnitName{fr}{26}{§~XXV}
\UnitName{fr}{27}{§~XXVI}
\UnitName{fr}{28}{§~XXVII}
\UnitName{fr}{29}{§~XXVIII}
\UnitName{fr}{30}{§~XXIX}
\UnitName{fr}{31}{§~XXX}
\UnitName{fr}{32}{§~XXXI}
\UnitName{fr}{33}{§~XXXII}
\UnitName{fr}{34}{§~XXXIII}
\UnitName{fr}{35}{§~XXXIV}
\UnitName{fr}{36}{§~XXXV}
\UnitName{fr}{37}{§~XXXVI}
\UnitName{fr}{38}{§~XXXVII}
\UnitName{fr}{39}{§~XXXVIII}
\UnitName{fr}{40}{§~XXXIX}
\UnitName{fr}{41}{§~XL}
\UnitName{fr}{42}{§~XLI}
\UnitName{fr}{43}{§~XLII}
\UnitName{fr}{44}{§~XLIII}
\UnitName{fr}{45}{§~XLIV}
\UnitName{fr}{46}{§~XLV}
\UnitName{fr}{47}{§~XLVI}
\UnitName{fr}{48}{§~XLVII}
\UnitName{fr}{49}{§~XLVIII}
\UnitName{fr}{50}{§~XLIX}
\UnitName{fr}{51}{§~L}
\UnitName{fr}{52}{§~LI}
\UnitName{fr}{53}{§~LII}
\UnitName{en}{1}{Introduction}
\UnitName{en}{2}{§~I}
\UnitName{en}{3}{§~II}
\UnitName{en}{4}{§~III}
\UnitName{en}{5}{§~IV}
\UnitName{en}{6}{§~V}
\UnitName{en}{7}{§~VI}
\UnitName{en}{8}{§~VII}
\UnitName{en}{9}{§~VIII}
\UnitName{en}{10}{§~IX}
\UnitName{en}{11}{§~X}
\UnitName{en}{12}{§~XI}
\UnitName{en}{13}{§~XII}
\UnitName{en}{14}{§~XIII}
\UnitName{en}{15}{§~XIV}
\UnitName{en}{16}{§~XV}
\UnitName{en}{17}{§~XVI}
\UnitName{en}{18}{§~XVII}
\UnitName{en}{19}{§~XVIII}
\UnitName{en}{20}{§~XIX}
\UnitName{en}{21}{§~XX}
\UnitName{en}{22}{§~XXI}
\UnitName{en}{23}{§~XXII}
\UnitName{en}{24}{§~XXIII}
\UnitName{en}{25}{§~XXIV}
\UnitName{en}{26}{§~XXV}
\UnitName{en}{27}{§~XXVI}
\UnitName{en}{28}{§~XXVII}
\UnitName{en}{29}{§~XXVIII}
\UnitName{en}{30}{§~XXIX}
\UnitName{en}{31}{§~XXX}
\UnitName{en}{32}{§~XXXI}
\UnitName{en}{33}{§~XXXII}
\UnitName{en}{34}{§~XXXIII}
\UnitName{en}{35}{§~XXXIV}
\UnitName{en}{36}{§~XXXV}
\UnitName{en}{37}{§~XXXVI}
\UnitName{en}{38}{§~XXXVII}
\UnitName{en}{39}{§~XXXVIII}
\UnitName{en}{40}{§~XXXIX}
\UnitName{en}{41}{§~XL}
\UnitName{en}{42}{§~XLI}
\UnitName{en}{43}{§~XLII}
\UnitName{en}{44}{§~XLIII}
\UnitName{en}{45}{§~XLIV}
\UnitName{en}{46}{§~XLV}
\UnitName{en}{47}{§~XLVI}
\UnitName{en}{48}{§~XLVII}
\UnitName{en}{49}{§~XLVIII}
\UnitName{en}{50}{§~XLIX}
\UnitName{en}{51}{§~L}
\UnitName{en}{52}{§~LI}
\UnitName{en}{53}{§~LII}

\begin{document}
\Drop{cover}{0}{Charles Hermite}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1885}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Charles Hermite}\par
\vskip 6mm
\noindent{\fontsize{26}{31}\selectfont\color{Ink}Sur quelques applications\\des fonctions elliptiques\par}
\vskip 5mm
\noindent{\Large\color{Ink}On Some Applications of Elliptic Functions}\par
\vskip 8mm\Rule\vskip 7mm
\noindent{\large The book treats Lamé's equation \(\frac{d^2y}{dx^2} = \left[n(n+1)k^2\operatorname{sn}^2x + h\right]y\) for every value of the constant~\(h\). Its solutions are written with theta functions and exponentials, as functions that take constant factors when a period is added to the variable. The cases \(n=1\) and \(n=2\) are applied to the rotation of a rigid body about a fixed point and to the spherical pendulum. The equilibrium shape of an elastic rod is treated with the same functions.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{fr-1}{Original text}{French, Paris 1885}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in French and English}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{French--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in French and English}
\THead
\URow{1}{}{1--3}{Titre, dédicace, [introduction: équation de Lamé; plan du travail]}{Title, dedication, [introduction: Lamé's equation; plan of the work]}
\URow{2}{I}{3--5}{[Fonctions $F(x)$ à multiplicateurs constants; éléments simples]}{[Functions $F(x)$ with constant multipliers; simple elements]}
\URow{3}{II}{5--6}{[Le cas des fonctions doublement périodiques]}{[The case of doubly periodic functions]}
\URow{4}{III}{7--9}{[Quotients de produits de fonctions $\Theta$ et $H$; fonctions $\varphi(x)$ et $\chi(x)$]}{[Quotients of products of $\Theta$ and $H$; the functions $\varphi(x)$ and $\chi(x)$]}
\URow{5}{IV}{9--12}{[Le cas de deux facteurs; intégrales de produits $\varphi(x,a)\varphi(x,b)$]}{[The case of two factors; integrals of products $\varphi(x,a)\varphi(x,b)$]}
\URow{6}{V}{12--13}{[Relation entre $\varphi(x)$ et $\chi(x)$; développement de $\chi(iK'+\varepsilon)$]}{[Relation between $\varphi(x)$ and $\chi(x)$; expansion of $\chi(iK'+\varepsilon)$]}
\URow{7}{VI}{14--15}{[Intégration de l'équation de Lamé pour $n=1$]}{[Integration of Lamé's equation for $n=1$]}
\URow{8}{VII}{15--17}{[Les solutions doublement périodiques pour $n=1$; intégrale complète]}{[The doubly periodic solutions for $n=1$; complete integral]}
\URow{9}{VIII}{17--20}{[Développement des quotients de fonctions $\Theta$ et $H$ en séries simples]}{[Expansion of quotients of the functions $\Theta$ and $H$ in single series]}
\URow{10}{IX}{20--23}{[Sommes de séries; comparaison avec les formules de Jacobi]}{[Sums of series; comparison with Jacobi's formulas]}
\URow{11}{X}{23--25}{[Rotation d'un corps autour d'un point fixe: équations du problème]}{[Rotation of a body about a fixed point: equations of the problem]}
\URow{12}{XI}{25--27}{[Les cosinus $a''$, $b''$, $c''$ en fonction du temps]}{[The cosines $a''$, $b''$, $c''$ as functions of time]}
\URow{13}{XII}{27--29}{[Équations différentielles pour les six autres cosinus]}{[Differential equations for the other six cosines]}
\URow{14}{XIII}{29--31}{[Premier calcul de $A$, $B$, $C$, par l'addition des arguments]}{[First calculation of $A$, $B$, $C$, by the addition of arguments]}
\URow{15}{XIV}{31--35}{[Vérification; formules de Jacobi; vitesses autour des axes fixes]}{[Verification; Jacobi's formulas; angular velocities about the fixed axes]}
\URow{16}{XV}{35--38}{[Second calcul de $A$, $B$, $C$, par l'équation de Lamé]}{[Second calculation of $A$, $B$, $C$, by Lamé's equation]}
\URow{17}{XVI}{38--42}{[Autres travaux sur la rotation; lettre de M. Siacci]}{[Other work on rotation; a letter from Siacci]}
\URow{18}{XVII}{43--45}{[L'erpoloïde: coordonnées et développements en série]}{[The herpolhode: coordinates and expansions in series]}
\URow{19}{XVIII}{45--47}{[Aire, arc et rayon de courbure de l'erpoloïde]}{[Sector, arc length and radius of curvature of the herpolhode]}
\URow{20}{XIX}{48--50}{[Courbe sphérique décrite par un point du corps]}{[The spherical curve described by a point of the body]}
\URow{21}{XX}{51--53}{[Points du corps dont la courbe a un arc exprimable sous forme finie]}{[Points of the body whose curves have an arc length in finite form]}
\URow{22}{XXI}{54--56}{[Équations de la rotation sous une forme symétrique]}{[The equations of rotation in a symmetric form]}
\URow{23}{XXII}{56--59}{[Le cas sans forces accélératrices: douze équations]}{[The case without accelerating forces: twelve equations]}
\URow{24}{XXIII}{60--63}{[Les quatre fonctions $\Phi_s(u)$; solution des douze équations]}{[The four functions $\Phi_s(u)$; solution of the twelve equations]}
\URow{25}{XXIV}{63--67}{[Retour aux formules de Jacobi; addition des indices des fonctions $\theta$]}{[Return to Jacobi's formulas; addition of the indices of the $\theta$ functions]}
\URow{26}{XXV}{67--69}{[Équations linéaires du second ordre auxquelles satisfait $\Phi_s(u)$]}{[Linear equations of the second order satisfied by $\Phi_s(u)$]}
\URow{27}{XXVI}{69--71}{[Autres équations du second ordre pour $\Phi_s(u)$]}{[Other equations of the second order for $\Phi_s(u)$]}
\URow{28}{XXVII}{71--75}{[Équations plus générales, avec une constante arbitraire $p$ dans l'intégrale]}{[More general equations, with an arbitrary constant $p$ in the integral]}
\URow{29}{XXVIII}{75--76}{[Équation dont l'intégrale est $CU+C'U_1$; points à apparence singulière]}{[The equation with the integral $CU+C'U_1$; apparently singular points]}
\URow{30}{XXIX}{77--79}{[Conditions pour que l'intégrale soit une fonction uniforme]}{[Conditions for the integral to be a single-valued function]}
\URow{31}{XXX}{79--83}{[Intégration directe de cette équation]}{[Direct integration of this equation]}
\URow{32}{XXXI}{83--86}{[Calcul des constantes $\omega$ et $\lambda$]}{[Calculation of the constants $\omega$ and $\lambda$]}
\URow{33}{XXXII}{86--87}{[Un cas singulier de l'intégrale]}{[A singular case of the integral]}
\URow{34}{XXXIII}{88--90}{[Les équations des §§~XXV et~XXVI comme cas particuliers]}{[The equations of §§~XXV and~XXVI as particular cases]}
\URow{35}{XXXIV}{90--92}{[Figure d'équilibre d'un ressort: l'élastique plane]}{[The equilibrium shape of a spring: the plane elastica]}
\URow{36}{XXXV}{93--96}{[L'élastique à double courbure: coordonnées explicites]}{[The elastica of double curvature: explicit coordinates]}
\URow{37}{XXXVI}{97--98}{[Rayons de courbure et de torsion de l'élastique]}{[Radii of curvature and torsion of the elastica]}
\URow{38}{XXXVII}{99--101}{[Équations linéaires d'ordre $n$ analogues à celle de Lamé]}{[Linear equations of order $n$ analogous to Lamé's]}
\URow{39}{XXXVIII}{101--104}{[Équations du troisième et du quatrième ordre (Picard, Mittag-Leffler)]}{[Equations of the third and fourth order (Picard, Mittag-Leffler)]}
\URow{40}{XXXIX}{104--107}{[Équation de Lamé pour $n=2$]}{[Lamé's equation for $n=2$]}
\URow{41}{XL}{107--109}{[Les cas où $\lambda$ est nul ou infini, pour $n=2$]}{[The cases in which $\lambda$ is zero or infinite, for $n=2$]}
\URow{42}{XLI}{109--112}{[Pendule sphérique: réduction à l'équation de Lamé pour $n=2$]}{[The spherical pendulum: reduction to Lamé's equation for $n=2$]}
\URow{43}{XLII}{113--118}{[Détermination des constantes pour le pendule]}{[Determination of the constants for the pendulum]}
\URow{44}{XLIII}{118--120}{[Condition pour que $x$ et $y$ se reproduisent au signe près]}{[Condition for $x$ and $y$ to be reproduced up to sign]}
\URow{45}{XLIV}{120--122}{[Développements en série tirés de l'équation de Lamé]}{[Expansions in series obtained from Lamé's equation]}
\URow{46}{XLV}{122--123}{[Solution générale pour $n$ quelconque]}{[General solution for arbitrary $n$]}
\URow{47}{XLVI}{123--126}{[Équations algébriques en $\operatorname{sn}\omega$ et $\lambda$]}{[Algebraic equations in $\operatorname{sn}\omega$ and $\lambda$]}
\URow{48}{XLVII}{126--129}{[Résolution pour $n=3$; réduction d'une intégrale hyperelliptique]}{[Solution for $n=3$; reduction of a hyperelliptic integral]}
\URow{49}{XLVIII}{129--132}{[Les produits $F(x)F(-x)$ et $F'(x)F'(-x)$]}{[The products $F(x)F(-x)$ and $F'(x)F'(-x)$]}
\URow{50}{XLIX}{132--134}{[La condition $N=0$; énoncé du résultat pour $\operatorname{sn}^2\omega$]}{[The condition $N=0$; statement of the result for $\operatorname{sn}^2\omega$]}
\URow{51}{L}{135--138}{[Démonstration; $\operatorname{sn}^2\omega$ et $\lambda$ exprimés en $h$]}{[Proof; $\operatorname{sn}^2\omega$ and $\lambda$ expressed in terms of $h$]}
\URow{52}{LI}{138--142}{[Les quatre espèces de solutions doublement périodiques]}{[The four kinds of doubly periodic solutions]}
\URow{53}{LII}{142--146}{[Solutions de la quatrième espèce déduites de la solution générale]}{[Solutions of the fourth kind deduced from the general solution]}
\par\vskip 6pt\noindent{\small The print has no table of contents, and its sections have a number only. The descriptions in square brackets are ours.\par}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Titre, dédicace, introduction}
\TitleOfPrint{Sur quelques applications}{des}{Fonctions elliptiques,}{Par M.\ Ch.\ Hermite.}{Paris,}{Gauthier-Villars, imprimeur-libraire}{des Comptes rendus des séances de l'Académie des Sciences,\\successeur de Mallet-Bachelier,}{Quai des Augustins, 55.}{1885}
\Dedication{A la mémoire de C.-W.\ Borchardt.}
\HEAD{\Pg{1}Sur quelques applications des fonctions elliptiques.}
La théorie analytique de la chaleur donne pour l'importante question de l'équilibre des températures d'un corps solide homogène, soumis à des sources calorifiques constantes, une \Example{20}équation aux différences partielles dont l'intégration, dans le cas de l'ellipsoïde, a été l'une des belles découvertes auxquelles est attaché le nom de Lamé. Les résultats obtenus par l'illustre \Example{34}géomètre découlent principalement de l'étude approfondie d'une équation \Example{22}différentielle linéaire du second ordre, que j'écrirai avec les notations de la théorie des \Example{26}fonctions elliptiques, sous la forme suivante:
\[
\frac{d^2 y}{dx^2} = \left[ n(n+1) k^2 \sn^2 x + h \right] y,
\]
$k$ étant le \Example{42}module, $n$ un nombre entier et $h$ une constante. Lamé a montré que, pour des valeurs convenables de cette constante, on y satisfait par des \Example{57}polynômes entiers en $\sn x$:
\[
y = \sn^n x + h_1 \sn^{n-2} x + h_2 \sn^{n-4} x + \ldots,
\]
dont les termes sont de même parité, puis encore par ces expressions:
\begin{alignat*}{4}
&y &&= (\sn^{n-1} x + h_1' \sn^{n-3} x &&+ h_2' \sn^{n-5} x &&+ \ldots) \cn x, \\
&y &&= (\sn^{n-1} x + h_1'' \sn^{n-3} x &&+ h_2'' \sn^{n-5} x &&+ \ldots) \dn x, \\
&y &&= (\sn^{n-2} x + h_1''' \sn^{n-4} x &&+ h_2''' \sn^{n-6} x &&+ \ldots) \cn x \dn x.
\end{alignat*}

M. Liouville a ensuite introduit, dans la question physique, la considération de la seconde solution de l'équation différentielle, d'où il a tiré des théorèmes du plus grand intérêt\footnote{\textit{Comptes rendus}, 1845, $1^{\text{er}}$ semestre, p.~1386 et 1609; \textit{Journal de Mathématiques}, t.~XI, p.~217 et 261.}. C'est également cette seconde solution, dont la nature et les propriétés ont été approfondies par M. Heine, qui a montré l'analogie de ces deux genres de \Example{27}fonctions de Lamé avec \Pg{2} les \Example{29}fonctions sphériques, et leurs rapports avec la théorie des fractions continues algébriques. On doit de plus à l'éminent géomètre une extension de ses profondes recherches à des équations différentielles linéaires du second ordre beaucoup plus générales, qui se rattachent aux \Example{37}intégrales abéliennes, comme celle de Lamé aux fonctions elliptiques\footnote{\textit{Journal de Crelle} (\textit{Beitrag zur Theorie des Anziehung und der Warme\Sic{1}}, t.~29); \textit{Journal de M.~Borchardt} (\textit{Ueber die Lameschen Functionen; Einige Eigenschaften der Lameschen Functionen}, dans le t.~56, et \textit{Die Lameschen Functionen verschiedener Ordnungen}, t.~57). Le premier de ces Mémoires, paru en 1845, mais daté du 19~avril 1844, contient une application de la seconde solution de l'équation de Lamé, qui a été par conséquent découverte par M.~Heine, indépendamment des travaux de M.~Liouville, et à la même époque.}.

Je me suis placé à un autre point de vue en me proposant d'obtenir, quel que soit $h$, l'\Example{39}intégrale générale de cette équation, et c'est l'objet principal des recherches qu'on va lire. On verra que la solution est toujours, comme dans les cas particuliers considérés par Lamé, une \Example{30}fonction uniforme de la variable, mais qui n'est plus doublement périodique. Elle est, en effet, donnée par la formule
\[
y = C F(x) + C' F(-x),
\]
ou\Sic{2} la fonction $F(x)$, qui satisfait à ces deux conditions
\begin{alignat*}{2}
&F(x + 2 K) &&= \mu F(x),\\
&F(x + 2iK') &&= \mu' F(x),
\end{alignat*}
dans lesquelles les facteurs $\mu$ et $\mu'$ sont des constantes, s'exprime comme il suit. Soit, pour un moment,
\[
\Phi(x) = \frac{H(x+\omega)}{\Theta(x)}\,
e^{\left[\lambda-\frac{\Theta'(\omega)}{\Theta(\omega)} \right] x} ,
\]
nous aurons
\[
F(x) = D^{n-1}_{x} \Phi(x)
- A_1 D^{n-3}_{x} \Phi(x)
+ A_2 D^{n-5}_{x} \Phi(x)
- \ldots ;
\]
les quantités $\sn^2 \omega$ et $\lambda^2$ sont des fonctions rationnelles du module et de $h$, et les coefficients $A_1$, $A_2$, \ldots, des fonctions entières. On a, par exemple,
\begin{align*}
A_1 &= \dfrac{(n-1)(n-2)}{2(2n-1)}
\left[ h + \dfrac{n(n+1)(1+k^2)}{3} \right], \\
A_2 &= \dfrac{ (n-1) (n-2) (n-3) (n-4) }{ 8 (2n-1) (2n-3) } \\
\times& \left[ h^2 + \dfrac{2n (n+1) (1+k^2)}{3} h
 + \dfrac{n^2 (n+1)^2}{9} (1+k^2)^2
  - \dfrac{2n (n+1) (2n-1)}{15} (1-k^2+k^4) \right],\\
&\qquad\dotfillgather
\end{align*}

\leavevmode\Pg{3}Je m'occuperai, avant de traiter le cas général où le nombre $n$ est quelconque, des cas particuliers de $n=1$ et $n=2$. Le premier s'applique à la \Example{6}rotation d'un corps solide autour d'un point fixe, lorsqu'il n'y a point de \Example{31}forces accélératrices, et nous conduira aux formules données par Jacobi dans son admirable Mémoire sur cette question (\textit{Œuvres complètes}, t.~II, p.~139, et \textit{Comptes rendus}, 30~juillet 1849). J'y rattacherai encore la détermination de la figure d'équilibre d'un ressort, qui a été le sujet de travaux de Binet et de Wantzel (\textit{Comptes rendus}, 1844, $1^{\mathrm{er}}$ semestre, p.~1115 et 1197). Le second se rapportant au \Example{51}pendule sphérique, j'aurai ainsi réuni quelques-unes des plus importantes applications qui aient été faites jusqu'ici de la théorie des fonctions elliptiques.

\setcounter{footnote}{0}\PaperStart{2}{§ I. Fonctions F(x) à multiplicateurs constants; éléments simples}
\SectionHead{I.}
La méthode que je vais exposer, pour intégrer l'\Example{21}équation de Lamé, repose principalement sur des expressions, par les quantités $\Theta(x)$, $H(x)$, \ldots, des fonctions $F(x)$, satisfaisant aux conditions énoncées tout à l'heure
\begin{alignat*}{3}
&F(x + 2 K) &&= \mu && F(x),\\
&F(x + 2iK') &&= \mu' && F(x),
\end{alignat*}
qui s'obtiennent ainsi:

Soit, en désignant par $A$ un facteur constant,
\[
f(x) = A \frac{H(x+\omega) e^{\lambda x}}{H(x)} ;
\]
les relations fondamentales
\begin{alignat*}{2}
&H(x+2 K) &&= -H(x),\\
&H(x+2iK') &&= -H(x) e^{-\frac{i\pi}{K} (x+iK')}
\end{alignat*}
donneront celles-ci:
\begin{alignat*}{2}
&f(x+2 K) &&= f(x) e^{2\lambda K},\\
&f(x+2iK') &&= f(x) e^{-\frac{i\pi\omega}{K} + 2i\lambda K'}.
\end{alignat*}

Disposant donc de $\omega$ et $\lambda$ de manière à avoir
\begin{alignat*}{2}
&\mu &&= e^{2\lambda K} ,\\
&\mu' &&= e^{-\frac{i\pi\omega}{K} + 2i\lambda K' },
\end{alignat*}
\Pg{4} on voit que le quotient $\frac{F(x)}{f(x)}$ est ramené aux \Example{24}fonctions doublement périodiques, d'où cette première forme générale et dont il sera souvent fait usage:
\[
F(x) = f(x) \Phi(x),
\]
la fonction $\Phi(x)$ n'étant assujettie qu'aux conditions
\[
\Phi(x + 2 K ) = \Phi(x), \qquad
\Phi(x + 2iK') = \Phi(x).
\]

En voici une seconde, qui est fondamentale pour notre objet. Je remarque que les relations
\begin{alignat*}{3}
& f(x + 2K ) &&= \mu && f(x),\\
& f(x + 2iK') &&= \mu' && f(x),
\end{alignat*}
ont pour conséquence celles-ci:
\begin{alignat*}{3}
& f(x - 2K) &&= \tfrac{1}{\mu } && f(x),\\
& f(x - 2iK') &&= \dfrac{1}{\mu'} && f(x),
\end{alignat*}
de sorte que le produit
\[
\Phi(z) = F(z) f(x-z)
\]
sera, quel que soit $x$, une fonction doublement périodique de $z$. Cela étant, nous allons calculer les \Example{63}résidus de $\Phi(z)$, pour les diverses valeurs de l'argument qui la rendent infinie, dans l'intérieur du \Example{62}rectangle des périodes; et, en égalant leur somme à zéro, nous obtiendrons immédiatement l'expression cherchée. Remarquons à cet effet que $f(x)$ ne devient infinie qu'une fois pour $x = 0$, et que, son résidu ayant pour valeur
\[
  \frac{AH(\omega)}{H'(0)},
\]
on peut disposer de $A$, de manière à le faire égal à l'unité. Posant donc, en adoptant cette détermination,
\[
  f(x) = \frac{ H'(0) H(x+\omega)e^{\lambda x} }{ H(\omega) H(x) },
\]
on voit que le résidu correspondant à la valeur $z = x$ de $\Phi(z)$ sera $-F(x)$. Ceux qui proviennent des \Example{56}pôles de $F(z)$ s'obtiennent ensuite \Pg{5} sous la forme suivante. Soit $z = a$ l'un d'eux, et posons en conséquence, pour $\varepsilon$ infiniment petit,
\begin{align*}
F(a+\varepsilon) &=
  A \varepsilon^{-1} +
  A_1 D_{\varepsilon} \varepsilon^{-1} +
  A_2 D_{\varepsilon}^2 \varepsilon^{-1} +
  \ldots +
  A_{\alpha} D_{\varepsilon}^{\alpha} \varepsilon^{-1} \\
  &\quad\ + a_0 + a_1 \varepsilon + a_2 \varepsilon^2 + \ldots, \\
f(x-a-\varepsilon) &=
  f(x-a) - \frac{\varepsilon}{1} D_x f(x-a) \\
&\quad\ +\frac{\varepsilon^2}{1 \cntrdot 2} D_x^2 f(x-a) -
  \ldots +
  \frac{(-1)^{\alpha} \varepsilon^{\alpha}}{1 \cntrdot 2 \ldots \alpha} D_x^{\alpha} f(x-a) + \ldots,
\end{align*}
le coefficient du terme en $\frac{1}{\varepsilon}$ dans le produit des seconds membres, qui est la quantité cherchée, se trouve immédiatement, en remarquant que
\[
D_{\varepsilon}^n \varepsilon^{-1} = (-1)^n \frac{1\cntrdot 2\ldots n}{\varepsilon^{n+1}},
\]
et a pour expression
\[
A f(x-a) + A_1 D_x f(x-a) +
A_2 D_x^2 f(x-a) + \ldots +
A_{\alpha} D_x^{\alpha} f(x-a) .
\]
La somme des résidus de la fonction $\Phi(z)$, égalée à zéro, nous conduit ainsi à la relation
\[
F(x) = \sum \left[
A f(x-a) + A_1 D_x f(x-a) + \ldots +
A_{\alpha} D_x^{\alpha} f(x-a) \right] ,
\]
où le signe $\sum$ se rapporte, comme il a été dit, à tous les pôles de $F(z)$ qui sont à l'intérieur du rectangle des périodes.

\setcounter{footnote}{0}\PaperStart{3}{§ II. Le cas des fonctions doublement périodiques}
\SectionHead{II.}
La fonction $F(x)$ comprend les fonctions doublement périodiques; en supposant égaux à l'unité les \Example{46}multiplicateurs $\mu$ et $\mu'$, je vais immédiatement rechercher ce que l'on tire, dans cette hypothèse, du résultat auquel nous venons de parvenir. Tout d'abord les relations
\[
\mu = e^{2\lambda K}, \qquad
\mu' = e^{-\frac{i\pi\omega}{K} + 2i\lambda K' }
\]
donnant nécessairement $\lambda=0$ et $\omega=2mK$, ou, ce qui revient au même, $\omega=0$, le nombre $m$ étant entier, la quantité $f(x) = \frac{H'(0) H(x+\omega) }{ H(\omega) H(x)} e^{\lambda x}$ devient infinie et la formule semble inapplicable. Mais il arrive seulement qu'elle subit un changement de forme analytique, qui s'obtient de la manière la plus facile, comme on va voir. Supposons, en effet, $\lambda=0$ et $\omega$ infiniment \Pg{6} petit, on aura, en développant suivant les \Example{16}puissances croissantes de $\omega$,
\begin{gather*}
  \frac{H'(0)}{H(\omega)}
= \frac{1}{\omega}
+ \left( \frac{1+k^2}{6} - \frac{J}{2K}\right) \omega
+ \ldots,
\\
  \frac{H(x+\omega)}{H(x)}
= 1 + \frac{H'(x)}{H(x)}\omega + \ldots;
\end{gather*}
d'où
\[
  f(x)
= \frac{1}{\omega} + \frac{H'(x)}{H(x)}
+ \left( \frac{1+k^2}{6} - \frac{J}{2K} \right) \omega
+ \ldots.
\]

D'autre part, observons que les coefficients $A$, $A_1$, \ldots\ doivent être considérés comme dépendants de $\omega$, et qu'on aura en particulier
\[
  A = \mathrm{a} + \mathrm{a}'\omega + \ldots,
\]
$\mathrm{a}$, $\mathrm{a}'$, \ldots\  désignant les valeurs de $A$ et de ses dérivées par rapport à $\omega$ pour $\omega = 0$. Nous obtenons donc, en n'écrivant point les termes qui contiennent $\omega$ en facteur,
\[
  A f(x-a) = \frac{\mathrm{a}}{\omega} + \mathrm{a}'
+ \mathrm{a}\frac{H'(x-a)}{H(x-a)} + \ldots
\]
et, par conséquent,
\[
  \sum A f(x-a)
= \frac{1}{\omega}\sum\mathrm{a} + \sum\mathrm{a}'
+ \sum\mathrm{a}\,\frac{H'(x-a)}{H(x-a)} + \ldots.
\]

Or on voit que le coefficient de $\frac{1}{\omega}$ disparaît, les quantités $\mathrm{a}$ ayant une somme nulle comme résidus d'une fonction doublement périodique, et la différentiation donnant immédiatement, pour $\omega = 0$,
\[
  D_x f(x)  = D_x  \frac{H'(x)}{H(x)}, \qquad
  D^2_x f(x) = D^2_x \frac{H'(x)}{H(x)}, \qquad\ldots,
\]
nous parvenons à l'expression suivante, où $\mathrm{a}$, $\mathrm{a}_1$, \ldots, $\mathrm{a}_{\alpha}$ sont les valeurs de $A$, $A_1$, \ldots, $A_{\alpha}$ pour $\omega = 0$:
\[
  F(x)
= \sum\mathrm{a}' + \sum\left[
  \mathrm{a}                   \dfrac{H'(x-a)}{H(x-a)}
+ \mathrm{a}_1      D_x        \dfrac{H'(x-a)}{H(x-a)} + \ldots
+ \mathrm{a}_{\alpha} D_x^{\alpha} \dfrac{H'(x-a)}{H(x-a)}
  \right].
\]

C'est la formule que j'ai établie directement, pour les fonctions doublement périodiques, dans une \textit{Note sur la théorie des fonctions elliptiques}, ajoutée à la sixième édition du \textit{Traité de Calcul différentiel et de Calcul intégral} de Lacroix.

\setcounter{footnote}{0}\PaperStart{4}{§ III. Quotients de produits de fonctions Θ et H; fonctions φ(x) et χ(x)}
\SectionHead{III.}
\leavevmode\Pg{7}Revenant au cas général pour donner des exemples de la détermination de la fonction $f(x)$, qui joue le rôle d'\Example{18}élément simple, et du calcul des coefficients $A$, $A_1$, $A_2$, \ldots, je considérerai ces deux expressions:
\begin{align*}
F(x)   &= \frac{\Theta (x+a) \Theta (x+b) \ldots \Theta(x+l) e^{\lambda x}}{\Theta^n(x)}, \\
F_1(x) &= \frac{H(x+a) H(x+b) \ldots H(x+l) e^{\lambda x}}{\Theta^n(x)},
\end{align*}
où $a$, $b$, \ldots, $l$ sont des constantes au nombre de $n$. On trouve d'abord aisément leurs multiplicateurs, au moyen des relations
\begin{alignat*}{2}
&\Theta(x+2K)  &&= +\Theta(x),\\
&H(x+2K)       &&= -H(x),     \\
&\Theta(x+2iK')&&= -\Theta(x) e^{-\frac{i\pi}{K}(x+iK')}, \\
&H(x+2iK')     &&= -H(x)      e^{-\frac{i\pi}{K}(x+iK')}.
\end{alignat*}
Elles montrent qu'en posant
\[
\omega = a + b + \ldots + l, \\
\]
puis, comme précédemment,
\begin{align*}
\mu &= e^{2\lambda K} , \\
\mu'&= e^{-\frac{i\pi\omega}{K} + 2i\lambda K'} ,
\end{align*}
on aura
\begin{alignat*}{5}
&F(x+2K ) &&= \mu &&F(x), &&\qquad F_1(x+2K ) &&= (-1)^n \mu F_1(x), \\
&F(x+2iK') &&= \mu'&&F(x), &&\qquad F_1(x+2iK') &&= \mu' \, F_1(x).
\end{alignat*}

Il en résulte que, quand $n$ est pair, la fonction
\[
f(x) = \frac{ H'(0) H(x+\omega) e^{\lambda x}}{H(\omega) H(x) },
\]
ayant ces quantités $\mu$ et $\mu'$ pour multiplicateurs, peut servir d'élément simple pour nos deux expressions; mais il n'en est plus de même relativement à la seconde $F_1(x)$, dans le cas où $n$ est impair: on voit aisément qu'il \Pg{8} faut prendre alors pour élément simple la fonction
\[
f_1(x) =
\frac{H'(0) \Theta(x+\omega) e^{\lambda x}}{\Theta(\omega) H(x)} ,
\]
afin de changer le signe du premier multiplicateur, le résidu correspondant à $x = 0$ étant d'ailleurs égal à l'unité. Cela posé, comme $F(x)$ et $F_1(x)$ ne deviennent infinies que pour $x = iK'$, ce sont les quantités $f(x-iK')$ et $f_1(x-iK')$ qui figureront dans notre formule. Il convient de leur attribuer une désignation particulière, et nous représenterons dorénavant, la première par $\varphi(x)$ et la seconde par $\chi(x)$, en observant que les relations
\begin{align*}
\Theta(x+iK') &=
iH(x) e^{-\frac{i\pi}{4K}(2x+iK')} ,\\
H(x+iK') &=
i\Theta(x) e^{-\frac{i\pi}{4K}(2x+iK')}
\end{align*}
donnent facilement, après y avoir changé $x$ en $-x$, ces valeurs:
\begin{align*}
\varphi(x) &=
\frac{H'(0) \Theta(x+\omega) e^{\lambda x}}{\sqrt{\mu'} H(\omega) \Theta(x)}, \\
\chi(x) &=
\frac{H'(0) H(x+\omega) e^{\lambda x}}{\sqrt{\mu'} \Theta(\omega) \Theta(x)}.
\end{align*}

Nous avons maintenant à calculer dans les développements de $F(iK'+\varepsilon)$ et $F_1(iK' + \varepsilon)$, suivant les puissances croissantes de $\varepsilon$, la partie qui renferme les puissances négatives de cette quantité, et qu'on pourrait, pour abréger, nommer la \Example{49}partie principale. A cet effet, je remarque qu'en faisant, pour un moment,
\[
F(x) = \frac{\Pi(x)}{\Theta^n(x)}, \qquad
F_1(x) = \frac{\Pi_1(x)}{\Theta^n(x)},
\]
on aura
\[
F(iK' +\varepsilon) = \frac{\sqrt{\mu'} \Pi_1(\varepsilon)}{H^n(\varepsilon)}, \qquad
F_1(iK' +\varepsilon) = \frac{\sqrt{\mu'} \Pi(\varepsilon)}{H^n(\varepsilon)}.
\]

Nous développerons donc $\Pi(\varepsilon)$ et $\Pi_1(\varepsilon)$, par la formule de Maclaurin, jusqu'aux termes en $\varepsilon^{n-1}$, et nous multiplierons par la partie principale de $\frac{1}{H^n(\varepsilon)}$, qui s'obtient, comme on va voir, au moyen de la fonction de M.~Weierstrass:
\[
\Al(x)_1 = x - \frac{1+k^2}{6} x^3 + \frac{1+4k^2+k^4}{120} x^5 - \ldots.
\]

\leavevmode\Pg{9}On a en effet, d'après la définition même de l'illustre analyste,
\[
H(x) =
H'(0) e^{\frac{J x^2}{2K}} \Al(x)_1 ,
\]
et l'on en déduit
\begin{align*}
\left[ \frac{H'(0)}{H(\varepsilon)} \right]^n
&=
e^{-\frac{n J \varepsilon^2}{2K}}
\left[ \varepsilon - \frac{1+k^2}{6} \varepsilon^3 +
\frac{1+4k^2+k^4}{120} \varepsilon^5 - \ldots \right]^{-n} \\
&=
e^{-\frac{n J \varepsilon^2}{2K}}
\left[ \frac{1}{\varepsilon^n} + \frac{n(1+k^2)}{6} \frac{1}{\varepsilon^{n-2}} + \ldots \right] \\
&=
\frac{1}{\varepsilon^n} +
n \left( \frac{1+k^2}{6} - \frac{J}{2K} \right) \frac{1}{\varepsilon^{n-2}} + \ldots .
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{§ IV. Le cas de deux facteurs; intégrales de produits φ(x,a)φ(x,b)}
\SectionHead{IV.}
Je vais appliquer ce qui précède au cas le plus simple, en supposant $n = 2$ et $\lambda = 0$, ce qui donnera
\begin{align*}
F(x) &=
\frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)} ,\\
F_1(x) &=
\frac{H(x+a) H(x+b)}{\Theta^2(x)} ,
\end{align*}
et, par conséquent
\begin{alignat*}{3}
\frac{1}{\sqrt{\mu'}} \Pi(\varepsilon)\Sic{3} &=
H(a) H(b) &&+
\left[H(a) H'(b) + H(b) H'(a)\right] \varepsilon &&+ \ldots, \\
\frac{1}{\sqrt{\mu'}} \Pi_1(\varepsilon)\Sic{4} &=
\Theta(a) \Theta(b) &&+
\left[\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a)\right] \varepsilon &&+ \ldots.
\end{alignat*}
Maintenant la partie principale de $\frac{1}{H^2(\varepsilon)}$ ne contenant que le seul terme $\frac{1}{H'^2(0)}\frac{1}{\varepsilon^2}$, on a immédiatement
\begin{alignat*}{4}
&\frac{H'^2(0)}{\sqrt{\mu'}} F(iK'+\varepsilon)
&&=
\frac{H(a) H(b)}{\varepsilon^2} &&+
\frac{H(a) H'(b) + H(b) H'(a)}{\varepsilon} &&+ \ldots, \\
&\frac{H'^2(0)}{\sqrt{\mu'}} F_1(iK'+\varepsilon)
&&=
\frac{\Theta(a) \Theta(b)}{\varepsilon^2} &&+
\frac{\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a)}{\varepsilon} &&+ \ldots,
\end{alignat*}
et, par conséquent, ces deux relations
\begin{multline*}
\frac{H'^2(0) \Theta(x+a) \Theta(x+b)}{\sqrt{\mu'} \Theta^2(x)} \\
\shoveright{
= -H(a) H(b) \varphi'(x) +
\left[H(a) H'(b) + H(b) H'(a) \right] \varphi(x), }\\
\shoveleft{
\frac{H'^2(0) H(x+a) H(x+b)}{\sqrt{\mu'} \Theta^2(x)} } \\
=
-\Theta(a) \Theta(b) \varphi'(x) +
\left[\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a) \right] \varphi(x) .
\end{multline*}

\leavevmode\Pg{10}En y remplaçant $\varphi(x)$ par sa valeur
\[
\frac{H'(0) \Theta(x+a+b)}{\sqrt{\mu'}H(a+b)\Theta(x)},
\]
je les écrirai sous la forme suivante, qui est plus simple:
\begin{multline*}
\frac{H'(0) H(a+b) \Theta(x+a) \Theta(x+b)}{H(a)H(b)\Theta^2(x)} \\
\shoveright{=
- D_x \frac{\Theta(x+a+b)}{\Theta(x)}
+ \left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)} \right]
\frac{\Theta(x+a+b)}{\Theta(x)}, }
\\
\shoveleft{
\frac{H'(0) H(a+b) H(x+a) H(x+b)}{\Theta(a)\Theta(b)\Theta^2(x)} }\\
=
- D_x \frac{\Theta(x+a+b)}{\Theta(x)}
+ \left[ \frac{\Theta'(a)}{\Theta(a)} + \frac{\Theta'(b)}{\Theta(b)} \right]
\frac{\Theta(x+a+b)}{\Theta(x)} .
\end{multline*}
On en tire d'abord, à l'égard des fonctions $\Theta$, cette remarque que, sous la condition
\[
a+b+c+d=0,
\]
on a l'égalité\footnote{Elle a été donnée par Jacobi, \textit{Journal de Crelle} (\textit{Formulæ novæ in theoria transcendentium ellipticarum fundamentales}, t.~15, p.~199).}
\begin{align*}
H'(0) H(a+b) H(a+c) H(b+c)
&= \Theta'(a) \Theta(b) \Theta(c) \Theta(d) \\
&+\, \Theta'(b) \Theta(c) \Theta(d) \Theta(a) \\
&+\, \Theta'(c) \Theta(d) \Theta(a) \Theta(b) \\
&+\, \Theta'(d) \Theta(a) \Theta(b) \Theta(c).
\end{align*}

Mais c'est une autre conséquence que j'ai en vue, et qu'on obtient en mettant la première, par exemple, sous la forme
\[
\Phi(x) = py - y',
\]
où $\Phi(x)$ désigne le \Example{58}premier membre, $y$ la fonction $\frac{\Theta(x+a+b)}{\Theta(x)}$ et $p$ la constante $\frac{H'(a)}{H(a)}+\frac{H'(b)}{H(b)}$.

Si nous multiplions par $e^{-px}$, elle devient, en effet,
\[
\Phi(x)e^{-px} = -D_x (y e^{-px}),
\]
d'où
\[
\int \Phi(x) e^{-px}\, dx = -y e^{-px}.
\]

Ce résultat appelle l'attention sur un cas particulier des fonctions $\varphi(x)$, \Pg{11} où, par suite d'une certaine détermination de $\lambda$, elles ne renferment plus qu'un paramètre. On voit qu'en posant
\[
\varphi(x,a)
= \frac{H'(0) \Theta(x+a)}{\sqrt{\mu'} H(a) \Theta(x)}\:
e^{-\frac{H'(a)}{H(a)}x},
\]
ce qui entraîne, pour le multiplicateur $\mu'$, la valeur
\[
\mu' = e^{ -\frac{i\pi a}{K} - 2iK' \frac{H'(a)}{H(a)} },
\]
l'intégrale $\int\varphi(x, a)\varphi(x, b)\, dx$ s'obtient \Example{66}sous forme finie explicite. Un calcul facile conduit en effet à la relation
\[
\int\varphi(x, a)\varphi(x, b)\, dx
= -\varphi(x,a+b)
e^{ \left[ \frac{H'(a+b)}{H(a+b)} - \frac{H'(a  )}{H(a  )}
  - \frac{H'(b  )}{H(b  )} \right](x-iK')}.
\]
Faisons, en second lieu,
\[
\chi(x,a) = \frac{ H'(0) H(x+a)  }{ \sqrt{\mu'} \Theta(a) \Theta(x) }\,
e^{ -\frac{\Theta'(a)}{\Theta(a)} x },
\]
en désignant alors par $\mu'$ la quantité
\[
\mu' = e^{ -\frac{i\pi a}{K} - 2iK'\frac{\Theta'(a)}{\Theta(a) }},
\]
et nous aurons semblablement
\[
\int\chi(x, a)\chi(x, b)\, dx
= -\varphi(x,a+b)
e^{ \left[ \frac{H'(a+b)}{H(a+b)} - \frac{\Theta'(a  )}{\Theta(a  )}
  - \frac{\Theta'(b  )}{\Theta(b  )} \right](x-iK') }.
\]
On en déduit aisément qu'en désignant par $a$ et $b$ deux racines, d'abord de l'équation $H'(x) = 0$, puis de l'équation $\Theta'(x) = 0$, on aura, dans le premier cas,
\[
\int_0^{2K} \varphi(x,a)\varphi(x,b)\, dx = 0;
\]
et dans le second,
\[
\int_0^{2K} \chi(x,a)\chi(x,b)\, dx = 0,
\]
sous la condition que les deux racines ne soient point égales et de signes contraires. Si l'on suppose $b = -a$, nous obtiendrons
\begin{align*}
\int_0^{2K} \varphi(x,a) \varphi(x,-a)\, dx
&= 2\left( J - \frac{K}{\sn^2 a} \right),
\\
\int_0^{2K} \chi(x,a) \chi(x,-a)\, dx
&= 2\left( J - k^2 K \sn^2 a \right).
\end{align*}
\Pg{12} On voit les recherches auxquelles ces théorèmes ouvrent la voie et que je me réserve de poursuivre plus tard; je me borne à les indiquer succinctement, afin de montrer l'importance des fonctions $\varphi(x)$ et $\chi(x)$. Voici maintenant comment on parvient à les définir par des équations différentielles.

\setcounter{footnote}{0}\PaperStart{6}{§ V. Relation entre φ(x) et χ(x); développement de χ(iK'+ε)}
\SectionHead{V.}
Nous remarquerons, en premier lieu, que les fonctions $\varphi(x)$ et $\chi(x)$ peuvent être réduites l'une à l'autre; leurs expressions, si l'on y remplace le multiplicateur $\mu'$ par sa valeur, étant, en effet,
\begin{align*}
  \varphi(x,\omega) &=
  \frac{ H'(0)\,\Theta(x+\omega) }{ H(\omega)\,\Theta(x) }\,
  e^{- \frac{ H'(\omega) }{ H(\omega) }(x-iK')
     + \frac{ i\pi\omega }{ 2K }} ,
\\
  \chi(x,\omega) &=
  \frac{ H'(0)\,H(x+\omega) }{ \Theta(\omega)\,\Theta(x) }\,
  e^{- \frac{\Theta'(\omega) }{ \Theta(\omega) }(x-iK')
     + \frac{ i\pi\omega }{ 2K }} ,
\end{align*}
on en déduit facilement les relations suivantes:
\begin{align*}
  \varphi(x,\omega+iK') &= \chi(x,\omega), \\
  \chi(x,\omega+iK') &= \varphi(x,\omega),
\end{align*}
dont nous ferons souvent usage. Cette propriété établie, nous rechercherons le développement, suivant les puissances croissantes de $\varepsilon$, de $\chi(iK'+\varepsilon)$, qui jouera plus tard un rôle important, et dont nous allons, comme on va voir, tirer l'équation différentielle que nous avons en vue. Pour le former, je partirai de l'égalité
\[
  D_x \log\chi(x)
= \frac{ H'(x+\omega) }{ H(x+\omega) }
- \frac{ \Theta'(x) }{ \Theta(x) }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) },
\]
d'où l'on déduit
\[
 D_{\varepsilon} \log\chi(iK' + \varepsilon)
= \frac{ \Theta'(\omega+\varepsilon) }{ \Theta(\omega+\varepsilon) }
- \frac{ H'(\varepsilon) }{ H(\varepsilon) }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) }.
\]
Cela posé, nous aurons d'abord
\[
  \frac{ \Theta'(\omega+\varepsilon) }{ \Theta(\varpi+\varepsilon)\Sic{5} }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) }
= \varepsilon D_{\omega}
  \frac{ \Theta'(\omega) }{ \Theta(\omega) }
+ \frac{ \varepsilon^2 }{ 1\cntrdot 2 } D_{\omega}^2
  \frac{ \Theta'(\omega) }{ \Theta(\omega) } + \cdots ;
\]
mais, l'équation de Jacobi
\[
  D_x \frac{ \Theta'(x) }{ \Theta(x) }
= \frac{J}{K} - k^2 \sn^2 x
\]
donnant en général
\[
   D_x^{n+1} \frac{ \Theta'(x) }{ \Theta(x) }
=- D_x^n k^2 \sn^2 x,
\]
\Pg{13} ce développement prend cette nouvelle forme
\begin{multline*}
  \frac{\Theta'(\omega+\varepsilon)}{\Theta(\omega+\varepsilon)}
- \frac{\Theta'(\omega)}{\Theta(\omega)} \\
= \varepsilon \left( \frac{J}{K} - k^2\sn^2\omega \right)
- \frac{\varepsilon^2}{1\cntrdot 2}
  D_{\omega} k^2 \sn^2\omega
- \frac{\varepsilon^3}{1\cntrdot 2\cntrdot 3}
  D_{\omega}^2 k^2 \sn^2\omega - \ldots.
\end{multline*}
Joignons-y le résultat qu'on tire de l'équation de M.~Weierstrass:
\[
  H(\varepsilon)
= H'(0)
  e^{ \frac{J\varepsilon^2}{2K} }
  \Al(\varepsilon)_1,
\]
en prenant la \Example{14}dérivée logarithmique des deux membres:
\[
  \frac{H'(\varepsilon)}{H(\varepsilon)}
= \varepsilon \frac{J}{K}
+ \frac{\Al'(\varepsilon)_1}{\Al(\varepsilon)_1},
\]
et nous aurons
\[
  D_{\varepsilon} \log \chi(iK' + \varepsilon)
= -\varepsilon k^2 \sn^2\omega
- \frac{\varepsilon^2}{1\cntrdot 2} D_{\omega} k^2 \sn^2\omega
- \cdots - \frac{\Al'(\varepsilon)_1}{\Al(\varepsilon)_1} ,
\]
d'où, par conséquent,
\begin{multline*}
\chi(iK' + \varepsilon)
= \frac{e^{- \frac{\varepsilon^2}{2} k^2\sn^2\omega
            - \frac{\varepsilon^3}{2\cntrdot 3}
     D_{\omega} k^2\sn^2\omega - \ldots }}{\Al(\varepsilon)_1}
\\
= e^{- \frac{\varepsilon^2}{2} k^2\sn^2\omega
      - \frac{\varepsilon^3}{2\cntrdot 3}
        D_{\omega} k^2\sn^2\omega - \ldots }
   \left( \frac{1}{\varepsilon} + \frac{1+k^2}{6}\varepsilon
        + \frac{7+8k^2+7k^4}{360}\varepsilon^3 + \cdots \right),
\end{multline*}
sans qu'il soit besoin d'introduire un facteur constant dans le second membre, puisque le premier terme de son développement est $\frac{1}{\varepsilon}$, comme il le faut d'après la nature de la fonction $\chi(x)$. Cette formule donne le résultat cherché par un calcul facile; elle montre qu'en posant
\[
  \chi(iK' + \varepsilon)
= \frac{1}{\varepsilon} - \frac{1}{2}\Omega \varepsilon
- \frac{1}{3}\Omega_1 \varepsilon^2
- \frac{1}{8}\Omega_2 \varepsilon^3 + \ldots,
\]
on aura
\begin{align*}
  \Omega\  &= k^2 \sn^2\omega - \frac{1+k^2}{3},  \\
  \Omega_1 &= k^2 \sn\omega\cn\omega\dn\omega,  \\
  \Omega_2 &= k^4 \sn^4\omega - \frac{2(k^2+k^4)}{3}\sn^2\omega
            - \frac{7-22k^2+7k^4}{45},  \\
  \dotfillalign
\end{align*}
En voici une première application.

\setcounter{footnote}{0}\PaperStart{7}{§ VI. Intégration de l'équation de Lamé pour n=1}
\SectionHead{VI.}
\leavevmode\Pg{14}Considérons, pour la décomposer en éléments simples, la fonction
\[
k^2\sn^2 x\chi(x),
\]
qui a les multiplicateurs de $\chi(x)$ et ne devient infinie que pour $x = iK'$. On devra, à cet effet, en posant $x = iK' + \varepsilon$, former la partie principale de son développement suivant les puissances croissantes de $\varepsilon$, que nous obtenons immédiatement en multipliant \Example{41}membre à membre les deux égalités
\begin{align*}
\chi(iK' + \varepsilon) & =
\frac{1}{\varepsilon} - \frac{1}{2} \Omega \varepsilon + \ldots, \\
\frac{1}{\sn^2 \varepsilon} & =
\frac{1}{\varepsilon^2} + \frac{1}{3} \left(1 + k^2\right) + \ldots.
\end{align*}
Il vient ainsi
\begin{align*}
k^2 \sn^2 (iK' + \varepsilon) \chi (iK' + \varepsilon) & =
\frac{1}{\varepsilon^3} + \left[\frac{1}{3}\left(1+k^{2}\right) - \frac{1}{2} \Omega \right] \frac{1}{\varepsilon} + \ldots \\
& = \frac{1}{2} D^2_{\varepsilon} \varepsilon^{-1} + \left[\frac{1}{2}\left( 1+k^2 \right) - \frac{1}{2} k^2 \sn^2 \omega \right] \varepsilon^{-1} + \ldots,
\end{align*}
et l'on en conclut la formule suivante:
\[
k^2 \sn^2 (x) \chi (x) = \frac{1}{2} D^2_x \chi (x) + \left[\frac{1}{2}\left( 1+k^2 \right) - \frac{1}{2} k^2 \sn^2 \omega \right] \chi (x).
\]
Elle montre que, en posant $y = \chi (x)$, nous obtenons une solution de l'équation linéaire du second ordre
\[
\frac{d^2 y}{dx^2} = \left(2k^2 \sn^2 x - 1 - k^2 + k^2 \sn^2 \omega \right)y,
\]
qui est celle de Lamé dans le cas le plus simple où l'on suppose $n = 1$, la constante $h = -1-k^2 + k^2 \sn^2 \omega$ étant quelconque, puisque $\omega$ est arbitraire; et, comme cette équation ne change pas lorsqu'on change $x$ en $-x$, la solution obtenue en donne une seconde, $y = \chi(-x)$, d'où, par suite, l'intégrale complète sous la forme
\[
y = C \chi(x) + C' \chi(-x).
\]
A ce résultat il est nécessaire de joindre ceux qu'on obtient quand on remplace successivement $\omega$ par $\omega + iK'$, $\omega + K$, $\omega + K + iK'$, ce qui conduit aux équations
\begin{align*}
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{1}{\sn^2 \omega} \right) y, \\
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{k^2 \cn^2 \omega}{\dn^2 \omega} \right) y, \\
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{\dn^2 \omega}{\cn^2 \omega} \right) y.
\end{align*}
\Pg{15} La première, d'après l'égalité $\chi(x,\omega + iK') = \varphi (x,\omega)$, a pour intégrale
\[
y = C \varphi (x) + C' \varphi (-x) ;
\]
et, en introduisant ces nouvelles fonctions, à savoir:
\begin{align*}
i \chi_1 (x,\omega) & =  \chi (x,\omega + K), \\
i \varphi_1 (x,\omega) & =  \varphi (x,\omega + K),
\end{align*}
nous aurons, sous une forme semblable, pour la seconde et la troisième:
\begin{align*}
y & = C \chi_1 (x) + C'  \chi_1 (-x),\\
y & = C \varphi_1 (x) + C' \varphi_1 (-x).
\end{align*}
Les expressions de $\varphi_1 (x)$ et $\chi_1 (x)$ s'obtiennent aisément à l'aide des fonctions $\Theta_1(x) = \Theta (x + K)$, $H_1 (x) = H(x + K)$; on trouve ainsi
\begin{align*}
\varphi_1(x,\omega) & =
\frac{H'(0)\Theta_1 (x+\omega)}{H_1(\omega)\Theta(x)}\,
e^{ -\frac{H'_1(\omega)}{H_1(\omega)} (x-iK')
    + \frac{i\pi \omega}{2K} } ,
\\
\chi_1(x,\omega) & =
\frac{H'(0) H_1(x+\omega)}{\Theta_1(\omega)\Theta(x)}\,
e^{ -\frac{\Theta'_1(\omega)}{\Theta_1(\omega)} (x-iK')
    + \frac{i\pi \omega}{2K}} .
\end{align*}
Nous allons en voir un premier usage dans la recherche des solutions de l'équation de Lamé par des fonctions doublement périodiques.

\setcounter{footnote}{0}\PaperStart{8}{§ VII. Les solutions doublement périodiques pour n=1; intégrale complète}
\SectionHead{VII.}
Nous supposons à cet effet $\omega = 0$ dans les équations précédentes, en exceptant toutefois celle où se trouve le terme $\frac{1}{\sn^2 \omega}$ qui deviendrait infini. On obtient ainsi, pour la constante $h$, les déterminations suivantes:
\[
h = -1 - k^2, \quad h = -1, \quad h = -k^2.
\]
Ce sont précisément les quantités qu'on trouve en appliquant la méthode de Lamé; et en même temps nous tirons des valeurs des fonctions $\chi(x)$, $\chi_1(x)$, $\varphi_1(x)$, pour $\omega = 0$, les solutions auxquelles conduit son analyse:
\[
y = \sqrt{k  } \frac{     H   (x)}{\Theta (x)}, \quad
y = \sqrt{kk'} \frac{     H_1 (x)}{\Theta (x)}, \quad
y = \sqrt{k' } \frac{\Theta_1 (x)}{\Theta (x)},
\]
ou, plus simplement, puisqu'on peut les multiplier par des facteurs constants,
\[
y = \sn x, \quad y = \cn x , \quad  y =\dn x.
\]
\Pg{16} Mais une circonstance se présente maintenant, qui demande un examen attentif. On ne peut plus, en effet, déduire de ces expressions d'autres qui en soient distinctes par le changement de signe de la variable, et il faut, par suite, employer une nouvelle méthode pour obtenir l'intégrale complète. Représentons, dans ce but, la solution générale de l'une quelconque de nos trois équations, en laissant $\omega$ indéterminé, par la formule
\[
  y = CF(x,\omega) + C'F(-x,\omega).
\]
Je la mettrai d'abord sous cette forme équivalente
\[
  y = CF(x,\omega) + C'F(x,-\omega);
\]
puis, en développant suivant les puissances croissantes de $\omega$, je ferai
\[
  F(x,\omega) = F_0(x) + \omega F_1(x) + \omega^2 F_2(x) + \ldots,
\]
ce qui permettra d'écrire
\[
y =         (C + C')F_0(x)
  + \omega  (C - C')F_1(x)
  + \omega^2(C + C')F_2(x) + \ldots,
\]
ou encore
\[
y = C_0F_0(x) + C_1F_1(x) + \omega C_0F_2(x)\Sic{6} + \ldots,
\]
en posant, d'après la méthode de d'Alembert,
\[
C_0 = C + C',\qquad  C_1 = \omega(C - C').
\]

Si l'on suppose maintenant $\omega = 0$, on parvient à la formule
\[
y = C_0F_0(x) + C_1F_1(x),
\]
qu'il faudra appliquer en faisant successivement
\[
F(x,\omega) = \chi(x),\quad
F(x,\omega) = \chi_1(x), \quad
F(x,\omega) = \varphi_1(x);
\]
mais le calcul sera plus simple si l'on prend
\begin{align*}
   F(x,\omega)
&= \frac{ H(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ \Theta'(\omega) }{ \Theta(\omega) }x} ,
\\
   F(x,\omega)
&= \frac{ H_1(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ \Theta_1'(\omega) }{ \Theta_1(\omega) }x} ,
\\
   F(x,\omega)
&= \frac{ \Theta_1(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ H_1'(\omega) }{ H_1(\omega) }x} ,
\end{align*}
\Pg{17} ces quantités ne différant des précédentes que par des facteurs constants. Observant donc que, pour $\omega = 0$, on a
\[
D_{\omega} \frac{\Theta' (\omega)}{\Theta (\omega)} = \frac{J}{K},\quad
D_{\omega} \frac{\Theta'_1 (\omega)}{\Theta_1 (\omega)} = \frac{J}{K} - k^2,\quad
D_{\omega} = \frac{H'_1 (\omega)}{H_1 (\omega)}\Sic{7} = \frac{J}{K} - 1,
\]
nous obtenons immédiatement les valeurs que prennent leurs dérivées par rapport à $\omega$, dans cette hypothèse de $\omega = 0$
\begin{align*}
F_1 (x) & = \frac{H' (x)}{\Theta (x)} - \frac{J H (x)}{K \Theta (x)} x,\\
F_1 (x) & = \frac{H'_1 (x)}{\Theta (x)} - \frac{(J - k^2 K) H_1 (x)}{K \Theta (x)} x,\\
F_1 (x) & = \frac{\Theta'_1 (x)}{\Theta (x)} - \frac{(J - K) \Theta_1 (x)}{K \Theta (x)} x.
\end{align*}

La solution générale de l'équation de Lamé, dans les cas particuliers que nous venons de considérer, peut donc se représenter par les formules suivantes:
\begin{align*}
\tag*{\primo} h &= -1 - k^2, &
  y &= C \sn x + C' \sn x \left[ \frac{H'(x)}{H(x)} - \frac{J}{K} x \right],
\\
\tag*{\secundo} h &= -1, &
  y &= C \cn x + C' \cn x \left[ \frac{H'_1 (x)}{H_1 (x)} - \frac{J-k^2 K}{K} x \right],
\\
\tag*{\tertio} h &= - k^2, &
  y &= C \dn x + C' \dn x \left[ \frac{\Theta'_1 (x)}{\Theta_1 (x)} - \frac{J-K}{K} x \right].
\end{align*}

\setcounter{footnote}{0}\PaperStart{9}{§ VIII. Développement des quotients de fonctions Θ et H en séries simples}
\SectionHead{VIII.}
Un dernier point me reste à traiter avant d'aborder, au moyen des résultats qui viennent d'être obtenus, le problème de la \Example{64}rotation d'un corps autour d'un point fixe, dans le cas où il n'y a point de forces accélératrices. On a vu que les quantités $\varphi (x)$, $\chi (x)$, $\varphi_1 (x)$, $\chi_1 (x)$ sont les produits d'une exponentielle par les fonctions périodiques
\[
\frac{H'(0) \Theta  (x + \omega)}{H      (\omega) \Theta (x)},\quad
\frac{H'(0) H       (x + \omega)}{\Theta (\omega) \Theta (x)},\quad
\frac{H'(0) \Theta_1(x + \omega)}{H      (\omega)\Sic{8} \Theta (x)},\quad
\frac{H'(0) H_1     (x + \omega)}{\Theta (\omega)\Sic{9} \Theta (x)},
\]
développables par conséquent en séries simples de sinus et cosinus de multiples entiers de $\frac{\pi x}{K}\Sic{10}$. Ces séries ont été données pour la première fois par Jacobi, à l'occasion même de ses recherches sur la rotation; et, comme l'observe l'illustre auteur, elles sont d'une grande importance dans la \Pg{18} théorie des fonctions elliptiques. Je vais montrer comment on peut y parvenir au moyen de l'équation suivante:
\begin{multline*}
\int_0^{2K} F(x_0+x)\, dx + \int_0^{2iK'} F(x_0+2K+x)\, dx \\
-\int_0^{2K} F(x_0+2iK'+x)\, dx - \int_0^{2iK'} F(x_0+x)\, dx
=2i\pi S,
\end{multline*}
ou\Sic{11}, les quatre intégrales étant rectilignes, $S$ représente la somme des résidus de la fonction $F(x)$ qui correspondent aux pôles situés à l'intérieur du rectangle dont les sommets ont pour \Example{2}affixes les quantités $x_0$, $x_0+2K$, $x_0+2K+2iK'$, $x_0+2iK'$. Supposons à cet effet qu'on ait:
\begin{alignat*}{3}
&F(x+ 2K) &&= \mu &&F(x),\\
&F(x + 2iK') &&= \mu' &&F(x),
\end{alignat*}
on obtiendra la relation
\[
(1-\mu') \int_0^{2K} F(x_0+x)\, dx -
(1-\mu) \int_0^{2iK'}F(x_0+x)\, dx = 2i\pi S,
\]
et si l'on admet en outre que le multiplicateur $\mu$ soit égal à l'unité, on en conclura le résultat suivant:
\[
\int_0^{2K} F(x_0+x)\, dx = \frac{2i\pi S}{1-\mu'}.
\]
Cela posé, soit, en désignant par $n$ un nombre entier quelconque,
\[
F(x)= \frac{H'(0)\Theta(x+\omega)}{H(\omega)\Theta(x)}\,
e^{-\frac{i\pi n x}{K}} ,
\]
on aura
\[
\mu=1, \qquad
\mu' = e^{-\frac{i\pi}{K}(\omega+2niK')},
\]
et, en limitant la constante $x_0$ de telle sorte que le pôle unique de $F(x)$ qui est à l'intérieur du rectangle soit $x=iK'$, nous obtiendrons pour le résidu correspondant, et par conséquent pour $S$, la valeur
\[
S= e^{-\frac{i\pi}{2K}(\omega+2niK')}.
\]

\leavevmode\Pg{19}De là résulte, pour l'intégrale définie, l'expression suivante:
\[
  \int_0^{2K} F(x_0+x)dx
= \frac{ 2i\pi e^{-\frac{i\pi}{2K} (\omega+2niK')} }{
           1 - e^{-\frac{i\pi}{K} (\omega+2niK')} }
= \frac{\pi }{ \sin \frac{\pi}{2K} (\omega+2niK')},
\]
et l'on voit qu'en posant l'équation
\[
  \frac{H'(0) \Theta(x_0+x+\omega)}{H(\omega) \Theta(x_0+x)}
= \sum A_n e^{ \frac{i\pi n(x_0+x)}{K} },
\]
on en déduit immédiatement la détermination de $A_n$. Nous avons, en effet,
\[
  2KA_n = \int_0^{2K} F(x_0+x)\, dx,
\]
et, par conséquent,
\[
  \frac{2K}{\pi} A_n
= \frac{1}{\sin\frac{\pi}{2K} (\omega+2niK')}.
\]

La constante $x_0$ que j'ai introduite pour plus de généralité, et aussi pour éviter qu'un pôle de $F(x)$ se trouve sur le contour d'intégration, peut maintenant sans difficulté être supposée nulle. Nous parvenons ainsi à une première formule de développement:
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) \Theta(x+\omega)}{H(\omega) \Theta(x)}
= \sum \frac{ e^{\frac{i\pi nx}{K}} }{
              \sin\frac{\pi}{2K} (\omega+2niK') },
\]
dont les trois autres résultent, comme on va le voir. Qu'on change, en effet, $\omega$ en $\omega+iK'$, on en conclura d'abord
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) H(x+\omega)}{\Theta(\omega) \Theta(x)}\,
  e^{-\frac{i\pi x}{2K}}
= \sum \frac{ e^{\frac{i\pi nx}{K}} }{
    \sin\frac{\pi}{2K} \left[\omega+(2n+1)iK'\right] };
\]
puis, en multipliant les deux membres par l'exponentielle, et posant $m = 2n+1$,
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) H(x+\omega)}{\Theta(\omega) \Theta(x)}
= \sum
  \frac{ e^{\frac{i\pi mx}{K}}\Sic{12} }{ \sin\frac{\pi}{2K} (\omega+miK') }.
\]

Mettons enfin, dans les deux formules que nous venons d'établir, \Pg{20} $\omega + K$ à la place de $K\Sic{13}$, et l'on obtiendra les suivantes, qui nous restaient à trouver:
\begin{align*}
& \frac{2K}{\pi}\,
  \frac{ H'(0) \Theta_1(x+\omega) }{ H_1(\omega) \Theta(x) }
= \sum \frac{ e^{\frac{ i\pi nx }{K}} }{
    \cos\frac{\pi}{2K} (\omega+2niK')} ,
\\
& \frac{2K}{\pi}\,
  \frac{ H'(0) H_1(x+\omega) }{ \Theta_1(\omega) \Theta(x) }
= \sum \frac{ e^{\frac{ i\pi mx }{ 2K }} }{
    \cos\frac{\pi}{2K} (\omega+ miK')} .
\end{align*}

Voici à leur sujet quelques remarques.

\setcounter{footnote}{0}\PaperStart{10}{§ IX. Sommes de séries; comparaison avec les formules de Jacobi}
\SectionHead{IX.}
Elles sont d'une forme différente de celles de Jacobi et l'on peut s'en servir utilement dans beaucoup de questions que je ne puis aborder en ce moment. Je me contenterai, sans en faire l'étude, d'indiquer succinctement comment on en tire les sommes des séries suivantes:
\[
  \sum f(2niK') e^{\frac{i\pi nx}{ K}}, \qquad
  \sum f( miK') e^{\frac{i\pi mx}{2K}},
\]
où $f(z)$ est une fonction rationnelle de $\sin \frac{\pi z}{2K}$ et $\cos \frac{\pi z}{2K}$, sans partie entière et assujettie à la condition $f(z+2K) = - f(z)$. Il suffit, en effet, d'employer la décomposition de cette fonction en éléments simples, c'est-à-dire en termes tels que $D_z^{\alpha} \dfrac{1}{\sin\frac{\pi}{2K}(z+\omega)}$, pour obtenir immédiatement la valeur des séries proposées, au moyen de ces deux expressions:
\begin{align*}
& \sum D_{\omega}^{\alpha}
  \left[ \frac{1}{ \sin\frac{\pi}{2K} (\omega+2niK') } \right]
  e^{\frac{i\pi nx}{K}}
=  D_{\omega}^{\alpha} \frac{2K}{\pi}
   \frac{ H'(0) \Theta(x+\omega) }{ H(\omega) \Theta(x) } ,
\\
& \sum D_{\omega}^{\alpha}
  \left[ \frac{1}{ \sin\frac{\pi}{2K} (\omega+ miK') } \right]
  e^{\frac{i\pi mx}{2K}}
=  D_{\omega}^{\alpha} \frac{2K}{\pi}
   \frac{ H'(0) H(x+\omega) }{ \Theta(\omega) \Theta(x) } .
\end{align*}

J'ajouterai encore qu'on retrouve les résultats de Jacobi, si l'on réunit les termes qui correspondent à des valeurs de l'indice égales et de signes \Pg{21} contraires. Il vient ainsi, en effet, en désignant par $m$ un nombre qu'on fera successivement pair et impair,
\begin{multline*}
  \frac{ e^{ \frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega+m i K') }
+ \frac{ e^{-\frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega-m i K') }
\\
=
  \frac{ 2\cos\frac{m\pi x}{2K}
    \cos\frac{m\pi iK'}{2K}
    \sin\frac{\pi\omega}{2K} }{ \sin\frac{\pi}{2K}(\omega+m i K')
    \sin\frac{\pi}{2K}(\omega-m i K')} \\
- i
  \frac{ 2\sin\frac{m\pi x}{2K}
    \sin\frac{m\pi iK'}{2K}
    \cos\frac{\pi\omega}{2K} }{ \sin\frac{\pi}{2K}(\omega+m i K')
    \sin\frac{\pi}{2K}(\omega-m i K')};
\end{multline*}
employons ensuite les équations de la page 85 des \textit{Fundamenta}, qui donnent:
\begin{align*}
  &\cos\frac{m\pi iK'}{2K} =  \frac{1+q^m}{2\sqrt{q^m}},\\
  &\sin\frac{m\pi iK'}{2K} = i\frac{1-q^m}{2\sqrt{q^m}},
\end{align*}
\[
  \sin\frac{\pi}{2K}(\omega+m i K')
  \sin\frac{\pi}{2K}(\omega-m i K')
= \frac{1-2q^m\cos\frac{\pi\omega}{K}+q^{2m}}{4q^m},
\]
et nous parviendrons à cette nouvelle forme:
\begin{multline*}
  \frac{ e^{ \frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega+m i K')}
+ \frac{ e^{-\frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega-m i K') }
\\[1ex]
 =
  \frac{ 4\sqrt{q^m}(1+q^m) \sin\frac{\pi\omega}{2K} }{ 1-2q^m\cos\frac{\pi\omega}{K} + q^{2m} }
  \cos\frac{m\pi x}{2K}
+
  \frac{ 4\sqrt{q^m}(1-q^m) \cos\frac{\pi\omega}{2K} }{
         1-2q^m\cos\frac{\pi\omega}{K} + q^{2m} }
  \sin\frac{m\pi x}{2K} .
\end{multline*}
C'est celle qu'on voit dans la lettre adressée à l'Académie des Sciences et publiée dans les \textit{Comptes rendus} du 30 juillet 1849; car, en introduisant la constante $b=\frac{i\omega}{K'}$, on peut écrire
\begin{align*}
  \sin\frac{\pi\omega}{2K}
&= \frac{q^{\frac{1}{2}b} - q^{-\frac{1}{2}b}\Sic{14} }{2i},
\\
  \cos\frac{\pi\omega}{2K}
&= \frac{q^{\frac{1}{2}b} + q^{-\frac{1}{2}b} }{2}
\end{align*}
et
\[
1-2q^m\cos\frac{\pi\omega}{K}+q^{2m} = (1-q^{m+b})(1-q^{m-b}).
\]
\Pg{22} Mais une faute d'impression, reproduite dans les \textit{Œuvres complètes}, t.~II, p.~143, et dans le \textit{Journal de Crelle}, t.~XXXIX, p.~297, s'est glissée dans ces formules. Les équations (3), (4), (5), (6) renferment en effet les quantités $\sqrt{q(1+q)}$, $\sqrt{q^3(1+q^3)}$, \ldots\ et $\sqrt{q(1-q)}$, $\sqrt{q^3(1-q^3)}$, \ldots, qui doivent être remplacées par $\sqrt{q}(1+q)$, $\sqrt{q^3}(1+q^3)$, \ldots\ et $\sqrt{q}(1-q)$, $\sqrt{q^3}(1-q^3)$, \ldots. On peut d'ailleurs parvenir par d'autres méthodes à ces résultats importants. M.~Somoff les obtient en décomposant la quantité
\[
\dfrac{ (1-qvz) (1-q^3vz) (1-q^5vz)\ldots
  (1-qv^{-1}z^{-1}) (1-q^3v^{-1}z^{-1}) (1-q^5v^{-1}z^{-1}) \ldots}{
  (z-1) (1-q^2z) (1-q^4z)\ldots (1-q^2z^{-1}) (1-q^4z^{-1})\ldots }
\]
en \Example{33}fractions simples:
\[
      \frac{A_0}{z-1}
+ \sum\frac{A_m}{1-q^{2m}z}
+ \sum\frac{B_m}{z-q^{2m}} .
\]
Le P.~Joubert m'a communiqué la remarque qu'on peut, en suivant la même marche, partir de ces expressions finies:
\begin{gather*}
\dfrac{ z(z-q^{1-b} ) (z-q^{3-b} ) \ldots (z-q^{2n-1-b} )
  (1-q^{1+b}z) (1-q^{3+b}z) \ldots (1-q^{2n-1+b}z) }{
  (z-q ) (z-q^3 ) \ldots (z-q^{2n+1} )
  (1-qz) (1-q^3z) \ldots (1-q^{2n+1}z) },
\\[1ex]
\dfrac{ z(z-q^{2-b} ) (z-q^{4-b} ) \ldots (z-q^{2n  -b} )
  (1-q^{2+b}z) (1-q^{4+b}z) \ldots (1-q^{2n  +b}z) }{
  (z-q ) (z-q^3 ) \ldots (z-q^{2n+1} )
  (1-qz) (1-q^3z) \ldots (1-q^{2n+1}z) };
\end{gather*}
et faire ensuite grandir indéfiniment le nombre $n$.

Enfin, et en dernier lieu, je remarque qu'au moyen de la formule
\[
  \int_0^{2K} F(x_0+x)\, dx = \frac{2i\pi S}{1-\mu'},
\]
qui a été le point de départ de mon procédé, nous pouvons très-simplement démontrer les relations établies au \S~\Go{\Here-5}{IV}, p.~\Go{\Here-p-11}{11}:
\begin{align*}
  \int_0^{2K} \frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)}\, dx &= 0,  \\
  \int_0^{2K} \frac{H(x+a)H(x+b)}{\Theta^2(x)}\, dx &= 0,
\end{align*}
où $a$ et $b$ désignent, dans la première, deux racines de l'équation $H'(x) = 0$, et dans la seconde, deux racines de l'équation $\Theta'(x) = 0$. Si l'on prend, en effet, successivement
\begin{align*}
  F(x) &= \frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)},\\
  F(x) &= \frac{H(x+a)H(x+b)}{\Theta^2(x)},
\end{align*}
\Pg{23} on aura $\mu=1$ et $\mu'$ différant de l'unité, sauf la supposition que nous excluons de $b=-a$. On obtient d'ailleurs, dans le premier cas,
\[
  S = \frac{H(a) H'(b) + H(b) H'(a)}{H'^2(0)} \sqrt{\mu'},
\]
et, dans le second,
\[
  S = \frac{\Theta(a)\Theta'(b) + \Theta(b)\Theta'(a)}{H'^2(0)} \sqrt{\mu'},
\]
de sorte que, sous les conditions admises, les deux valeurs de $S$ s'évanouissent. Cela étant, nous pouvons, dans la relation ainsi démontrée
\[
  \int_0^{2K} F(x_0+x)\, dx = 0,
\]
supposer $x_0 = 0$; car l'intégrale est une fonction continue de $x_0$, non-seulement dans le voisinage de cette valeur particulière, mais dans l'intervalle des deux parallèles à l'axe des abscisses, menées à la même distance $K'$ au-dessus et au-dessous de cet axe.

\setcounter{footnote}{0}\PaperStart{11}{§ X. Rotation d'un corps autour d'un point fixe: équations du problème}
\SectionHead{X.}
Dans la théorie de la rotation d'un corps autour d'un point fixe $O$, le mouvement d'un point quelconque du solide se détermine en rapportant ce point aux \Example{4}axes principaux d'inertie $Ox'$, $Oy'$, $Oz'$, immobiles dans le corps, mais entraînés par lui, et dont on donne la position à un instant quelconque par rapport à des axes fixes $Ox$, $Oy$, $Oz$, le plan des $xy$ étant le \Example{53}plan invariable et l'axe $Oz$ la perpendiculaire à ce plan. Soient donc $x$, $y$, $z$ les coordonnées d'un point du corps par rapport aux axes fixes, et $\xi$, $\eta$, $\zeta$ les coordonnées par rapport aux axes mobiles; ces quantités seront liées par les relations
\begin{alignat*}{3}
  x &= a  \xi &&+ b  \eta &&+ c  \zeta,\\
  y &= a' \xi &&+ b' \eta &&+ c' \zeta,\\
  z &= a''\xi &&+ b''\eta &&+ c''\zeta,
\end{alignat*}
et la question consiste à obtenir en fonction du temps les neuf coefficients $a$, $b$, $c$, \ldots. Jacobi le premier en a donné une solution complète et définitive, qui offre l'une des plus belles applications de calcul à la Mécanique et ouvre en même temps des voies nouvelles dans la théorie des fonctions elliptiques. C'est à l'étude des résultats si importants découverts par l'immortel \Pg{24} géomètre que je dois les recherches exposées dans ce travail, et tout d'abord l'intégration de l'équation de Lamé, dans le cas dont je viens de m'occuper, où l'on suppose $n = 1$; on va voir en effet comment la théorie de la rotation, lorsqu'il n'y a point de forces accélératrices, se trouve étroitement liée à cette équation.

Pour cela je partirai des relations suivantes, données dans le tome~II du \textit{Traité de Mécanique} de Poisson, p.~135:
\begin{align*}
  \frac{da  }{dt} &= b  r - c  q,\quad
& \frac{da' }{dt} &= b' r - c' q,\quad
& \frac{da''}{dt} &= b''r - c''q,
\\
  \frac{db  }{dt} &= c  p - a  r,\quad
& \frac{db' }{dt} &= c' p - a' r,\quad
& \frac{db''}{dt} &= c''p - a''r,
\\
  \frac{dc  }{dt} &= a  q - b  p,\quad
& \frac{dc' }{dt} &= a' q - b' p,\quad
& \frac{dc''}{dt} &= a''q - b''p,
\end{align*}
dans lesquelles $p$, $q$, $r$ sont les composantes rectangulaires de la \Example{72}vitesse de rotation, par rapport aux mobiles\Sic{15} $Ox'$, $Oy'$, $Oz'$. Cela étant, des conditions connues
\[
  p = \alpha a'', \quad  q = \beta b'', \quad  r = \gamma c'',
\]
où $\alpha$, $\beta$, $\gamma$ sont des constantes, on tire immédiatement les équations
\[
  \frac{da''}{dt} = (\gamma - \beta )b''c'',\quad
  \frac{db''}{dt} = (\alpha - \gamma)c''a'',\quad
  \frac{dc''}{dt} = (\beta  - \alpha)a''b'',
\]
dont une première intégrale algébrique est donnée par l'égalité
\[
  a''^2 + b''^2 + c''^2 = 1,
\]
et une seconde intégrale par celle-ci:
\[
  \alpha a''^2 + \beta b''^2 + \gamma c''^2 = \delta,
\]
$\delta$ étant une \Example{5}constante arbitraire. Ces quantités $\alpha$, $\beta$, $\gamma$, $\delta$ sont liées aux constantes $A$, $B$, $C$, $h$, $l$ du Mémoire de Jacobi, par les relations
\[
  \alpha = \frac{l}{A},\quad
  \beta  = \frac{l}{B},\quad
  \gamma = \frac{l}{C},\quad
  \delta = \frac{h}{l};
\]
elles sont donc du signe de $l$ qui peut être positif ou négatif, comme représentant le \Example{43}moment d'impulsion dans le plan invariable. Dans ces deux cas, $\beta$ sera compris entre $\alpha$ et $\gamma$, puisqu'on suppose $B$ compris entre $A$ et $C$; \Pg{25} mais j'admettrai, pour fixer les idées, que $l$ soit positif. On voit de plus que, $\delta$ étant une moyenne entre $\alpha$, $\beta$, $\gamma$, peut être plus grand ou plus petit que $\beta$: la première hypothèse donne $Bh > l^2$, et Jacobi suppose alors $A > B > C$; dans la seconde, on a $Bh < l^2$, avec $A < B < C$; ces conditions  prendront, avec nos constantes, la forme suivante:
\begin{align*}
\tag*{\AtKey{\Here-e-x1}I.} \alpha < \beta &< \delta < \gamma,\\
\tag*{\AtKey{\Here-e-x2}II.} \alpha > \beta &> \delta > \gamma,
\end{align*}
et nous allons immédiatement en faire usage en recherchant les expressions des coefficients $a''$, $b''$, $c''$, par des fonctions elliptiques du temps.

\setcounter{footnote}{0}\PaperStart{12}{§ XI. Les cosinus a'', b'', c'' en fonction du temps}
\SectionHead{XI.}
J'observe, en premier lieu, qu'on obtient, si l'on exprime $a''$ et $c''$ au moyen de $b''$, les valeurs
\[
  (\gamma-\alpha)a''^2 = \gamma - \delta - (\gamma-\beta) b''^2,\qquad
  (\gamma-\alpha)c''^2 = \delta - \alpha - (\beta-\alpha) b''^2.
\]
Posons maintenant
\[
  a''^2 = \frac{\gamma-\delta}{\gamma-\alpha} V^2,\quad
  b''^2 = \frac{\gamma-\delta}{\gamma-\beta } U^2,\quad
  c''^2 = \frac{\delta-\alpha}{\gamma-\alpha} W^2,
\]
puis
\[
k^2 = \frac{(\beta -\alpha)(\gamma-\delta)}{(\delta-\alpha)(\gamma- \beta)};
\]
il viendra plus simplement
\[
  V^2 = 1 - U^2, \qquad W^2 = 1 - k^2 U^2.
\]
Introduisons, en outre, la quantité $n^2 = (\delta-\alpha)(\gamma-\beta)$; l'équation
\[
\frac{db''}{dt} = (\alpha-\gamma)c''a''
\]
prend cette forme:
\[
\frac{dU}{dt} = nVW,
\]
et l'on en conclut, en désignant par $t_0$ une constante arbitraire,
\[
  U = \sn\left[n(t-t_0), k\right], \quad
  V = \cn\left[n(t-t_0), k\right], \quad
  W = \dn\left[n(t-t_0), k\right].
\]

J'ajoute que les quantités $\frac{\gamma-\delta}{\gamma-\alpha}$, $\frac{\gamma-\delta}{\gamma- \beta}$, $\frac{\delta-\alpha}{\gamma-\alpha}$, $(\delta-\alpha)(\gamma-\beta)$ sont toutes positives et que $k^2$ est positif et moindre que l'unité, sous les conditions \Go{\Here-e-x1}{I} et~\Go{\Here-e-x2}{II}. A l'égard du module il suffit en effet de remarquer que l'identité
\[
  (\delta-\alpha)(\gamma- \beta)
= (\gamma-\alpha)(\delta- \beta)
+ ( \beta-\alpha)(\gamma-\delta)
\]
\Pg{26} donne
\[
k'^2 = \frac{(\gamma-\alpha)(\delta-\beta)}{(\delta-\alpha)(\gamma-\beta)},
\]
de sorte que $k^2$ et $k'^2$, étant évidemment positifs, sont par cela même tous deux inférieurs à l'unité. Ce point établi, désignons par $\varepsilon$, $\varepsilon'$, $\varepsilon''$ des facteurs égaux à $\pm 1$; en convenant de prendre dorénavant les racines carrées avec le signe $+$, nous pourrons écrire
\[
  a'' = \varepsilon  \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}}V,\quad
  b'' = \varepsilon' \sqrt{\frac{\gamma-\delta}{\gamma-\beta }}U,\quad
  c'' = \varepsilon''\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}W,
\]
et la \Example{68}substitution dans les équations
\[
  \frac{da''}{dt} = (\gamma-\beta ) b''c'',\quad
  \frac{db''}{dt} = (\alpha-\gamma) c''a'',\quad
  \frac{dc''}{dt} = (\beta -\alpha) a''b''
\]
donnera les conclusions suivantes. Admettons d'abord les conditions~\Go{\Here-e-x1}{I}: les trois différences $\gamma-\beta$, $\alpha-\gamma$, $\beta-\alpha$ seront négatives, et l'on trouvera $\varepsilon  = -\varepsilon' \varepsilon''$, $\varepsilon' = -\varepsilon''\varepsilon  $, $\varepsilon''= -\varepsilon  \varepsilon'$; mais sous les conditions~\Go{\Here-e-x2}{II}, ces mêmes quantités étant positives, nous aurons $\varepsilon  = \varepsilon' \varepsilon''$, $\varepsilon' = \varepsilon''\varepsilon  $, $\varepsilon''= \varepsilon  \varepsilon' $; ainsi, en faisant, avec Jacobi, $\varepsilon = -1$, $\varepsilon' = +1$, on voit qu'il faudra prendre $\varepsilon'' = +1$ dans le premier cas et la valeur contraire $\varepsilon'' = -1$ dans le second. Cela posé, et en convenant toujours que les racines carrées soient positives, je dis qu'on peut déterminer un argument $\omega$ par les deux conditions
\[
  \cn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\delta}},\qquad
  \dn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\beta }};
\]
d'où nous tirons $\frac{\dn\omega}{\cn\omega} = \sqrt{\frac{\gamma-\delta}{\gamma-\beta}}$; ces quantités satisfont en effet à la relation
\[
  \dn^2\omega - k^2\cn^2\omega = k'^2,
\]
comme on le vérifie aisément. Je remarque, en outre, que, $\cn\omega$ et $\dn\omega$ étant des fonctions paires, on peut encore à volonté disposer du signe de $\omega$. Or, ayant $\frac{\sn^2\omega}{\cn^2\omega} = \frac{\alpha-\delta}{\gamma-\alpha}$, nous fixerons ce signe de manière que, suivant les conditions \Go{\Here-e-x1}{I} ou~\Go{\Here-e-x2}{II}, $\frac{\sn\omega}{i\cn\omega}$, qui est une fonction impaire, soit égal à $+\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}$ ou à $-\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}$. Nous éviterons, en définissant la constante $\omega$ comme on vient de le faire, les doubles signes qui figurent dans les relations \Pg{27} de Jacobi; ainsi, à l'égard de $a''$, $b''$, $c''$, on aura, dans tous les cas, les formules suivantes, où je fais pour abréger $u = n(t-t_0)$:
\[
  a'' = -\frac{\cn u}{ \cn\omega},\quad
  b'' =  \frac{\dn\omega \sn u}{\cn\omega},\quad
  c'' =  \frac{\sn\omega \dn u}{i\cn\omega}.
\]
Enfin il est facile de voir que $\omega = i\upsilon$, $\upsilon$ étant réel; de la formule  $\cn(i\upsilon, k) = \frac{1}{\cn(\upsilon, k')}$, on conclut, en effet,
\[
\cn(\upsilon, k') = \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}},
\]
valeur qui est dans les deux cas non-seulement réelle, mais moindre que l'unité.

\setcounter{footnote}{0}\PaperStart{13}{§ XII. Équations différentielles pour les six autres cosinus}
\SectionHead{XII.}
J'aborde maintenant la détermination des six coefficients $a$, $b$, $c$, $a'$, $b'$, $c'$ en introduisant les quantités
\[
  A = a + ia', \quad  B = b + ib', \quad  C = c + ic',
\]
et partant des relations suivantes:
\begin{align*}
  Aa'' + Bb'' + Cc'' &= 0, \\
  iA   - Bc'' + Cb'' &= 0,
\end{align*}
qu'il est facile de démontrer. La première est une suite des égalités
\[
  aa'' + bb'' + cc'' = 0, \qquad
  a'a''+ b'b''+c'c'' = 0,
\]
et la seconde résulte de celles-ci:
\[
  a  = b' c'' - c' b'', \quad
  a' = b''c   - c''b  , \quad
  a''= b  c'  - c  b' , \quad\ldots.
\]
Qu'on prenne, en effet, les valeurs de $a$ et $a'$, on en déduira
\[
  a + ia' = (b' - ib)c'' - b''(c' - ic),
\]
ce qui revient bien à la relation énoncée. Cela posé, je fais usage des équations de Poisson rappelées plus haut, et qui donnent
\[
  D_t A = Br - Cq, \quad D_t B = Cp - Ar, \quad D_t C = Aq - Bp,
\]
puis, en remplaçant $p$, $q$, $r$ par $\alpha a''$, $\beta b''$, $\gamma c''$,
\[
  D_t A = Bc''\gamma - Cb''\beta,  \quad
  D_t B = Ca''\alpha - Ac''\gamma, \quad
  D_t C = Ab''\beta  - Ba''\alpha.
\]

\leavevmode\Pg{28}Mettons maintenant dans la première les expressions de $B$ et $C$ en $A$, qu'on tire de nos deux relations, à savoir
\[
  B=\frac{a''b'' - ic''}{a''^2-1}A, \qquad
  C=\frac{a''c'' + ib''}{a''^2-1}A,
\]
on obtiendra aisément
\[
  \frac{D_t A}{A} =
  \frac{ (\gamma-\beta) a''b''c'' - i (\gamma c''^2 + \beta b''^2)}{a''^2 -1} ,
\]
ou bien encore
\[
  \frac{D_t A}{A} =
  \frac{a'' D_t a'' + i(\alpha a''^2 - \delta)}{a''^2 - 1},
\]
et, par un simple changement de lettres, on en conclut, sans nouveau calcul,
\begin{align*}
  \frac{D_t B}{B} &=
  \frac{b'' D_t b'' + i(\beta b''^2 - \delta)}{b''^2 - 1}, \\
  \frac{D_t C}{C} &=
  \frac{c'' D_t c'' + i(\gamma c''^2 - \delta)}{c''^2 - 1}.
\end{align*}
Ces formules seront plus simples si l'on fait
\[
  A = \mathrm{a} e^{i\alpha t},\quad
  B = \mathrm{b} e^{i\beta  t},\quad
  C = \mathrm{c} e^{i\gamma t};
\]
car il vient ainsi
\begin{align*}
  \frac{D_t \mathrm{a}}{\mathrm{a}} &=
  \frac{a'' D_t a'' + i(\alpha - \delta)}{a''^2 - 1}, \\
  \frac{D_t \mathrm{b}}{\mathrm{b}} &=
  \frac{b'' D_t b'' + i(\beta  - \delta)}{b''^2 - 1}, \\
  \frac{D_t \mathrm{c}}{\mathrm{c}} &=
  \frac{c'' D_t c'' + i(\gamma - \delta)}{c''^2 - 1}.
\end{align*}
Cela étant, j'envisage la première, et pour un instant je pose $a''^2 -1 = \mathfrak{a}^2$, ce qui donnera
\[
  \frac{D_t \mathrm{a}}{\mathrm{a}}
  =
  \frac{\mathfrak{a} D_t \mathfrak{a} + i (\alpha-\delta)}{\mathfrak{a}^2}
  =
  \frac{D_t \mathfrak{a}}{\mathfrak{a}} + i \frac{\alpha-\delta}{\mathfrak{a}^2} .
\]
On en conclut ensuite, en différentiant,
\[
  \frac{D_t^2 \mathrm{a}}{\mathrm{a}} - \left( \frac{D_t\mathrm{a}}{\mathrm{a}} \right)^2
  =
  \frac{D_t^2 \mathfrak{a}}{\mathfrak{a}} - \left( \frac{D_t\mathfrak{a}}{\mathfrak{a}} \right)^2
  - 2i \frac{(\alpha-\delta) D_t\mathfrak{a}}{\mathfrak{a}^{3}};
\]
puis encore, par l'élimination de $\frac{D_t\mathrm{a}}{\mathrm{a}}$,
\[
  \frac{D_t^2\mathrm{a}}{\mathrm{a}} =
  \frac{D_t^2\mathfrak{a}}{\mathfrak{a}} - \frac{(\alpha-\delta)^2}{\mathfrak{a}^{4}};
\]
\Pg{29} mais, comme conséquence de l'équation différentielle,
\[
(D_t a'')^2 = (\gamma-\beta)^2 b''^2c''^2
= \left[ \delta - \beta  - (\alpha-\beta )a''^2 \right]
\left[ \gamma - \delta - (\gamma-\alpha)a''^2 \right],
\]
on a la suivante:
\[
  \frac{\mathfrak{a}^2}{1+\mathfrak{a}^2} (D_t\mathfrak{a})^2
= - (\delta-\alpha)^2
  - (\delta-\alpha)(\beta+\gamma-2\alpha)\mathfrak{a}^2
  - (\beta-\gamma)\Sic{16}(\gamma-\alpha)\mathfrak{a}^4,
\]
qui peut s'écrire
\begin{multline*}
  (D_t\mathfrak{a})^2 + \frac{(\delta-\alpha)^2}{\mathfrak{a}^2}  \\
= - (\delta-\alpha)^2
  - (\delta-\alpha)(\beta+\gamma-2\alpha)(1+\mathfrak{a}^2)
  - (\beta-\gamma)\Sic{17}(\gamma-\alpha)(\mathfrak{a}^2+\mathfrak{a}^4).
\end{multline*}
Or on en tire, en différentiant et divisant ensuite les deux membres par $2\mathfrak{a}D_t\mathfrak{a}$,
\begin{multline*}
  \frac{D_t^2\mathfrak{a}}{\mathfrak{a}}
- \frac{(\delta-\alpha)^2}{\mathfrak{a}^4}
\\
= -[ (\delta-\alpha)(\beta+\gamma-2\alpha)
   + (\beta-\alpha)(\gamma-\alpha) ]
  - 2(\beta-\alpha)(\gamma-\alpha)\mathfrak{a}^2.
\end{multline*}
Nous avons donc, après avoir remplacé $\mathfrak{a}^2$ par $a''^2-1$,
\[
  \frac{D_t^2 \mathrm{a}}{\mathrm{a}}
= (\beta -\alpha)(\gamma-\delta)
- (\delta-\alpha)(\gamma-\alpha)
-2(\beta -\alpha)(\gamma-\alpha)a''^2;
\]
c'est le résultat que j'avais en vue d'obtenir.

\setcounter{footnote}{0}\PaperStart{14}{§ XIII. Premier calcul de A, B, C, par l'addition des arguments}
\SectionHead{XIII.}
Deux voies s'ouvrent maintenant pour parvenir aux expressions de $A$, $B$, $C$; voici d'abord la plus élémentaire. Revenant aux formules
\[
  B = \frac{a''b''-ic''}{a''^2-1} A, \qquad
  C = \frac{a''c''+ib''}{a''^2-1} A,
\]
je remplace $a''$, $b''$, $c''$ par les valeurs obtenues au \S~\Go{\Here-12}{XI}, page~\Go{\Here-p-27}{27}:
\[
  a'' = -\frac{          \cn u}{ \cn\omega}, \quad
  b'' =  \frac{\dn\omega \sn u}{ \cn\omega}, \quad
  c'' =  \frac{\sn\omega \dn u}{i\cn\omega},
\]
et, au moyen des relations relatives à l'\Example{1}addition des arguments, j'obtiens \Pg{30} ces résultats:
\begin{align*}
  \frac{a'' b'' - ic''}{a''^2-1} &=
  \frac{\sn u \cn u \dn\omega + \sn\omega\cn\omega\dn u}{\sn^2 u - \sn^2\omega}
  = \frac{\cn(u-\omega)}{\sn(u-\omega)}, \\
  \frac{a'' c'' + ib''}{a''^2-1} &=
  \frac{\sn u \cn\omega\dn\omega + \sn\omega\cn u \dn u}{i(\sn^2 u - \sn^2\omega)}
  = \frac{1}{i\sn(u-\omega)},
\end{align*}
de sorte que nous pouvons écrire
\[
  B=\frac{\cn(u-\omega)}{\sn(u-\omega)} A, \qquad
  C=\frac{A}{i\sn(u-\omega)} .
\]
Cela posé, j'envisage l'expression
\[
  \frac{D_t\mathrm{a}}{\mathrm{a}} =
  \frac{a'' D_t a'' + i(\alpha-\delta)}{a''^2-1} =
  \frac{(\gamma-\beta)a''b''c'' + i(\alpha-\delta)}{a''^2 - 1}
\]
et je fais le même calcul, après avoir remplacé $\gamma-\beta$ et $\alpha-\delta$ par les valeurs suivantes:
\[
  \gamma-\beta = in\frac{\cn\omega}{\sn\omega\dn\omega}, \qquad
  \alpha-\delta= in\frac{\sn\omega\dn\omega}{\cn\omega},
\]
qu'on tire facilement des équations posées page~\Go{\Here-p-26}{26}:
\[
  \cn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\delta}}, \quad
  \dn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\beta}},  \quad
  \sn\omega =i\sqrt{\frac{\delta-\alpha}{\gamma-\delta}}
\]
et de $n=\sqrt{(\delta-\alpha)(\gamma-\beta)}$. L'expression à laquelle nous parvenons ainsi,
\[
  \frac{D_t\mathrm{a}}{\mathrm{a}} =
  n \frac{\sn u \cn u \dn u + \sn\omega\cn\omega\dn\omega}{\sn^2 u - \sn^2 \omega},
\]
nous offre une fonction doublement périodique, dont les périodes sont $2K$, $2iK'$, et qui a deux pôles, $u = \omega$, $u = iK'$. Les résidus correspondant à ces pôles étant $+1$ et $-1$, la \Example{12}décomposition en éléments simples donne immédiatement
\[
  \frac{\sn u \cn u \dn u + \sn\omega\cn\omega\dn\omega}{\sn^2 u - \sn^2 \omega}
  =  \frac{H'(u-\omega)}{H(u-\omega)} - \frac{\Theta'(u)}{\Theta(u)} + C,
\]
et la constante se détermine en faisant, par exemple, $u=0$; on obtient de cette manière:
\[
  C =
  \frac{H'(\omega)}{H(\omega)} - \frac{\cn\omega\dn\omega}{\sn\omega} =
  \frac{\Theta'(\omega)}{\Theta(\omega)} .
\]
\Pg{31} Nous pouvons donc écrire, après avoir pris pour variable $u=n(t-t_0)$,
\[
  \frac{D_u\mathrm{a}}{\mathrm{a}} = \frac{H'(u-\omega)}{H(u-\omega)}
  - \frac{\Theta'(u)}{\Theta(u)} + \frac{\Theta'(\omega)}{\Theta(\omega)} ,
\]
et, si l'on désigne par $Ne^{i\nu}$ une nouvelle constante à laquelle nous donnons cette forme, parce qu'elle doit être, en général, supposée imaginaire, on aura
\[
  \mathrm{a} = Ne^{i\nu} \frac{H(u-\omega)}{\Theta(u)} \,
    e^{\frac{\Theta'(\omega)}{\Theta(\omega)}u} .
\]
De cette formule résulte ensuite
\[
  A= Ne^{i(\nu+\alpha t_0)}
  \frac{H(u-\omega)}{\Theta(u)}\, e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u} ,
\]
ou plus simplement, en mettant $\nu-\alpha t_0$ au lieu de $\nu$,
\[
  A= Ne^{i\nu}
  \frac{H(u-\omega)}{\Theta(u)}\, e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u} ,
\]
et l'on en conclut immédiatement
\begin{alignat*}{2}
  B &= \frac{\cn(u-\omega)}{\sn(u-\omega)}\: A &&=
    \sqrt{k'} Ne^{i\nu} \frac{H_1(u-\omega)}{\Theta(u)}\,
    e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u} , \\
  C &= \frac{1}{i\sn(u-\omega)} A &&=
    \sqrt{k}  Ne^{i\nu} \frac{\Theta(u-\omega)}{i\Theta(u)}\,
    e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u} .
\end{alignat*}
Des deux indéterminées $N$ et $\nu$ qui figurent dans ces expressions, la dernière seule subsistera comme quantité arbitraire; $N$, qui est réel et positif, se détermine comme nous allons le montrer.

\setcounter{footnote}{0}\PaperStart{15}{§ XIV. Vérification; formules de Jacobi; vitesses autour des axes fixes}
\SectionHead{XIV.}
Je fais à cet effet, pour plus de simplicité, dans les expressions précédentes,
\[
\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} = i\lambda,
\]
en observant que cette quantité $\lambda$ est réelle, car on a $\omega=i\upsilon$, ainsi que \Pg{32} nous l'avons fait voir (p.~\Go{\Here-p-27}{27}). Cela étant, nous pouvons écrire
\begin{align*}
  A &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{\Theta(u)} \sn(u-\omega),
\\
  B &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{\Theta(u)} \cn(u-\omega),
\\
  C &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{i\Theta(u)} ,
\end{align*}
et je remarque tout d'abord que ces formules permettent de vérifier facilement les conditions auxquelles doivent satisfaire les neuf coefficients $a$, $b$, $c$,~\ldots. En premier lieu, nous en déduisons:
\begin{multline*}
  Aa'' + Bb'' + Cc''
= \sqrt{k} N \frac{\Theta(u-\omega)e^{i(\lambda u+\nu)}}{\cn\omega\,\Theta(u)}
  [-\cn u \sn(u-\omega)
\\
+ \dn\omega \sn u \cn(u-\omega) - \sn\omega \dn u].
\end{multline*}
Or on a
\[
\cn u \sn(u-\omega)
- \dn\omega \sn u \cn(u-\omega)
+ \sn\omega \dn u = 0,
\]
cette équation étant l'une des relations fondamentales pour l'addition des arguments [\textsc{Jacobi}, \textit{Œuvres complètes}, t.~II, p.~171, équation~(16)], et nous obtenons ainsi:
\[
  a a'' + b b'' + c c'' = 0, \qquad
  a'a'' + b'b'' + c'c'' = 0.
\]
Je remarque ensuite que la somme des carrés $A^2 + B^2 + C^2$ s'évanouit comme contenant en facteur $\sn^2(u-\omega) + \cn^2(u-\omega) - 1$, et nous en concluons
\[
  a^2 + b^2 + c^2 = a'^2 + b'^2+ c'^2, \qquad
  aa' + bb' + cc' = 0.
\]

Ayant d'ailleurs
\begin{multline*}
  a''^2 + b''^2 + c''^2
= \left( \frac{          \cn u}{\cn\omega} \right)^2
 + \left( \frac{\dn\omega \sn u}{\cn\omega} \right)^2
 - \left( \frac{\sn\omega \dn u}{\cn\omega} \right)^2
\\
= \frac{ 1-                \sn^2 u}{\cn^2\omega}
 + \frac{(1-k^2\sn^2\omega) \sn^2 u}{\cn^2\omega}
 - \frac{(1-k^2\sn^2 u) \sn^2\omega}{\cn^2\omega} = 1,
\end{multline*}
les six relations que nous avons en vue seront complétement vérifiées dès que $N$ sera déterminé de manière à obtenir $a^2 + b^2 + c^2 = 1$\footnote{\allowdisplaybreaks[4]Les équations
\[
  iA = Bc'' - Cb'', \qquad iB = Ca'' - Ac'', \qquad iC = Ab'' - Ba'',
\]
dont la première a été employée précédemment, page~\Go{\Here-p-27}{27}, et qui contiennent les suivantes:
\begin{align*}
  a &= b'c'' - c'b'', &
  b &= c'a'' - a'c'', &
  c &= a'b'' - b'a'';
\\
  a'&= b''c - c''b, &
  b'&= c''a - a''c, &
  c'&= a''b - b''a,
\end{align*}
se vérifient aussi de la manière la plus facile. Les relations auxquelles elles conduisent, à savoir:
\begin{alignat*}{2}
   \cn\omega
&= \cn u      \cn(u-\omega) &&+ \dn\omega\sn u \sn (u-\omega),
\\
   \cn u
&= \cn \omega \cn(u-\omega) &&- \dn\omega\sn u\Sic{18} \sn (u-\omega),
\\
   \dn\omega\sn u
&= \cn \omega \sn(u-\omega) &&+ \sn\omega\dn u \cn (u-\omega),
\end{alignat*}
figurent, en effet, dans le tableau donné par Jacobi sous les n\textsuperscript{os}~9, 10 et 11. Formons enfin les trois produits
\[
(b-ib')(c + ic'),\quad (c-ic')(a + ia'),\quad (a-ia')(b+ib'),
\]
nous trouverons
\begin{align*}
   (b-ib')(c+ic')
&= \frac{ \Theta(0)H_1(0)H_1(u+\omega)\Theta(u-\omega) }
        {  H_1^2(\omega)\Theta^2(u) } i,
\\
   (c-ic')(a+ia')
&= \frac{ \Theta_1(0)H_1(0)\Theta(u+\omega)H(u-\omega) }
        { iH_1^2(\omega)\Theta^2(u) },
\\
   (a-ia')(b+ib')
&= \frac{ \Theta(0)\Theta_1(0)H(u+\omega)H_1(u-\omega) }
        {  H_1^2(\omega)\Theta^2(u) };
\end{align*}
or les relations élémentaires
\begin{align*}
   \Theta(0)H_1(0)H_1(u+\omega)\Theta(u-\omega)
&= H(\omega)\Theta_1(\omega)H(u)\Theta_1(u)
 - H_1(\omega)\Theta(\omega)\Theta(u)H_1(u),
\\
   \Theta_1(0)H_1(0)\Theta(u+\omega)H(u-\omega)
&= H(\omega)\Theta(\omega)H_1(u)\Theta_1(u)
 - H_1(\omega)\Theta_1(\omega)\Theta(u)H(u),
\\
   \Theta(0)H_1(0)\Sic{19}H(u+\omega)H_1(u-\omega)
&= \Theta(\omega)\Theta_1(\omega)H(u)H_1(u)
 + H(\omega)H_1(\omega)\Theta(u)\Theta_1(u)
\end{align*}
conduisent facilement à ces égalités
\begin{align*}
(b-ib')(c + ic') & = -b''c''+ia'',\\
(c-ic')(a + ia') & = -c''a''+ib'',\\
(a-ia')(b + ib') & = -a''b''+ic'';
\end{align*}
d'où l'on tire ce nouveau système de conditions:
\begin{align*}
bc+b'c'+b''c'' &= 0, &
bc' - cb' &= a'',\\
ca+c'a'+c''a'' &= 0, &
ca' - ac' &= b'',\\
ab+a'b'+a''b'' &= 0, &
ab' - ba' &= c''.
\end{align*}
}. Formons \Pg{33}pour cela les carrés des modules de $A$, $B$, $C$; en remarquant que, par le changement de $i$ en $-i$, $\omega$ se change en $-\omega$, on trouve immédiatement
\begin{align*}
   a^2 + a'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)}
   \sn(u+\omega)\sn(u-\omega),
\\
   b^2 + b'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)}
   \cn(u+\omega)\cn(u-\omega),
\\
   c^2 + c'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)};
\end{align*}
\Pg{34} d'où, en ajoutant membre à membre,
\[
  2=
  kN^2 \frac{\Theta(u+\omega) \Theta(u-\omega)}{\Theta^2(u)}
  [\sn(u+\omega)\sn(u-\omega) + \cn(u+\omega)\cn(u-\omega) + 1].
\]
Or les formules élémentaires
\begin{align*}
  \sn(u+\omega)\sn(u-\omega) &=
  \frac{\sn^2 u - \sn^2 \omega}{1-k^2\sn^2 u\sn^2 \omega},\\
  \cn(u+\omega)\cn(u-\omega) &=
  -1+\frac{\cn^2 u + \cn^2 \omega}{1-k^2\sn^2 u\sn^2 \omega}
\end{align*}
donnent
\[
  \sn(u+\omega)\sn(u-\omega) + \cn(u+\omega)\cn(u-\omega) + 1
  = \frac{2\cn^2 \omega}{1-k^2 \sn^2 u \sn^2 \omega};
\]
on a d'ailleurs
\[
\frac{\Theta^2(0)\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)\Theta^2(\omega)}
  = 1- k^2\sn^2 u \sn^2 \omega ;
\]
nous obtenons donc
\[
  1 = kN^2 \frac{\Theta^2(\omega) \cn^2 \omega}{\Theta^2 (0)},
\]
et par conséquent, après une réduction facile,
\[
  N = \frac{\Theta_1(0)}{H_1(\omega)} .
\]
On en conclut les résultats de Jacobi, que nous gardons sous la forme suivante:
\begin{align*}
  a+ia' &=
\frac{ \Theta_1(0) H(u-\omega) e^{i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u) },
\\
  b+ib' &=
\frac{ \Theta(0) H_1(u-\omega) e^{i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u) },
\\
  c+ic' &=
\frac{ H_1(0) \Theta(u-\omega) e^{i(\lambda u+\nu)} }{ i H_1(\omega) \Theta(u) },
\end{align*}
et il ne nous reste plus qu'à y joindre les expressions des vitesses de rotation autour des axes fixes $Ox$, $Oy$, $Oz$.

Ces quantités, que je désignerai par $v$, $v'$, $v''$, ont pour valeurs
\begin{alignat*}{3}
  v  &= ap  &&+ bq  &&+ cr, \\
  v' &= a'p &&+ b'q &&+ c'r, \\
  v''&= a''p&&+ b''q&&+ c''r,
\end{alignat*}
\Pg{35} ou encore, en remplaçant $p$, $q$, $r$ par $\alpha a''$, $\beta b''$, $\gamma c''$,
\begin{alignat*}{3}
  v  &= aa'' \alpha &&+ bb'' \beta &&+ cc''\gamma, \\
  v' &= a'a'' \alpha &&+ b'b'' \beta &&+ c'c'' \gamma , \\
  v''&= a''^2 \alpha &&+ b''^2 \beta &&+ c''^2 \gamma = \delta .
\end{alignat*}

Cela posé, soit $v+iv' = V$, nous pouvons écrire
\[
  V = A a'' \alpha + B b'' \beta + C c'' \gamma,
\]
et, si nous employons de nouveau les égalités
\[
  B = \frac{a'' b'' -ic''}{a''-1\Sic{20}} A, \qquad
  C = \frac{a'' c'' +ib''}{a''^2-1} A,
\]
on obtiendra la formule
\[
  V = \frac{(\delta-\alpha)a'' + i(\gamma-\beta)b''c''}{a''^2-1} A.
\]
Or, au moyen des relations
\[
  \delta-\alpha = -in \frac{\sn\omega\dn\omega}{\cn\omega}, \qquad
  \gamma-\beta  = in \frac{\cn\omega}{\sn\omega\dn\omega}
\]
et des valeurs de $a''$, $b''$, $c''$, il vient
\begin{align*}
  \frac{(\delta-\alpha)a'' + i(\gamma-\beta)b''c''}{a''^2-1} &=
  -in \frac{\sn u\cn u\dn\omega + \sn\omega\cn\omega\dn u\Sic{21}}{\sn^2 u - \sn^2\omega} \\
  &= -in \frac{\dn(u-\omega)}{\sn(u-\omega)} ;
\end{align*}
l'expression précédente de $A$ nous donne donc immédiatement
\[
  V= -in \frac{H'(0)\Theta_1(u-\omega) e^{i(\lambda u+\nu)} }{H_1(\omega)\Theta(u)} .
\]

Voici maintenant la seconde méthode que j'ai annoncée pour parvenir à la détermination des quantités $A$, $B$, $C$.

\setcounter{footnote}{0}\PaperStart{16}{§ XV. Second calcul de A, B, C, par l'équation de Lamé}
\SectionHead{XV.}
Je reprends l'équation différentielle du second ordre, obtenue au \S~\Go{\Here-13}{XII}, p.~\Go{\Here-p-29}{29}, à savoir:
\[
  D_t^2 \mathrm{a} =
  \left[(\beta-\alpha)(\gamma-\delta) - (\delta-\alpha)(\gamma-\alpha)
   - 2(\beta-\alpha)(\gamma-\alpha) a''^2 \right] \mathrm{a},
\]
\Pg{36} et j'y joins les deux suivantes, qui s'en tirent par un changement de lettres:
\begin{align*}
D^2_t\mathrm{b} &= \left[ (\gamma-\beta)(\alpha-\delta) -(\delta-\beta)(\alpha-\beta) -2(\gamma-\beta)(\alpha-\beta)b''^2 \right] \mathrm{b},\\
D^2_t\mathrm{c} &= \left[ (\alpha-\gamma)(\beta-\delta) -(\delta-\gamma)(\beta-\gamma) -2(\alpha-\gamma)(\beta-\gamma)c''^2 \right] \mathrm{c}.
\end{align*}
Cela posé, au moyen des expressions de $a''$, $b''$, $c''$, en fonction de $u$, et de ces formules qu'on établit sans peine,
\begin{align*}
\alpha-\beta  &= in \frac{k^2\sn\omega\cn\omega}{\dn\omega},&
\beta -\delta &= in \frac{k'^2\sn\omega}{\cn\omega\dn\omega},\\
\alpha-\delta &= in \frac{\sn\omega\dn\omega}{\cn\omega},&
\gamma -\beta &= in \frac{\cn\omega}{\sn\omega\dn\omega},\\
\gamma-\alpha &= in \frac{\cn\omega\dn\omega}{\sn\omega},&
\gamma-\delta &= in \frac{\dn\omega}{\sn\omega\cn\omega},
\end{align*}
nous obtenons, par un calcul facile,
\begin{align*}
&(\beta-\alpha)(\gamma-\delta) -(\delta-\alpha)(\gamma-\alpha) -2(\beta-\alpha)(\gamma -\alpha)a''^2 \\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+k^2{\sn}^2\omega\right],\\[1ex]
&(\gamma-\beta)(\alpha-\delta) -(\delta-\beta)(\alpha-\beta) -2(\gamma-\beta)(\alpha-\beta)b''^2 \\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+k^2\frac{\cn^2\omega}{\dn^2\omega} \right],\\[1ex]
&(\alpha-\gamma)(\beta-\delta) -(\delta-\gamma)(\beta-\gamma) -2(\alpha-\gamma)(\beta-\gamma)c''^2\\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+\frac{1}{\sn^2\omega}\right].
\end{align*}
Prenant donc pour variable indépendante $u$ au lieu de $t$, on aura
\begin{align*}
D^2_u\mathrm{a} & = \left[2k^2{\sn}^2u-1-k^2+k^2{\sn}^2\omega\right]\mathrm{a},\\
D^2_u\mathrm{b} & = \left[2k^2{\sn}^2u-1-k^2+k^2\frac{\cn^2\omega}{\dn^2\omega}\right] \mathrm{b},\\
D^2_u\mathrm{c} & = \left[2k^2{\sn}^2u-1-k^2 + \frac{1}{\sn^2\omega}\right]\mathrm{c};
\end{align*}
et nous nous trouvons, par conséquent, amenés à trois des quatre formes canoniques de l'équation de Lamé, qui ont été considérées au \S~\Go{\Here-7}{VI}, p.~\Go{\Here-p-14}{14}. La solution générale de ces équations nous donne donc, en désignant les constantes arbitraires par $P$, $Q$, $R$, $P'$, $Q'$, $R'$,
\begin{alignat*}{2}
\mathrm{a} & = P\frac{H(u-\omega) e^{\frac{\Theta'(\omega)}{\Theta(\omega)}u}}{\Theta(u)} &&+
P'\frac{H(u+\omega) e^{-\frac{\Theta'(\omega)}{\Theta(\omega)}u}}{\Theta(u)},\\
\mathrm{b} & = Q\frac{H_1(u-\omega) e^{\frac{\Theta'_1(\omega)}{\Theta_1(\omega)}u}}{\Theta(u)} &&+
Q'\frac{H_1(u+\omega) e^{-\frac{\Theta'_1(\omega)}{\Theta_1(\omega)}u}}{\Theta(u)},\\
\mathrm{c} & = R\frac{\Theta(u-\omega) e^{\frac{H'(\omega)}{H(\omega)}u}}{\Theta(u)} &&+
R'\frac{\Theta(u+\omega) e^{-\frac{H'(\omega)}{H(\omega)}u}}{\Theta(u)},
\end{alignat*}
\Pg{37} et l'on en conclut, si l'on écrit, pour plus de simplicité, $P$, $Q$, $R$,~\ldots\ au lieu de $Pe^{i\alpha t_0}$, $Qe^{i\beta t_0}$, $Re^{i\gamma t_0}$,~\ldots,
\begin{alignat*}{4}
  A &= P \frac{H(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\alpha}{n}
               + \frac{\Theta'(\omega)}{\Theta(\omega)} \right]u}
&&     + P'\frac{H(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\alpha}{n}
               - \frac{\Theta'(\omega)}{\Theta(\omega)} \right]u},
\\
  B &= Q \frac{H_1(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i \beta}{n}
               + \frac{\Theta_1'(\omega)}{\Theta_1(\omega)} \right]u}
&&     + Q'\frac{H_1(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i \beta}{n}
               - \frac{\Theta_1'(\omega)}{\Theta_1(\omega)} \right]u},
\\
  C &= R \frac{\Theta(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\gamma}{n}
               + \frac{H'(\omega)}{H(\omega)} \right]u}
&&     + R'\frac{\Theta(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\gamma}{n}
               - \frac{H'(\omega)}{H(\omega)} \right]u}.
\end{alignat*}
La détermination des six constantes qui entrent dans ces expressions se fait très-facilement, comme on va le voir.

Je remarque, en premier lieu, que nous pouvons poser
\[
  \frac{i\alpha}{n} + \frac{\Theta'  (\omega)}{\Theta  (\omega)}
= \frac{i \beta}{n} + \frac{\Theta'_1(\omega)}{\Theta_1(\omega)}
= \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)}
= i\lambda,
\]
$\lambda$ désignant la quantité déjà considérée au \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}. On a, en effet,
\begin{alignat*}{2}
  \frac{\Theta'_1(\omega)}{\Theta_1(\omega)}
- \frac{\Theta'  (\omega)}{\Theta  (\omega)}
&= D_{\omega} \log\dn\omega
&&= -\frac{k^2 \sn\omega \cn\omega}{\dn\omega},
\\
  \frac{H'(\omega)}{H(\omega)}
- \frac{\Theta'  (\omega)}{\Theta  (\omega)}
&= D_{\omega} \log\sn\omega
&&= \frac{ \cn\omega \dn\omega}{\sn\omega},
\end{alignat*}
et les égalités précédentes sont vérifiées au moyen des relations
\[
  \alpha - \beta = in\frac{k^2 \sn\omega \cn\omega}{\dn\omega},
\qquad
  \gamma -\alpha = in\frac{    \cn\omega \dn\omega}{\sn\omega},
\]
que nous avons données plus haut. Une conséquence importante découle de là: c'est qu'en changeant $u$ en $u + 4K$, les fonctions
\[
\frac{H     (u-\omega) e^{i\lambda u}}{\Theta(u)},\quad
\frac{H_1   (u-\omega) e^{\lambda iu}}{\Theta(u)},\quad
\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)}
\]
se reproduisent multipliées par le même facteur $e^{4i\lambda K}$, tandis que les quantités
\[
\frac{H(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i\alpha}{n}
        - \frac{\Theta'  (\omega)}{\Theta  (\omega)} \right]u},
\
\frac{H_1(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i \beta}{n}
        - \frac{\Theta'_1(\omega)}{\Theta_1(\omega)} \right]u},
\
\frac{\Theta(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i\gamma}{n}
        - \frac{H'(\omega)}{H(\omega)} \right]u},
\]
sont affectées des facteurs $e^{4i\left( \frac{\alpha}{n} - \lambda K \right)}$, $e^{4i\left( \frac{\beta }{n} - \lambda K \right)}$, $e^{4i\left( \frac{\gamma}{n} - \lambda K \right)}$, essentiellement inégaux. Or on a obtenu, pour les quotients $\frac{B}{A}$, $\frac{C}{A}$, des fonctions doublement périodiques, ne changeant point quand on met $u + 4K$ au \Pg{38} lieu de $u$; il faut donc que les facteurs qui multiplient $A$, $B$, $C$, lorsqu'on remplace $u$ par $u + 4K$, soient les mêmes, ce qui exige qu'on fasse $P'= 0$, $Q'= 0$, $R' = 0$. Ce point établi, j'écris, en modifiant convenablement la forme des constantes $P$, $Q$,~$R$,
\begin{align*}
A &= P\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)} \sn(u-\omega),
\\
B &= Q\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)} \cn(u-\omega),
\\
C &= R\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)};
\end{align*}
et j'emploie la condition $Aa'' + Bb'' + Cc'' = 0$, qui conduit à l'égalité
\[
  -P \cn u \sn(u-\omega)
+  Q \dn\omega \sn u \cn (u-\omega)
- iR \sn\omega \dn u = 0.
\]
Or, en faisant $a = 0\Sic{22}$ et $u = \omega$, on en déduit
\[
  P = Q = iR;
\]
de sorte qu'on peut poser
\[
  P = \sqrt{k}Ne^{i\nu}, \quad
  Q = \sqrt{k}Ne^{i\nu}, \quad
  R = \frac{\sqrt{k}Ne^{i\nu}}{i},
\]
ce qui nous donne les expressions de $A$, $B$, $C$ obtenues au \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}. Le calcul s'achève donc en déterminant, ainsi qu'on l'a fait plus haut, la valeur du facteur $N$.

\setcounter{footnote}{0}\PaperStart{17}{§ XVI. Autres travaux sur la rotation; lettre de M. Siacci}
\SectionHead{XVI.}
Les formules que nous venons d'établir ont été le sujet des travaux de plusieurs géomètres; M.~Somoff en a donné une démonstration dans un Mémoire du \textit{Journal de Crelle}\footnote{\textit{Démonstration des formules de M.~Jacobi relatives à la théorie de la rotation d'un corps solide}, t.~42, p.~95.}, peu différente de celle de Jacobi, et qui repose aussi sur l'emploi des trois angles d'Euler. M.~Brill, dans un excellent travail intitulé: \textit{Sul problema della rotazione dei corpi} (\textit{Annali di Matematica}, serie~II, t.~III, p.~33), a employé le premier les équations différentielles de Poisson et les quantités $a + ia'$, $b + ib'$, $c + ic'$ dont j'ai fait usage, mais son analyse est entièrement différente de la mienne. C'est à un autre point de vue que s'est placé M.~Chelini\footnote{\textit{Determinazione analitica della rotazione dei corpi liberi secundo\Sic{23} i concetti del signor Poinsot} (\textit{Memorie dell'Accademia delle Scienze dell'Istituto di Bologna}, vol.~X).} en déduisant pour la première \Pg{39} fois les conséquences analytiques de la belle théorie de Poinsot, que son auteur ni personne n'avait encore données d'une manière aussi approfondie. Je mentionnerai enfin deux récents Mémoires de M.~Siacci, professeur à l'Université de Turin, et dont l'auteur a bien voulu, dans la lettre suivante, m'indiquer les points les plus essentiels:
\par\addvspace{10pt}

{\small\hfill«~Turin, 24 décembre 1877.\indent}

«~Poinsot, à la fin de son \textit{Mémoire sur la rotation des corps}, démontre que la section diamétrale de l'\Example{19}ellipsoïde central, déterminée par le plan parallèle au \Example{8}couple d'impulsion, a son aire constante. Ce théorème a été le point de départ d'un Mémoire\footnote{\textit{Memorie della Società italiana delle Scienze}, serie~III, t.~III.} dont les résultats se rattachent à la théorie des fonctions elliptiques aussi bien qu'à la théorie de la rotation. Je me suis d'abord proposé le problème de déterminer le mouvement des axes de cette section: pour abréger, je l'appellerai \textit{section invariable}, et son plan, \textit{plan invariable}. Une première solution du problème est suggérée par l'homothétie de la section invariable avec l'indicatrice de Dupin, relative à l'extrémité de l'\Example{3}axe instantané (pôle). La rotation d'un système de trois axes rectangulaires, dont les premiers coïncident avec les axes de la section, n'est que la résultante de deux rotations, l'une due au mouvement du pôle sur la poloïde, l'autre due au mouvement de l'ellipsoïde. Soient, sur ces axes, $P_1$, $P_2$, $P_3$ les composantes de la première vitesse angulaire; $m_1$, $m_2$, $m_3$ celles de la seconde. La résultante se composera de $P_1+m_1$, $P_2+m_2$, $P_3+m_3$; et, comme le pôle reste sur un plan, on aura
\[
\tag*{\AtKey{\Here-e-s1}(1)}
  P_1+m_1 = 0,\quad
  P_2+m_2 = 0,\quad
  P_3+m_3 = d\psi:dt,
\]
$\psi$ étant la longitude d'un des axes de la section. Soient $\sqrt{a_1}$, $\sqrt{a_2}$, $\sqrt{a_3}$ les demi-axes de l'ellipsoïde (le troisième est celui qui ne se couche jamais sur le plan invariable); $x_1$, $x_2$, $x_3$ les coordonnées du pôle; $\lambda_1$, $\lambda_2$, $\lambda_3$ (${\lambda_3=0}$, $\lambda_1$, $\lambda_2$ sont les demi-axes carrés de la section) les racines de l'équation
\[
(\lambda) \equiv
\frac{x_1^2}{a_1-\lambda} +\frac{x_2^2}{a_2-\lambda} +\frac{x_3^2}{a_3-\lambda}-1=0.
\]
On aura
\[
m_r^2= \frac{(a_1-\lambda_r)(a_2-\lambda_r)(a_3-\lambda_r)
  }{(\lambda_r-\lambda_s)(\lambda_r-\lambda_{s'})},
\quad
2P_r dt=\frac{m_s m_{s'}}{\lambda_s-\lambda_{s'}}
\left(\frac{d\lambda_s}{m^2_s} +\frac{d\lambda_{s'}}{m^2_{s'}}\right)
\]
($r$, $s$, $s'$ étant trois nombres de la série 1, 2, 3). Comme $\lambda_1\lambda_2 = \textrm{const.}= c^2$, on a ${m_3 = \textrm{const}}$. C'est, en effet, la distance du centre $O$ au plan fixe de contact; \Pg{40} de même $m_1$, $m_2$ sont les distances de $O$ des plans tangents aux surfaces $(\gamma_1\Sic{24})$ et $(\lambda_2)$. Au moyen de ces valeurs, les équations~\Go{\Here-e-s1}{(1)}, qui reviennent en substance aux équations d'Euler, donnent $t$ et $\psi$ en fonction de $x = \lambda_1 + \lambda_2$. En posant $t = nu$ ($n$ expression connue), on obtient
\begin{align*}
\tag*{\AtKey{\Here-e-s2}(2)}
  \psi
&= \mp \frac{u}{2} \left( \frac{d\log\sn i\sigma}{d\sigma}
                        + \frac{d\log\sn i\tau  }{d\tau  } \right)
   \pm \frac{1}{2i} \left[\Pi(u, i\sigma) + \Pi(u, i\tau) \right],
\\
\tag*{\AtKey{\Here-e-s3}(3)}
  \psi
&= \mp \frac{u}{2} \left[ \frac{d\log H(i\sigma)}{d\sigma}
                        + \frac{d\log H(i\tau  )}{d\tau  } \right]
   \pm \frac{1}{4i} \log
          \frac{\Theta(u-i\sigma) \Theta(u-i\tau)}{\Theta(u+i\sigma) \Theta(u+i\tau)},
\end{align*}
et l'on prendra le signe supérieur ou inférieur, suivant que $m_3^2 >$ ou $< a_2$. Le module est
\[
k = \sqrt{ \frac{a_3(a_2-a_1)(c^2-a_1a_2)}{a_1(a_2-a_3)(c^2-a_2a_3)} },
\]
et $\sigma$ et $\tau$ sont ainsi donnés:
\begin{gather*}
  \tau   = \int_0^F \frac{d\varphi}{\sqrt{1-k'^2\sin^2\varphi}}, \qquad
  \sigma = \int_0^G \frac{d\varphi}{\sqrt{1-k'^2\sin^2\varphi}},
\\[0.7ex]
  \cos\begin{pmatrix}F\\G\end{pmatrix} = \frac{c\pm a_3\Sic{25}}{a_3\pm c}
  \sqrt{\frac{a_3}{a_2}},
\end{gather*}
$F$ étant un angle aigu négatif ou positif, suivant que $m_3^2 \gtrless a_2$ et $G$ un angle positif, qui sera $<$ ou $> \frac{1}{2}\pi$, suivant que la zone entourée par la poloïde comprendra deux ombilics ou aucun: c'est, en effet, ce qui revient aux cas de $G \lessgtr \frac{1}{2}\pi$ ou de $\sigma \lessgtr K'$. La double expression
\[
c\,\frac{    H(i\sigma) \sqrt{ \Theta(u+i\tau  ) \Theta(u-i\tau  ) }
       \pm H(i\tau  ) \sqrt{ \Theta(u+i\sigma) \Theta(u-i\sigma) }}{
           H(i\sigma) \sqrt{ \Theta(u+i\tau  ) \Theta(u-i\tau  ) }
       \mp H(i\tau  ) \sqrt{ \Theta(u+i\sigma) \Theta(u-i\sigma) }}
\]
donne $\lambda_1$ et $\lambda_2$. L'étude de l'expression~\Go{\Here-e-s3}{(3)} démontre que le \Example{45}mouvement moyen des demi-axes de la section est donné par le terme multiplié par $u$, et l'inégalité par l'autre, lorsque $\sigma < K'$; lorsque $\sigma > K'$, le mouvement moyen et l'inégalité sont donnés par les mêmes termes en y changeant $\sigma$ en $\sigma - 2K'$; et l'on trouve que, dans le second cas, le mouvement moyen coïncide avec celui des projections des demi-axes $\sqrt{a_1}$ et $\sqrt{a_2}$, et dans le premier avec celui des projections de $\sqrt{a_3}$ et de l'axe instantané.

«~On peut tirer $\psi$ de l'expression de la longitude $(\mu)$ d'une droite quelconque $OR$, dont l'extrémité a $\xi_1$, $\xi_2$, $\xi_3$ pour coordonnées. Je trouve ainsi
\[
\psi + \arctang \left[
  \left( \dfrac{m_2 x_1 \xi_1}{a_1 - \lambda_2}
       + \dfrac{m_2 x_2 \xi_2}{a_2 - \lambda_2}
       + \dfrac{m_2 x_3 \xi_3}{a_3 - \lambda_2}
  \right) :
  \left( \dfrac{m_1 x_1 \xi_1}{a_1 - \lambda_1}
       + \dfrac{m_1 x_2 \xi_2}{a_2 - \lambda_1}
       + \dfrac{m_1 x_3 \xi_3}{a_3 - \lambda_1}
  \right)
\right] = (\mu),
\]
et je donne aussi l'expression développée de $(\mu)$. Comme $\xi_1$, $\xi_2$, $\xi_3$ sont fonctions arbitraires de $u$, on voit l'infinité de formes qu'on peut donner à l'expression~\Go{\Here-e-s2}{(2)} de~$\psi$.

\leavevmode\Pg{41}En faisant coïncider $OR$ avec $\sqrt{a_1}$, $\sqrt{a_2}$, $\sqrt{a_3}$ et avec l'axe instantané, on obtient leurs longitudes $\mu_1$, $\mu_2$, $\mu_3$, $\mu$ et l'on a
\[
\tag*{\AtKey{\Here-e-s4}(4)}
\psi =\mu_r-\arctang\frac{m_2}{m_1}\frac{a_r-\lambda_1}{a_r-\lambda_2}
=\mu-\arctang\frac{m_2}{m_1}.
\]

Ces quatre expressions de $\psi$ contiennent les principaux théorèmes sur la transformation et sur l'addition des paramètres des \Example{38}intégrales elliptiques de troisième espèce, mais sous une forme nouvelle, à cause des termes circulaires.

Le mouvement des projections des axes du corps et de l'axe instantané a été déterminé par Jacobi: leurs inégalités sont données au moyen d'une constante $a$, qui se trouve liée avec nos quantités par l'équation $\sigma+\tau = 2a$; mais aux expressions des mouvements moyens concourent les \Example{44}moments d'inertie du corps. Au moyen des quantités $\sigma$ et $\tau$, elles acquièrent, comme on a vu, une forme plus homogène. Si nous posons $\sigma-\tau = 2b$, les constantes du problème $a_1$, $a_2$, $a_3$, $m_3$ se transforment en $a$, $b$, $c$, $k$. Ainsi l'on a
\begin{align*}
  \frac{a_1}{c}&=\frac{\sn ia \dn ia \cn ib}{\sn ib \dn ib \cn ia},
& \frac{a_2}{c}&=\frac{\sn ia \cn ib \dn ib}{\sn ib \cn ia \dn ia},
& \frac{a_3}{c}&=\frac{\sn ib \cn ib \dn ia}{\sn ia \cn ia \dn ib},
\\[0.7ex]
  \frac{x_1^2}{a_1}&= \frac{\cn^2  u}{\cn^2 ib},
& \frac{x_2^2}{a_2}&= \frac{\dn^2 ib}{\cn^2 ib}\sn^2 u,
& \frac{x_3^2}{a_3}&=-\frac{\sn^2 ib}{\cn^2 ib}\dn^2 u;
\end{align*}
en changeant $x_r^2:a_r$ en $m_3^2x_r^2:a_r^2$, on change $b$ en $a$.

J'ajouterai aux résultats de mon Mémoire les \Example{7}cosinus de direction des axes de la section invariable par rapport à l'axe instantané et aux axes du corps; ils sont:
\begin{gather*}
\dfrac{m_1}{\sqrt{m_1^2+m_2^2}} =\mp\dfrac{Y\dn(u+ia)-X\dn(u-ia)}{2i\sqrt{XY\dn(u+ia)\dn(u-ia)}},
\\
\dfrac{m_2}{\sqrt{m_1^2+m_2^2}} =-\dfrac{Y\dn(u+ia)+X\dn(u-ia)}{2\sqrt{XY\dn(u+ia)\dn(u-ia)}},
\\[0.7ex]
\begin{aligned}
  \dfrac{m_1x_1}{a_1-\lambda\Sic{26}}
&=-\dfrac{Y\sn(u+ia)+X\sn(u-ia)}{2\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_1}{a_1-\lambda_2}
&=\mp\dfrac{Y\sn(u+ia)-X\sn(u-ia)}{2i\cn ia\sqrt{XYZ}},
\\
\dfrac{m_1x_2}{a_2-\lambda_1}
&=-\dfrac{Y\cn(u+ia)+X\cn(u-ia)}{2\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_2}{a_2-\lambda_2}
&=\mp\dfrac{Y\cn(u+ia)-X\cn(u-ia)}{2i\cn ia\sqrt{XYZ}},
\\
\dfrac{m_1x_3}{a_3-\lambda_1}
&=\mp\dfrac{Y-X}{2i\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_3}{a_3-\lambda_2}
&=-\dfrac{Y+X}{2\cn ia\sqrt{XYZ}},
\end{aligned}
\end{gather*}
\Pg{42} où
\begin{gather*}
  X^2= 1-k^2 \sn^2 ib \sn^2(u + ia),\qquad
  Y^2= 1-k^2 \sn^2 ib \sn^2(u - ia),\\
  Z(1-k^2 \sn^2 ia \sn^2 u) =1, \\
  \frac{n}{\sqrt{c}} =
    \pm\frac{2\sn i\sigma \sn i\tau}{\sqrt{\sn^2 i\tau - \sn^2 i\sigma}} .
\end{gather*}
Les doubles signes se rapportent aux cas de $m_3^2\gtrless a_2$, avec la convention que, suivant que $a+b >$ ou $<K'$, $X$, $Y$, ou bien $X\sn(u-ia)$, $Y\sn(u+ia)$ \Example{35}imaginaires conjugués, aient leur \Example{50}partie réelle positive. On tire ces expressions de \Go{\Here-e-s4}{(4)}. La substitution directe des valeurs $x_1$, $x_2$, $x_3$; $m_1$, $m_2$; $\lambda_1$, $\lambda_2$ donne des expressions assez simples, mais tout à fait différentes, et leur comparaison donne lieu à des formules remarquables.~»
\par\addvspace{10pt}

Les résultats dont on vient de voir l'indication succincte sont les premiers qui aient été ajoutés aux travaux de Jacobi dans la théorie de la rotation; mais je dois signaler encore, en raison de l'intérêt que j'y attache, un point non mentionné dans le résumé précédent. Remplaçons, dans le plan invariable, les axes fixes $Ox$, $Oy$ par deux autres également rectangulaires, mais mobiles, $Ox_1$, $Oy_1$, dont le premier soit constamment parallèle à la direction du \Example{61}rayon vecteur de l'\Example{23}erpoloïde; M.~Chelini a introduit, en suivant la méthode de Poinsot, les angles des axes d'inertie avec les droites $Ox_1$, $Oy_1$, $Oz$, et donné ce système de formules, où $\iota$ désigne le rayon vecteur de l'erpoloïde:
\begin{align*}
  \cos(x_1 x') &= \frac{(\alpha-\delta)a''}{\iota}, &
  \cos(y_1 x') &= \frac{(\gamma-\beta )b''c''}{\iota}, &
  \cos(z_1 x') &= a'',\\
  \cos(x_1 y') &= \frac{( \beta-\delta)b''}{\iota}, &
  \cos(y_1 y') &= \frac{(\alpha-\gamma)c''a''}{\iota}, &
  \cos(z_1 y') &= b'',\\
  \cos(x_1 z') &= \frac{(\gamma-\delta)c''}{\iota}, &
  \cos(y_1 z') &= \frac{(\beta -\alpha)a''b''}{\iota}, &
  \cos(z_1 z') &= c''.
\end{align*}
C'est le passage des neuf cosinus de M.~Chelini à ceux de Jacobi, qu'il était important d'effectuer pour compléter la déduction analytique de la théorie de Poinsot, alors même que, par cette voie, on ne dût peut-être pas y arriver de la manière la plus rapide. Je renverrai, sur ce point essentiel, aux beaux Mémoires de M.~Siacci, en me bornant à remarquer les relations suivantes, dans lesquelles $V_1 = v-iv'$:
\begin{align*}
  \cos(x_1 x') +i\cos(y_1 x') &= \frac{1}{\iota}AV_1, \\
  \cos(x_1 y') +i\cos(y_1 y') &= \frac{1}{\iota}BV_1, \\
  \cos(x_1 z') +i\cos(y_1 z') &= \frac{1}{\iota}CV_1,
\end{align*}
et j'y ajouterai quelques formules relatives à l'erpoloïde.

\setcounter{footnote}{0}\PaperStart{18}{§ XVII. L'erpoloïde: coordonnées et développements en série}
\SectionHead{XVII.}
\leavevmode\Pg{43}Si l'on met, au lieu de $\xi$, $\eta$, $\zeta$, dans les équations du \S~\Go{\Here-11}{X}, p.~\Go{\Here-p-23}{23}, les quantités suivantes:
\[
  \xi = p\rho, \quad  \eta = q\rho, \quad  \zeta = r\rho,
\]
où $p$, $q$, $r$ sont les composantes de la vitesse et $\rho$ une indéterminée, on aura, pour déterminer la position de l'axe instantané de rotation par rapport aux axes fixes, les formules
\begin{alignat*}{4}
  x &=  (a  p && + b  q && + c  r) &\rho &= v  \rho, \\
  y &=  (a' p && + b' q && + c' r) &\rho &= v' \rho, \\
  z &=  (a''p && + b''q && + c''r) &\rho &= v''\rho,
\end{alignat*}
dont la dernière est simplement $z = \delta\rho$. Or, l'erpoloïde étant la trace de cet axe mobile sur le plan tangent à l'ellipsoïde central, $z = \delta$, on voit qu'il suffit de faire $\rho = 1$ pour obtenir les coordonnées de cette courbe, exprimées en fonction du temps, ou de la variable $u$. Nous avons ainsi $x = v$, $y = v'$; mais ce sont plutôt les quantités $x + iy$ et $x - iy$ qu'il convient de considérer, et je poserai en conséquence
\begin{alignat*}{2}
  x + iy
&= -in\frac{ H'(0) \Theta_1(u-\omega) e^{ i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u)}
&&= \Phi(u),\\
  x - iy
&= +in\frac{ H'(0) \Theta_1(u+\omega) e^{-i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u)}
&&= \Phi_1(u),
\end{alignat*}
ce qui permettra d'employer les conditions caractéristiques
\begin{align*}
  \Phi(u+2 K ) &= \mu \Phi(u),
& \Phi(u+2iK') &=-\mu'\Phi(u),
\\
  \Phi_1(u+2 K ) &= \frac{1}{\mu} \Phi_1(u),
& \Phi_1(u+2iK') &=-\frac{1}{\mu'} \Phi_1(u),
\end{align*}
où j'ai fait
\[
  \mu  = e^{2i\lambda K}, \qquad
  \mu' = e^{\frac{i\pi\omega}{K} - 2\lambda K'} .
\]
Elles montrent, en effet, que les produits $\Phi(u)\Phi_1(u)$, $D_u \Phi(u) D_u \Phi_1(u)$, et en général $D_u^m \Phi(u) D_u^n \Phi_1(u)$, quels que soient $m$ et $n$, sont des fonctions doublement périodiques, ayant $2K$ et $2iK'$ pour périodes. En particulier, nous envisagerons l'expression $D_u \Phi(u) D_u \Phi_1(u) = x'^2 + y'^2$, puis les \Pg{44} coefficients de $i$ dans les suivantes:
\begin{alignat*}{5}
  &D_u\Phi(u)\;\Phi_1(u)      &&= xx' &&+ yy' &&+ i(xy' &&- yx'), \\[1ex]
  &D^2_u\Phi(u)D_u\Phi_1(u) &&= x'x'' &&+y'y'' &&+ i(x'y'' &&-y'x''),
\end{alignat*}
ces fonctions doublement périodiques donnant, par les formules connues, les éléments de l'arc, du secteur et le \Example{60}rayon de courbure. J'emploierai, pour les obtenir, la formule de décomposition en éléments simples, rappelée au commencement de ce travail (\S~\Go{\Here-2}{I}, p.~\Go{\Here-p-5}{5}), et dont l'application sera facile, $\Phi(u)$ et $\Phi_1(u)$ ayant pour pôle unique $u = iK'$. N'ayant ainsi à considérer qu'un seul élément simple, $\frac{\Theta'(u)}{\Theta(u)}$, il suffit d'avoir les développements suivant les puissances croissantes de $\varepsilon$ de $\Phi(iK'+ \varepsilon)$ et $\Phi_1(iK'+ \varepsilon)$; ils s'obtiennent comme on va voir.

Je remarque d'abord que, au moyen de la fonction $\varphi_1(x,\omega)$, définie au \S~\Go{\Here-7}{III}, p.~\Go{\Here-p-15}{8}\Sic{27}, on peut écrire
\[
\Phi(u) = C  \varphi_1(u,-\omega) e^{\frac{i\delta u}{n}}, \qquad
\Phi_1(u)=C_1\varphi_1(x, \omega)\Sic{28} e^{-\frac{i\delta u}{n}},
\]
$C$ et $C_1$ désignant des constantes. C'est ce que l'on voit en joignant aux relations précédemment employées,
\[
  i\lambda
= \frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}
= \frac{i \beta}{n} + \frac{\Theta_1'(\omega)}{\Theta_1(\omega)}
= \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)} ,
\]
la suivante:
\[
  i\lambda = \frac{i\delta}{n} + \frac{H_1'(\omega)}{H_1(\omega)} ,
\]
qui résulte de la condition $\alpha-\delta = in\frac{\sn\omega\dn\omega}{\cn\omega}$ (\S~\Go{\Here-16}{XV}, p.~\Go{\Here-p-36}{36}), en la mettant sous la forme
\[
  \frac{i\alpha}{n}-\frac{i\delta}{n} = D_{\omega} \log\cn\omega
  = \frac{H_1'(\omega)}{H_1(\omega)}
  - \frac{\Theta'(\omega)}{\Theta(\omega)} .
\]
Cela posé, l'équation $i\varphi_1(u, \omega) = \chi(u, \omega+K+iK')$ montre qu'on a le développement de $\varphi_1(iK'+\varepsilon, \omega)$ en changeant simplement $\omega$ en $\omega+K+iK'$ dans la formule de la page~\Go{\Here-p-13}{13}:
\[
  \chi(iK'+\varepsilon,\omega) = \frac{1}{\varepsilon}
  - \frac{1}{2}\Omega\varepsilon
  - \frac{1}{3}\Omega_1\varepsilon^2
  - \frac{1}{8}\Omega_2\varepsilon^3 + \ldots ,
\]
et il vient ainsi, en nous bornant aux seuls termes nécessaires,
\[
  i\varphi_1(iK'+\varepsilon,\omega) = \frac{1}{\varepsilon}
  - \left( \frac{k'^2}{\cn^2\omega}
    + \frac{2k^2-1}{3} \right) \frac{\varepsilon}{2}
  - \frac{k'^2 \sn\omega\dn\omega}{\cn^3\omega}
    \frac{\varepsilon^2}{3} - \ldots.
\]

Désignons par $S_1$, pour abréger, la série du second membre, et par $S$ \Pg{45} ce qu'elle devient lorsqu'on change $i$ en $-i$, c'est-à-dire $\omega$ en $-\omega$; puisqu'on a $\omega = i\upsilon$, on aura les expressions
\[
  \Phi(iK'+\varepsilon) = R  S  e^{ \frac{i\delta\varepsilon}{n}}, \qquad
  \Phi_1(iK'+\varepsilon)=R_1S_1e^{-\frac{i\delta\varepsilon}{n}},
\]
où $R$ et $R_1$ sont deux nouvelles constantes, dont la signification se montre d'elle-même. Il est clair, en effet, que ces quantités sont les résidus des fonctions $\Phi(u)$ et $\Phi_1(u)$ pour $u=iK'$, de sorte qu'on trouve immédiatement les valeurs
\[
  R=-ne^{ \frac{i\pi\omega}{2K}-\lambda K'+i\nu} ,\qquad
  R_1=+ne^{-\frac{i\pi\omega}{2K}+\lambda K'-i\nu}
\]
et par suite la relation $RR_1=-n^2$. Voici maintenant les applications de nos formules.

\setcounter{footnote}{0}\PaperStart{19}{§ XVIII. Aire, arc et rayon de courbure de l'erpoloïde}
\SectionHead{XVIII.}
Je pars des équations suivantes:
\begin{alignat*}{2}
&  D_{\varepsilon}\Phi(iK'+\varepsilon) D_{\varepsilon}\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S' + \frac{i\delta}{n} S \right) \left( S'_1-\frac{i\delta}{n} S_1\right), \\
&  D_{\varepsilon}\Phi(iK'+\varepsilon) \;\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S' + \frac{i\delta}{n} S \right) S_1, \\
&  D^2_{\varepsilon}\Phi(iK'+\varepsilon) D_{\varepsilon}\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S''+ \frac{2i\delta}{n} S' - \frac{\delta^2}{n^2} S \right) \left( S'_1-\frac{i\delta}{n} S_1\right),
\end{alignat*}
et je me borne à la partie principale des développements en faisant, dans les deux dernières, abstraction des termes réels; le calcul donne pour résultats
\[
   \frac{P}{\varepsilon^2} - \frac{n^2}{\varepsilon^4}, \qquad
  -\frac{n\delta}{\varepsilon^2}, \qquad
  -\frac{Q}{n\varepsilon^2},
\]
si l'on écrit, pour abréger,
\begin{align*}
  P\Sic{29} &=
  \frac{n^2 k'^2}{\cn^2\omega} + \frac{n^2(2k^2-1)}{3} + \delta^2, \\
  Q &=
  \frac{2n^3 k'^2 \sn\omega \dn\omega}{i \cn^3\omega} +
  \frac{3\delta n^2 k'^2}{\cn^2\omega} +
  \delta n^2(2k^2-1) + \delta^3 .
\end{align*}
Remplaçant donc $\frac{1}{\varepsilon^2}$ et $\frac{1}{\varepsilon^4}$ par $-D_{\varepsilon}\frac{1}{\varepsilon}$, $-\frac{1}{6} D^3_{\varepsilon}\frac{1}{\varepsilon}$, on obtiendra, en désignant \Pg{46} par $C$, $C'$, $C''$ des constantes,
\begin{align*}
x'^2 + y'^2 &= C - PD_u\frac{\Theta'(u)}{\Theta(u)} +\frac{1}{6}n^2 D^3_u\frac{\Theta'(u)}{\Theta(u)},\\
xy' - yx' &= C' + n\delta D_u\frac{\Theta'(u)}{\Theta(u)},\\
x'y'' - y'x'' &= C'' +\frac{Q}{n}D_u\frac{\Theta'(u)}{\Theta(u)}.
\end{align*}
Employons enfin la relation $D_u\frac{\Theta'(u)}{\Theta(u)} = \frac{J}{K}-k^2\sn^2u$, et nous parviendrons, en modifiant convenablement les constantes, aux expressions suivantes:
\begin{align*}
  x'^2 + y'^2
&= C
 + \left(n^2-\delta^2-\frac{n^2 k'^2}{\cn^2\omega}\right) k^2\sn^2u
 - n^2k^4\sn^4u,
\\
  xy'  - yx'  &= C'  - \delta n   k^2\sn^2u,\\
  xy'' - yx''\Sic{30} &= C'' - \frac{Q}{n}k^2\sn^2u.
\end{align*}
Pour déterminer $C$, $C'$, $C''$, je supposerai $u = 0$; il suffira ainsi de connaître les valeurs des fonctions $\Phi(u)$, $\Phi_1(u)$ et de leurs premières dérivées quand on pose $u = 0$; or on obtient, par un calcul facile dont je me borne à donner le résultat,
\begin{align*}
e^{-i\nu}\Phi(u)
&= -in  \frac{\dn\omega}{\cn\omega}
 + \beta\frac{\dn\omega}{\cn\omega}u
 + i\frac{ n^2k^2\cn^2\omega + \beta^2\dn^2\omega }{ n\cn\omega\dn\omega }\,
   \frac{u^2}{2} + \ldots,
\\
e^{+i\nu}\Phi_1(u)
&= +in  \frac{\dn\omega}{\cn\omega}
 + \beta\frac{\dn\omega}{\cn\omega}u
 - i\frac{ n^2k^2\cn^2\omega + \beta^2\dn^2\omega }{ n\cn\omega\dn\omega }
   \frac{u^2}{2} + \ldots;
\end{align*}
on en conclut
\[
C   =  \beta^2\frac{\dn^2\omega}{\cn^2\omega},\quad
C'  = n\beta  \frac{\dn^2\omega}{\cn^2\omega},\quad
C'' =  \beta\frac{n^2k^2\cn^2\omega+\beta^2\dn^2\omega}{n\cn^2\omega}.
\]
Soit donc $S$ l'aire d'un secteur, $s$ la longueur de l'arc et $R$ le rayon de courbure de l'erpoloïde, nous aurons
\begin{align*}
   D_uS
&= n\left( \beta\frac{\dn^2\omega}{\cn^2\omega}
         - \delta k^2\sn^2u \right),
\\
   (D_us)^2
&= \beta^2\frac{\dn^2\omega}{\cn^2\omega}
 + \left(n^2 - \delta^2 - \frac{n^2k'^2}{\cn^2\omega}\right) k^2\sn^2u
 - n^2k^4\sn^4u,
\\
R &= \frac{ n\cn^2\omega
  \left[ \beta^2\frac{\dn^2\omega}{\cn^2\omega}
   + \left(n^2-\delta^2-\frac{n^2k'^2}{\cn^2\omega^2\Sic{31}}\right) k^2\sn^2u
   - n^2k^4\sn^4u \right]^{\frac{3}{2}} }
         { \beta(n^2k^2\cn^2\omega+\beta^2\dn^2\omega)
         - Qk^2\cn^2\omega\sn^2u } .
\end{align*}
Ces formules donnent lieu à quelques remarques.

\leavevmode\Pg{47}J'observerai, en premier lieu, qu'on tire de la première, en comptant l'aire à partir de $t = t_0$ ou $u = 0$,
\begin{align*}
S &= n\beta\frac{\dn^2\omega}{\cn^2\omega}u
   - n\delta\left[\frac{J}{K}u-\frac{\Theta'(u)}{\Theta(u)}\right]\\
&= nu\left(\beta\frac{\dn^2\omega}{\cn^2\omega}-\delta\frac{J}{K}\right)
 + n\delta\frac{\Theta'(u)}{\Theta(u)};
\end{align*}
il en résulte que, $u$ devenant $u + 2K$, le secteur s'accroît de la quantité constante
\[
  2n\left(\beta\frac{\dn^2\omega}{\cn^2\omega}K - \delta J\right),
\]
ou, sous une autre forme,
\[
  2\sqrt{\frac{\delta-\alpha}{\gamma-\beta}}
  [(\gamma-\delta)\beta K - (\gamma-\beta)\delta J ].
\]
Je démontrerai ensuite que le trinôme en $\sn u$ qui se présente dans l'élément de l'arc, et dont les racines sont réelles et de signes contraires, a sa racine positive comprise entre $1$ et $\frac{1}{k}$. En faisant, en effet, $\sn u = 1$, puis $\sn u = \frac{1}{k}$, nous trouvons pour résultats les quantités
\[
  \frac{\alpha^2(\gamma-\delta)(\delta-\beta)}{(\gamma-\beta)(\delta-\alpha)},
  \qquad
  \frac{\gamma^2(\beta-\delta)}{\gamma-\beta},
\]
dont la première est positive et la seconde négative. On verra sans peine aussi qu'en introduisant $\dn u$ au lieu de $\sn u$, il prend la forme suivante, qui est assez simple:
\[
  \frac{\gamma^2(\beta-\delta)}{\gamma-\beta}
- [\gamma(\alpha+\beta-2\delta) - \alpha\beta]\dn^2u
- (\gamma-\beta)(\delta-\alpha)\dn^4u.
\]
Enfin, et en dernier lieu, je remarquerai que les constantes qui entrent dans le dénominateur du rayon de courbure peuvent s'écrire ainsi:
\begin{gather*}
Q = -4\delta^3 + 4(\alpha+\beta+\gamma)\delta^2
  - 3(\alpha\beta+\alpha\gamma+\beta\gamma)\delta
 + 2\alpha\beta\gamma,
\\[0.7ex]
\frac{\beta(n^2k^2\cn^2\omega+\beta^2\dn^2\omega)}{\cn^2\omega}
= \frac{\beta(\gamma-\delta)(\beta\alpha+\beta\gamma-\alpha\gamma)}{\gamma-\beta};
\end{gather*}
mais, malgré cette simplification, il paraît difficile de déduire de la formule qui détermine les points stationnaires,
\[
  k^2\sn^2u
= \frac{\beta(n^2k^2\cn^2\omega + \beta^2\dn^2\omega)}{Q\cn^2\omega},
\]
les conditions sous lesquelles ces points seront réels ou imaginaires, et je ne m'y arrêterai pas.

\setcounter{footnote}{0}\PaperStart{20}{§ XIX. Courbe sphérique décrite par un point du corps}
\SectionHead{XIX.}
\leavevmode\Pg{48}Après l'erpoloïde, je considère encore la courbe sphérique décrite par un point déterminé du corps pendant la rotation, et dont les équations sont
\begin{alignat*}{3}
  x &= a  \xi &&+ b  \eta &&+ c  \zeta, \\
  y &= a' \xi &&+ b' \eta &&+ c' \zeta, \\
  z &= a''\xi &&+ b''\eta &&+ c''\zeta.
\end{alignat*}
Je remarquerai tout d'abord que les éléments géométriques, qui conservent la même valeur quand on passe d'un système de coordonnées rectangulaires à un autre quelconque, seront des fonctions doublement périodiques du temps. Si l'on pose, en effet,
\begin{alignat*}{3}
  D^n_t x &= a  \xi_n &&+ b  \eta_n &&+ c\zeta_n, \\
  D^n_t y &= a' \xi_n &&+ b' \eta_n &&+ c'\zeta_n, \\
  D^n_t z &= a''\xi_n &&+ b''\eta_n &&+ c''\zeta_n,
\end{alignat*}
les équations de Poisson donnent facilement
\begin{alignat*}{3}
  \xi_{n+1}  &= D_t \xi_n   &&+ q\zeta_n &&- r\eta_n, \\
  \eta_{n+1} &= D_t \eta_n  &&+ r\xi_n   &&- p\zeta_n, \\
  \zeta_{n+1}&= D_t \zeta_n &&+ p\eta_n  &&- q\xi_n,
\end{alignat*}
et ces relations permettent d'exprimer de proche en proche, pour toute valeur de $n$, les quantités $\xi_n$, $\eta_n$, $\zeta_n$ par des fonctions rationnelles et entières de $a''$, $b''$, $c''$. On trouvera, en particulier,
\[
  \xi_1  = b''\beta\zeta - c''\gamma\eta, \quad
  \eta_1 = c''\gamma\xi  - a''\alpha\zeta, \quad
  \zeta_1= a''\alpha\eta - b''\beta\xi,
\]
et, par conséquent, en désignant par $s$ l'arc de la courbe, nous aurons la formule
\[
(D_t s)^2 = \xi_1^2 + \eta_1^2 + \zeta_1^2.
\]
On obtient ensuite, pour le rayon de courbure $R$ et le rayon de torsion $R_1$, les expressions suivantes:
\[
R^2 = \frac{(\xi_1^2 + \eta_1^2 + \zeta_1\Sic{32})^3}{u^2 + v^2 + w^2},
\qquad
R_1 = \frac{u^2 + v^2 + w^2}{\Delta},
\]
\Pg{49} où j'ai fait, pour abréger,
\begin{gather*}
  u =  \eta_1\zeta_2 - \zeta_1\eta_2,  \quad
  v = \zeta_1  \xi_2 - \zeta_2 \xi_1,  \quad
  w =   \xi_1 \eta_2 -   \xi_2\eta_1,
\\
  \Delta =
  \begin{vmatrix}
    \xi_1   & \xi_2   & \xi_3   \\
    \eta_1  & \eta_2  & \eta_3  \\
    \zeta_1 & \zeta_2 & \zeta_3
  \end{vmatrix}
.
\end{gather*}
C'est à l'élément de l'arc que je m'arrêterai un moment, afin de tirer quelques conséquences de la forme analytique remarquable que présente la quantité $\xi_1^2 + \eta_1^2 + \zeta_1^2$. Nous avons, en effet, la relation
\[
  \xi\xi_1 + \eta\eta_1 + \zeta\zeta_1 = 0,
\]
qui donne facilement
\[
  (\xi^2 + \zeta^2) (D_t s)^2
= (\xi^2 + \eta^2 + \zeta^2)\eta_1^2 + (\zeta\xi_1 - \xi\zeta_1)^2,
\]
et, par suite, cette décomposition en facteurs imaginaires conjugués, où j'écris, pour abréger, $\rho^2 = \xi^2 + \eta^2 + \zeta^2$,
\[
  (\xi^2 + \zeta^2) (D_t s)^2
= (\zeta\xi_1 - \xi\zeta_1 + i\rho\eta_1)
  (\zeta\xi_1 - \xi\zeta_1 - i\rho\eta_1) .
\]
Or les valeurs de $a''$, $b''$, $c''$, à savoir:
\[
  a'' = -\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}} \cn u,  \quad
  b'' =  \sqrt{\frac{\gamma-\delta}{\gamma-\beta }} \sn u,  \quad
  c'' =  \sqrt{\frac{\delta-\alpha}{\gamma-\alpha}} \dn u,
\]
conduisent à l'expression suivante:
\begin{multline*}
  \zeta\xi_1 - \xi\zeta_1 + i\rho\eta_1
= \alpha\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}}
   (\xi\eta + i\rho\zeta) \cn u \\
+ \beta \sqrt{\frac{\gamma-\delta}{\gamma-\beta }}
   (\xi^2 + \zeta^2)      \sn u
- \gamma\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}
   (\eta\zeta - i\rho\xi) \dn u,
\end{multline*}
et nous allons facilement en déduire les valeurs particulières des coordonnées $\xi$, $\eta$, $\zeta$, pour lesquelles l'arc de la courbe sphérique, au lieu de dépendre d'une transcendante compliquée, s'obtient sous forme finie explicite. Je me fonderai, à cet effet, sur cette remarque, que le produit de deux fonctions linéaires
\[
  \Pi(u) = (A\cn u + B\sn u + C\dn u) (A'\cn u + B'\sn u + C'\dn u)
\]
devient le carré d'une fonction uniforme si l'on a
\[
  A^2 k'^2 + B^2  - C^2 k'^2 = 0, \qquad
  A'^2k'^2 + B'^2 - C'^2k'^2 = 0.
\]
\Pg{50} A cet effet, j'observe que les formules
\begin{align*}
  \sn 2u &= \frac{2\sn u \cn u \dn u          }{1 - k^2\sn^4 u},  \\
  \cn 2u &= \frac{1 - 2   \sn^2 u + k^2\sn^4 u}{1 - k^2\sn^4 u},  \\
  \dn 2u &= \frac{1 - 2k^2\sn^2 u + k^2\sn^4 u}{1 - k^2\sn^4 u}
\end{align*}
permettent d'écrire
\begin{multline*}
  A\cn 2u + B\sn 2u + C\dn 2u  \\
= \frac{A+C - 2(A+Ck^2)\sn^2 u +
    (A+C)k^2\sn^4 u + 2B\sn u\cn u\dn u}{1 - k^2\sn^4 u}.
\end{multline*}
Cela étant, soit, en désignant par $g$ et $h$ deux constantes,
\begin{multline*}
  A+C - 2(A+Ck^2)\sn^2 u + (A+C)k^2\sn^4 u  \\
+ 2B\sn u\cn u\dn u = (g\sn u + h\cn u\dn u)^2,
\end{multline*}
on verra que les quatre équations résultant de l'identification se réduisent aux trois suivantes:
\[
  A + C = h^2,  \quad
  2(A+Ck^2) = h^2(1+k^2) - g^2,  \quad
  B = gh;
\]
or l'élimination de $g$ et $h$ conduit immédiatement à la condition
\[
  Ak'^2\Sic{33} + B^2 - C^2k'^2 = 0.
\]
Soit de même ensuite
\[
  A'\cn 2u + B'\sn 2u + C'\dn 2u
= \frac{(g'\sn u + h'\cn u\dn u)^2}{1 - k^2\sn^4 u},
\]
sous la condition semblable
\[
  A'k'^2\Sic{34} + B'^2 - C'^2 k'^2 = 0;
\]
nous en conclurons, pour $\sqrt{\Pi(2u)}$, l'expression suivante:
\[
  \sqrt{\Pi(2u)} = \frac{(g \sn u + h \cn u\dn u)
                         (g'\sn u + h'\cn u\dn u)}{1 - k^2\sn^4 u} ,
\]
ou, en développant,
\begin{multline*}
  \sqrt{\Pi(2u)} = \\
  \frac{ gg'\sn^2 u + hh' \left[1 - (1+k^2)\sn^2 u + k^2\sn^4 u \right]
    + (gh'+hg')\sn u\cn u\dn u }{1 - k^2\sn^4 u} ;
\end{multline*}
on en déduit ensuite facilement, si l'on change $u$ en $\frac{u}{2}$,
\[
  2\sqrt{\Pi(u)} = \frac{1}{k'^2} gg'(\dn u - \cn u)
                 + (gh'+hg')\sn u
                 + hh'(\dn u + \cn u).
\]
Voici maintenant l'application de la remarque que nous venons d'établir.

\setcounter{footnote}{0}\PaperStart{21}{§ XX. Points du corps dont la courbe a un arc exprimable sous forme finie}
\SectionHead{XX.}
\leavevmode\Pg{51}Revenant à l'expression précédemment donnée des facteurs de $(D_t s)^2$, je pose
\begin{align*}
   A &= \alpha\sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta\Sic{35} } }(\xi\eta + i\rho\zeta),
& A'&= \alpha\sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta\Sic{36} } }(\xi\eta - i\rho\zeta), \\
   B &= \beta \sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta } }(\xi^2  + \zeta^2),
& B'&= \beta \sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta } }(\xi^2  + \zeta^2), \\
   C &=-\gamma\sqrt{ \dfrac{\delta-\alpha}{\gamma-\alpha} }(\eta\zeta + i\rho\xi\Sic{37}),
& C'&=-\gamma\sqrt{ \dfrac{\delta-\alpha}{\gamma-\alpha} }(\eta\zeta - i\rho\xi\Sic{38}),
\end{align*}
et j'observe que, au moyen de la valeur $k'^2 = \frac{(\alpha-\gamma)(\beta -\delta)}{(\beta -\gamma)(\alpha-\delta)}$, nos conditions se présentent sous la forme suivante:
\begin{align*}
  \frac{\alpha^2}{\alpha-\delta} (\xi\eta   + i\rho\zeta)^2
+ \frac{ \beta^2}{ \beta-\delta} (\xi^2     + \zeta^2   )^2
+ \frac{\gamma^2}{\gamma-\delta} (\eta\zeta - i\rho\xi  )^2 &= 0,
\\
  \frac{\alpha^2}{\alpha-\delta} (\xi\eta   - i\rho\zeta)^2
+ \frac{ \beta^2}{ \beta-\delta} (\xi^2     + \zeta^2   )^2
+ \frac{\gamma^2}{\gamma-\delta} (\eta\zeta + i\rho\xi  )^2 &= 0.
\end{align*}
Elles donnent immédiatement $\xi\eta\zeta = 0$; et nous poserons en conséquence:
\begin{align*}
\tag*{\primo}
  \xi   = 0, & \quad
  \left( \frac{\gamma^2}{\gamma-\delta}
       - \frac{\alpha^2}{\alpha-\delta} \right)\eta^2
+ \left( \frac{ \beta^2}{ \beta-\delta}
       - \frac{\alpha^2}{\alpha-\delta} \right)\zeta^2 = 0,
\\
\tag*{\secundo}
  \eta  = 0, & \quad
  \left( \frac{\alpha^2}{\alpha-\delta}
       - \frac{ \beta^2}{ \beta-\delta} \right)\zeta^2
+ \left( \frac{\gamma^2}{\gamma-\delta}
       - \frac{ \beta^2}{ \beta-\delta} \right)\xi^2 = 0,
\\
\tag*{\tertio}
  \zeta = 0, & \quad
  \left( \frac{ \beta^2}{ \beta-\delta}
       - \frac{\gamma^2}{\gamma-\delta} \right)\xi^2
+ \left( \frac{\alpha^2}{\alpha-\delta}
       - \frac{\gamma^2}{\gamma-\delta} \right)\eta^2 = 0.
\end{align*}

Soit, pour abréger,
\begin{align*}
  \mathrm{a} &= (\alpha-\delta)(\gamma-\beta )
       (\gamma\delta + \beta \delta - \gamma\beta ),
\\
  \mathrm{b} &= (\beta -\delta)(\alpha-\gamma)
       (\alpha\delta + \gamma\delta - \alpha\gamma),
\\
  \mathrm{c} &= (\gamma-\delta)(\beta -\alpha)
       (\beta \delta + \alpha\delta - \beta \alpha);
\end{align*}
au moyen de ces quantités, qu'on verra facilement vérifier les relations
\[
  \mathrm{a} + \mathrm{b} + \mathrm{c} = 0,  \qquad
  \frac{\mathrm{a}\alpha^2}{\alpha-\delta} +
  \frac{\mathrm{b} \beta^2}{\beta -\delta} +
  \frac{\mathrm{c}\gamma^2}{\gamma-\delta} = 0,
\]
nous obtenons les trois systèmes de valeurs
\begin{align*}
\tag*{\primo}
  \xi   &= 0, &  \eta^2 &= \mathrm{c}, & \zeta^2 &= \mathrm{b},
\\
\tag*{\secundo}
  \eta  &= 0, & \zeta^2 &= \mathrm{a}, &   \xi^2 &= \mathrm{c},
\\
\tag*{\tertio}
  \zeta &= 0, &   \xi^2 &= \mathrm{b}, &  \eta^2 &= \mathrm{a}.
\end{align*}
\Pg{52} Maintenant je vais démontrer que, de ces diverses solutions, la première est seule réelle et répond à la question proposée.

Pour cela, je rappelle que les constantes $\alpha$, $\beta$, $\gamma$, $\delta$ satisfont aux conditions
\[
\tag*{(I)}
\alpha < \beta < \delta < \gamma,
\]
ou à celles-ci
\[
\tag*{(II)}
\alpha > \beta > \delta > \gamma,
\]
et j'observe qu'on aura, dans les deux cas,
\[
(\alpha - \delta)(\gamma - \beta) < 0, \quad
(\beta  - \delta)(\alpha - \gamma) > 0, \quad
(\gamma - \delta)(\beta  - \alpha) > 0.
\]
J'ajoute à ces résultats les suivants:
\[
\gamma\delta + \beta\delta - \gamma\beta > 0, \quad
\alpha\delta + \gamma\delta - \alpha\gamma > 0, \quad
\beta\delta  + \alpha\delta - \beta\alpha > 0,
\]
qui donneront, comme on voit,
\[
\mathrm{a} < 0, \quad
\mathrm{b} > 0, \quad
\mathrm{c} > 0.
\]
On peut écrire, en effet,
\begin{align*}
\gamma\delta + \beta \delta - \gamma\beta  &= \beta \delta + (\delta - \beta )\gamma, \\
\alpha\delta + \gamma\delta - \gamma\alpha &= \alpha\delta + (\delta - \alpha)\gamma, \\
\beta \delta + \alpha\delta - \beta \alpha &= \alpha\delta + (\delta - \alpha)\beta,
\end{align*}
et, dans le premier système de conditions, on voit ainsi que les premiers membres sont tous positifs. Nous ferons ensuite, en passant au second système,
\begin{align*}
\gamma\delta + \beta \delta - \gamma\beta  &= \gamma\delta + (\delta - \gamma)\beta, \\
\alpha\delta + \gamma\delta - \alpha\gamma &= \gamma\delta + (\delta - \gamma)\alpha;
\end{align*}
mais ces transformations faciles ne suffisent plus, à l'égard de la troisième quantité $\beta\delta + \alpha\delta - \beta\alpha$, pour reconnaître qu'elle est toujours positive comme les autres. Il est nécessaire, en effet, d'introduire une condition nouvelle, $\frac{1}{\alpha} + \frac{1}{\beta} > \frac{1}{\gamma}$, ayant son origine dans la définition des quantités $\frac{1}{\alpha}$, $\frac{1}{\beta}$, $\frac{1}{\gamma}$, qui sont proportionnelles aux moments principaux d'inertie. Nous écrirons, dans ce cas,
\[
\beta\delta + \alpha\delta - \alpha\beta = \frac{1}{\alpha\beta\delta}\Sic{39}
\left[\left(\frac{1}{\alpha} + \frac{1}{\beta} - \frac{1}{\gamma}\right) +
      \left(\frac{1}{\gamma} - \frac{1}{\delta}\right)\right],
\]
et le dernier résultat qui nous restait à établir se trouve démontré. Les valeurs réelles ainsi obtenues pour les coordonnées $\xi$, $\eta$, $\zeta$, à savoir $\xi = 0$, $\eta = \sqrt{\mathrm{b}}$, \Pg{53} $\zeta=\sqrt{\mathrm{c}}$, donnent, en prenant les radicaux avec le double signe, quatre points qui décrivent des \Example{10}courbes rectifiables, ou plutôt deux droites remarquables: $\xi = 0$, $\eta = \pm \sqrt{\frac{\mathrm{b}}{\mathrm{c}}}\zeta$, dont tous les points décrivent pendant la rotation du corps de telles courbes. Pour former l'expression de l'arc $s$, observons que, d'après l'égalité $\mathrm{a}+\mathrm{b}+\mathrm{c} = 0$, on peut écrire $i\rho = \sqrt{\mathrm{a}}$, ce qui donne les valeurs suivantes:
\[
  A=\zeta\alpha\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}\mathrm{a}}, \quad
  B=\zeta\beta \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}\mathrm{b}}, \quad
  C=\zeta\gamma\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}\mathrm{c}}.
\]
On a ensuite
\[
  A'=-A,\quad B'=B,\quad C'=C,
\]
et nous en concluons
\begin{multline*}
(A\cn u + B\sn u + C\dn u)(A'\cn u + B'\sn u + C'\dn u) \\
= (B\sn u + C\dn u)^2 - A^2\cn^2 u.
\end{multline*}
La condition $A^2 k'^2 + B^2 - C^2 k'^2 = 0$ conduit enfin à cette nouvelle transformation
\begin{align*}
\lefteqn{  (B\sn u + C\dn u)^2 - A^2\cn^2 u} \\
&\qquad = (B\sn u+C\dn u)^2 - \frac{C^2 k'^2-B^2}{k'^2} (\dn^2 u-k'^2\sn^2 u) \\
&\qquad = \left(Ck'\sn u +\frac{B}{k'}\dn u \right)^2 ,
\end{align*}
et il vient, en définitive, après quelques réductions, pour l'expression de l'arc de la courbe sphérique,
\[
  s=\gamma\sqrt{\dfrac{\beta-\delta}{\beta-\gamma}(\beta\delta+\alpha\delta-\beta\alpha)}
  \int k\sn u\,du
  + \beta\sqrt{\dfrac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}
  \int \dn u\, du ,
\]
puis, en effectuant les intégrations,
\begin{align*}
  s&= \gamma\sqrt{\frac{\beta-\delta}{\beta-\gamma}(\beta\delta+\alpha\delta-\beta\alpha)}
  \log(\dn u-k\cn u) \\
  &{}+ \beta\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}
  \am u.
\end{align*}
Il en résulte que, $u$ devenant $u+4K$, l'arc s'accroît de la quantité constante
\[
2\pi\beta\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}.
\]

\setcounter{footnote}{0}\PaperStart{22}{§ XXI. Équations de la rotation sous une forme symétrique}
\SectionHead{XXI.}
\leavevmode\Pg{54}Je terminerai cette étude de la rotation en indiquant encore un point de vue sous lequel on peut traiter la question et où l'on évitera le défaut de symétrie des méthodes précédemment exposées, qui donnent d'abord les quantités $A$, $B$, $C$; puis, par un calcul différent, la quantité $V$, en séparant ainsi des expressions composées de la même manière avec les quatre \Example{28}fonctions fondamentales de Jacobi. Des transformations algébriques faciles des équations de la rotation, lorsqu'on suppose en général le corps sollicité par des forces quelconques, permettent, en effet, d'associer les composantes de la vitesse aux neuf cosinus; elles seront le point de départ du nouveau procédé que je vais donner pour le cas où il n'y a point de forces accélératrices. Avant de les exposer, je rappelle d'abord les équations d'Euler
\begin{align*}
  \mathrm{a}\,D_tp &= (\mathrm{b-c})qr + P,  \\
  \mathrm{b}\,D_tq &= (\mathrm{c-a})rp + Q,  \\
  \mathrm{c}\,D_tr &= (\mathrm{a-b})pq + R,
\end{align*}
où les moments d'inertie sont désignés par $\mathrm{a}$, $\mathrm{b}$, $\mathrm{c}$, et celles de Poisson, dont j'ai déjà fait usage,
\[
  D_ta'' = b''r - c''q,  \quad
  D_tb'' = c''p - a''r,  \quad
  D_tc'' = a''q - b''p,
\]
puis
\[
  D_tA = Br - Cq,  \quad
  D_tB = Cp - Ar,  \quad
  D_tC = Aq - Bp.
\]
Cela étant, soit, comme précédemment,
\begin{alignat*}{4}
& v  &&= ap  &&+ bq   &&+ cr,\\
& v' &&= a'p &&+ b'q  &&+ c'r,\\
& v''&&= a''p&&+ b''q &&+ c''r,\\
& V  &&= Ap  &&+ Bb\Sic{40} &&+ Cr;
\end{alignat*}
en écrivant, pour abréger,
\[
  \Delta = pD_tp + qD_tq + rD_tr
- (a''p + b''q + c''r) (a''D_tp + b''D_tq + c''D_tr),
\]
nous aurons, comme conséquence, les relations suivantes, que je vais démontrer:
\begin{gather*}
\begin{array}{c@{\qquad}c}
\text{I.} & \text{II.} \\
  A\Delta = V(D_tp - a''D_tv'') + iD_tV \cntrdot D_ta'', &
  Va'' = Av'' + iD_tA,
\\
  B\Delta = V(D_tq - b''D_tv'') + iD_tV \cntrdot D_tb'', &
  Vb'' = Bv'' + iD_tB,
\\
  C\Delta = V(D_tr - c''D_tv'') + iD_tV \cntrdot D_tc''; &
  Vc'' = Cv'' + iD_tC;
\end{array}
\\
\Pg{55}
\begin{array}{c@{\qquad}c}
  \text{III.} & \text{IV.} \\
  iCD_t b'' = Br + ic'' D_t B,  &
  iBD_t c'' = Cq + ib'' D_t C,\\
  iAD_t c'' = Cp + ia'' D_t C,  &
  iCD_t a'' = Ar + ic'' D_t A,\\
  iBD_t a'' = Aq + ib'' D_t A;  &
  iAD_t b'' = Bp + ia'' D_t B.
\end{array}
\end{gather*}

A cet effet, je remarque que, en écrivant $\Delta$ sous la forme
\[
\Delta = \tfrac{1}{2} D_t(p^2+q^2+r^2) - v''D_tv'',
\]
la condition $p^2 + q^2 + r^2 = v^2 + v'^2 + v''^2$ donne immédiatement
\[
\Delta = v D_t v + v'D_tv'.
\]
Observons encore qu'on tire des équations
\[
v = ap + bq + cr, \qquad v' = a'p + b'q + c'r,
\]
en employant les égalités $ab' - ba' = c''$, $ca' - ac' = b''$, l'expression suivante:
\[
a'v - av' = b''r - c''q = D_ta''.
\]
On a d'ailleurs immédiatement
\[
D_t p - a''D_t v'' = aD_tv + a' D_t v',
\]
et ces résultats transforment l'équation
\[
A\Delta = V(D_tp - a''D_tv'') + i D_t V D_t a''
\]
dans la suivante:
\begin{multline*}
(a + ia')(v D_t v + v' D_t v')\\
= (v + iv')(a D_tv + a'D_tv') + i(D_tv + i D_t v')(a'v - av'),
\end{multline*}
qui est une identité.

Passons à l'égalité $Va'' = Av'' + i D_t A$; il suffit d'y remplacer les quantités $V$, $v''$, $D_t A$ par leurs expressions en $A$, $B$, $C$, $p$, $q$, $r$, ce qui donne
\[
(Ap + Bq + Cr) a'' = A(a''p + b''q + c''r) + i(Br - Cq),
\]
et par conséquent encore une identité, en l'écrivant ainsi:
\[
q(Ba'' - Ab'' + iC) + r(Ca'' - Ac'' - iB) = 0.
\]
\Pg{56} Enfin les équations $iAD_t c'' = Cp+ iD_t Ca''$, $iAD_t b'' = Bp + iD_t Ba''$ des systèmes III et IV conduisent, par un calcul semblable, en se servant des expressions de $D_tc''$ et $D_tb''$, aux mêmes égalités
\[
Ab'' - Ba'' = iC,\qquad
Ac'' - Ca'' = - iB;
\]
elles se trouvent donc encore vérifiées; or toutes les autres équations, dans les quatre systèmes, se démontreraient de même, ou se déduisent de celles que nous venons d'établir par un simple changement de lettres.

\setcounter{footnote}{0}\PaperStart{23}{§ XXII. Le cas sans forces accélératrices: douze équations}
\SectionHead{XXII.}
J'applique maintenant ces résultats au cas où il n'y a point de forces accélératrices, et je pose à cet effet $p=\alpha a''$, $q=\beta b''$, $r=\gamma c''$, $v''=\delta$, ce qui donne d'abord
\[
\Delta = \alpha^2 a'' D_t a'' + \beta^2 b'' D_t b'' + \gamma^2 c'' D_t c''
  = (\alpha-\beta)(\beta-\gamma)(\gamma-\alpha) a'' b'' c''.
\]
Ayant ensuite $D_t p - a'' D_t v'' = \alpha(\gamma-\beta)b''c''$, on voit que, en supprimant le facteur $(\gamma-\beta)b''c''$, l'équation
\[
A\Delta = V (D_t p - a'' D_t v'') + i D_t V D_t a''
\]
devient simplement
\[
Aa'' (\alpha-\beta)(\alpha-\gamma) = V\alpha + i D_t V.
\]
Dans les trois autres systèmes, les réductions sont encore plus faciles, et nous nous trouvons ainsi amenés aux relations suivantes:
\begin{gather*}
\begin{array}{c@{\qquad}c}
\text{I.} & \text{II.} \\
Aa''(\alpha -  \beta)(\alpha-\gamma) = V\alpha + iD_t V,
  & Va'' = A\delta + iD_t A, \\
Ab''\Sic{41}(\beta  - \gamma)(\beta -\alpha) = V\beta  + iD_t V,
  & Vb'' = B\delta + iD_t B, \\
Ac''\Sic{42}(\gamma - \alpha)(\gamma-\beta ) = V\gamma + iD_t V;
  & Vc'' = C\delta + iD_t C;
\end{array}
\\
\begin{array}{c@{\qquad}c}
\text{III.} & \text{IV.} \\
iCa'' (\alpha-\gamma) = B\gamma + iD_t B,
  &  iBa'' ( \beta -\alpha) = C\beta  + iD_t C, \\
iAb'' (\beta -\alpha) = C\alpha + iD_t C,
  &  iCb'' ( \gamma- \beta) = A\gamma + iD_t A, \\
iBc'' (\gamma-\beta ) = A\beta + iD_t A;
  &  iAc'' ( \alpha-\gamma) = B\alpha + iD_t B.
\end{array}
\end{gather*}
\Pg{57} La question est maintenant d'obtenir quatre fonctions $A$, $B$, $C$, $V$, qui vérifient à la fois ces douze équations. Nous ferons un premier pas vers notre but, par un changement d'inconnues, en posant
\[
A = \frac{i}{k\cn\omega}\mathfrak{a},
\quad
B = \frac{\dn\omega}{k\cn\omega}\mathfrak{b},
\quad
C =-\frac{\sn\omega}{\cn\omega} \mathfrak{c},
\quad
V = -in\mathfrak{v};
\]
nous prendrons aussi la quantité $u$ pour variable indépendante à la place de $t$; enfin, en employant les expressions de $a''$, $b''$, $c''$, on trouvera les transformées suivantes de nos équations:
\begin{align*}
  &\mspace{30mu}\text{I.}  &&\mspace{25mu}\text{III.}\Sic{43}
\\
  ik\cn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{v} - D_u\mathfrak{v},
& ik\cn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{a} - D_u\mathfrak{a},
\\
   k\sn u \,\mathfrak{b}
&= \frac{i\beta} {n}\mathfrak{v} - D_u\mathfrak{v},
&  k\sn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
  i \dn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{v} - D_u\mathfrak{v};
& i \dn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{c} - D_u\mathfrak{c};
\\[2ex]
  &\mspace{25mu}\text{II.}\Sic{44}  &&\mspace{25mu}\text{IV.}
\\
  ik\cn u \,\mathfrak{b}
&= \frac{i\beta} {n}\mathfrak{c} - D_u\mathfrak{c},
& ik\cn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
   k\sn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{a} - D_u\mathfrak{a},
&  k\sn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{c} - D_u\mathfrak{c},
\\
   i\dn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{b} - D_u\mathfrak{b};
& i \dn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{a} - D_u\mathfrak{a}.
\end{align*}

Je ne m'arrêterai point aux calculs faciles qui donnent ces résultats, et je remarque immédiatement qu'il convient de les disposer dans ce nouvel ordre, à savoir:
\begin{align*}
  ik\cn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{v} - D_u\mathfrak{v},
&  k\sn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{c} - D_u\mathfrak{c},
& i \dn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
  ik\cn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{c} - D_u\mathfrak{c},
&  k\sn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{v} - D_u\mathfrak{v},
& i \dn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{a} - D_u\mathfrak{a},
\\
  ik\cn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{b} - D_u\mathfrak{b},
&  k\sn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{a} - D_u\mathfrak{a},
& i \dn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{v} - D_u\mathfrak{v},
\\
  ik\cn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{a} - D_u\mathfrak{a},
&  k\sn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{b} - D_u\mathfrak{b},
& i \dn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{c} - D_u\mathfrak{c}.
\end{align*}
Par là se trouvent mises en évidence trois substitutions remarquables, qui \Pg{58} correspondent aux multiplications des quatre fonctions par $\cn u$, $\sn u$, $\dn u$, à savoir:
\[
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{v}, & \mathfrak{c}, & \mathfrak{b}, & \mathfrak{a}
\end{pmatrix},
\quad
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{c}, & \mathfrak{v}, & \mathfrak{a}, & \mathfrak{b}
\end{pmatrix},
\quad
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{b}, & \mathfrak{a}, & \mathfrak{v}, & \mathfrak{c}
\end{pmatrix};
\]
elles ont la propriété caractéristique de laisser invariables les quantités du type $(\mathfrak{a}-\mathfrak{b}) (\mathfrak{c}-\mathfrak{v})$, et, si on les applique deux fois, chacune d'elles donne la substitution identique. Représentons les quatre lettres $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{v}$ par $X_s$ pour les valeurs $0, 1, 2, 3$ de l'indice, en convenant de prendre cet indice \Example{69}suivant le module 4; elles s'expriment comme il suit:
\[
\begin{pmatrix}
X_s \\ X_{3-s}
\end{pmatrix},
\quad
\begin{pmatrix}
X_s \\ X_{2+s}
\end{pmatrix},
\quad
\begin{pmatrix}
X_s \\ X_{1-s}
\end{pmatrix}.
\]

Si l'on adopte un autre ordre, en supposant que $Z_s$ donne $\mathfrak{c}$, $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{v}$ pour $s = 0, 1, 2, 3$, on retrouvera encore, sauf un certain échange, les mêmes fonctions de l'indice, à savoir:
\[
\begin{pmatrix}
Z_s \\ Z_{2+s}
\end{pmatrix},
\quad
\begin{pmatrix}
Z_s \\ Z_{1-s}
\end{pmatrix},
\quad
\begin{pmatrix}
Z_s \\ Z_{3-s}
\end{pmatrix}.
\]
C'est cette disposition qu'il convient de garder, et semblablement nous désignerons les constantes $\frac{i\gamma}{n}$, $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\delta}{n}$ par $\varepsilon_s$ pour $s = 0, 1, 2, 3$; cela étant, nous pouvons comprendre, dans ces trois seules équations, le système de nos douze relations:
\[
\tag*{\AtKey{\Here-e-xx1}(I)}
\left\{
\begin{array}{r}
ik\cn u Z_s = \varepsilon_s Z_{2+s} - D_u Z_{2+s}, \\
 k\sn u Z_s = \varepsilon_s Z_{1-s} - D_u Z_{1-s}, \\
 i\dn u Z_s = \varepsilon_s Z_{3-s} - D_u Z_{3-s}.
\end{array}\right.
\]

Le résultat relatif aux quantités $X_s$ ne diffère de celui-ci qu'en ce que $ik\cn u$, $k\sn u$, $i\dn u$ se trouvent remplacés respectivement par $i\dn u$, $ik\cn u$, $k\sn u$; en désignant $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\gamma}{n}$, $\frac{i\delta}{n}$ par $\eta_s$ pour $s = 0, 1, 2, 3$, nous aurons, en effet,
\[
\tag*{\AtKey{\Here-e-xx2}(II)}
\left\{
\begin{array}{r}
ik\cn u X_s = \eta_s X_{3-s} - D_u X_{3-s}, \\
 k\sn u X_s = \eta_s X_{2+s} - D_u X_{2+s}, \\
 i\dn u X_s = \eta_s X_{1-s} - D_u X_{1-s}.
\end{array}\right.
\]
Avant d'aller plus loin, je crois devoir montrer comment ces deux systèmes \Pg{59} d'équations se ramènent l'un à l'autre, par un changement très-simple de la variable et des constantes.

Je me fonderai, à cet effet, sur les formules de la transformation du premier ordre:
\[
  \cn \left( iku, \frac{ik'}{k} \right) = \frac{  1    }{\dn u}, \quad
  \sn \left( iku, \frac{ik'}{k} \right) = \frac{ik\sn u}{\dn u}, \quad
  \dn \left( iku, \frac{ik'}{k} \right) = \frac{  \cn u}{\dn u},
\]
en les écrivant de la manière suivante, où j'ai fait, pour abréger, $l=\dfrac{ik'}{k}$,
\begin{align*}
  k'\cn(iku, l) &= -\dn(u - K + 2iK'),\\
   l\sn(iku, l) &= +\cn(u - K + 2iK'),\\
    \dn(iku, l) &= -\sn(u - K + 2iK').
\end{align*}

Changeons, en effet, $u$ en $u - K + 2iK'$, et désignons par $Z'_s$ ce que devient ainsi $Z_s$; les équations \Go{\Here-e-xx1}{(I)} donneront celles-ci:
\begin{align*}
  ikl \sn (iku, l)Z'_s &= \varepsilon_s Z'_{2+s} - D_u Z'_{2+s},\\
  -k' \dn (iku, l)\Sic{45}Z'_s &= \varepsilon_s Z'_{1-s} - D_u Z'_{1-s},\\
 -ik' \cn (iku, l)Z'_s &= \varepsilon_s Z'_{3-s} - D_u Z''_{3-s}\Sic{46}.
\end{align*}
Soit encore $Z''_s$ le résultat de la substitution de $\frac{u}{ik}$, au lieu de $u$, on trouvera, si l'on remarque que $il = -\frac{k'}{k}$,
\begin{align*}
  l \sn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{2+s} - D_u Z''_{2+s},\\
  i \dn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{1-s} - D_u Z''_{1-s},\\
 il \cn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{3-s} - D_u Z''_{3-s},
\end{align*}
nous sommes donc ainsi ramenés aux équations \Go{\Here-e-xx2}{(II)}, en y remplaçant les constantes $\eta_s$ par $\frac{\varepsilon_s}{ik}$, ce qui entraîne le changement de $k$ en $l$.

Je vais montrer maintenant comment la théorie des fonctions elliptiques donne la solution de ces nouvelles équations auxquelles nous a conduit le problème de la rotation.

\setcounter{footnote}{0}\PaperStart{24}{§ XXIII. Les quatre fonctions Φs(u); solution des douze équations}
\SectionHead{XXIII.}
\leavevmode\Pg{60}Je représenterai dans ce qui va suivre les fonctions $\Theta(u)$, $H(u)$, $H_1(u)$, $\Theta_1(u)$ par $\theta_0(u)$, $\theta_1(u)$, $\theta_2(u)$, $\theta_3(u)$, en adoptant une notation employée pour la première fois par Jacobi dans ses leçons à l'Université de Kœnigsberg, et dont plusieurs auteurs ont depuis fait usage. L'une quelconque des quatre fonctions fondamentales sera ainsi désignée par $\theta_s(u)$, et je ferai de plus la convention que l'indice sera pris suivant le module 4, afin de pouvoir lui supposer une valeur entière quelconque. Cela posé, soit $R_s$ le résidu correspondant au pôle $u = iK'$ de la quantité $\dfrac{\theta_s(u + a) e^{\lambda u}}{\theta_0 (u)}$, où $a$ et $\lambda$ sont des constantes quelconques, et posons
\[
\Phi_s(u) = \frac{\theta_s(u + a) e^{\lambda u}}{R_s \theta_0 (u)}.
\]

Nous définissons ainsi un système de quatre fonctions comprenant comme cas particuliers $\sn u$, $\cn u$, $\dn u$, lorsqu'on suppose $a = 0$, $\lambda = 0$, mais qui, en général, ne sont point doublement périodiques, et se reproduisent multipliées par des constantes, lorsqu'on change $u$ en $u + 2K$ et en $u + 2iK'$\footnote{Peut-être pourrait-on, afin d'abréger, convenir de désigner les quantités de cette nature sous le nom de \textit{fonctions doublement périodiques de seconde espèce}, les fonctions périodiques de première espèce correspondant au cas où les multiplicateurs seraient égaux à l'unité. Enfin les quantités telles que $\Theta(u)$, $H(u)$, \ldots, les fonctions intermédiaires de MM.~Briot et Bouquet, où les multiplicateurs sont des exponentielles, recevraient par analogie le nom de \textit{fonctions périodiques de troisième espèce}.}. On a en effet, en posant $\mu = e^{2 \lambda K}$, $\mu' = e^{-\frac{i\pi a}{K} + 2i \lambda K'}$, les relations suivantes:
\begin{alignat*}{2}
& \Phi_s(u + 2K) &&= \mu (-1)^{\frac{1}{2}s(s + 1)} \Phi_s (u), \\
& \Phi_s(u + 2iK') &&= \mu'(-1)^{\frac{1}{2}s(s - 1)} \Phi_s (u),
\end{alignat*}
et, en passant aux valeurs particulières de l'indice, les multiplicateurs seront indiqués comme il suit:
\[
\begin{matrix}
\Phi_0 (s)\Sic{47}, & +\mu, & +\mu',\\
\Phi_1 (s)\Sic{48}, & -\mu, & +\mu',\\
\Phi_2 (s)\Sic{49}, & -\mu, & -\mu',\\
\Phi_3 (s)\Sic{50}, & +\mu, & -\mu'.
\end{matrix}
\]

\leavevmode\Pg{61}L'étude de leurs propriétés pourrait peut-être former un chapitre nouveau dans la théorie des fonctions elliptiques, mais en ce moment je dois me borner à en tirer la solution que j'ai en vue du problème de la rotation. Je partirai de ce que les expressions $\Phi_s(u)$, ayant un seul pôle $u = iK'$ à l'intérieur du rectangle des périodes et pour résidu correspondant l'unité, peuvent jouer le rôle d'éléments simples à l'égard des fonctions qui ont les mêmes multiplicateurs. Telles seront, par exemple, les quantités
\[
\cn u\, \Phi_s(u), \quad \sn u\, \Phi_s(u), \quad \dn u\, \Phi_s(u);
\]
si l'on remarque qu'en mettant $2+s$, $1-s$, $3-s$ au lieu de $s$, le facteur $(-1)^{\frac{1}{2}s(s+1)}$ se reproduit multiplié par $-1$, $-1$, $+1$, tandis que $(-1)^{\frac{1}{2}s(s-1)}$ est multiplié successivement par $-1$, $+1$, $-1$, on reconnaît en effet qu'elles ont respectivement les multiplicateurs des fonctions
\[
\Phi_{2+s}(u), \quad \Phi_{1-s}(u), \quad \Phi_{3-s}(u).
\]

Nous voyons aussi qu'elles n'admettent que le pôle $u = iK'$, dans le rectangle des périodes, de sorte que la décomposition en éléments simples s'obtiendra immédiatement au moyen de la partie principale des trois développements
\[
\cn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon), \quad
\sn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon), \quad
\dn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon).
\]
Or on a, sans aucun terme constant dans les seconds membres,
\[
ik \cn(iK' + \varepsilon) = \frac{1}{\varepsilon}, \quad
 k \sn(iK' + \varepsilon) = \frac{1}{\varepsilon}, \quad
 i \dn(iK' + \varepsilon) = \frac{1}{\varepsilon},
\]
et par conséquent il suffit de calculer les deux premiers termes du développement de l'autre facteur $\Phi_s(iK' + \varepsilon)$, c'est-à-dire le terme en $\frac{1}{\varepsilon}$, et le terme constant. J'emploie à cet effet la relation, sur laquelle je reviendrai tout à l'heure,
\[
\theta_s(u+iK') = \sigma \theta_{1-s}(u) e^{-\frac{i\pi}{4K} (2u + iK')},
\]
\Pg{62} où $\sigma$ est égal à $i$ pour $s = 0$, $s = 1$, et à l'unité, si l'on suppose $s = 2$, $s = 3$, de sorte qu'on peut faire $\sigma = -e^{-\frac{i\pi}{4} (s+1)(s+2)(2s+1)}$. On en conclut l'expression suivante:
\[
\Phi_s(iK' + \varepsilon) = A\frac{\theta_{1-s}(a + \varepsilon) e^{\lambda \varepsilon}}{\theta_1(\varepsilon)},
\]
$A$ désignant un facteur constant, et par suite ce développement, que je limite à ses deux premiers termes:
\[
\Phi_s(iK' + \varepsilon) = \frac{A\theta_{1-s}(a)}{\theta'_1(0)}
  \left[ \frac{1}{\varepsilon} + \lambda + D_a \log \theta_{1-s}(a) \right].
\]
Mais $A$ doit être tel que le coefficient de $\frac{1}{\varepsilon}$ soit l'unité; nous avons donc simplement
\[
\Phi_s(iK' + \varepsilon) = \frac{1}{\varepsilon} + \lambda + D_a \log \theta_{1-s}(a),
\]
et l'on voit que les parties principales des développements des fonctions
\begin{align*}
ik\cn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon), \\
 k\sn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon), \\
 i\dn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon)
\end{align*}
se réduisent à cette seule et même expression dans les trois cas, à savoir:
\[
\frac{1}{\varepsilon^2} + \left[\lambda + D_a \log \theta_{1-s}(a)\right] \frac{1}{\varepsilon}.
\]

La formule générale de décomposition en éléments simples nous donne en conséquence les relations suivantes:
\begin{align*}
ik \cn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{2+s}(u) - D_u \Phi_{2+s}(u),\\
 k \sn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{1-s}(u) - D_u \Phi_{1-s}(u),\\
 i \dn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{3-s}(u) - D_u \Phi_{3-s}(u);
\end{align*}
et l'on voit qu'on les identifiera aux équations \Go{\Here-e-xx1}{(I)}, obtenues dans le paragraphe précédent, en disposant des indéterminées $a$ et $\lambda$ de manière à avoir
\[
\varepsilon_s = \lambda + D_a \log \theta_{1-s}(a).
\]

\leavevmode\Pg{63}Reprenons, à cet effet, les égalités données, p.~\Go{\Here-p-36}{36}, \S~\Go{\Here-16}{XV},
\[
\alpha-\beta = in\frac{k^2\sn\omega\cn\omega}{\dn\omega},
  \quad \alpha-\delta = in\frac{\sn\omega\dn\omega}{\cn\omega},
  \quad \gamma-\alpha = in\frac{\cn\omega\dn\omega}{\sn\omega},
\]
en les écrivant d'abord de cette manière (voir p.~\Go{\Here-p-37}{37}):
\[
\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} =
  \frac{i\beta}{n} + \frac{\Theta'_1(\omega)}{\Theta_1(\omega)} =
  \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)} =
  \frac{i\delta}{n} + \frac{H'_1(\omega)}{H_1(\omega)}.
\]

Rappelons ensuite que les constantes $\frac{i\gamma}{n}$, $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\delta}{n}$ ont été désignées par $\varepsilon_s$ pour $s = 0, 1, 2, 3$, et elles prendront, en introduisant les quantités $\theta_s(\omega)$, cette nouvelle forme
\begin{align*}
\varepsilon_1 + D_{\omega}\log\theta_0(\omega) &= \varepsilon_2 + D_{\omega}\log\theta_3(\omega) \\
  &= \varepsilon_0 + D_{\omega}\log\theta_1(\omega) = \varepsilon_3 + D_{\omega}\log\theta_2(\omega).
\end{align*}
Il en résulte que l'expression
\[
\varepsilon_s + D_{\omega}\log\theta_{1-s}(\omega)
\]
reste la même pour toutes les valeurs de $s$; par conséquent on satisfait immédiatement à la condition posée en faisant
\[
a = -\omega \quad\text{et}\quad \lambda = \varepsilon_s + D_{\omega}\log\theta_{1-s}(\omega).
\]

\setcounter{footnote}{0}\PaperStart{25}{§ XXIV. Retour aux formules de Jacobi; addition des indices des fonctions θ}
\SectionHead{XXIV.}
Les résultats que nous venons d'obtenir montrent encore par un nouvel exemple combien la question de la rotation se trouve intimement liée à la théorie des fonctions elliptiques. C'est même à l'étude d'un problème de Mécanique qu'est due la considération de ces nouveaux éléments analytiques $\Phi_s(u)$, très-voisins des fonctions $\varphi(x,\omega)$, $\varphi_1(x,\omega)$, $\chi(x,\omega)$, $\chi_1(x,\omega)$, employées au commencement de ce travail pour intégrer l'équation de Lamé, mais qui en sont néanmoins distincts et offrent un ensemble de propriétés propres. Il est nécessaire, en effet, d'attribuer à la constante $\lambda$ quatre valeurs particulières pour en déduire ces dernières \Pg{64} fonctions, et de là résultent, pour les multiplicateurs de chacune d'elles, des déterminations essentiellement différentes, tandis que la propriété essentielle qui réunit en un seul système les fonctions $\Phi_s(u)$, c'est d'avoir, sauf le signe, les mêmes multiplicateurs. Je me bornerai à leur égard à considérer, pour en donner l'intégrale complète, les équations différentielles auxquelles elles satisfont, équations linéaires et du second ordre comme celle de Lamé; mais auparavant je dois d'abord montrer comment les formules de Jacobi résultent de l'expression à laquelle nous venons de parvenir, $Z_s=N\Phi_s(u)$, où $N$ désigne une constante. J'emploie, à cet effet, la valeur de $R_s$, qu'on obtient facilement sous la forme
\[
R_s = \frac{\sigma\theta_{1-s}(a) e^{-\frac{i\pi a}{2K}+i\lambda K'}}{i\theta'_1(0)}
\]
et où l'on doit faire $a = -\omega$. En se rappelant la détermination du facteur $\sigma$, et écrivant pour un moment
\[
\Omega = \sigma\frac{e^{\frac{i\pi\omega}{2K}+i\lambda K'}}{i\theta'_1(0)}\Sic{51},
\]
nous obtenons ainsi
\[
R_0 = -i\Omega\theta_1(\omega),\quad
  R_1 = i\Omega\theta_0(\omega),\quad
  R_2 = \Omega\theta_3(\omega),\quad
  R_3 = \Omega\theta_2(\omega).
\]
Or on a
\[
A = \frac{i}{k\cn\omega}Z_1,\quad
  B = \frac{\dn\omega}{k\cn\omega}Z_2,\quad
  C = -\frac{\sn\omega}{\cn\omega}Z_0,\quad
  V = -inZ_3;
\]
de là résultent, si l'on remplace $N$ par $\Omega N$ et les quantités $\theta_s$ par $\Theta$, $H$, \ldots, les valeurs suivantes:
\begin{gather*}
\begin{alignedat}{2}
A &= \frac{iN}{k\cn\omega}\frac{H(u-\omega)e^{\lambda u}}{i\Theta(\omega)\Theta(\omega)\Sic{52}}
  &&= \frac{N}{\sqrt{kk'}}\frac{H(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)},\\
B &= \frac{\dn\omega N}{k\cn\omega}\frac{H_1(u-\omega)e^{\lambda u}}{\Theta_1(\omega)\Theta(u)}
  &&= \frac{N}{\sqrt{k}}\frac{H_1(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)},\\
C &= \frac{\sn\omega N}{\cn\omega}\frac{\Theta(u-\omega)e^{\lambda u}}{iH(\omega)\Theta(u)}
  &&= \frac{N}{\sqrt{k'}}\frac{\Theta(u-\omega)e^{\lambda u}}{iH_1(\omega)\Theta(u)},
\end{alignedat}\\
V = -inN\frac{\Theta_1(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)}.
\end{gather*}
\Pg{65} Je ne m'arrête pas à la détermination de la constante $N$, qui s'obtient comme on l'a déjà vu au \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}; elle a pour valeur $H'(0)e^{i\nu}$, et nous retrouvons bien, sauf le changement de $\lambda$ en $i\lambda$, les résultats qu'il fallait obtenir.

Je reviens encore un moment sur la désignation par $\theta_s(u)$ des quatre fonctions fondamentales de Jacobi, afin de la rapprocher de la notation qui résulte de la définition même de ces fonctions, par la série
\[
  \theta_{\mu,\nu}(u) =
  e^{-\frac{\mu\nu i\pi}{2}}
  \sum (-1)^{m\nu}
    e^{\frac{i\pi}{K}\left[ (2m+\mu)u\Sic{53} + \frac{1}{4}(2m+\mu)^2 iK' \right]} .
\]
Supposant $\mu$ et $\nu$ égaux à zéro ou à l'unité, on a donc en même temps
\begin{align*}
  \Theta(u)  &= \theta_0 (u) = \theta_{0,1}(u), \\
   H    (u)  &= \theta_1 (u) = \theta_{1,1}(u), \\
   H_1  (u)  &= \theta_2 (u) = \theta_{0,1}(u)\Sic{54}, \\
  \Theta_1(u)&= \theta_3 (u) = \theta_{0,0}(u);
\end{align*}
et, en premier lieu, je remarquerai que le système des quatre équations fondamentales
\begin{align*}
  \Theta(u+iK') &=
    iH(u)       e^{-\frac{i\pi}{4K}(2u+iK')} , \\
  H     (u+iK') &=
    i\Theta(u)  e^{-\frac{i\pi}{4K}(2u+iK')} , \\
  H_1   (u+K'\Sic{55}) &=
    \Theta_1(u)e^{-\frac{i\pi}{4K}(2u+iK')} , \\
 \Theta_1(u+iK')&=
    H_1(u)     e^{-\frac{i\pi}{4K}(2u+iK')}
\end{align*}
peut être remplacé par la relation unique dont j'ai déjà fait usage, à savoir
\[
  \theta_s (u+iK') = \sigma\theta_{1-s}(u)
    e^{-\frac{i\pi}{4K}(2u+iK')} .
\]
On doit y joindre les suivantes:
\begin{alignat*}{2}
  \theta_s(u+K) &=
    \sigma' &&\theta_{3-s}(u) e^{-\frac{i\pi}{4K}(2u+iK')}\Sic{56} , \\
  \theta_s(u+K+iK') &=
    \sigma''&&\theta_{2+s}(u) e^{-\frac{i\pi}{4K}(2u+iK')} ,
\end{alignat*}
\Pg{66} les facteurs $\sigma$, $\sigma'$, $\sigma''$ ayant pour valeurs
\[
\sigma   = -e^{-\frac{i \pi}{4}(s + 1)(s + 2)(2s + 1)}, \quad
\sigma'  =  e^{ \frac{i \pi}{2} s (s^2 -1)}, \quad
\sigma'' =  e^{-\frac{i \pi}{4} s (s - 1)};
\]
puis celles-ci:
\begin{align*}
\theta_s(u + 2K)    &= \phantom{-}(-1)^{\frac{1}{2}s(s+1)} \theta_s(u), \\
\theta_s(u + 2iK')  &=           -(-1)^{\frac{1}{2}s(s-1)} \theta_s(u) e^{-\frac{i\pi}{K}(u + iK')} .
\end{align*}

Je remarquerai enfin qu'en passant du système de deux indices à un indice unique on est amené à exprimer, d'une manière générale, $s$ au moyen de $\mu$ et $\nu$. Si nous avons égard à la convention admise que $s$ est pris suivant le module 4, on trouve aisément l'expression
\[
s \equiv - 1 - \mu + \nu + 2\mu\nu.
\]
Cela étant, soit de même
\[
s' \equiv -1 - \mu' + \nu' + 2\mu'\nu',
\]
et désignons par $S$ la quantité relative aux sommes $\mu+\mu'$ et $\nu+\nu'$. Les admirables travaux de M. Weierstrass ayant montré de quelle importance est, pour la théorie des fonctions abéliennes, l'addition des indices dans les fonctions $\theta$ à $n$ variables, où entrent $2n$ quantités analogues à $\mu$ et $\nu$, on est amené, dans le cas le plus simple des fonctions elliptiques, à chercher l'expression de $S$ en $s$ et $s'$. M.~Lipschitz m'a communiqué la solution de cette question par la formule élégante
\[
S \equiv -1 - s - s' - 2ss' \pmod{4},
\]
et voici comment l'éminent géomètre la démontre. Écrivons l'égalité précédemment donnée: $2s\Sic{57} \equiv -1 - \mu + \nu + 2\mu\nu$ sous cette forme
\[
2s + 1 \equiv (2\mu + 1)(2\nu - 1) \pmod{8},
\]
et remarquons qu'on peut poser, $\mu$ et $\nu$ étant zéro ou l'unité,
\[
2 \mu + 1 \equiv  3^{\mu}, \quad
2 \nu - 1 \equiv -7^{\nu} \pmod{8}.
\]
\Pg{67} On en conclura
\[
2s + 1 \equiv -3^{\mu} 7^{\nu} \pmod{8};
\]
or les relations analogues
\[
2s'+1 \equiv -3^{\mu'}7^{\nu'},\quad 2S+1\equiv -3^{\mu+\mu'}7^{\nu+\nu'} \pmod{8}
\]
donneront immédiatement:
\[
2S+1 \equiv -(2s+1)(2s'+1)\pmod{8},
\]
et l'on en conclut l'équation qu'il s'agissait d'obtenir.

\setcounter{footnote}{0}\PaperStart{26}{§ XXV. Équations linéaires du second ordre auxquelles satisfait Φs(u)}
\SectionHead{XXV.}
Nous avons vu que le système des quatre fonctions représentées, en faisant $s = 0, 1, 2, 3$, par l'expression
\[
\Phi_s(u) = \frac{\theta_s(u+a)e^{\lambda u}}{R_s\theta_0(u)},
\]
où $a$ et $\lambda$ sont des constantes quelconques et $R_s$ le résidu correspondant au pôle $u = iK'$ de $\frac{\theta_s(u+a)e^{\lambda u}}{\theta_0(u)}$, conduit aux équations différentielles suivantes (\S~\Go{\Here-24}{XXIII}, p.~\Go{\Here-p-62}{62}):
\begin{align*}
ik\cn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{2+s}(u)-D_u\Phi_{2+s}(u),\\
k\sn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{1-s}(u)-D_u\Phi_{1-s}(u),\\
i\dn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{3-s}(u)-D_u\Phi_{3-s}(u).
\end{align*}
Ces relations me paraissent appeler l'attention, comme donnant d'elles-mêmes des équations linéaires du second ordre, dont la solution complète s'obtient, ainsi que celle de Lamé, dans le cas de $n = 1$, par des fonctions \Example{25}doublement périodiques de seconde espèce, ayant la \Example{13}demi-période $iK'$ pour \Example{36}infini simple. Pour y parvenir facilement, il convient de représenter les quantités $ik \cn u$, $k \sn u$, $i \dn u$ par $U_1$, $U_2$, $U_3$, de manière à avoir sous forme entièrement symétrique:
\[
D_u U_1 = -U_2 U_3,\quad
D_u U_2 = -U_1 U_3,\quad
D_u U_3 = -U_1 U_2.
\]
\Pg{68} Cela étant, si nous changeons successivement $s$ en $2+s$, $1-s$, $3-s$, on obtiendra, en écrivant, pour abréger, $\Phi_s$ au lieu de $\Phi_s(u)$ et $\varepsilon_s$ pour $\lambda+ D_a\log\theta_{1-s}(a)$, ces trois groupes de deux équations, à savoir:
\begin{gather*}
\left\{
\begin{alignedat}{5}
&U_1\Phi_s     &&= \varepsilon_s    &&\Phi_{2+s} && - D_u\Phi_{2+s},\\
&U_1\Phi_{2+s} &&= \varepsilon_{2+s}&&\Phi_s     && - D_u\Phi_s,
\end{alignedat}
\right.\\
\left\{
\begin{alignedat}{5}
&U_2\Phi_s     &&= \varepsilon_s    &&\Phi_{1-s} && - D_u\Phi_{1-s},\\
&U_2\Phi_{1-s} &&= \varepsilon_{1-s}&&\Phi_s     && - D_u\Phi_s,
\end{alignedat}
\right.\\
\left\{
\begin{alignedat}{5}
&U_3\Phi_s     &&= \varepsilon_s    &&\Phi_{3-s} && - D_u\Phi_{3-s},\\
&U_3\Phi_{3-s} &&= \varepsilon_{3-s}&&\Phi_s     && - D_u\Phi_s.
\end{alignedat}
\right.
\end{gather*}
L'élimination successive des quantités $\Phi_{2+s}$, $\Phi_{1-s}$, $\Phi_{3-s}$ donne ensuite
\begin{gather*}
\tag*{\AtKey{\Here-e-v1}(I)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{2+s}+D_u\log U_1)D_u\Phi_s \\ &+
  (\varepsilon_s\varepsilon_{2+s}+\varepsilon_{2+s}D_u\log U_1-U_1^2)\Phi_s=0,
\end{split} \\
\tag*{\AtKey{\Here-e-v2}(II)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{1-s}+D_u\log U_2)D_u\Phi_s \\ &+
  (\varepsilon_s\varepsilon_{1-s}+\varepsilon_{1-s}D_u\log U_2-U_2^2)\Phi_s=0,
\end{split} \\
\tag*{\AtKey{\Here-e-v3}(III)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{3-s}+D_u\log U_3)D_u\Phi_s \\&+
  (\varepsilon_s\varepsilon_{3-s}+\varepsilon_{3-s}D_u\log U_3-U_3^2)\Phi_s=0.
\end{split}
\end{gather*}
Nous avons donc trois équations du second ordre dont une \Example{65}solution particulière est la fonction $\Phi_s(u)$; voici comment on parvient à les intégrer complètement.

Faisons successivement dans \Go{\Here-e-v1}{(I)}, \Go{\Here-e-v2}{(II)} et~\Go{\Here-e-v3}{(III)}
\begin{align*}
\Phi_s &= X_1e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{2+s})},\\
\Phi_s &= X_2e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{1-s})},\\
\Phi_s &= X_3e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{3-s})};
\end{align*}
on aura pour transformées:
\begin{align*}
D_u^2X_1-D_u\log U_1D_uX_1-(\delta_1^2+\delta_1D_u\log U_1+U_1^2)X_1&=0,\\
D_u^2X_2-D_u\log U_2D_uX_2-(\delta_2^2+\delta_2D_u\log U_2+U_2^2)X_2&=0,\\
D_u^2X_3-D_u\log U_3D_uX_3-(\delta_3^2+\delta_3D_u\log U_3+U_3^2)X_3&=0,
\end{align*}
en posant, pour abréger l'écriture,
\[
\delta_1 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{2+s}),\quad
  \delta_2 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{1-s}),\quad
  \delta_3 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{3-s}).
\]

Je remarque maintenant que ces équations ne changent pas si, en remplaçant \Pg{69} dans la première, la deuxième et la troisième, $s$ par $2+s$, $1-s$ et $3-s$, on écrit dans toutes en même temps $-u$ au lieu de $u$. Par conséquent, on peut, d'une solution, en tirer une autre: la première, par exemple, qui est vérifiée en prenant
\[
X_1 = \Phi_s(u) e^{-\frac{u}{2}(\varepsilon_s + \varepsilon_{2+s})} , \]
le sera encore si l'on fait
\[
X_1 = \Phi_{2+s}(-u)e^{+\frac{u}{2}(\varepsilon_s + \varepsilon_{2+s})}.
\]
En employant les formules
\[
\varepsilon_s = \lambda + D_a \log \theta_{1-s}(a), \qquad
\varepsilon_{2+s} = \lambda + D_a \log \theta_{3-s}(a),
\]
et mettant pour abréger $\theta_s$ au lieu de $\theta_s(a)$, on en conclut pour l'intégrale générale
\[
X_1 = \frac{C \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2} D_a \log \theta_{1-s} \theta_{3-s} }
+     \frac{C'\theta_{2+s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2} D_a \log \theta_{1-s} \theta_{3-s} } .
\]
Les solutions des deux autres équations seront semblablement
\begin{align*}
X_2 &= \frac{C  \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2}D_a \log \theta_s \theta_{1-s} }
     + \frac{C' \theta_{1-s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2}D_a \log \theta_s \theta_{1-s} },\\
X_3 &= \frac{C  \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2}D_a \log \theta_s \theta_{2+s}\Sic{58} }
     + \frac{C' \theta_{3-s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2}D_a \log \theta_s \theta_{2+s}\Sic{59} }.
\end{align*}

\setcounter{footnote}{0}\PaperStart{27}{§ XXVI. Autres équations du second ordre pour Φs(u)}
\SectionHead{XXVI.}
Les relations qui nous ont servi de point de départ donnent lieu à d'autres combinaisons dont se tirent de nouvelles équations du second ordre analogues aux précédentes, et qu'il est important de former. On a, par exemple, comme on le voit facilement,
\[
U_1(\varepsilon_s \Phi_{1-s} - D_u \Phi_{1-s}) = U_2 ( \varepsilon_s \Phi_{2+s} - D_u \Phi_{2+s} ),
\]
et l'on en conclut, en changeant $s$ en $1-s$,
\[
U_1(\varepsilon_{1-s} \Phi_s - D_u \Phi_s) = U_2(\varepsilon_{1-s} \Phi_{3-s} - D_u \Phi_{3-s}).
\]

Joignons à cette équation la suivante:
\[
U_3 \Phi_{3-s} = \varepsilon_{3-s} \Phi_s - D_u \Phi_s,
\]
\Pg{70} et l'on trouvera, par l'élimination de $\Phi_{3-s}$,
\begin{align*}
D_u^2 \Phi_s &- (\varepsilon_{1-s} + \varepsilon_{3-s} + D_u \log U_2 U_3) D_u \Phi_s \\
             &+ (\varepsilon_{1-s}\varepsilon_{3-s} + \varepsilon_{1-s} D_u \log U_2 + \varepsilon_{3-s} D_u \log U_3 ) \Phi_s = 0.
\end{align*}
De simples changements de lettres donneront ensuite
\begin{align*}
D_u^2 \Phi_s &- (\varepsilon_{3-s} + \varepsilon_{2+s} + D_u \log U_1 U_3) D_u \Phi_s \\
             &+ (\varepsilon_{3-s}\varepsilon_{2+s} + \varepsilon_{3-s} D_u \log U_3 + \varepsilon_{2+s} D_u \log U_1) \Phi_s = 0, \\
D_u^2 \Phi_s &- (\varepsilon_{1-s} + \varepsilon_{2+s} + D_u \log U_1 U_2) D_u \Phi_s \\
             &+ (\varepsilon_{1-s}\varepsilon_{2+s} + \varepsilon_{1-s} D_u \log U_2 + \varepsilon_{2+s} D_u \log U_1) \Phi_s = 0.
\end{align*}

Cela posé, je fais dans la première, la deuxième et la troisième de ces équations, les substitutions
\begin{align*}
\Phi_s &= Y_1\, e^{ \frac{u}{2} (\varepsilon_{1-s} + \varepsilon_{3-s})},\\
\Phi_s &= Y_2\, e^{ \frac{u}{2} (\varepsilon_{3-s} + \varepsilon_{2+s})},\\
\Phi_s &= Y_3\, e^{ \frac{u}{2} (\varepsilon_{1-s} + \varepsilon_{2+s})}.
\end{align*}

J'écris aussi, pour abréger,
\[
\delta'_1 = \tfrac{1}{2}( \varepsilon_{1-s} - \varepsilon_{3-s}), \quad
\delta'_2 = \tfrac{1}{2}( \varepsilon_{2+s} - \varepsilon_{3-s}), \quad
\delta''\Sic{60}  = \tfrac{1}{2}( \varepsilon_{2+s} - \varepsilon_{1-s});
\]
les transformées qui en résultent, savoir:
\begin{align*}
D_u^2 Y_1 - D_u \log U_2 U_3 D_u Y_1 - \left( \delta_1'^2 - \delta_1' D_u \log \frac{U_2}{U_3} \right) Y_1 &= 0, \\
D_u^2 Y_2 - D_u \log U_1 U_3 D_u Y_2 - \left( \delta_2'^2 - \delta_2' D_u \log \frac{U_1}{U_3} \right) Y_2 &= 0, \\
D_u^2 Y_3 - D_u \log U_1 U_2 D_u Y_3 - \left( \delta_3'^2 - \delta_3' D_u \log \frac{U_2}{U_1} \right) Y_3 &= 0,
\end{align*}
se reproduisent comme les équations en $X$, lorsqu'on change $s$ en $2+s$, $1-s$, $3-s$ et $u$ en $-u$, les quantités $\delta$ et $\delta'$, ainsi que les dérivées logarithmiques, changeant de signe. On en conclut immédiatement pour les intégrales complètes les formules
\begin{alignat*}{2}
Y_1 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(a)\Sic{61} } e^{-\frac{u}{2} D_a \log \theta_s     \theta_{2+s}}
     &&+ \frac{ C' \theta_{2+s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_s     \theta_{2+s}} , \\
Y_2 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(u) } e^{-\frac{u}{2} D_a \log \theta_{2+s} \theta_{3-s}}
     &&+ \frac{ C' \theta_{1-s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_{2+s} \theta_{3-s}} , \\
Y_3 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(u) } e^{-\frac{u}{2} D_a \log \theta_s     \theta_{3-s}}
     &&+ \frac{ C' \theta_{3-s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_s     \theta_{3-s}} .
\end{alignat*}

\leavevmode\Pg{71}Ce sont donc les mêmes quotients des fonctions $\theta$ qui figurent dans les valeurs de $X_1$ et $Y_1$, $X_2$ et $Y_2$, $X_3$ et $Y_3$, les exponentielles qui multiplient ces quotients étant seules différentes. Cette circonstance fait présumer l'existence d'équations linéaires du second ordre plus générales, dont la solution s'obtiendrait en remplaçant, dans les expressions $CA + C'B$ des quantités $X$ et $Y$, les fonctions déterminées $A$ et $B$ par $A e^{pu}$ et $B e^{-pu}$, où $p$ est une constante quelconque; voici comment on les obtient.

\setcounter{footnote}{0}\PaperStart{28}{§ XXVII. Équations plus générales, avec une constante arbitraire p dans l'intégrale}
\SectionHead{XXVII.}
Considérons en général une équation linéaire du second ordre à laquelle nous donnerons la forme suivante:
\[
PX''-P'X'+QX = 0,
\]
où $P$ et $Q$ sont des fonctions quelconques de la variable $u$, et dont l'intégrale soit
\[
X = CA+C'B.
\]

Je dis que, si l'on connaît le produit de deux solutions particulières, et qu'on fasse en conséquence
\[
AB = R,
\]
nous pourrons obtenir l'équation qui aurait pour solution l'expression plus générale
\[
\mathfrak{X} = CA\, e^{pu} + C'B\, e^{-pu}.
\]
J'observe à cet effet que, le résultat de l'élimination des constantes $C$ et $C'$ étant
\[
\begin{vmatrix}
\mathfrak{X}     & A                & B                  \\
\mathfrak{X}'    & Ap + A'          & -Bp + B'           \\
\mathfrak{X}''   & Ap^2 + 2A'p + A''  & Bp^2 - 2B'p + B''
\end{vmatrix}
= 0,
\]
le développement du déterminant donne pour l'équation cherchée
\[
\mathfrak{PX'' - P'X' + QX} = 0,
\]
\Pg{72} les nouvelles fonctions $\mathfrak{P}$ et $\mathfrak{Q}$ ayant pour expressions
\begin{align*}
\mathfrak{P} &= AB'-BA'-2ABp,\\
\mathfrak{Q} &= A'B''-B'A''+(AB''-4A'B'+BA'')p-3(AB'-BA')p^2+2ABp^3.
\end{align*}
Or on a, quelles que soient les solutions particulières $A$ et $B$, la relation
\[
AB'-BA'=Pg,
\]
en désignant par $g$ une constante dont voici la détermination.

Donnons à la variable une valeur $u = u_0$ qui annule $B$ dans cette équation et la suivante:
\[
AB'+BA'= R',
\]
et soient $P_0$ et $R'_0$ les valeurs que prennent $P$ et $R$; on trouvera immédiatement la condition
\[
P_0g=R'_0.
\]
La constante $g$ étant ainsi connue, nous avons déjà la formule
\[
\mathfrak{P}=Pg-2Rp.
\]
Pour obtenir $\mathfrak{Q}$, je remarque d'abord qu'on peut écrire
\[
A'B''-B'A''=\frac{P'B'-QB}{P}A'-\frac{P'A'-QA}{P}B'=Qg,
\]
puis semblablement
\[
AB''+BA''=\frac{P'B'-QB}{P}A+\frac{P'A'-QA}{P}B=\frac{P'R'-2QR}{P};
\]
nous avons d'ailleurs
\[
AB''+2A'B'+BA''=R'',
\]
par conséquent
\[
AB''-4A'B'+BA''= -\frac{2PR''-3P'R'+6QR}{P},
\]
et l'on en conclut la valeur cherchée:
\[
\mathfrak{Q}=Qg-\frac{2PR''-3P'R'+6QR}{P}p-3Pgp^2+2Rp^3.
\]

\leavevmode\Pg{73}Ce point établi, j'envisage, dans les équations différentielles en $X_1$, $X_2$, $X_3$, les expressions du produit $AB$, que je désignerai successivement par $R_1(u)$, $R_2(u)$, $R_3(u)$, en faisant
\begin{align*}
R_1(u) &= \frac{\theta'^2(0)\Sic{62} \theta_s(u + a) \theta_{2+s}(u - a)}{
                \theta_0^2(u) \theta_{1-s}(a) \theta_{3-s}(a)},  \\
R_2(u) &= \frac{\theta'^2_1(0) \theta_s(u + a) \theta_{1-s}(u - a)}{
                \theta_0^2(u) \theta_s(a)     \theta_{1-s}(a)},  \\
R_3(u) &= \frac{\theta'^2_1(0) \theta_s(u + a) \theta_{3-s}(u - a)}{
                \theta_0^2(u) \theta_{1-s}(a) \theta_{2+s}(a)}.
\end{align*}

Les formules élémentaires concernant les fonctions $\theta$ donneraient ces quantités pour chaque valeur de $s$, mais j'y parviendrai par une autre voie en conservant l'indice variable. Et d'abord, au moyen des relations
\begin{alignat*}{2}
&\theta_s(u + 2K)   &&= (-1)^{\frac{s(s+1)}{2}}    \theta_s(u), \\
&\theta_s(u + 2iK') &&= (-1)^{\frac{(s+1)(s+2)}{2}} \theta_s(u) e^{-\frac{i\pi}{K}(u + iK')} ,
\end{alignat*}
on obtient
\begin{align*}
R_1(u + 2K) &= -R_1(u), & R_1(u + 2iK') &= -R_1(u), \\
R_2(u + 2K) &= -R_2(u), & R_2(u + 2iK') &= +R_2(u), \\
R_3(u + 2K) &= +R_3(u), & R_3(u + 2iK') &= -R_3(u).
\end{align*}
Les fonctions $R_1(u)$, $R_2(u)$, $R_3(u)$ possèdent ainsi la même \Example{52}périodicité que $\cn u$, $\sn u$, $\dn u$, par conséquent les quantités proportionnelles $U_1$, $U_2$, $U_3$, ayant le seul pôle $u = iK'$ à l'intérieur du rectangle des périodes $2K$, $2iK'$, et pour résidu correspondant l'unité, peuvent servir, à leur égard, d'éléments simples. Employons maintenant l'équation
\[
\theta_s(u + iK') = \sigma \theta_{1-s}(u) e^{- \frac{i\pi}{4K}(2u + iK')} ,
\]
où j'ai posé
\[
\sigma = -e^{ -\frac{i\pi}{4} (s+1)(s+2)(2s+1) } ,
\]
et désignons par $\sigma_1$, $\sigma_2$, $\sigma_3$ ce que devient $\sigma$, et, changeant\Sic{63} $s$ en $2+s$, \Pg{74} $1-s$, $3-s$, nous trouverons\footnote{On démontre facilement qu'on a
\[
\sigma\sigma_1 = -(-1)i^{\frac{s(s-1)}{2}}\Sic{64},  \quad
\sigma\sigma_2 =  1,  \quad
\sigma\sigma_3 = -i.
\]
}:
\begin{align*}
R_1(iK'+\varepsilon) &= -\sigma\sigma_1
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{3-s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{3-s}(a) },
\\
R_2(iK'+\varepsilon) &= -\sigma\sigma_2
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{  s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{  s}(a) },
\\
R_3(iK'+\varepsilon) &= -\sigma\sigma_3
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{2+s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{2+s}(a) }.
\end{align*}
Cela étant, comme on peut introduire à volonté un facteur constant dans la fonction $R$, je prends, au lieu des expressions précédentes, celles-ci, qui en diffèrent seulement par le signe ou le facteur $\pm i$, savoir:
\begin{align*}
R_1(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
          \theta_{1-s}( a+\varepsilon)
          \theta_{3-s}( a-\varepsilon) }{
          \theta_1^2(\varepsilon)
          \theta_{1-s}(a)
          \theta_{3-s}(a) },
\\
R_2(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{  s}( a-\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{  s}(a) },
\\
R_3(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{2+s}( a-\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{2+s}(a) }.
\end{align*}
Développant donc suivant les puissances de $\varepsilon$ et faisant usage des quantités $\delta$, précédemment introduites, qui donnent:
\begin{alignat*}{2}
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{3-s}(a)}{\theta_{3-s}(a)} &= 2\delta_1 ,
\\
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{  s}(a)}{\theta_{  s}(a)} &= 2\delta_2 ,
\\
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{2+s}(a)}{\theta_{2+s}(a)} &= 2\delta_3 ,
\end{alignat*}
nous obtenons, pour les parties principales, les quantités
\[
\frac{1}{\varepsilon^2} + \frac{2\delta_1}{\varepsilon}, \quad
\frac{1}{\varepsilon^2} + \frac{2\delta_2}{\varepsilon}, \quad
\frac{1}{\varepsilon^2} + \frac{2\delta_3}{\varepsilon},
\]
et l'on en conclut les valeurs suivantes, qu'il s'agissait d'obtenir:
\begin{align*}
R_1(u) &= 2\delta_1 U_1 - D_u U_1 , \\
R_2(u) &= 2\delta_2 U_2 - D_u U_2 , \\
R_3(u) &= 2\delta_3 U_3 - D_u U_3 .
\end{align*}

\leavevmode\Pg{75}Ces résultats nous permettent de former les fonctions $\mathfrak P$ et $\mathfrak Q$; mais, pour la deuxième, le calcul est un peu long, et je me bornerai à en retenir cette conclusion, que dans les trois cas on parvient, en désignant par $U$ une quantité qui soit successivement $U_1$, $U_2$, $U_3$, à des expressions de cette forme:
\begin{align*}
  \mathfrak{P} &= \alpha U + \alpha' D_u U,  \\
  \mathfrak{Q} &= \beta  U + \beta'  D_u U + \beta'' D_u^2 U,
\end{align*}
où les coefficients $\alpha$ et $\beta$ sont des constantes. Leur complication tient à ce qu'ils sont exprimés au moyen des quantités $a$ et $p$ qui figurent explicitement dans l'intégrale, et nous allons voir comment l'introduction d'autres éléments conduit à des valeurs beaucoup plus simples.

\setcounter{footnote}{0}\PaperStart{29}{§ XXVIII. Équation dont l'intégrale est CU+C'U1; points à apparence singulière}
\SectionHead{XXVIII.}
Soient $U$ et $U_1$ deux fonctions doublement périodiques de seconde espèce ayant chacune un pôle unique $u = 0$, et représentées par les formules
\[
  U  = \frac{H(u+\alpha) e^{pu}}{H(u)} , \qquad
  U_1= \frac{H(u+\beta ) e^{qu}}{H(u)} ;
\]
je me propose de former en général l'équation du second ordre, admettant pour intégrale l'expression
\[
  \mathfrak{X} = CU + C'U_1,
\]
qui est
\[
\begin{vmatrix}
  \mathfrak{X}  & U   & U_1 \\
  \mathfrak{X'} & U'  & U'_1 \\
  \mathfrak{X''}& U'' & U'_1\Sic{65}
\end{vmatrix}
= \mathfrak{PX'' - P'X' + Q X} = 0,
\]
en posant
\[
  \mathfrak{P} = UU'_1   - U_1U',  \qquad
  \mathfrak{Q} = U'U''_1 - U'_1U'' .
\]

Nommons pour un moment $\mu$ et $\mu'$ les multiplicateurs de $A\Sic{66}$, $\nu$ et $\nu'$ ceux de $B\Sic{67}$; on voit d'abord que les coefficients $\mathfrak P$ et $\mathfrak Q$ sont des fonctions de seconde espèce aux multiplicateurs $\mu\nu$ et $\mu'\nu'$, ayant de même pour seul pôle $u = 0$, qui est un infini double pour $\mathfrak P$ et un infini triple pour $\mathfrak Q$. L'équation $\mathfrak P = 0$ n'admet ainsi à l'intérieur du rectangle des périodes que deux racines, $u = a$ et $u = b$, et, en décomposant en éléments simples les fonctions de première espèce, $\frac{\mathfrak{P'}}{\mathfrak{P}}$ et $\frac{\mathfrak{Q}}{\mathfrak{P}}$, on aura les expressions \Pg{76} suivantes:
\begin{alignat*}{4}
\mathfrak{ \frac{P'}{P} } &=  \frac{H'(u-a)}{H(u-a)}  &&+
    \frac{H'(u-b)}{H(u-b)} &&-
    2\frac{H'(u)}  {H(u)}   &&+ \lambda, \\
\mathfrak{ \frac{Q}{P}  } &=  \frac{PH'(u-a)}{H(u-a)} &&+
    \frac{QH'(u-b)}{H(u-b)} &&+
    \frac{RH'(u)}{H(u)}    &&+ S,
\end{alignat*}
où $P$, $Q$, \ldots\ sont des constantes assujetties à la condition $P+Q+R=0$.

Les quantités $a$ et $b$, que nous venons d'introduire, représentent donc, à l'égard de l'équation différentielle, des points que M. Weierstrass nomme \textit{\Example{55}à apparence singulière}, $u = 0$ étant seul un point singulier. Ce sont les véritables éléments qu'il convient d'employer comme appropriés à la formation de l'équation différentielle, au lieu des constantes $\alpha$, $\beta$, $p$, $q$ qui entrent dans les fonctions $A\Sic{68}$ et $B\Sic{69}$. Je me fonderai, à cet effet, sur le lemme suivant, qui donnera, par un calcul facile, la détermination des coefficients $P$, $Q$,~\ldots.

Considérons l'équation différentielle
\[
y'' - f(u)y' + g(u)y = 0,
\]
où les fonctions uniformes $f(u)$, $g(u)$ admettent seulement des infinis simples qui soient, d'une part, $u = 0$ et, de l'autre, $u=a,b,c,$ \ldots. Posons d'abord, en développant suivant les puissances croissantes de~$\varepsilon$,
\[
f(\varepsilon) = -\frac{2}{\varepsilon} + F + \ldots, \qquad
g(\varepsilon) =  \frac{G}{\varepsilon} + \ldots,
\]
et en second lieu, pour les diverses quantités $a$, $b$, $c$, \ldots,
\[
f(a + \varepsilon) = \frac{1}  {\varepsilon} + f_a + \ldots, \qquad
g(a + \varepsilon) = \frac{g_a}{\varepsilon} + g_a^1 + \ldots.
\]
Si l'on a, d'une part,
\[
F+G = 0,
\]
puis, pour toutes les quantités $a$, $b$, $c$, \ldots,
\[
g_a^1 = g_a(f_a - g_a),
\]
l'intégrale de l'équation proposée sera une fonction uniforme ayant pour seul point singulier $u=0$, et, \Example{11}dans le domaine de ce point, les intégrales nommées \textit{fondamentales} par M.~Fuchs seront de la forme $\varphi_1(u)$ et $\frac{1}{u} + \varphi_2(u)$, où $\varphi_1(u)$ et $\varphi_2(u)$ représentent des séries qui procèdent suivant les puissances ascendantes entières et positives de la variable.

\setcounter{footnote}{0}\PaperStart{30}{§ XXIX. Conditions pour que l'intégrale soit une fonction uniforme}
\SectionHead{XXIX.}
\leavevmode\Pg{77}Ce sont ces belles et importantes découvertes de M.~Füchs\Sic{70} dans la théorie générale des équations différentielles linéaires qui permettent ainsi d'obtenir les conditions nécessaires et suffisantes pour que l'intégrale complète de l'équation considérée soit une fonction uniforme de la variable. Il n'est pas inutile, à l'égard de ces conditions, de remarquer qu'elles se conservent, comme on le vérifie aisément, dans les transformées auxquelles conduit la substitution $y = ze^{-\alpha x}\Sic{71}$, à savoir
\[
z'' - \left[2\alpha + f(u)\right] z' + \left[\alpha^2 + \alpha f(u) + g(u)\right] z = 0.
\]
J'observe encore que l'on peut supposer doublement périodiques les fonctions $f(u)$ et $g(u)$, en convenant que les quantités $u = 0$, $u = a$, $u = b$, \ldots, au lieu de représenter tous leurs pôles, désigneront seulement ceux de ces pôles qui sont à l'intérieur du rectangle des périodes. Soit donc, en nous plaçant dans ce cas,
\[
f(u) = \frac{\mathfrak{P'}}{\mathfrak{P}}, \qquad
g(u) = \frac{\mathfrak{Q}}{\mathfrak{P}},
\]
ou bien, d'après la remarque qui vient d'être faite,
\[
f(u) = 2\alpha  + \frac{\mathfrak{P'}}{\mathfrak{P}}, \qquad
g(u) = \alpha^2 + \alpha \frac{\mathfrak{P'}}{\mathfrak{P}} +
\frac{\mathfrak{Q}}{\mathfrak{P}},
\]
$\alpha$ étant une constante arbitraire. Je disposerai de cette constante de sorte qu'on ait
\[
f(u) = \frac{H'(u-a)}{H(u-a)} +
       \frac{H'(u-b)}{H(u-b)} -
       2 \frac{H'(u)}{H(u)}   +
       \frac{\Theta'(a)}{\Theta(a)} +
       \frac{\Theta'(b)}{\Theta(b)},
\]
et par conséquent, d'après les formules connues,
\[
f(u) = \frac{ \sn a }{ \sn u \sn (u-a) } +
       \frac{ \sn b }{ \sn u \sn (u-b) }.
\]
\Pg{78} Cela étant, il est clair qu'on peut écrire, avec trois indéterminées $A$, $B$, $C$,
\[
g(u) = \frac{ A\sn a }{ \sn u \sn(u-a) } +
       \frac{ B\sn b }{ \sn u \sn(u-b) } + C,
\]
et nous tirerons sur-le-champ de ces expressions les valeurs suivantes:
\begin{align*}
F     &= -\frac{ \cn a \dn a }{ \sn a } - \frac{ \cn b \dn b }{ \sn b },     \\
G     &= -A - B,                                                             \\
f_a   &= -\frac{ \cn a \dn a }{ \sn a } + \frac{ \sn b }{ \sn a \sn (a-b) }, \\
g_a   &= A,                                                                  \\
g_a^1 &= -\frac{ A\cn a \dn a }{ \sn a } + \frac{ B \sn b }{ \sn a \sn (a-b)} + C.
\end{align*}
Or la condition
\[
g_a^1 = g_a(f_a - g_a)
\]
conduit à
\[
\frac{ \sn b (A-B) }{ \sn a \sn (a-b) } - A^2 - C = 0;
\]
le second pôle $u = b$ donne semblablement
\[
\frac{ \sn a (B-A) }{\sn b \sn (b-a)} - B^2 - C = 0,
\]
et l'on conclut enfin de l'équation $F+G=0$
\[
  \frac{ \cn a \dn a }{ \sn a } +
  \frac{ \cn b \dn b }{ \sn b } + A + B = 0.
\]

Je remarque immédiatement que cette dernière relation n'est point distincte des deux autres et qu'elle en résulte en les retranchant membre à membre et divisant par $A-B$. En l'employant avec la première, nous trouvons, par l'élimination de $B$,
\[
A^2 - 2A\frac{ \sn b }{ \sn a \sn(a-b) }
    - \frac{ \sn^2 a - \sn^2 b }{ \sn^2 a \sn^2 (a-b) } + C = 0,
\]
ou encore
\[
\left[ A - \frac{ \sn b }{ \sn a \sn (a-b) } \right]^2
- \frac{1}{ \sn^2 (a-b) } + C = 0.
\]

Remplaçant désormais $C$ par $\dfrac{1}{ \sn^2 (a-b) } - C^2$, on voit qu'on aura
\[
A = \frac{ \sn b }{ \sn a \sn (a-b)} + C,
\]
\Pg{79} et par conséquent
\[
B = \frac{ \sn a }{ \sn b \sn (b-a) } - C.
\]

Telles sont donc, exprimées au moyen de la nouvelle indéterminée $C$, les valeurs très simples des constantes $A$ et $B$ pour lesquelles, d'après les principes de M. Füchs\Sic{72}, l'intégrale complète de l'équation
\begin{align*}
y''  &- \left[ \frac{ \sn a }{ \sn u \sn (u-a) } +
                \frac{ \sn b }{ \sn u \sn (u-b) } \right] y' \\
     &+ \left[ \frac{ A \sn a }{ \sn u \sn (u-a) } +
                \frac{ B \sn b }{ \sn u \sn (u-b) } +
                \frac{ 1 }{ \sn^2 (a-b) } - C^2 \right] y = 0
\end{align*}
est une fonction uniforme de la variable avec le seul pôle $u = 0$.

Nous sommes assurés de plus, par une proposition générale de M. Picard (\textit{Comptes rendus} du 21~juillet 1879, p.~140, et du 19~janvier 1880, p.~128), que cette intégrale s'exprime dès lors par deux fonctions doublement périodiques de seconde espèce. Si donc on restitue, en faisant la substitution $y = ze^{\alpha x}\Sic{73}$, une constante arbitraire dont il a été disposé pour simplifier les calculs, il est certain que la nouvelle équation différentielle contiendra, comme cas particuliers, toutes celles dont il a été précédemment question. C'est, en effet, ce que je ferai bientôt voir; mais je veux auparavant obtenir une confirmation de l'important théorème du jeune géomètre en effectuant directement l'intégration de cette équation et donner ainsi, avant d'aborder des cas plus généraux, un nouvel exemple du procédé déjà employé pour l'équation de Lamé dans le cas le plus simple de $n = 1$.

\setcounter{footnote}{0}\PaperStart{31}{§ XXX. Intégration directe de cette équation}
\SectionHead{XXX.}
Considérons la fonction doublement périodique de seconde espèce la plus générale, admettant pour seul pôle $u = 0$, à savoir
\[
f(u) = \frac{ H'(0)\Theta(u + \omega) }{ H(u) }\Sic{74}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u }
\]
et proposons-nous de déterminer $\omega$ et $\lambda$ de telle sorte qu'elle soit une solution de l'équation proposée. Soit, à cet effet, $\Phi(u)$ le résultat de la substitution de $f(u)$ dans son premier membre. Les coefficients de l'équation ayant pour périodes $2K$ et $2iK'$, on voit que cette quantité est une fonction de seconde espèce, ayant les mêmes multiplicateurs que $f(u)$, qui pourra, \Pg{80} par conséquent, remplir à son égard le rôle d'élément simple. On voit aussi que les pôles de $\Phi(u)$ sont $u = a$, $u = b$, $u = 0$, les deux premiers représentant des infinis simples et le troisième un infini triple. Nous aurons donc
\[
\Phi(u) =
  \mathfrak{A}   f(u - a) +
  \mathfrak{B}   f(u - b) +
  \mathfrak{C}   f(u) +
  \mathfrak{C'}  f'(u) +
  \mathfrak{C''} f''(u),
\]
et la condition $\Phi(u) = 0$ entraîne ces cinq équations
\[
\mathfrak{A}  = 0, \quad
\mathfrak{B}  = 0, \quad
\mathfrak{C}  = 0, \quad
\mathfrak{C'} = 0, \quad
\mathfrak{C''}= 0,
\]
qu'il est aisé de former, comme on va voir.

Nous avons pour cela à décomposer en éléments simples les produits de $f(u)$ et $f'(u)$ par deux quantités de la même forme $\frac{ \sn p }{ \sn u \sn (u-p) }$, c'est-à-dire à chercher les parties principales des développements de ces produits, d'abord suivant les puissances de $u$, puis, en posant $u = p+\varepsilon$, suivant les puissances de $\varepsilon$. Or il résulte de l'expression de $f(u)$ qu'on a
\[
f(u) = \chi( iK' + u ) e^{ \lambda u },
\]
$\chi(u)$ désignant la fonction considérée au \S~\Go{\Here-6}{V}, p.~\Go{\Here-p-12}{12}, et par conséquent
\begin{align*}
f(u) &= \left[ \frac{1}{u}
  - \frac{1}{2} \left( k^2 \sn^2 \omega - \frac{1 + k^2}{3} \right) u
  + \ldots \right] e^{\lambda u} \\
&= \frac{1}{u} + \lambda
  + \frac{1}{2} \left( \lambda^2 - k^2 \sn^2 \omega
  + \frac{1 + k^2}{3} \right) u + \ldots.
\end{align*}

On trouve ensuite
\[
\frac{ \sn p }{ \sn u \sn (u-p) } =
  -\frac{1}{u} - \frac{ \cn p \dn p }{ \sn p }
  -\left( \frac{1}{ \sn^2 p } - \frac{1 + k^2}{2}\Sic{75} \right) u
  + \ldots
\]
et sans nouveau calcul, en remplaçant $u$ par $-\varepsilon$,
\[
\frac{ \sn p }{ \sn ( p + \varepsilon ) \sn \varepsilon } =
  \frac{1}{\varepsilon}
  - \frac{ \cn p \dn p }{ \sn p }
  + \left( \frac{1}{ \sn^2 p } - \frac{1 + k^2}{2}\Sic{76} \right) \varepsilon
  + \ldots.
\]
Ces développements nous donnent les formules
\begin{multline*}
\frac{ \sn p }{ \sn u \sn (u-p) } f(u)  = f(p)f(u-p)
  - \left( \lambda + \frac{ \cn p \dn p }{ \sn p } \right) f(u)
  + f'(u), \\
\shoveleft{\frac{ \sn p }{ \sn u \sn (u-p) } f'(u) = f'(p) f(u-p) }\\
  {}- \frac{1}{2} \left( \lambda^2 - k^2\sn^2 \omega - \frac{2}{\sn^2 p} + 1 + k^2 \right) f(u)
  -\frac{ \cn p \dn p }{ \sn p } f'(u) + \frac{1}{2} f''(u),
\end{multline*}
\Pg{81} et l'on en conclut, en faisant successivement $p=a$, $p=b$, les expressions cherchées
\begin{align*}
\mathfrak{A}   &= Af(a) - f'(a), \\
\mathfrak{B}   &= Bf(b) - f'(b), \\
\mathfrak{C}   &= \lambda^2
               - A \left( \lambda + \frac{ \cn a \dn a }{ \sn a } \right)
               - B \left( \lambda + \frac{ \cn b \dn b }{ \sn b } \right)
               - C^2 + \frac{1}{ \sn^2(a-b) } \\
               &\quad + k^2 \sn^2 \omega\Sic{77}
                  - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2, \\
\mathfrak{C'}  &= A + B + \frac{ \cn a \dn a }{ \sn a }
                        + \frac{ \cn b \dn b }{ \sn b }, \\
\mathfrak{C''} &= 0.
\end{align*}

Ces résultats obtenus, nous observons d'abord que $\mathfrak{C}'$ s'évanouit, d'après une des relations trouvées entre $A$ et $B$; j'ajoute que l'équation $\mathfrak{C} = 0$ est une conséquence des deux premières; par conséquent, les cinq conditions se réduisent, comme il est nécessaire, à deux seulement qui serviront à déterminer $\omega$ et $\lambda$. Nous recourrons, pour l'établir, à la transformation suivante de la valeur de $\mathfrak{C}$. Soit, pour abréger l'écriture,
\begin{align*}
G &= \left( \lambda - C + \frac{\cn b \dn b}{\sn b} \right)
     \left( \lambda + C + \frac{\cn a \dn a}{\sn a} \right), \\
H &= \left(       A - C + \frac{\cn b \dn b}{\sn b} \right)
     \left(       B + C + \frac{\cn a \dn a}{\sn a} \right);
\end{align*}
on a identiquement
\[
\mathfrak{C} = G - H + (A-C)(B+C)
             - k^2\sn^2 \omega + \frac{1}{\sn^2 (a-b)}
             - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 a}\Sic{78} + 1 + k^2
\]
et plus simplement déjà
\[
\mathfrak{C} = G - H - k^2 \sn^2 \omega - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2,
\]
les valeurs de $A$ et $B$ que je rappelle,
\[
A = \frac{ \sn b }{ \sn a \sn (a-b) } + C, \qquad
B = \frac{ \sn a }{ \sn b \sn (b-a) } - C,
\]
donnant
\[
(A-C)(B+C) = - \frac{1}{\sn^2 (a-b)}.
\]
Nous obtenons ensuite, en faisant usage de ces expressions,
\begin{align*}
H &= \left[ \dfrac{ \sn b }{ \sn a \sn (a-b) } + \dfrac{ \cn b \dn b }{ \sn b } \right]
     \left[ \dfrac{ \sn a }{ \sn b \sn (b-a) } + \dfrac{ \cn a \dn a }{ \sn a } \right] \\
  &= -\dfrac{1}{\sn^2(a-b)} + \dfrac{1}{\sn (a-b)}
     \left( \dfrac{ \sn b \cn a \dn a }{ \sn^2 a }
           - \dfrac{ \sn a \cn b \dn b }{ \sn^2 b } \right)
     + \dfrac{ \cn a \dn a \cn b \dn b }{ \sn a \sn b }.
\end{align*}
\Pg{82} On a d'ailleurs
\begin{multline*}
\frac{1}{\sn(a-b)} \left( \frac{\sn b \cn a \dn a}{\sn^2 a}
                         - \frac{\sn a \cn b \dn b}{\sn^2 b} \right) \\
\begin{aligned}
&= \left( \frac{ \sn a \cn b \dn b + \sn b \cn a \dn a }{
                  \sn^2 a - \sn^2 b } \right)
   \left( \frac{ \sn^3 b \cn a \dn a - \sn^3 a \cn b \dn b }{
                  \sn^2 a \sn^2 b } \right) \\
&= -\frac{ \sn^2 a + \sn^2 b }{ \sn^2 a \sn^2 b }
   -\frac{ \cn a \dn a \cn b \dn b }{ \sn a \sn b } + 1 + k^2,
\end{aligned}
\end{multline*}
et la valeur de $H$ qui en résulte, à savoir
\[
H = -\frac{1}{\sn^2 (a-b)} - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2,
\]
donne cette nouvelle réduction:
\[
\mathfrak{C} = G - k^2 \sn^2 \omega + \frac{1}{\sn^2 (a-b) }.
\]

C'est maintenant qu'il est nécessaire d'introduire les conditions $\mathfrak{A} = 0$, $\mathfrak{B} = 0$, c'est-à-dire
\[
A = \frac{f'(a)}{f(a)},\qquad
B = \frac{f'(b)}{f(b)}.
\]
Or, au moyen des valeurs de $A$, de $B$ et de l'expression
\begin{align*}
\frac{f'(x)}{f(x)}
&= \frac{\Theta'(x + \omega)}{\Theta(x+\omega)}
  -\frac{H'(x)}{H(x)} - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda \\
&= - k^2 \sn x \sn \omega \sn ( x + \omega ) - \frac{\cn x \dn x}{\sn x} + \lambda,
\end{align*}
on en tire
\begin{alignat*}{3}
\lambda - C &= \frac{\sn b}{\sn a \sn (a-b)} &&+ \frac{\cn a \dn a}{\sn a}
  &&+ k^2 \sn a \sn \omega \sn ( a + \omega ), \\
\lambda + C &= \frac{\sn a}{\sn b \sn (b-a)} &&+ \frac{\cn b \dn b}{\sn b}
  &&+ k^2 \sn b \sn \omega \sn ( b + \omega ).
\end{alignat*}

Cela étant, une réduction qui se présente facilement donne
\begin{alignat*}{3}
\lambda - C &+ \frac{ \cn b \dn b }{\sn b} &&= \frac{\sn a}{\sn b \sn (a-b)}
&&  + k^2 \sn a \sn \omega \sn (a + \omega), \\
\lambda + C &+ \frac{ \cn a \dn a }{\sn a} &&= \frac{\sn b}{\sn a \sn (b-a)}
&&  + k^2 \sn b \sn \omega \sn (b + \omega),
\end{alignat*}
et nous pouvons écrire en conséquence
\begin{multline*}
G =  \left[ \frac{ \sn a }{ \sn b \sn (a-b) } + k^2 \sn a \sn \omega \sn (a+\omega) \right]\\
             \times \left[ \frac{ \sn b }{ \sn a \sn (b-a) } + k^2 \sn b \sn \omega \sn (b+\omega) \right].
\end{multline*}

\leavevmode\Pg{83}Je considérerai cette expression comme une fonction doublement périodique de $\omega$, ayant pour infinis simples $\omega = iK' - a$, $\omega = iK' - b$ et pour infini double $\omega = iK'$. Elle présente cette circonstance que les résidus qui correspondent aux infinis simples sont nuls. En effet, des deux facteurs dont elle se compose, le premier s'évanouit en faisant $\omega = iK' - b$ et le second pour $\omega = iK' - a$. Il en résulte que le résidu relatif au troisième pôle $\omega = iK'$ est également nul, de sorte qu'en décomposant en éléments simples on obtient
\[
G = -D_{\omega} \frac{\Theta'(\omega)}{\Theta(\omega)} + \textrm{const.}
  = k^2 \sn^2 \omega + \textrm{const.}
\]

Posons, afin de déterminer la constante, $\omega = 0$; nous trouverons finalement
\[
G = k^2 \sn^2 \omega - \frac{1}{\sn^2 (a-b)},
\]
et de là résulte, comme il importait essentiellement de le démontrer, que l'équation $\mathfrak{C} = 0$ est une conséquence des relations $\mathfrak{A} = 0$ et $\mathfrak{B} = 0$.

\setcounter{footnote}{0}\PaperStart{32}{§ XXXI. Calcul des constantes ω et λ}
\SectionHead{XXXI.}
La détermination des constantes $\omega$ et $\lambda$ s'effectue au moyen des deux équations
\begin{align*}
\lambda - C &= \frac{\sn b}{\sn a \sn (a-b)} + \frac{\cn a \dn a}{\sn a}
               + k^2 \sn a \sn \omega \sn (a+\omega), \\
\lambda + C &= \frac{\sn a}{\sn b \sn (b-a)} + \frac{\cn b \dn b}{\sn b}
               + k^2 \sn b \sn \omega \sn (b+\omega),
\end{align*}
que nous avons maintenant à traiter. En les retranchant et après une réduction qui s'offre facilement, elles donnent d'abord
\begin{multline*}
k^2 \sn \omega \left[ \sn b \sn (b+\omega) - \sn a \sn (a + \omega) \right] \\
-2 \frac{\sn a \cn a \dn a + \sn b \cn b \dn b}{\sn^2 a - \sn^2 b} - 2C = 0,
\end{multline*}
et nous démontrerons immédiatement, le premier membre étant une fonction doublement périodique, qu'on n'aura, dans le rectangle des périodes $2K$ et $2iK'$, que deux valeurs pour l'inconnue. En effet, la fonction, qui au \Pg{84} premier abord paraît avoir les trois pôles $\omega = iK' - a$, $\omega = iK' - b$, $\omega = iK'$, ne possède en réalité que les deux premiers, le résidu relatif au troisième, qui est un infini simple, étant nul, comme on le vérifie aisément. Ce point établi, nous donnerons, pour éviter des longueurs de calcul, une autre forme à l'équation, en employant l'identité suivante,
\begin{multline*}
\sn b \sn (b + \omega) - \sn a \sn(a + \omega) \\
   = \sn (b - a) \sn (a + b + \omega)
     \left[ 1 - k^2 \sn a \sn b \sn (a + \omega) \sn (b + \omega) \right],
\end{multline*}
à laquelle je m'arrête un moment. Elle est la conséquence immédiate de la relation mémorable obtenue par Jacobi, dans un article intitulé \textit{Formulæ novæ in theoria transcendentium ellipticarum fundamentales} (\textit{Journal de Crelle}, t.~XV, p.~201), à savoir
\begin{multline*}
E(u) + E(a) + E(b) - E(u + a + b) \\
  = k^2 \sn(u+a) \sn(u+b) \sn(a+b)
    \left[1 - k^2 \sn u \sn a \sn b \sn (u+a+b)\Sic{79} \right].
\end{multline*}

Qu'on change en effet $a$ en $- a$, puis $u$ en $a + \omega$, on aura
\begin{multline*}
E(a+\omega) - E(a) + E(b) - E(b+\omega) \\
   = k^2 \sn \omega \sn(b-a) \sn(a+b+\omega)
     \left[1 - k^2 \sn a \sn b \sn(a+\omega) \sn(b+\omega) \right],
\end{multline*}
et il suffit de remarquer que le premier membre, étant la différence des quantités $E(a + \omega) - E(a) - E(\omega)$, $E(b + \omega) - E(b) - E(\omega)$, peut être remplacé par $k^2 \sn \omega \left[\sn b \sn(b + \omega) - \sn a \sn(a + \omega)\right]$.

On y parvient encore d'une autre manière au moyen de la relation précédemment démontrée,
\begin{multline*}
G =      \left[ \frac{\sn a}{\sn b \sn(a-b)} + k^2 \sn a \sn \omega \sn(a+\omega) \right] \\
  \times \left[ \frac{\sn b}{\sn a \sn(b-a)} + k^2 \sn b \sn \omega \sn(b+\omega) \right]
   = k^2 \sn^2 \omega - \frac{1}{\sn^2 (a-b)},
\end{multline*}
car on en tire
\begin{multline*}
\sn b \sn(a+\omega) - \sn a \sn(b+\omega) \\
  = \sn \omega \sn(b-a) \left[ 1 - k^2 \sn a \sn b \sn(a+\omega) \sn(b+\omega) \right],
\end{multline*}
ce qui donne la formule proposée en changeant $a$ en $-a$, $b$ en $-b$ et $\omega$ en $\omega + a + b$.

\leavevmode\Pg{85}Cela posé, soit $\upsilon=\omega+\frac{a+b}{2}$; faisons aussi, pour abréger, $\alpha=\frac{a+b}{2}$, $\beta=\frac{a-b}{2}$; nous trouverons, par cette formule,
\begin{multline*}
\sn\omega \left[\sn b\sn(b+\omega)-\sn a\sn(a+\omega) \right] =
{} -\sn 2\beta\sn(\upsilon+\alpha)\sn(\upsilon-\alpha) \\\times
  \left[1-k^2\sn(\alpha+\beta)\sn(\alpha-\beta)\sn(\upsilon+\beta)
      \sn(\upsilon-\beta) \right].
\end{multline*}

Or on voit que le second membre devient ainsi une fonction rationnelle de $\sn^2\upsilon$; on peut, en outre, supprimer au numérateur et au dénominateur le facteur $1-k^2\sn^2\upsilon\sn^2\alpha$, de sorte qu'il se réduit à l'expression
\[
-\frac{\sn2\beta(1-k^2\sn^4\beta)(\sn^2\upsilon-\sn^2\alpha)}{
  (1-k^2\sn^2\alpha\sn^2\beta)(1-k^2\sn^2\upsilon\sn^2\beta)}.
\]

Remarquant encore que l'on a
\[
\sn2\beta(1-k^2\sn^4\beta)=2\sn\beta\cn\beta\dn\beta,
\]
nous poserons, pour simplifier l'écriture,
\[
L=\frac{1-k^2\sn^2\alpha\sn^2\beta}{k^2\sn\beta\cn\beta\dn\beta}
  \left(\frac{\sn a\cn a\dn a+\sn b\cn b\dn b}{\sn^2a-\sn^2b}+C\right),
\]
et l'équation en $\sn\upsilon$ sera simplement
\[
\frac{\sn^2\upsilon-\sn^2\alpha}{1-k^2\sn^2\upsilon\sn^2\beta}=-L.
\]
On en tire
\begin{gather*}
\sn^2\upsilon=\frac{\sn^2\alpha-L}{1-k^2\sn^2\beta L},\qquad
  \cn^2\upsilon=\frac{\cn^2\alpha+\dn^2\beta L}{1-k^2\sn^2\beta L},\\
  \dn^2\upsilon=\frac{\dn^2\alpha+k^2\cn^2\beta L}{1-k^2\sn^2\beta L},
\end{gather*}
et, si l'on fait
\[
\mathfrak{L}= \left(\sn^2\alpha-L \right)
  \left(\cn^2\alpha+\dn^2\beta L \right)
  \left(\dn^2\alpha+k^2\cn^2\beta L \right)
  \left(1-k^2\sn^2\beta L \right),
\]
ces valeurs donnent
\[
\sn\upsilon\cn\upsilon\dn\upsilon =\frac{\sqrt{\mathfrak{L}}}{(1-k^2\sn^2\beta L)^2}.
\]

Nous ferons usage de cette expression pour le calcul de $\lambda$, qui nous reste à déterminer. A cet effet je reprends, pour les ajouter membre à membre, les équations
\begin{alignat*}{3}
\lambda-C &= \frac{\sn b}{\sn a\sn(a-b)} &&+\frac{\cn a\dn a}{\sn a}
  &&+ k^2\sn a\sn\omega\sn(a+\omega),\\
\lambda+C &= \frac{\sn a}{\sn b\sn(b-a)} &&+\frac{\cn b\dn b}{\sn b}
  &&+ k^2\sn b\sn\omega\sn(b+\omega),
\end{alignat*}
\Pg{86} et j'obtiens, comme on le voit facilement,
\[
2\lambda = k^2 \left[\sn a \sn \omega \sn(a+\omega) + \sn b \sn \omega \sn(b+\omega) \right],
\]
ou bien encore
\[
2\lambda = k^2 \left[\sn(\alpha+\beta) \sn(\upsilon-\alpha) \sn(\upsilon+\beta)
              +\sn(\alpha-\beta) \sn(\upsilon-\alpha) \sn(\upsilon-\beta) \right].
\]

Maintenant, un calcul sans difficulté donne en premier lieu l'expression
\begin{multline*}
\lambda
= \frac{\sn\alpha \cn\alpha \dn\alpha\Sic{80} \left(\sn^2 \upsilon - \sn^2 \beta \right)}{
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \alpha \right)
    \left(1 - k^2 \sn^2 \alpha   \sn^2 \beta \right)} \\
+ \frac{\sn\upsilon\cn\upsilon\dn\upsilon\Sic{81}
    \left(\sn^2\beta - \sn^2\alpha \right)}{
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \alpha \right)
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \beta \right)};
\end{multline*}
on en conclut ensuite la valeur cherchée, à savoir
\begin{multline*}
\lambda = \frac{k^2 \sn \alpha \cn \alpha \dn \alpha \left[\sn^2 \alpha - \sn^2 \beta - (1 - k^2 \sn^4 \beta)L\right]}{
                \left(1-k^2 \sn^2 \alpha \sn^2 \beta\right) \left[1 - k^2 \sn^4 \alpha + k^2 \left(\sn^2 \alpha - \sn^2 \beta\right)L\right]} \\
        + \frac{k^2 \left(\sn^2 \beta - \sn^2 \alpha \right) \sqrt{\mathfrak{L}}}{
                \left(1-k^2 \sn^2 \alpha \sn^2 \beta\right) \left[1 - k^2 \sn^4 \alpha + k^2 (\sn^2 \alpha - \sn^2 \beta)L \right]}.
\end{multline*}

Cette expression devient illusoire lorsqu'on suppose d'abord
\[
1 - k^2 \sn^2 \alpha \sn^2 \beta = 0,
\]
c'est-à-dire $\alpha + \beta = a = iK'$ ou bien $\alpha - \beta = b = iK'$, puis en faisant
\[
1 - k^2 \sn^4 \alpha + k^2 (\sn^2 \alpha - \sn^2 \beta)L = 0.
\]

La première condition, ayant pour effet de rendre infinis les coefficients de l'équation différentielle, doit être écartée; mais la seconde appelle l'attention, et je m'y arrêterai un moment, afin d'obtenir la nouvelle forme analytique que prend l'intégrale dans ce cas singulier.

\setcounter{footnote}{0}\PaperStart{33}{§ XXXII. Un cas singulier de l'intégrale}
\SectionHead{XXXII.}
Remarquons en premier lieu que cette condition se trouve en posant
\[
\sn^2 \upsilon = \frac{\sn^2 \alpha - L}{1 - k^2 \sn^2 \beta L}
  = \frac{1}{ k^2 \sn^2 \alpha},
\]
c'est-à-dire $\upsilon = \alpha + iK'$, et donne par conséquent $\omega = iK'$. Cela étant, je fais dans la solution de l'intégrale, qui est représentée par la formule
\[
\frac{\Theta(u + \omega)}{H(u)}\,
e^{\left[\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u},
\]
$\omega = iK' + \varepsilon$, $\varepsilon$ étant infiniment petit, et je développe suivant les puissances croissantes de $\varepsilon$ la différence $\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}$. Or l'expression \Pg{87} précédemment employée
\[
2 \lambda = k^2 \left[ \sn a \sn \omega \sn(a + \omega) + \sn b \sn \omega \sn(b+\omega) \right]
\]
donne facilement
\[
\lambda = \frac{1}{\varepsilon} - \frac{\cn a \dn a}{2 \sn a} - \frac{\cn b \dn b}{2 \sn b} + \ldots;
\]
nous avons d'ailleurs
\[
\frac{\Theta'(\omega)}{\Theta (\omega)}
  = \frac{H'(\varepsilon)}{H (\varepsilon)} - \frac{i\pi}{2K}
  = \frac{1}{\varepsilon} - \frac{i\pi}{2K} + \ldots,
\]
et l'on en conclut, pour $\varepsilon = 0$, la limite finie
\[
\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}
  = \frac{i\pi}{2K} - \frac{\cn a\dn a}{2 \sn a} - \frac{\cn b \dn b}{2 \sn b}.
\]
Remplaçant donc $\Theta(u + iK')$ par $iH(u)e^{-\frac{i\pi}{4K}(2u+iK')}$, on voit qu'au lieu de la fonction doublement périodique de seconde espèce nous obtenons l'exponentielle
\[
e^{-\left( \tfrac{\cn a \dn a}{2\sn a} + \tfrac{\cn b\dn b}{2\sn b}\right) u},
\]
qui devient ainsi une des solutions de l'équation différentielle. Nous parvenons à l'autre solution en employant, au lieu de $\upsilon = \alpha + iK'$, la valeur égale et de signe contraire $\upsilon = -\alpha - iK'$, d'où l'on tire $\omega = -2\alpha - iK' = -a-b-iK'$, et par conséquent
\[
\lambda = \frac{\sn^2 a + \sn^2 b}{2\sn (a+b)\sn a\sn b}, \qquad
\frac{\Theta'(\omega)}{\Theta(\omega)} = -\frac{H'(a + b)}{H(a + b)} + \frac{i\pi}{2K}.
\]

Des réductions qui s'offrent d'elles-mêmes en employant la formule
\[
\frac{H'(a + b)}{H(a + b)} = \frac{H'(a)}{H(a)}
                           + \frac{H'(b)}{H(b)}
                           - \frac{\sn b}{\sn a \sn(a+b)}
                           - \frac{\cn b\dn b}{\sn b}
\]
donnent ensuite
\[
\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}
  = \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)}
  - \frac{\cn a \dn a}{2\sn a} - \frac{\cn b \dn b}{2\sn b}
  + \frac{i\omega}{2K}\Sic{82}.
\]

La seconde intégrale devient donc
\[
\frac{H(u - a - b)}{H(a)}\Sic{83}\,
  e^{\textstyle\left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)} -
    \frac{\cn a \dn a}{2\sn a} - \frac{\cn b \dn b}{2\sn b}\right] u},
\]
et l'on voit que, pour le cas singulier considéré, la solution générale est représentée par la relation suivante:
\[
y\, e^{ \textstyle\left( \frac{\cn a \dn a}{2\sn a} + \frac{\cn b\dn b}{2\sn b} \right) u}
  = C + C'\frac{H(u-a-b)}{H(u)} \,
    e^{\textstyle\left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)}\right] u}.
\]

\setcounter{footnote}{0}\PaperStart{34}{§ XXXIII. Les équations des §§ XXV et XXVI comme cas particuliers}
\SectionHead{XXXIII.}
\leavevmode\Pg{88}Un dernier point me reste maintenant à traiter; j'ai encore à montrer comment les équations différentielles obtenues aux \S\S~\Go{\Here-18}{XVII} et \Go{\Here-19}{XVIII}\Sic{84} se tirent comme cas particulier de l'équation que nous venons de considérer, ou plutôt de celle qui en résulte si l'on change $u$ en $u + iK'$, à savoir,
\[
\begin{split}
y'' &- \left[k^2 \sn u \sn a \sn (u-a) + k^2 \sn u \sn b \sn(u-b) \right]y' \\
    &+\left[Ak^2 \sn u \sn a \sn (u-a) \vphantom{\frac{1}{\sn^2(a-b)}} \right. \\
    & \left. \qquad {} + Bk^2 \sn u \sn b \sn (u-b) + \frac{1}{\sn^2(a-b)} - C^2 \right] y = 0.
\end{split}
\]

Je me fonde, à cet effet, sur ce que les deux déterminations de la quantité $\upsilon = \omega + \frac{a+b}{2}$ peuvent être supposées égales et de signes contraires, de sorte que, en désignant par $\omega$ et $\omega'$ les valeurs correspondantes de $\omega$, on a la condition $\omega + \omega' = -a-b$. Qu'on se reporte maintenant aux expressions données au \S~\Go{\Here-26}{XXV}, p.~\Go{\Here-p-69}{69}):\Sic{85}
\begin{alignat*}{2}
X_1 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_{1-s} \theta_{3-s}}
&&     + \frac{C'\theta_{2+s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_{1-s} \theta_{3-s}}, \\
X_2 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_s     \theta_{1-s}}
&&     + \frac{C'\theta_{1-s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_s     \theta_{1-s}}, \\
X_3 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_s     \theta_{2+s}}\Sic{86}
&&     + \frac{C'\theta_{3-s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_s     \theta_{2+s}}\Sic{87}.
\end{alignat*}
On voit aisément que les quantités qui jouent le rôle des constantes $\omega$ et $\omega'$ ont pour somme, successivement, $K + iK'$, $iK'$, $K$. C'est, en effet, la conséquence des relations déjà remarquées:
\begin{alignat*}{2}
\theta_s(u + iK') &= \sigma  &&\theta_{1-s}(u)\,
  e^{-\frac{i\pi}{4K}(2u+iK')},\\
\theta_s(u +  K ) &= \sigma' &&\theta_{3-s}(u)\,
  e^{-\frac{i\pi}{4K}(2u+iK')}\Sic{88},\\
\theta_s(u+K+iK') &= \sigma'' &&\theta_{2+s}(u)\,
  e^{-\frac{i\pi}{4K}(2u+iK')}.
\end{alignat*}

D'après cela, je ferai successivement $a + b = K + iK'$, $iK'$, $K$; je poserai \Pg{89} en outre, en changeant d'inconnue dans ces divers cas,
\[
y =
  ze^{-\frac{u}{2}D_a \log \cn a}, \quad
  ze^{-\frac{u}{2}D_a \log \sn a}, \quad
  ze^{-\frac{u}{2}D_a \log \dn a}.
\]
Or, en considérant, pour abréger, seulement le premier de ces cas, voici le calcul et le résultat auquel il conduit. La condition supposée $b = K + iK' -a$ donne d'abord
\[
\sn     b =  \frac{\dn a}{k\cn a}    , \quad
\sn (u-b) = -\frac{\dn(u+a)}{k\cn (u+a)}, \quad
\sn (a-b) = -\frac{\dn 2a}{k\cn 2a},
\]
et nous obtenons, pour la transformée en $z$, l'équation suivante,
\[
\begin{split}
z'' &- \left[ k^2 \sn u \sn a \sn(u-a)
              - \frac{\sn u\dn a\dn(u+a)}{\cn a\cn(u+a)}
              - \frac{\sn a\dn a}{\cn a} \right] z' \\
    &+ \left[ Pk^2 \sn u \sn a \sn(u-a)
              - Q\frac{\sn u\dn a\dn(u+a)}{\cn a\cn(u+a)}
              + R \right] z = 0,
\end{split}
\]
où j'ai fait, pour abréger,
\begin{gather*}
P = A - \frac{\sn a\dn a}{2\cn a}, \qquad
Q = B - \frac{\sn a\dn a}{2\cn a}, \\
R = \frac{\sn^2 a \dn^2 a}{4\cn^2 a} + \frac{k^2\cn^2 2a}{\dn^2 2a} - C^2.
\end{gather*}

Soit maintenant
\[
\mathfrak{P} = \cn(u+a) \left( 1-k^2\sn^2 u \sn^2 a \right)
  = \cn a \cn u - \sn a \dn a \sn u \dn u,
\]
on trouvera d'abord que le coefficient de $z'$ est simplement $D_u \log \mathfrak{P} = \frac{\mathfrak{P'}}{\mathfrak{P}}$.

Représentons ensuite par $\frac{\mathfrak{Q}}{\mathfrak{P}}$ le coefficient de $z$; au moyen de la formule élémentaire
\[
\sn(u-a)\cn(u+a) = \frac{\sn u\cn u\dn a - \dn u\sn a\cn a}
                        {1 - k^2\sn^2 u\sn^2 a},
\]
nous obtiendrons
\[
\begin{split}
\mathfrak{Q} &= P k^2 \sn u \sn a \left(\sn u \cn u \dn a - \dn u \sn a \cn a \right) \\
             &\qquad {} - Q\frac{\sn a\dn a}{\cn a}\Sic{89} \left(\dn u\dn a - k^2\sn u\cn u\sn a\cn a \right)\\
             &\qquad {} + R \left(\cn u \cn a - \sn u \dn u \sn a \dn a \right),
\end{split}
\]
ou bien, en réunissant les termes semblables,
\begin{multline*}
\mathfrak{Q} = (P+Q) k^2 \sn a \dn a \sn^2 u \cn u \\
     -\left( Pk^2 \sn^2 a \cn a + Q\frac{\sn a}{\cn a}\Sic{90} + R\sn a\dn a \right)
        \sn u \dn u + R \cn a \cn u.
\end{multline*}

\leavevmode\Pg{90}Soit maintenant $C = \delta - \frac{\sn a\dn a}{2\cn a}$, cette nouvelle forme de la constante donnera, après quelques réductions,
\begin{multline*}
\mathfrak{Q} = -k^2\cn a \sn^2 u \cn u
  +\left[ \sn a \cn a \, \delta^2\Sic{91}  \vphantom{\frac{k^2}{\dn^2}} \right.\\
  \left. + \cn a \left(1 - 2k^2\sn^2 a\right) \delta  + k^2 \sn^3 a \dn a
    - \frac{ k^2 \cn^2 2a }{\dn^2 2a} \sn a \dn a \right] \sn u \dn u \\
  -\left[ \cn a \, \delta^2 - \sn a \dn a \, \delta
         - \frac{k^2 \cn^2 2a}{\dn^2 2a}\cn a \right] \cn u.
\end{multline*}

Or, en faisant successivement $a = 0$, puis $a = k\Sic{92}$, on tire de là les équations
\begin{gather*}
\cn u \, z'' - D_u \cn u \, z' - \left[k^2 \sn^2 u \cn u - \sn u \dn u \, \delta
  + (\delta^2 - k^2)\cn u\right] z = 0, \\
\sn u \dn u \, z'' - D_u \sn u \dn u \, z'
  - \left[ \cn u \, \delta + \sn u \dn u \, \delta^2 \right] z = 0;
\end{gather*}
ce sont précisément les relations en $X_1$ et $Y_1$ des \S\S~\Go{\Here-26}{XXV} et \Go{\Here-27}{XXVI}, en supposant dans la première $\delta = \delta_1$ et dans la seconde $\delta = -\delta'_1$.

\setcounter{footnote}{0}\PaperStart{35}{§ XXXIV. Figure d'équilibre d'un ressort: l'élastique plane}
\SectionHead{XXXIV.}
Les fonctions doublement périodiques de seconde espèce avec un pôle simple, qu'on pourrait nommer \textit{\Example{71}unipolaires}, donnent, comme nous l'avons vu, la solution découverte par Jacobi du problème de la rotation d'un corps autour d'un point fixe, lorsqu'il n'y a point de forces accélératrices. Ces mêmes quantités s'offrent encore dans une autre question mécanique importante, la recherche de la figure d'équilibre d'un ressort soumis à des forces quelconques, que je vais traiter succinctement. On sait que Binet a réussi le premier à ramener aux \Example{59}quadratures l'expression des \Example{17}coordonnées de l'élastique, dans le cas le plus général où la courbe est \Example{9}à double courbure (\textit{Comptes rendus}, t.~XVIII, p.~1115, et t.~XIX, p.~1). Son analyse et ses résultats ont été immédiatement beaucoup simplifiés par Wantzel\footnote{Wantzel, enlevé à la Science par une mort prématurée à l'âge de trente-sept ans, en 1849, a laissé d'excellents travaux, parmi lesquels un Mémoire extrêmement remarquable sur les nombres incommensurables, publié dans le \textit{Journal de l'École Polytechnique} (t.~XV, p.~151), et une Note sur l'intégration des équations de la courbe élastique à double courbure (\textit{Comptes rendus}, t.~XVIII, p.~1197).}, et j'adopterai la marche de l'éminent géomètre en me proposant \Pg{91} de conduire la question à son terme et d'obtenir explicitement les coordonnées de la courbe en fonction de l'arc. Mais d'abord je crois devoir considérer le cas particulier où l'élastique est supposée plane et où l'on a, en désignant l'arc par $s$ (\textit{Mécanique} de Poisson, t.~I, p.~598),
\[
ds = \frac{2c^2 \: dx}{\sqrt{4c^4 - (2ax - x^2)^2}}, \qquad
dy = \frac{(2ax - x^2)\: dx}{\sqrt{4c^4 - (2ax - x^2)^2}}.
\]

Soit alors
\[
x   = a - \sqrt{2c^2 + a^2}\sqrt{1 - X^2}, \qquad
k^2 = \frac{1}{2} + \frac{a^2}{4c^2},
\]
on obtient facilement
\[
ds = \frac{ c \: dX }{ \sqrt{ (1 - X^2)(1 - k^2 X^2) } },
\]
de sorte qu'on peut prendre $X = \sn \left( \frac{s-s_0}{c} \right)$, $s_0$ étant une constante arbitraire. Mais il est préférable de faire $X = \sn \left(\frac{s-s_0}{c} + K \right)$; nous parviendrons ainsi à des expressions mieux appropriées au cas important qui a été considéré par Poisson, où $c$ est supposé une ligne dont la longueur est très grande par rapport à $a$, $s$ et $x$. En premier lieu, les formules
\[
\cn(z+K) = -k' \frac{\sn z}{\dn z}, \qquad
k^2 = \frac{1}{2} - \frac{a^2}{4c^2}\Sic{93}
\]
donnent, pour l'abscisse,
\[
x = a + \frac{ \sqrt{4c^4-a^4} }{2c}
  \frac{ \sn \left( \frac{s-s_0}{c} \right) }{ \dn \left( \frac{s-s_0}{c} \right) } .
\]

La valeur de l'ordonnée, à savoir
\[
2c^2y = \int \left(2ax - x^2 \right) ds
      = \int \left[a^2 - (2c^2+a^2)\cn^2 \left( \dfrac{s-s_0}{c} + K \right) \right] ds,
\]
s'obtient ensuite immédiatement en employant la relation
\[
\int^z_0 k^2 \cn^2 (z+K)\, dz = k^2 z + D_z \log \Al(z)_3.
\]

Or ces formules conduisent comme il suit aux développements de $x$ et $y$ suivant les puissances décroissantes de $c$. J'emploie à cet effet la série
\[
\frac{\sn z}{\dn z} = z + \frac{k^2 - k'^2}{6}z^3 + \frac{1 - 16k^2 k'^2}{120}z^5 + \ldots,
\]
et je remarque qu'en désignant par $F_n(k)$ le coefficient de $z^{2n+1}$, qui est un \Pg{92} polynôme de degré $n$ en $k^2$, on a la relation suivante:
\[
F_n(k') = (-1)^n F_n(k).
\]
Nous en concluons facilement pour $n$ pair l'expression
\[
F_n(k) = \alpha_0 + \alpha_1 (kk')^2 + \alpha_2 (kk')^4 + \ldots + \alpha_{\frac{1}{2}n} (kk')^n,
\]
et pour $n$ impair,
\[
F_n(k) = (k^2 - k'^2) \left[ \beta_0 + \beta_1 (kk')^2 + \ldots + \beta_{\frac{n-1}{2}} (kk')^{n-1} \right] .
\]
Cela étant, les formules
\[
k^2 k'^2 = \frac{1}{4} - \frac{a^4}{16c^4} \quad \text{et} \quad
     k^2 - k'^2 = \frac{a^2}{2c^2}
\]
montrent que le terme général $F_n(k)z^{2n+1}$, qui est de l'ordre $\frac{1}{c^{2n+1}}$, lorsqu'on remplace $z$ par $\frac{s-s_0}{c}$, devient, si l'on suppose $n$ impair, de l'ordre $\frac{1}{c^{2n+3}}$. Nous pourrons donc écrire, en négligeant $\frac{1}{c^8}$ dans la parenthèse,
\[
x = a + \frac{\sqrt{4c^4 - a^4}}{2c^2}
  \left[s-c+\frac{a^2(s-c)^3}{12c^4}\Sic{94}
   - \frac{(s-c)^5}{40c^4}\Sic{95} \right].
\]
Remplaçons enfin le facteur $\frac{\sqrt{4c^4-a^4}}{2c^2}$ par $1 - \frac{a^4}{8c^4}$, et prenons $s_0 = a$; il viendra, avec le même ordre d'approximation,
\[
x = s - \frac{s-a}{120c^4} \left[ 3 (s-a)^4 - 10a^2(s-a)^2 + 15a^4 \right].
\]
Le développement de $c^2 y$ résulte ensuite de l'équation
\begin{multline*}
\int_0^z k^2 \cn^2(z+K) \,dz \\
  = \frac{k^2 k'^2}{3}z^3
    + \frac{k^2 k'^2(k^2-k'^2)}{3 \cntrdot 5}z^5
    + \frac{k^2 k'^2 (2 - 17k^2 k'^2)}{3 \cntrdot 5 \cntrdot 7} z^7
    + \ldots;
\end{multline*}
mettant $\frac{s-a}{c}$ au lieu de $z$ et déterminant la constante amenée par l'intégration de manière qu'on ait $y = 0$ pour $s = a$, on en tire, par un calcul facile,
\[
2 c^2 y = as^2 - s^3 + \frac{(s-a)^3}{420c^4}
\left[ 9(s-a)^4 - 14a^2(s-a)^2 + 140a^4 \right].
\]
Le second membre, dans cette expression de l'ordonnée, est exact aux termes près de l'ordre $\frac{1}{c^8}$, comme la valeur trouvée pour l'abscisse.

\setcounter{footnote}{0}\PaperStart{36}{§ XXXV. L'élastique à double courbure: coordonnées explicites}
\SectionHead{XXXV.}
\leavevmode\Pg{93}Les équations différentielles de l'élastique, dans le cas le plus général où la courbe est à double courbure, se ramènent par un choix convenable de coordonnées, comme l'a remarqué Wantzel, à la forme suivante,
\begin{align*}
y'z'' - y''z' &= \alpha x' + \beta y, \\
z'x'' - z''x' &= \alpha y' - \beta x, \\
x'y'' - x''y' &= \alpha z' + \gamma,
\end{align*}
où $x'$, $y'$, $z'$, $x''$, $y''$, $z''$ désignent les dérivées par rapport à l'arc $s$ de $x$, $y$, $z$ et $\alpha$, $\beta$, $\gamma$ des constantes dont les deux premières sont essentiellement positives.

Cela étant, j'observerai en premier lieu que, si on les ajoute après les avoir multipliées respectivement, d'abord par $x'$, $y'$, $z'$, puis par $x''$, $y''$, $z''$, on obtient
\begin{align*}
\alpha(x'^2  + y'^2  + z'^2)  + \beta(x'y  - xy')  + \gamma z' &= 0, \\
\alpha(x'x'' + y'y'' + z'z'') + \beta(x''y - xy'') + \gamma z''&= 0.
\end{align*}
Or la première de ces relations donne, par la différentiation,
\[
2\alpha(x'x'' + y'y'' + z'z'') + \beta(x''y - xy'') + \gamma z'' = 0;
\]
nous avons donc
\[
x'x'' + y'y'' + z'z'' = 0,
\]
d'où
\[
x'^2 + y'^2 + z'^2 = \textrm{const.},
\]
et l'on voit que, en prenant la constante égale à l'unité, on satisfera à la condition que l'arc $s$ soit, comme on l'a admis, la variable indépendante.

Cela posé, et après avoir écrit les équations précédentes de cette manière,
\[
\beta(xy' - x'y) = \gamma z' + \alpha, \qquad
\beta(xy''-x''y) = \gamma z'',
\]
j'en déduis
\[
\beta \left[ (xy'-x'y)z'' - (xy'' - x''y)z' \right] = \alpha z'';
\]
mais le premier membre, étant écrit ainsi,
\[
\beta \left[ (y'z'' - y''z')x + (z'x'' - z''x')y \right],
\]
se réduit à
\[
\beta \left[ (\alpha x' + \beta y)x + (\alpha y' - \beta x)y \right] =
   \alpha \beta (xx' + yy'),
\]
\Pg{94} de sorte que nous avons
\[
\beta(xx' + yy') = z'',
\]
puis par l'intégration, en désignant par $\delta$ une constante arbitraire,
\[
\beta(x^2 + y^2) = 2(z' - \delta).
\]

Soit maintenant $z' = \zeta$; nous remplacerons le système des équations à intégrer par celles-ci:
\begin{align*}
\beta(x^2 + y^2) &= 2(\zeta - \delta), \\
\beta(xx' + yy') &= \zeta', \\
     x'^2 + y'^2 &= 1 - \zeta^2, \\
\beta(xy' - x'y) &= \gamma\zeta + \alpha.
\end{align*}
Or l'identité
\[
(x^2 + y^2)(x'^2 + y'^2) = (xx' + yy')^2 + (xy' - x'y)^2
\]
donne en premier lieu
\[
\zeta'^2 = 2\beta(\zeta - \delta)(1 - \zeta^2) - (\gamma\zeta + \alpha)^2,
\]
et l'on trouve ensuite facilement
\[
\frac{x' + iy'}{x + iy} = \frac{\zeta' + i(\gamma\zeta + \alpha)}
                               {2(\zeta - \delta)};
\]
ces résultats obtenus, les expressions des coordonnées en fonction de l'arc s'en déduisent comme il suit.

Soient $a$, $b$, $c$ les racines de l'équation
\[
2 \beta (\zeta - \delta)(1 - \zeta^2) - (\gamma\zeta + \alpha)^2 = 0,
\]
de sorte qu'on ait
\[
\zeta'^2 = -2\beta(\zeta - a)(\zeta - b)(\zeta - c).
\]
Désignons aussi par $\zeta_0$ une des valeurs de $\zeta$, qu'on doit, d'après la condition $x'^2 + y'^2 + \zeta^2 = 1$, supposer comprise entre $+1$ et $-1$. Le facteur $\beta$ étant positif, comme nous l'avons dit, le polynôme $2\beta(\zeta-a)(\zeta-b)(\zeta-c)$ sera négatif en faisant $\zeta = \zeta_0$. Mais il prend pour $\zeta=+1$ et $\zeta=-1$ les valeurs positives $(\gamma + \alpha)^2$ et $(\gamma-\alpha)^2$; par conséquent, les racines $a$, $b$, $c$ sont réelles, et, si on les suppose rangées par ordre décroissant de grandeur, $a$ sera compris entre $+1$ et $\zeta_0$, $b$ entre $\zeta_0$ et $-1$, et $c$ entre $-1$ et $-\infty$. Remarquons aussi que, ayant pour $z = \zeta\Sic{96}$ un résultat positif, il est nécessaire que cette constante $\delta$ soit supérieure à $a$ ou comprise entre $b$ et $c$. Mais la relation $x^2 + y^2 = 2(\zeta-\delta)\Sic{97}$ montre que la seconde hypothèse est seule \Pg{95} possible, car dans la première $x^2+y^2$ serait négatif. Cela posé, puisque $\zeta$ a pour limites $a$ et $b$, nous ferons
\[
\zeta = a - (a - b) U^2;
\]
soit encore
\[
k^2 = \frac{a-b}{a-c}, \qquad k'^2 = \frac{b-c}{a-c},
\]
on aura
\[
(\zeta - a)(\zeta - b)(\zeta - c) = -(a - b)^2(a - c)U^2(1 - U^2)(1 - k^2U^2),
\]
et de l'équation
\[
\zeta'^2 = -2\beta(\zeta - a)(\zeta - b)(\zeta - b)\Sic{98}
\]
nous conclurons
\[
U'^2 = \frac{(a - c)\beta}{2}(1 - U^2)(1 - k^2U^2).
\]

Faisons donc $n = \sqrt{ \frac{(a-c)\beta}{2} }$; puis, en désignant par $s_0$ une constante $u = n(s - s_0)$, on aura
\[
U = \sn u, \qquad
\zeta = a - (a - b)\sn^2 u,
\]
et par conséquent
\[
n(z - z_0) = \int^u_0 \zeta \,du = \left[ a - (a - c)\frac{J}{K} \right] u
  + (a - c) \frac{ \Theta'(u) }{ \Theta(u) },
\]
$z_0$ étant la valeur arbitraire de $z$ pour $u = 0$.

Considérons, pour obtenir la valeur de $x+iy$, l'expression $\frac{\zeta' + i(\gamma\zeta + \alpha)}{2(\zeta - \delta)}$, qui en représente la dérivée logarithmique. C'est une fonction doublement périodique de la variable $u$, ayant pour pôles, d'une part $u = iK'$ et de l'autre les racines de l'équation $\zeta-\delta=0$. Mais des deux solutions $u=\pm \omega$ qu'on en tire, une seule est en effet un pôle, comme le montre la relation $\zeta'^2 + (\gamma\zeta + \alpha)^2 = 2\beta(\zeta - \delta)(1 - \zeta^2)$, d'où l'on déduit
\[
\zeta' = \pm i(\gamma\delta + \alpha),
\]
en faisant $\zeta = \delta$. Il en résulte que, si nous prenons pour $u = \omega$ la valeur $\zeta' = +i(\gamma\delta + \alpha)$, on aura $\zeta' = -i(\gamma\delta + \alpha)$ pour $u=-\omega$, la dérivée changeant de signe avec la variable. En même temps on voit que le résidu de la fonction qui correspond au pôle $u = \omega$ est $+n$; le résidu relatif à l'autre pôle $u = iK'$ est donc $-n$ et, par la décomposition en éléments simples, nous obtenons
\[
\frac{ \zeta' + i(\gamma\zeta + \alpha) }
     { 2(\zeta - \delta) } =
  \frac{1}{n} \left[ \lambda - \frac{\Theta'(u)}{\Theta(u)}
                      + \frac{H'(u - \omega)}{H(u - \omega)} \right].
\]
\Pg{96} La constante $\lambda$ se détermine en supposant $u = 0$ ou $\zeta=a$, ce qui donne immédiatement
\[
\lambda = \frac{in(a\gamma + \alpha)}{a - \delta}+\frac{H'(\omega)}{H(\omega)},
\]
et l'expression cherchée se conclut de la relation
\[
D_s\log(x+iy) = \tfrac{1}{n}D_u\log(x+iy)
  = \frac{1}{n}\left[\lambda-\frac{\Theta'(u)}{\Theta(u)}+\frac{H'(u-\omega)}{H(u-\omega)}\right]
\]
au moyen d'une fonction doublement périodique de seconde espèce:
\[
x+iy = (x_0+iy_0) \frac{\Theta(0)H(\omega-u)e^{\lambda u}}{\Theta(u)H(\omega)}.
\]
Dans cette formule, $x_0$ et $y_0$ désignent les valeurs que prennent $x$ et $y$ pour $u = 0$; elles sont liées par l'équation
\[
\beta(x_0^2+y_0^2)=2(a-\delta)
\]
et ne contiennent, par conséquent, qu'une seule indéterminée. En y joignant les constantes $z_0$, $s_0$ et $\delta$, on a donc quatre quantités arbitraires dans l'expression générale des coordonnées de l'élastique. A l'égard de $\delta$, nous avons vu que sa valeur doit rester comprise entre $b$ et $c$; de là résulte que $\sn^2 \omega$, déterminé par la formule $\sn^2\omega=\frac{a-\delta}{a-b}$, a pour limites 1 et $\frac{1}{k^2}$. On peut écrire par suite $\omega=K+i\upsilon$, $\upsilon$ étant réel, et poser
\[
x+iy = (x_0+iy_0)\frac{\Theta(0)H_1(i\upsilon-u)e^{\lambda u}}{\Theta(u)H_1(i\upsilon)}.
\]
Changeons $i$ en $-i$, ce qui change $\lambda$ en $-\lambda$, on aura
\[
x-iy = (x_0-iy_0)\frac{\Theta(0)H_1(i\upsilon+u)e^{-\lambda u}}{\Theta(u)H_1(i\upsilon)},
\]
et ces relations, jointes à celle qui a été précédemment obtenue, à savoir:
\[
n(z-z_0) = \left[a-(a-c)\frac{J}{K}\right]u + (a-c)\frac{\Theta'(u)}{\Theta(u)},
\]
donnent la solution complète de la question proposée.

\setcounter{footnote}{0}\PaperStart{37}{§ XXXVI. Rayons de courbure et de torsion de l'élastique}
\SectionHead{XXXVI.}
\leavevmode\Pg{97}Les expressions des rayons de courbure et de torsion, $R$ et $r$, se calculent facilement, sans qu'il soit besoin d'employer les valeurs des coordonnées, et comme conséquence immédiate des équations différentielles
\begin{align*}
  y'z'' - y''z' &= \alpha x' + \beta y,\\
  z'x'' - z''x' &= \alpha y' - \beta x,\\
  x'y'' - x''y' &= \alpha z' + \gamma.
\end{align*}

On trouve, en effet, après les réductions qui s'offrent d'elles-mêmes,
\begin{align*}
  \frac{1}{R^2} &= (\alpha x' + \beta y)^2 +
                   (\alpha y' - \beta x)^2 +
                   (\alpha z' + \gamma)^2       \\
  &= 2\beta(\zeta - \delta) + \gamma^2 - \alpha^2 =
     2\beta \left[a - \delta - (a - b) \sn^2 u \right] + \gamma^2 - \alpha^2,
\end{align*}
puis
\[
  \begin{vmatrix}
    x' & x'' & x''' \\
    y' & y'' & y''' \\
    z' & z'' & z'''
  \end{vmatrix}
  = \alpha\beta(\zeta-\delta)-\beta(\alpha\delta+\gamma)+\alpha(\gamma^2-\alpha^2),
\]
et, par conséquent,
\[
  \frac{1}{r} = \frac{\alpha\beta(\zeta-\delta)-\beta(\alpha\delta+\gamma)+\alpha(\gamma^2-\alpha^2)}
                {2\beta(\zeta-\delta)+\gamma^2-\alpha^2}.
\]
Cette expression du rayon de torsion conduit naturellement à envisager le cas particulier où elle devient indépendante de $\zeta$ et a la valeur constante $r=\frac{2}{\alpha}$. La condition à remplir à cet effet étant
\[
  2\beta(\alpha\delta+\gamma)-\alpha(\gamma^2-\alpha^2)=0,
\]
je remarque que, en remplaçant l'indéterminée $\zeta$ par $-\frac{\gamma}{\alpha}$, dans l'égalité
\[
  2\beta(\zeta-\delta)(1-\zeta^2)-(\gamma\zeta+\alpha)^2 =
    -2\beta(\zeta-a)(\zeta-b)(\zeta-c),
\]
le résultat peut s'écrire ainsi:
\[
  (\gamma^2-\alpha^2)\left[2\beta(\alpha\delta+\gamma)-\alpha(\gamma^2-\alpha^2)\right] =
    2\beta(\gamma+a\alpha)(\gamma+b\alpha)(\gamma+c\alpha),
\]
par où l'on voit que l'une des racines $a$, $b$, $c$ est alors égale à $-\frac{\gamma}{\alpha}$. Mais notre condition donne
\[
  \delta + \frac{\alpha^2-\gamma^2}{2\beta} = -\frac{\gamma}{\alpha};
\]
\Pg{98} ainsi l'on doit poser
\[
\delta + \frac{\alpha^2-\gamma^2}{2\beta} = a, b \text{ ou } c,
\]
et voici la conséquence remarquable qui résulte de là. Nous avons trouvé tout à l'heure
\[
\frac{1}{R^2}=2\beta\left[a-\delta-(a-b)\sn^2 u\right]+\gamma^2-\alpha^2,
\]
ou plutôt
\[
\frac{1}{R^2}=2\beta\left(a-\delta-\frac{\alpha^2-\gamma^2}{2\beta}\right)
  - 2\beta(a-b)\sn^2 u;
\]
or cette expression montre que le premier cas, où l'on suppose
\[
\delta + \frac{\alpha^2-\gamma^2}{2\beta} = a,
\]
doit être rejeté, comme conduisant à une valeur négative pour $R^2$. Mais les deux autres peuvent avoir lieu et donnent successivement, en employant la valeur du module $k^2=\frac{a-b}{a-c}$,
\begin{align*}
  \frac{1}{R^2} &= 2\beta(a-b)\cn^2u, \\
  \frac{1}{R^2} &= 2\beta(a-c)\dn^2u.
\end{align*}

Le rayon de courbure devient donc, comme les coordonnées elles-mêmes, une fonction uniforme de l'arc, en même temps que le rayon de torsion prend une valeur constante. Ces circonstances remarquables me semblent appeler l'attention sur la courbe qui les présente, mais ce serait trop m'étendre d'essayer d'en suivre les conséquences et je reviens à mon objet principal, en donnant une dernière remarque sur la formation des équations linéaires d'ordre quelconque dont les intégrales sont des fonctions doublement périodiques de seconde espèce, unipolaires\footnote{On doit à M. de Saint-Venant un travail important sur les flexions considérables des verges élastiques, que l'éminent géomètre a publié dans le \textit{Journal de Mathématiques} de M. Liouville (t.~IX, 1844), et auquel je dois renvoyer; je citerai aussi, sur la même question, un Mémoire récemment publié par M. Adolph Steen, sous le titre: \textit{Der elastike Kurve, og dens anvendelse i böjningstheorien}. Copenhague, 1879.}.

\setcounter{footnote}{0}\PaperStart{38}{§ XXXVII. Équations linéaires d'ordre n analogues à celle de Lamé}
\SectionHead{XXXVII.}
\leavevmode\Pg{99}Soit, comme au \S~\Go{\Here-31}{XXX} (p.~\Go{\Here-p-79}{79}),
\[
f(u)=\frac{H'(0)\Theta(u+\omega)}{H(u)\Theta(\omega)}\,
  e^{\left[\lambda-\frac{\Theta'\omega}{\Theta\omega}\right]u};
\]
désignons par $f_i(u)$ ce que devient cette fonction quand on y remplace les quantités $\omega$, $\lambda$ par $\omega_i$, $\lambda_i$, nommons enfin $\mu_i$ et $\mu'_i$ ses multiplicateurs. Si l'on pose
\[
y = C_1 f_1(u)+C_2 f_2(u)+\ldots+C_n f_n(u),
\]
l'équation différentielle linéaire d'ordre $n$, admettant cette expression analytique pour intégrale, se présente sous la forme suivante:
\[
\begin{vmatrix}
  y     & f_1(u)   & f_2(u)   & \ldots & f_n(u)   \\
  y'    & f'_1(u)  & f'_2(u)  & \ldots & f'_n(u)  \\
  \ldots & \ldots    & \ldots    & \ldots & \ldots    \\
  y^n   & f^n_1(u) & f^n_2(u) & \ldots & f^n_n(u)
\end{vmatrix} = 0.
\]

D'après cela, j'observe que, le déterminant étant mis sous la forme
\[
\Phi_0(u)y^n+\Phi_1(u)y^{n-1}+\ldots+\Phi_n(u)y,
\]
les coefficients $\Phi_i(u)$ sont des fonctions de seconde espèce, aux multiplicateurs $\mu_1\mu_2\ldots\mu_n$, $\mu'_1\mu'_2\ldots\mu'_n$, ayant le pôle $u = 0$, avec l'\Example{48}ordre de multiplicité $n + 1$, sauf le premier $\Phi_0(u)$, où l'ordre de multiplicité est $n$. C'est ce que l'on voit immédiatement en retranchant la seconde colonne du déterminant de celles qui suivent, attendu que les différences $f_2(u)-f_1(u)$, $f_3(u)-f_1(u)$, \ldots, ainsi que leurs dérivées, ne sont plus infinies pour $u = 0$. Nous pouvons donc poser, comme je l'ai fait voir ailleurs (\textit{Sur l'intégration de l'équation différentielle de Lamé}, dans le \textit{Journal de M.~Borchardt}, t.~LXXXIX, p.~10),
\[
\Phi_0(u)=\frac{G_0H(u-a_1)H(u-a_2)\ldots H(u-a_n)e^{g_0u}}{H^n(u)},
\]
les quantités $G_0$, $g_0$, $a_i$ étant des constantes, puis d'une manière semblable, pour les coefficients suivants:
\[
\Phi_i(u)=\frac{G_iH(u-a^i_1)H(u-a^i_2)\ldots H(u-a^i_{n+1})e^{g_iu}}{H^{n+1}(u)}.
\]
Il en résulte qu'en décomposant en éléments simples les quotients $\frac{\Phi_i(u)}{\Phi_0(u)}$, \Pg{100} qui sont des fonctions doublement périodiques de première espèce, on aura
\begin{multline*}
\frac{\Phi_i(u)}{\Phi_0(u)} = \text{const.} +
\frac{A_1 H'(u-a_1) }{ H(u-a_1) } \\ {}+
\frac{A_2 H'(u-a_2) }{ H(u-a_2) } + \ldots +
\frac{A_n H'(u-a_n) }{ H(u-a_n) } +
\frac{A_0 H'(u    ) }{ H(u    ) } ,
\end{multline*}
avec la condition
\[
  A_0 = -(A_1 + A_2 + \ldots + A_n).
\]
C'est donc la généralisation du résultat trouvé au \S~\Go{\Here-22}{XXI} (p.~\Go{\Here-p-106}{106})\Sic{99} pour les équations du second ordre, et il est clair qu'on peut encore écrire
\[
\frac{\Phi_i(u)}{\Phi_0(a)}\Sic{100} = \text{const.} +
\frac{A_1 \sn a_1 }{\sn u \sn(u-a_1) } +
\frac{A_2 \sn a_2 }{\sn u \sn(u-a_2) } + \ldots +
\frac{A_n \sn a_n }{\sn u \sn(u-a_n) } .
\]

La détermination des constantes $A_1$, $A_2$, \ldots, qui entrent dans ces expressions des coefficients de l'équation linéaire, par la condition que les solutions soient des fonctions uniformes, est une question difficile et importante, que je n'ai pas abordée au delà du cas le plus simple de $n = 2$; je me borne à donner la forme analytique générale de ces coefficients et à observer que, chacune des fonctions $f_i(u)$ contenant deux arbitraires, l'équation différentielle en renferme en tout $2n$. Les remarques que j'ai à présenter ont un autre objet, comme on va le voir. Je me suis attaché à cette circonstance que présente l'équation de Lamé, $y'' = (2k^2 \sn^2 u + h)y$, de ne contenir aucun point à apparence singulière; elle m'a paru donner l'indication d'un type spécial, à distinguer et à caractériser, de manière qu'on ait ses analogues, si je puis dire, pour un ordre quelconque. Introduisons donc la condition $\Phi_0(u)=\textrm{const.}$ pour amener la disparition des points à apparence singulière $u=a_1, a_2, \ldots, a_n$, et posons, à cet effet, les $n + 1$ conditions
\[
  a_1=0, \quad a_2=0, \quad \ldots, \quad a_n=0, \quad g_0=0.
\]

J'observerai, en premier lieu, que, dans ce type particulier d'équations, le nombre des arbitraires se trouve réduit à $2n-(n+1)$, c'est-à-dire à $n-1$. Je remarque ensuite que, les fonctions $\Phi_i(u)$ ayant toutes les mêmes multiplicateurs, ces multiplicateurs seront nécessairement l'unité, puisque l'une d'elles, $\Phi_0(u)$, est une constante. C'est dire qu'elles deviennent des fonctions doublement périodiques de première espèce, ayant pour pôle unique $u=0$, avec l'ordre de multiplicité maximum $n+1$. Nous avons, par conséquent, l'expression
\[
  \Phi_i(u) = a + b\, \frac{1}{\sn^2 u} + c\, D_u \frac{1}{\sn^2 u}
    + \ldots + h\, D^{n-1}_u \frac{1}{\sn^2 u},
\]
que la considération suivante va nous permettre encore de simplifier.

\leavevmode\Pg{101}Et, d'abord, il résulte des expressions de $\Phi_0(u)$ et $\Phi_1(u)$, sous forme de déterminants, qu'on a, en général,
\[
\Phi_1(u) = -D_u\Phi_0(u).
\]
La condition $\Phi_0(u) = \textrm{const.}$ donne donc
\[
\Phi_1(u) = 0,
\]
et l'on voit que l'équation d'ordre $n$, analogue à celle de Lamé, a la forme
\[
y^n + \Phi_2(u)y^{n-2} + \ldots + \Phi_n(u)y = 0.
\]

Je ferai maintenant un nouveau pas en appliquant l'un des beaux théorèmes donnés par M.~Fuchs, à savoir que le point singulier effectif $u = 0$ doit être, dans le coefficient $\Phi_i(u)$, un pôle dont l'ordre de multiplicité ne dépasse pas $i$, pour que l'intégrale de l'équation différentielle soit une fonction uniforme de la variable. On a, en conséquence, les expressions suivantes des coefficients, en remplaçant $u$ par $u + iK'$, afin de nous rapprocher autant que possible de l'équation de Lamé:
\begin{align*}
  \Phi_2(u) &= \alpha_0 + \alpha_1 \sn^2 u, \\
  \Phi_3(u) &= \beta_0 + \beta_1 \sn^2 u + \beta_2 D_u \sn^2 u, \\
  \Phi_4(u) &= \gamma_0 + \gamma_1 \sn^2 u + \gamma_2 D_u \sn^2 u +
    \gamma_3 D^2_u \sn^2 u,\\
\dotfillalign
\end{align*}

La question de déterminer les constantes $\alpha_0$, $\alpha_1$, \ldots, de manière à réaliser complètement la condition que l'intégrale soit une fonction uniforme, offre, comme on le voit, beaucoup d'intérêt. Elle a fait le sujet des recherches d'un jeune géomètre du talent le plus distingué, M.~Mittag-Leffler, professeur à l'Université d'Helsingfors, et je vais exposer les résultats auxquels il est parvenu.

\setcounter{footnote}{0}\PaperStart{39}{§ XXXVIII. Équations du troisième et du quatrième ordre (Picard, Mittag-Leffler)}
\SectionHead{XXXVIII.}
Considérons en premier lieu les équations du troisième ordre, que nous savons devoir contenir deux constantes arbitraires. Elles présentent deux types distincts, et l'un d'eux, découvert antérieurement par M.~Picard, a offert le premier et mémorable exemple de l'intégration au moyen des fonctions elliptiques d'une équation différentielle d'ordre supérieur au \Pg{102} second\footnote{\textit{Sur une classe d'équations différentielles} (\textit{Comptes rendus}, t.~XC, p.~128).}. C'est l'équation
\[
y''' + \left(\alpha - 6 k^2 \sn^2 u \right) y' + \beta y = 0,
\]
à laquelle on satisfait de la manière suivante.

Soit
\[
y = \frac{H(u + \omega)}{\Theta(u)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u},
\]
et posons, comme au \S~\Go{\Here-6}{V} (p.~\Go{\Here-p-13}{13})
\begin{alignat*}{2}
&\Omega   &&= k^2 \sn^2 \omega - \dfrac{1 + k^2}{3},  \\
&\Omega_1 &&= k^2 \sn \omega \cn \omega \dn \omega, \\
&\Omega_2 &&= k^2 \sn^4 \omega\Sic{101} - \frac{2(k^2 + k^4)}{3} \sn^2 \omega - \frac{ 7 - 22k^2 + 7k^4 }{45}, \\
\dotfillalignat,
\end{alignat*}
de sorte que l'on ait, pour $u = iK' + \varepsilon$,
\[
y = Ce^{\lambda \varepsilon} \left( \frac{1}{\varepsilon}
    - \frac{1}{2} \Omega   \varepsilon
    - \frac{1}{3} \Omega_1 \varepsilon^2
    - \frac{1}{8} \Omega_2 \varepsilon^3 - \ldots \right),
\]
$C$ désignant un facteur constant. Les quantités $\omega$ et $\lambda$ se déterminent au moyen des relations
\begin{align*}
3(\lambda^2 - \Omega) + \alpha - 2(1 + k^2)     &= 0,  \\
2\lambda^3 - 6\lambda\Omega - 4\Omega_1 - \beta &= 0,
\end{align*}
et il a été démontré par M.~Picard qu'elles admettent trois systèmes de solutions, d'où se tirent trois intégrales particulières et par conséquent l'intégrale complète de l'équation considérée.

Le second type qu'il faut joindre au précédent pour avoir, dans le troisième ordre, toutes les équations analogues à celle de Lamé, est
\[
y''' + (\alpha - 3k^2 \sn^2 u)y' +
  (\beta + \gamma k^2 \sn^2 u - 3k^2 \sn u \cn u \dn u) y = 0,
\]
avec la condition
\[
3(\alpha - 1 - k^2) + \gamma^2 = 0.
\]
Il présente cette circonstance bien remarquable que, dans les trois intégrales particulières, la constante $\lambda$ a la même valeur, à savoir: $\lambda = -\frac{\gamma}{3}$. \Pg{103} Cela étant, $\omega$ s'obtient par la relation
\[
2\lambda^3-\lambda(3\Omega-1-k^2)-\Omega_1-\beta = 0.
\]

En passant maintenant au quatrième ordre, on obtient quatre équations A, B, C, D avec trois constantes arbitraires, et pour chacune d'elles les constantes $\omega$ et $\lambda$ se déterminent ainsi que je vais l'indiquer.

\begin{gather*}
\text{A.} \\
y^{\textsc{IV}} + (\alpha-12k^2 \sn^2 u)y'' + \beta y' + (\gamma+\delta k^2\sn^2 u)y = 0,
\end{gather*}
avec la condition
\[
2\alpha - 8(1+k^2)+\delta = 0.
\]
Les relations entre $\omega$ et $\lambda$ sont
\begin{gather*}
4\lambda^3-\lambda(12\Omega+\delta)-8\Omega_1+\beta = 0, \\
\begin{split}
18\lambda^4-3\lambda^2(36\Omega + \gamma\Sic{102})-144\lambda\Omega_1-54\Omega_2-3\delta\Omega\Sic{103} \\
{}-6\gamma-2\delta(1+k^2)+16(1-k^2+k^4) &= 0.
\end{split}
\end{gather*}

\begin{gather*}
\text{B.} \\
\begin{split}
y^{\textsc{IV}}+(\alpha-8 k^2 \sn^2 u)y''
   &+ (\beta  + \gamma      k^2 \sn^2 u - 8      k^2 \sn u \cn u \dn u)y'  \\
   &+ (\delta + \varepsilon k^2 \sn^2 u - \gamma k^2 \sn u \cn u \dn u)y  = 0,
\end{split}
\end{gather*}
sous les conditions
\[
4\varepsilon=\gamma^2, \qquad \gamma^3+8\gamma(\alpha-2-2k^2)+16\beta = 0.
\]
On a ensuite
\begin{gather*}
48(\lambda^2-\Omega)+12\lambda\gamma+24\alpha+3\gamma^2-64(1+k^2)=0, \\
\begin{split}
120\lambda^4 - 720\lambda^2\Omega - 960\lambda\Omega_1 - 360\Omega_2
       - 60(\lambda^3 - 3\lambda\Omega - 2\Omega_1) \gamma \\
  {} -15(\lambda^2-\Omega)\gamma^2-120\delta-10(1+k^2)\gamma^2+64(1-k^2+k^4)&=0.
\end{split}
\end{gather*}

\begin{gather*}
\text{C.} \\
y^{\textsc{IV}} + (\alpha-6k^2 \sn^2 u) y''+(\beta-12 k^2 \sn u \cn u \dn u)y'+(\gamma+\delta k^2 \sn^2 u)y = 0,
\end{gather*}
avec la relation
\[
12\gamma-\delta^2-2\delta [ \alpha-4(1+k^2) ] = 0.
\]
Les équations en $\omega$ et $\lambda$ sont
\begin{align*}
6(\lambda^2-\Omega) + 2\alpha + \delta - 4(1+k^2)        &=0, \\
2\lambda^3 - \lambda(6\Omega+\delta\Sic{104}) - 4\Omega_1 - \beta &=0.
\end{align*}

\Pg{104}
\begin{gather*}
\text{D.} \\
\begin{split}
  y^{\textsc{IV}} + (\alpha - 4k^2 \sn^2 u)y'' +
    (\beta + \gamma k^2 \sn^2 u - 8k^2 \sn u \cn u \dn u) y' &\\
{} + (\delta + \varepsilon k^2 \sn^2 u - 8k^4 \sn ^4 u +
    \gamma k^2 \sn u \cn u \dn u) y &= 0.
\end{split}
\end{gather*}
On a entre les constantes les deux conditions
\begin{align*}
8\alpha - 32(1 + k^2) + 4\varepsilon + \gamma ^2 &= 0, \\
4\beta + \gamma \left[ \varepsilon - 4(1 + k^2 ) \right] &= 0.
\end{align*}

Ce dernier cas présente un second exemple de la circonstance remarquable qui s'est offerte dans l'une des équations du troisième ordre, la quantité $\lambda$ ayant dans toutes les intégrales particulières la même valeur, à savoir $\lambda = -\frac{\gamma}{4}$. L'équation en $\omega$ est ensuite
\begin{align*}
  90\lambda^4 - 15(\lambda^2 - \Omega) \left[3\varepsilon - 8(1+k^2)\Sic{105} \right]
    -360\lambda^2\Omega - 360\lambda\Omega_1 &\\
{} -90\Omega_2 - 90\delta - 30\varepsilon(1+k^2) +
    16(11 + 4k^2 + 11k^4) &= 0.
\end{align*}

\setcounter{footnote}{0}\PaperStart{40}{§ XXXIX. Équation de Lamé pour n=2}
\SectionHead{XXXIX.}
Les recherches dont je viens d'énoncer succinctement les premiers résultats ont été étendues par M.~Mittag-Leffler aux équations linéaires d'ordre quelconque, dans un travail qui paraîtra prochainement. Il sera ainsi établi que la théorie des fonctions elliptiques conduit aux premiers types généraux, après celui des équations à coefficients constants, dont la solution est connue sous forme explicite. L'équation de Lamé
\[
D_x^2 y = \left[ n(n+1)k^2 \sn^2 x + h \right]y,
\]
ayant été l'origine et le point de départ de ces recherches, doit d'autant plus appeler notre attention, et j'y reviens pour aborder un second cas, celui de $n=2$, en me proposant d'en faire l'application à la théorie du pendule. Je traiterai ce cas par une méthode spéciale que j'expose avant d'arriver au cas général où le nombre $n$ est quelconque, afin de réunir divers points de vue sous lesquels peut être traitée la même question. Reprenons à cet effet l'équation considérée au \S~\Go{\Here-31}{XXX} (p.~\Go{\Here-p-79}{79}) et dont nous avons obtenu la solution complète, à savoir:
\begin{align*}
  D_u^2 y &- \left[ \frac{\sn a}{\sn u \sn(u-a)} +
         \frac{\sn b}{\sn u \sn(u-b)} \right] D_u y \\
    &+ \left[ \frac{A\sn a}{\sn u \sn(u-a)} +
         \frac{B\sn b}{\sn u \sn(u-b)} +
         \frac{1}{\sn^2(a-b)} - C^2 \right] y = 0.
\end{align*}

\leavevmode\Pg{105}Soit $u = x + iK'$, et changeons aussi $a$ et $b$ en $a + iK'$ et $b + iK'$, de sorte que les constantes $A$ et $B$ deviennent
\begin{align*}
A &= \frac{\sn a}{\sn b \sn(a - b)} + C, \\
B &= \frac{\sn b}{\sn a \sn(b - a)} - C.
\end{align*}
L'équation prendra la forme suivante:
\[
\begin{split}
D^2_x y &- \left[ \frac{  \sn x}{\sn a \sn(x-a)}
                 + \frac{  \sn x}{\sn b \sn(x-b)} \right] D_x y \\
        &+ \left[ \frac{A \sn x}{\sn a \sn(x-a)}
                 + \frac{B \sn x}{\sn b \sn(x-b)}
                 + \frac{1}{\sn^2 (a-b)} - C^2 \right] y = 0,
\end{split}
\]
et aura pour solution la fonction de seconde espèce
\[
y = \frac{H(x + \omega)}{\Theta(x)}\,
  e^{ \left[\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x},
\]
les quantités $\omega$ et $\lambda$ étant déterminées maintenant par les conditions
\begin{align*}
\lambda - C &= \frac{\sn a}{\sn b \sn(a-b)}
  - \frac{\cn a \dn a}{\sn a} + \frac{\sn \omega}{\sn a \sn (a+\omega)}, \\
\lambda + C &= \frac{\sn b}{\sn a \sn(b-a)}
  - \frac{\cn b \dn b}{\sn b} + \frac{\sn \omega}{\sn b \sn (b+\omega)}.
\end{align*}

Cela posé, considérons le cas où $b =-a$; on trouve aisément, en chassant le dénominateur $\sn^2 x - \sn^2 a$, l'équation
\begin{multline*}
(\sn^2 x - \sn^2 a) D^2_x y - 2\sn x \cn x \dn x\, D_x y \\
   + \left[ \frac{2A \cn a \dn a}{\sn a} \sn^2 x
           + \left( \frac{1}{\sn^2 2a} - C^2 \right) (\sn^2 x - \sn^2 a)
   \right] y = 0.
\end{multline*}

Particularisons encore davantage et, observant qu'on a
\[
A = -\frac{1}{\sn 2a} + C,
\]
faisons disparaître le terme en $\sn^2 x$ dans le coefficient de $y$, en posant
\[
\frac{2 \cn a \dn a}{\sn a} = \frac{1}{\sn 2a} + C.
\]
Ce coefficient se réduisant à une constante, l'équation précédente devient
\begin{multline*}
(\sn^2 x - \sn^2 a) D^2_x y - 2 \sn x \cn x \dn x\, D_x y \\
  + 2\left[3 k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1 \right] y = 0.
\end{multline*}

\leavevmode\Pg{106}Soit donc, pour un moment,
\[
\Phi(x) = \sn^2 x - \sn^2 a;
\]
on voit qu'on peut l'écrire ainsi:
\[
\Phi(x) D^2_x y - \Phi'(x) D_x y + \Phi''(a) y = 0,
\]
et l'on en conclut, par la différentiation,
\[
\Phi(x) D^3_x y - \left[ \Phi''(x) - \Phi''(a) \right] D_x y = 0.
\]

Ce résultat remarquable donne, en remplaçant $D_x y$ par $z$,
\[
D^2_x z = \left[ \frac{ \Phi''(x) - \Phi''(a) }{ \Phi(x) } \right] z
  = \left( 6k^2 \sn^2 x + 6k^2 \sn^2 a - 4 - 4k^2\right) z \colon
\]
c'est précisément l'équation de Lamé dans le cas de $n = 2$, la constante qui y figure étant $h = 6k^2 \sn^2 a - 4 - 4k^2$. Nous n'avons donc plus, pour parvenir à notre but, qu'à former l'intégrale de l'équation en $y$, c'est-à-dire à déterminer les quantités $\omega$ et $\lambda$ au moyen des équations rappelées plus haut. Introduisons, à cet effet, les conditions
\[
b = -a,\qquad
C = \frac{2 \cn a \dn a}{\sn a} - \frac{1}{\sn 2a};
\]
on en tirera successivement, en les retranchant et les ajoutant,
\begin{align*}
\frac{\sn^2 \omega}{\sn^2 a- \sn^2 \omega} &= \frac{\sn^2 a \left(2k^2 \sn^2 a - 1 - k^2 \right)}{\cn^2 a \dn^2 a}, \\
\lambda &= \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}.
\end{align*}
De là nous concluons d'abord, pour $\omega$, les expressions suivantes:
\begin{align*}
\sn^2 \omega &=\phantom{-}\frac{\sn^4 a \left(2k^2 \sn^2 a - 1 - k^2 \right)}{
    3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1}, \\
\cn^2 \omega &= -         \frac{\cn^4 a \left(2k^2 \sn^2 a - 1\right)}{
    3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1}, \\
\dn^2 \omega &= -         \frac{\dn^4 a \left(2\sn^2 a - 1\right)}{
    3 k^2 \sn^4 a - 2(1+k^2)\sn^2 a + 1}.
\end{align*}
On a ensuite
\[
\lambda^2 = \frac{\sn^2 \omega \cn^2 \omega \dn^2 \omega}{ (\sn^2 a - \sn^2 \omega)^2 }
   = \frac{ (2 k^2 \sn^2 a - 1 - k^2)(2 k^2 \sn^2 a - 1)(2 \sn^2 a - 1) }
          { 3k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1},
\]
et l'on voit que les constantes $\sn^2 \omega$ et $\lambda^2$ sont des fonctions rationnelles de $\sn^2 a$ ou de $h$. Nous remarquerons en même temps que, $\sn \omega$ et, par conséquent, $\omega$ ayant deux déterminations égales et de signes contraires, \Pg{107} le signe de $\lambda$ est donné par celui de $\omega$, en vertu de la relation $\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}$. Aucune ambiguïté ne s'offre donc dans la formule
\[
y = C \frac{H(x + \omega)}{\Theta(x)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }
  + C'\frac{H(x - \omega)}{\Theta(x)}
    e^{-\left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x },
\]
et l'on en conclut, pour l'intégrale de l'équation de Lamé
\[
D^2_x y = \left(6k^2 \sn^2 x + 6k^2 \sn^2 a - 4 - 4k^2 \right) y,
\]
l'expression
\[
y = C D_x \frac{H(x+\omega)}{\Theta(x)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x } +
    C'D_x \frac{H(x-\omega)}{\Theta(x)}
    e^{-\left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }.
\]
Voici les remarques auxquelles elle donne lieu.

\setcounter{footnote}{0}\PaperStart{41}{§ XL. Les cas où λ est nul ou infini, pour n=2}
\SectionHead{XL.}
Nous allons supposer nulle ou infinie la quantité $\lambda$, en nous proposant d'étudier les circonstances qu'offre alors la solution de l'équation différentielle.

Et d'abord, on voit, par l'expression de $\lambda^2$, que le premier cas a lieu en posant les conditions
\begin{align*}
2 k^2 \sn^2 a - 1 - k^2 &= 0, \\
      2 k^2 \sn^2 a - 1 &= 0, \\
          2 \sn^2 a - 1 &= 0,
\end{align*}
qui donnent successivement $\sn \omega = 0$, $\cn \omega = 0$, $\dn \omega = 0$. Les valeurs de $\omega$ qui en résultent, à savoir, $\omega = 0$, $\omega = K$, $\omega = K + iK'$, conduisent aux solutions considérées par Lamé, qui sont des fonctions doublement périodiques de la variable, avec la périodicité caractéristique de $\sn x$, $\cn x$, $\dn x$. Nous avons, en effet, pour $\omega = 0$ et $\omega = K$: $y = D_x \sn x$, $y = D_x \cn x$. Il suffit ensuite d'employer les relations
\begin{align*}
H(x + K + iK') &= \Theta_1(x) e^{ -\frac{i\pi}{4K}(2x + iK') }, \\
\frac{ \Theta'(K + iK') }{ \Theta(K + iK') } &= - \frac{i\pi}{2K},
\end{align*}
pour conclure de la valeur $\omega = K + iK'$ l'expression $y = D_x \dn x$.

\leavevmode\Pg{108}Supposons maintenant $\lambda$ infini, et soit à cet effet
\[
3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1 = 0;
\]
en désignant une solution de cette équation par $a = \alpha$, je ferai $a = \alpha + \eta$, $\omega = iK' + \varepsilon$, les quantités $\eta$ et $\varepsilon$ étant infiniment petites. D'après la relation
\[
\sn^2 \omega = \frac{ \sn^4 a \left(2k^2 \sn^2 a - 1 - k^2 \right) }{
  3 k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1},
\]
on voit d'abord qu'on aura, en développant en série,
\[
\varepsilon^2 = p\eta + q\eta^2 + \ldots,
\]
$p$, $q$ étant des constantes. Cela étant, nous développerons aussi $\lambda$ suivant les puissances croissantes de $\varepsilon$, au moyen de l'expression
\[
\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}
  = \frac{\cn \varepsilon \dn \varepsilon}{\sn \varepsilon}\,
    \frac{1}{1 - k^2 \sn^2 (\alpha + \eta) \sn^2 \varepsilon}.
\]

Or, ayant
\begin{align*}
\frac{\cn \varepsilon \dn \varepsilon}{\sn \varepsilon}
  &= \frac{1}{\varepsilon} - \frac{1+k^2}{3}\varepsilon + \ldots,\\
\frac{1}{1 - k^2 \sn^2 (\alpha + \eta) \sn^2 \varepsilon}
  &= 1 + k^2 \sn^2 \alpha \cntrdot \varepsilon^2 + \ldots,
\end{align*}
on en conclut
\[
\lambda = \frac{1}{\varepsilon}
    \left( +k^2 \sn^2 \alpha - \frac{1+k^2}{3} \right)\Sic{106} \varepsilon + \ldots.
\]

Employons maintenant l'équation
\[
\frac{\Theta'(iK' + \varepsilon)}{\Theta (iK' + \varepsilon)}
  = \frac{H'(\varepsilon)}{H (\varepsilon)} - \frac{i\pi}{2K}
  = \frac{1}{\varepsilon} - \frac{i\pi}{2K}
    + \left( \frac{J}{K} - \frac{1+k^2}{3} \right) \varepsilon + \ldots,
\]
nous obtenons cette expression, qui est finie, pour $\varepsilon = 0$, à savoir
\[
\lambda - \frac{\Theta'(iK' + \varepsilon)}{\Theta(iK' + \varepsilon)}
  = \frac{i\pi}{2K} + \left( k^2 \sn^2 \alpha - \frac{J}{K} \right) \varepsilon + \ldots.
\]

Enfin, je remplace, dans la solution de l'équation différentielle, la quantité $H(x + iK + \varepsilon)\Sic{107}$ par
\[
i\Theta(x + \varepsilon) e^{ -\frac{i\pi}{4K} (2x + 2\varepsilon + iK')};
\]
il viendra ainsi
\[
\frac{H(x + \omega)}{\Theta(x)} \,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }
= ie^{ \frac{\pi K'}{4K} } \,\frac{\Theta(x + \varepsilon)\,
  e^{g\varepsilon} }{\Theta(x)},
\]
\Pg{109} en faisant, pour abréger,
\[
g = -\frac{i\pi}{2K} + \left( k^2 \sn^2 \alpha - \frac{J}{K} \right) x.
\]

Or, en développant suivant les puissances de $\varepsilon$, on obtient, si l'on se borne aux deux premiers termes,
\[
\frac{\Theta(x + \varepsilon) e^{g\varepsilon}}{\Theta(x)}
   = 1 + \left[ \frac{\Theta'(x)}{\Theta(x)} + g \right] \varepsilon\,;
\]
il suffira donc de remplacer la constante arbitraire $C$ par $\frac{C}{\varepsilon}$, pour avoir la limite cherchée, lorsqu'on pose $\varepsilon = 0$. Nous trouvons ainsi
\[
\frac{1}{\varepsilon} D_x \left[ \frac{\Theta(x+\varepsilon) e^{g\varepsilon}}{\Theta(x)} \right]
   = D_x \left[ \frac{\Theta'(x)}{\Theta(x)} + g \right]
   = k^2 (\sn^2 \alpha - \sn^2 x),
\]
où la constante $\sn^2 \alpha$ est déterminée par l'équation
\[
3 k^2 \sn^4 \alpha - 2(1+k^2) \sn^2 \alpha + 1 = 0.
\]

Ces deux solutions de l'équation différentielle, réunies à celles qui ont été obtenues précédemment, complètent l'ensemble des cinq solutions de Lamé, qui sont des fonctions doublement périodiques, ces deux dernières ayant, comme on voit, la périodicité de $\sn^2 x$.

\setcounter{footnote}{0}\PaperStart{42}{§ XLI. Pendule sphérique: réduction à l'équation de Lamé pour n=2}
\SectionHead{XLI.}
La théorie du pendule conique ou du mouvement d'un \Example{54}point pesant sur une sphère conduit à une application immédiate de l'équation qui vient de nous occuper. C'est M.~Tissot qui a le premier traité cette question importante, par une analyse semblable à celle de Jacobi dans le problème de la rotation, et donné explicitement, en fonction du temps, les coordonnées du point mobile (\textit{Thèse de Mécanique}, \textit{Journal de M.~Liouville}, t.~XVII, p.~88). En suivant une autre marche, nous trouvons une autre forme analytique de la solution que j'ai indiquée, sans démonstration, dans une Lettre adressée à M. H.~Gyldén et publiée dans le \textit{Journal de Borchardt}, t.~85, p.~246. Ces résultats s'établissent de la manière suivante.

Soient $x$, $y$, $z$ les coordonnées rectangulaires d'un point pesant, assujetti à rester sur une sphère de rayon égal à l'unité; les équations du mouvement, \Pg{110} si l'on désigne par $g$ la pesanteur et $N$ la force accélératrice, seront\footnote{\textit{Traité de Mécanique} de Poisson, t.~I, p.~386.}
\begin{align*}
\frac{d^2x}{dt^2} + Nx &= 0,\\
\frac{d^2y}{dt^2} + Ny &= 0,\\
\frac{d^2z}{dt^2} + Nz &= g,
\end{align*}
\[
x^2 + y^2 + z^2 = 1.
\]
Elles donnent d'abord, comme on sait, en désignant par $c$ et $l$ des constantes:
\begin{gather*}
\left( \frac{dx}{dt} \right)^2 +
\left( \frac{dy}{dt} \right)^2 +
\left( \frac{dz}{dt} \right)^2 = 2g(z + c), \\
y \frac{dx}{dt} - x \frac{dy}{dt} = l.
\end{gather*}
Cela étant, j'emploie la combinaison suivante:
\[
(x + iy) \left( \frac{dx}{dt} - i\frac{dy}{dt} \right)
   = x\frac{dx}{dt} + y\frac{dy}{dt} + i\left( y\frac{dx}{dt} - x\frac{dy}{dt}\right)
   = -z \frac{dz}{dt} + il,
\]
et je remarque que le carré du module du premier membre,
\[
(x^2 + y^2) \left[ \left( \frac{dx}{dt} \right)^2
                  + \left( \frac{dy}{dt} \right)^2 \right],
\]
s'exprime par
\[
(1 - z^2) \left[ 2g(z+c) - \left( \frac{dz}{dt} \right)^2 \right],
\]
de sorte qu'on obtient, en l'égalant au carré du module du second membre,
\[
(1-z^2) \left[ 2g (z+c) - \left( \frac{dz}{dt} \right)^2 \right]
  = z^2 \left( \frac{dz}{dt} \right)^2 + l^2,
\]
ou bien
\[
\left( \frac{dz}{dt} \right)^2 = 2g(z+c)(1-z^2) - l^2.
\]
La variable $z$ étant déterminée par cette relation, une première méthode pour obtenir les deux autres coordonnées consiste à diviser membre à \Pg{111} membre les équations
\begin{gather*}
(x + iy)\left( \frac{dx}{dt} - i\frac{dy}{dt} \right)
= -z \frac{dz}{dt} + il,  \\
x^2 + y^2 = 1 - z^2.
\end{gather*}

On obtient facilement ainsi les expressions qui conduisent aux résultats de M. Tissot, à savoir:
\[
x - iy = e^{\textstyle-\int \frac{z \,dz - il \,dt}{1 - z^2}},
\]
puis, en changeant $i$ en $-i$,
\[
x + iy = e^{\textstyle-\int \frac{z \,dz + il \,dt}{1 - z^2}}.
\]
Mais j'opérerai différemment; je déduis d'abord des équations différentielles, et les ajoutant\Sic{108} après les avoir multipliées respectivement par $x$, $y$, $z$,
\[
x\frac{d^2x}{dt^2} + y\frac{d^2y}{dt^2} + z\frac{d^2z}{dt^2} + N = gz,
\]
puis de l'équation de la sphère, différentiée deux fois,
\[
x\frac{d^2x}{dt^2} + y\frac{d^2y}{dt^2} + z\frac{d^2z}{dt^2}
  = -\left( \frac{dx}{dt} \right)^2
    -\left( \frac{dy}{dt} \right)^2
    -\left( \frac{dz}{dt} \right)^2
  = -2g(z+c).
\]
Nous avons donc
\[
N = g(3z+2c),
\]
et, par conséquent,
\[
\frac{d^2(x+iy)}{dt^2} = -g(3z+2c)(x+iy);
\]
or on est ainsi amené à l'équation de Lamé, dans le cas de $n = 2$, comme nous allons le voir.

Formons pour cela l'expression de $z$, et soit à cet effet
\[
2g(z+c)(1-z^2) - l^2 = -2g(z-\alpha)(z-\beta)(z-\gamma),
\]
ce qui donne les relations suivantes:
\begin{align*}
\alpha + \beta + \gamma &= -c, \\
\alpha\beta + \beta\gamma + \gamma\alpha &= -1, \\
a\beta\gamma\Sic{109} &= c - \frac{l^2}{2g}.
\end{align*}

On sait que les racines $\alpha$, $\beta$, $\gamma$ sont nécessairement réelles, et qu'en les \Pg{112} rangeant par ordre décroissant de grandeur $\alpha$ sera positive, $\beta$ positive ou négative, et toutes deux moindres en valeur absolue que l'unité, tandis que $\gamma$ sera négative et supérieure à l'unité en valeur absolue. Soit donc
\begin{align*}
k^2 &= \frac{\alpha - \beta}{\alpha - \gamma}, \\
  u &= n(t - t_0), \\
  n &= \sqrt{ \frac{ g(\alpha - \gamma) }{2} },
\end{align*}
on aura
\[
z = \alpha - (\alpha - \beta) \sn^2 (u, k),
\]
$t_0$ étant une constante et le coefficient $n$ étant pris positivement. Introduisons maintenant la variable $u$ dans l'équation du second ordre, elle deviendra
\[
D_u^2(x+iy) = \frac{g}{n^2} \left[3(\alpha - \beta)\sn^2 u - 3\alpha + 2c\Sic{110} \right](x + iy)
\]
et, en simplifiant,
\[
D_u^2(x+iy) = \left( 6k^2\sn^2 u - 2\frac{\alpha - 2\beta - 2\gamma}{\alpha - \gamma} \right) (x+iy).
\]

C'est donc l'équation de Lamé dont nous avons donné la solution complète au moyen de deux fonctions doublement périodiques de seconde espèce à \Example{47}multiplicateurs réciproques. Or une seule de ces fonctions doit figurer dans l'expression de $x+iy$, comme le montre la formule obtenue tout à l'heure
\[
x + iy = e^{\textstyle -\int \frac{z \,dz + il \,dt}{1 + z^2\Sic{111}}};
\]
par conséquent, nous pouvons immédiatement écrire
\[
x + iy = CD_u \frac{H(u+\omega)}{\Theta(u)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u}
\]
ou, sous une autre forme, en modifiant la constante arbitraire,
\[
x + iy = AD_u \frac{H'(0) H(u + \omega)}{\Theta(\omega)\Theta(u)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u};
\]
maintenant il nous faut déterminer cette constante, ainsi que les quantités $\omega$ et $\lambda$.

\setcounter{footnote}{0}\PaperStart{43}{§ XLII. Détermination des constantes pour le pendule}
\SectionHead{XLII.}
\leavevmode\Pg{113}En posant la condition
\[
6k^2 \sn^2 a - 4 - 4k^2 = -2 \frac{\alpha - 2\beta - 2\gamma}{\alpha - \gamma},
\]
et employant l'expression du module $k^2 = \frac{\alpha-\beta}{\alpha-\gamma}$, on trouve d'abord
\[
\sn^2 a = \frac{\alpha}{\alpha-\beta}.
\]
De là se tirent ensuite, après quelques réductions faciles où l'on fera usage de la relation
\[
\alpha\beta + \beta\gamma + \gamma\alpha = -1,
\]
les formules suivantes:
\begin{align*}
\sn^2 \omega &= -\frac{\alpha^2 (\beta  + \gamma)}
                      {\alpha - \beta}, \\
\cn^2 \omega &= +\frac{\beta^2  (\alpha + \gamma)}
                      {\alpha - \beta}, \\
\dn^2 \omega &= +\frac{\gamma^2 (\alpha + \beta)}
                      {\alpha - \gamma},\\
\lambda^2 &= -\frac{(\alpha + \beta)(\beta + \gamma)(\gamma + \alpha)}
                   {\alpha - \gamma}.
\end{align*}

Cela étant, nous remarquerons en premier lieu que, d'après les limites entre lesquelles sont comprises les quantités $\alpha$, $\beta$, $\gamma$, on obtient pour $\sn^2 \omega$ et $\dn^2 \omega$ des valeurs positives, tandis que $\cn^2 \omega$ est négatif. Il en résulte que $\sn^2 \omega$ est plus grand que l'unité et moindre que $\frac{1}{k^2}$, de sorte qu'on doit supposer
\[
\omega = \pm K + i\upsilon,
\]
$\upsilon$ étant réel et donné par ces expressions
\begin{align*}
\sn^2(\upsilon, k')
&= \frac{\beta^2 (\gamma^2 - \alpha^2)}{\alpha^2(\gamma^2 - \beta^2)}, \\
\cn^2(\upsilon, k')
&= \frac{\gamma^2(\beta^2  - \alpha^2)}{\alpha^2(\beta^2 - \gamma^2)}, \\
\dn^2(\upsilon, k')
&= \frac{\beta - \alpha}{\alpha^2(\beta + \gamma)}.
\end{align*}

\leavevmode\Pg{114}J'observe ensuite qu'ayant $n^2 = \frac{g(\alpha - \gamma)}{2}$ nous pouvons écrire la valeur de $\lambda^2$ de cette manière:
\[
\lambda^2 = -\frac{g(\alpha + \beta)(\beta + \gamma)(\gamma + \alpha)}{2n^2},
\]
d'où l'on conclut facilement
\[
\lambda^2 = -\frac{l^2}{4n^2}.
\]
Les constantes $\omega$ et $\lambda$ se trouvent ainsi déterminées, mais seulement au signe près, et deux autres relations sont encore nécessaires pour lever toute ambiguïté. La première résulte d'abord de la condition qui a été donnée pour la solution générale de l'équation de Lamé, à savoir:
\[
\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega},
\]
et l'on en tire immédiatement
\[
\lambda = -\frac{(\alpha - \beta)\sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma}.
\]
Nous obtiendrons tout à l'heure la seconde comme conséquence de l'équation considérée plus haut:
\[
(x + iy)\left( \frac{dx}{dt} - i\frac{dy}{dt} \right) = -z\frac{dz}{dt} + il.
\]
Mais voici d'abord la détermination de la constante $A$ qui entre dans la formule
\[
x + iy = AD_u\frac{H'(0) H(u + \omega)}{\Theta(\omega) \Theta(u)}\,
         e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u }.
\]
Soit, pour abréger,
\[
F(u) = \frac{H'(0) H(u + \omega)}{\Theta(\omega)\Theta(u)}\,
       e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta'(\omega)}\Sic{112} \right] u }.
\]
Désignons par $F_1(u)$ ce que devient cette fonction lorsqu'on change $i$ en $-i$, et par $A_1$ la quantité conjuguée de $A$, de sorte qu'on ait
\begin{align*}
x + iy &= AF'(u),\\
x - iy &= A_1 F'_1(u),
\end{align*}
et, par conséquent,
\[
x^2 + y^2 = A A_1 F'(u) F'_1(u).
\]

\leavevmode\Pg{115}Nous supposerons $u=0$, ce qui donne $z=\alpha$, dans l'équation $x^2+y^2{+z^2=1}$; il viendra ainsi
\[
A A_1 F'(0) F'_1(0) = 1 - \alpha^2,
\]
ou encore, au moyen de la condition $\alpha\beta + \beta\gamma + \gamma d\Sic{113} = -1$,
\[
A A_1 F'(0) F'_1(0) = -(\alpha + \beta)(\alpha + \gamma).
\]

J'emploie maintenant, pour y faire $u = 0$, la relation
\[
\frac{F'(u)}{F(u)} = \frac{H'(u+\omega)}{H(u+\omega)}
    - \frac{\Theta'(u)}{\Theta(u)}
    - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda;
\]
on en tire d'abord
\[
\frac{F'(0)}{F(0)} = \frac{\cn \omega \dn \omega}{\sn \omega} + \lambda,
\]
puis, au moyen de la valeur donnée précédemment de $\lambda$,
\[
\frac{F'(0)}{F(0)} = \frac{\cn \omega \dn \omega}{\sn \omega}
 - \frac{\alpha - \beta}{\alpha\beta\gamma}\sn \omega \cn \omega \dn \omega
 = \frac{\cn \omega \dn \omega}{\sn \omega}
   \left( 1 - \frac{\alpha - \beta}{\alpha\beta\gamma}\sn^2 \omega \right)
\]
et enfin
\[
\frac{F'(0)}{F(0)} = -\frac{\cn \omega \dn \omega}{\beta \gamma \sn \omega},
\]
comme conséquence de la formule
\[
\sn^2 \omega = -\frac{\alpha^2 (\beta + \gamma)}{\alpha-\beta};
\]
mais l'expression de $F(u)$ donne immédiatement
\[
F(0) = \frac{H'(0) H(\omega)}{\Theta(0)\Theta(\omega)} = k\sn \omega,
\]
et nous en concluons l'expression cherchée, à savoir
\[
F'(0) = -\frac{k \cn \omega \dn \omega}{\beta\gamma}.
\]

Changeons enfin $i$ en $-i$; la constante $\omega = \pm K + i\upsilon$ deviendra
\[
\omega' = \pm K - i\upsilon;
\]
on a donc
\[
\sn \omega' = \sn \omega, \qquad
\cn \omega' \dn \omega' = -\cn \omega \dn \omega,
\]
et par suite
\[
F'(0) F'_1(0) = -\frac{k^2 \cn^2 \omega \dn^2 \omega}{\beta^2 \gamma^2}
              = -\frac{(\alpha + \beta)(\alpha + \gamma)}{(\alpha - \gamma)^2}.
\]

\leavevmode\Pg{116}De cette expression nous tirons
\begin{align*}
  A A_1          &= (\alpha - \gamma)^2, \\
\intertext{de sorte qu'on peut écrire}
  A &= (\alpha - \gamma) e^{i \varphi},
\end{align*}
$\varphi$ désignant un angle arbitraire.

Ce point établi, je reprends l'équation
\[
(x + iy)\left( \frac{dx}{dt} - i \frac{dy}{dt} \right) = -z \frac{dz}{dt} + il,
\]
qui devient, si l'on introduit, au lieu de $t$, la variable $u$,
\[
(x + iy)\left( \frac{dx}{du} - i\frac{dy}{du} \right) = -z\frac{dz}{du} + \frac{il}{n},
\]
et j'y fais $u = 0$. En remarquant qu'alors $\frac{dz}{du}$ s'évanouit, on trouve
\[
(\alpha - \gamma)^2 F'(0) F''_1(0) = \frac{il}{n},
\]
ce qui nous mène à chercher la valeur de $F''_1 (0)$. Pour cela, je déduis de la relation employée tout à l'heure
\[
\frac{F'(u)}{F(u)} = \frac{H'(u + \omega)}{H(u + \omega)}
    - \frac{\Theta'(u)}{\Theta(u)}
    - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda,
\]
la suivante:
\[
\frac{F''(u)}{F(u)} - \frac{F'^2(u)}{F^2(u)} = -\frac{1}{\sn^2(u+\omega)} + k^2\sn^2 u,
\]
et j'en tire d'abord
\[
\frac{F''(0)}{F(0)} = \frac{F'^2(0)}{F^2(0)} - \frac{1}{\sn^2 \omega}
   = \frac{\cn^2 \omega \dn^2 \omega}{\beta^2 \gamma^2 \sn^2 \omega} - \frac{1}{\sn^2 \omega},
\]
puis, après une réduction facile et au moyen de la valeur obtenue pour $F(0)$,
\[
F''(0) = -\frac{2k\sn \omega}{\alpha(\alpha - \gamma)}.
\]

Cette expression restant la même lorsqu'on change $i$ en $-i$, nous pouvons écrire
\[
F''_1(0) = -\frac{2k\sn \omega}{\alpha(\alpha - \gamma)},
\]
\Pg{117} et, comme on a déjà trouvé
\[
F'(0) = -\frac{k\cn \omega \dn \omega}{\beta \gamma},
\]
nous en concluons
\[
F'(0) F''_1(0) = \frac{2k^2\sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma(\alpha-\gamma)},
\]
et, en employant la valeur de $k^2$, l'équation suivante:
\[
(\alpha - \gamma)^2 F'(0) F''_1(0) = \frac{2(\alpha - \beta) \sn \omega \cn \omega \dn \omega}{\alpha \beta \gamma} = \frac{il}{n}.
\]

Si on se rapproche maintenant de la relation déjà donnée
\[
\lambda = -\frac{(\alpha - \beta)\sn \omega \cn \omega \dn \omega}{\alpha \beta \gamma},
\]
on trouve immédiatement
\[
\lambda = -\frac{il}{2n};
\]
c'est le résultat que j'ai principalement en vue d'obtenir, afin d'avoir la détermination précise de la constante $\lambda$, qui n'était encore connue qu'au signe près.

En dernier lieu, et à l'égard de $\omega$, on remarquera que la fonction $F(u)$ change seulement de signe ou se reproduit quand on met $\omega + 2K$ et $\omega + 2iK'$ à la place de $\omega$. Et comme on peut obtenir un tel changement de signe pour la valeur de $x+iy$, en remplaçant $\varphi$ par $\varphi + \pi$ dans l'argument du facteur constant $A$, il en résulte qu'il est permis de faire $\omega = K + i\upsilon$, au lieu de $\omega = \pm K + i\upsilon$, et de déterminer une valeur de $\upsilon$, comprise entre $-K'$ et $+K'$.

Or, de la relation
\[
\sn^2(\upsilon, k') = \frac{\beta^2 (\gamma^2 - \alpha^2)}{\alpha^2 (\gamma^2 - \beta^2)},
\]
se tirent deux valeurs égales et de signes contraires de cette quantité entre lesquelles il reste à choisir. C'est à quoi l'on parvient au moyen de la condition
\[
\frac{il}{2n} = \frac{(\alpha - \beta) \sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma},
\]
qui prend, si l'on y fait $\omega = K + i\upsilon$, la forme suivante,
\[
\frac{l}{2n}
= -\frac{(\alpha-\beta)k'^2 \sn(\upsilon, k)\Sic{114} \cn(\upsilon, k')}{
    \alpha\beta\gamma \dn^3(\upsilon, k')};
\]
\Pg{118} or, $\gamma$ étant négatif, on voit ainsi que $\upsilon$ aura le signe de $l$ ou un signe contraire, suivant que la racine moyenne $\beta$ sera positive ou négative. Dans le cas de $\beta = 0$, on a donc
\[
  \omega = K
\]
et, par suite,
\[
  F(u) = kD_u e^{\frac{ilu}{2n}} \cn u\Sic{115} \colon
\]
c'est un exemple de ces fonctions particulières de seconde espèce qui ont été considérées par M. Mittag-Leffler dans un article intitulé, \textit{Sur les fonctions doublement périodiques de seconde espèce} (\textit{Comptes rendus}, t.~XC, p.~177).

\setcounter{footnote}{0}\PaperStart{44}{§ XLIII. Condition pour que x et y se reproduisent au signe près}
\SectionHead{XLIII.}
Je terminerai par une remarque sur l'équation
\[
  \frac{il}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} = 0,
\]
qui exprime que les coordonnées $x$ et $y$ se reproduisent sauf le signe, lorsqu'on change $u$ en $u + 2K$. Soit $\omega = K + i\upsilon$ et posons
\[
  i\,\Pi(\upsilon) = \frac{il}{n} + \frac{\Theta'(K+i\upsilon)}{\Theta(K+i\upsilon)};
\]
cette fonction $\Pi(\upsilon)$, évidemment réelle, finie et continue pour toute valeur réelle de $\upsilon$, a pour dérivée l'expression
\[
  \Pi'(\upsilon) = \frac JK - k^2 \sn^2(K+i\upsilon),
\]
qui est toujours négative. On a, en effet,
\[
  J < k^2 K,
\]
comme conséquence des formules
\[
  K = \int_0^1 \frac{        dx}{\sqrt{(1-x^2)(1-k^2x^2)}},  \quad
  J = \int_0^1 \frac{k^2x^2\,dx}{\sqrt{(1-x^2)(1-k^2x^2)}},
\]
et l'on sait d'ailleurs que $\sn^2(K + i\upsilon)$ est supérieur à l'unité. La fonction $\Pi(\upsilon)$, étant décroissante, ne peut s'évanouir qu'une fois; or on a, en désignant par $a$ un nombre entier,
\[
  \frac{ \Theta'(K+2i aK') }{ \Theta(K+2i aK') } = -\frac{ia\pi}{K},
\]
\Pg{119} et par conséquent
\[
\Pi(0) = \frac{l}{n},\qquad \Pi(2aK')=\frac{l}{n}-\frac{a\pi}{K}.
\]
Nous établissons ainsi l'existence d'une racine, puisqu'on peut disposer de $a$ de manière que $\frac{l}{n} - \frac{a\pi}{K}$ soit de signe contraire à $\frac{l}{n}$. Mais c'est en déterminant les quantités $c$ et $l$ qu'il serait surtout important d'obtenir les cas où le mouvement du pendule est périodique, ces constantes représentant les éléments essentiels de la question. N'ayant pu surmonter les difficultés qui s'offrent alors, je me borne à donner de l'équation précédente une transformée où ces constantes se trouvent plus explicitement en évidence. Soit, à cet effet,
\[
R(z) = 2g(z+c)(1-z^2)-l^2;
\]
on aura, en premier lieu,
\[
K = \int_{\beta}^{\alpha} \frac{n\,dz}{\sqrt{R(z)}},\qquad
J = \int_{\beta}^{\alpha} \frac{n(\alpha-z)\,dz}{(\alpha-\gamma)\sqrt{R(z)}};
\]
on trouvera ensuite
\[
z=\alpha - (\alpha-\beta)\sn^2\omega = -\alpha\beta\gamma,
\]
d'où
\[
\omega=\int_{-\alpha\beta\gamma}^{\alpha} \frac{n\,dz}{\sqrt{R(z)}},
\qquad
\int_0^{\omega} k^2\sn^2 x\,dx =
\int_{-\alpha\beta\gamma}^{\alpha} \frac{n(\alpha-z)\,dz}{(\alpha-\gamma)\sqrt{R(z)}}.
\]
Enfin, en partageant l'intervalle compris entre les limites, en deux parties, l'une de $-\alpha\beta\gamma$ à $\beta$, et l'autre de $\beta$ à $\alpha$, l'équation se présentera, après une réduction facile, sous la forme suivante:
\[
\frac{2l}{g} \int_{\beta}^{\alpha} \frac{dz}{\sqrt{R(z)}} =
  \int_{\beta}^{\alpha} \frac{z\,dz}{\sqrt{R(z)}}
  \int_{-\alpha\beta\gamma}^{\beta} \frac{dz}{\sqrt{-R(z)}} -
  \int_{\beta}^{\alpha} \frac{dz}{\sqrt{R(z)}}
  \int_{-\alpha\beta\gamma}^{\beta} \frac{z\,dz}{\sqrt{-R(z)}}.
\]

La question qui vient d'être traitée termine les applications à la Mécanique que j'ai annoncées au commencement de ce travail, et j'arrive maintenant, pour la considérer dans toute sa généralité, à l'équation
\[
D_x^2 y = \left[ n(n+1)k^2\sn^2x+h \right] y,
\]
dont la solution n'a encore été obtenue que pour $n=1$ et $n = 2$. Au moyen des méthodes de M.~Fuchs, permettant de reconnaître que l'intégrale est une fonction uniforme de la variable, et de l'importante proposition de M.~Picard, que cette intégrale est dès lors une fonction doublement périodique \Pg{120} de seconde espèce, la solution de l'équation de Lamé est donnée directement par l'application de principes généraux s'appliquant aux équations linéaires d'un ordre quelconque. J'exposerai néanmoins une méthode indépendante de ces principes; je m'attacherai ensuite, et ce sera mon principal but, à la question difficile de la détermination, sous forme entièrement explicite, des éléments de la solution. La considération du développement en série, qu'on tire de l'équation proposée lorsqu'on suppose $x=iK'+\varepsilon$, aura, dans ce qui va suivre, une grande importance; voici, en premier lieu, comment on l'obtient.

\setcounter{footnote}{0}\PaperStart{45}{§ XLIV. Développements en série tirés de l'équation de Lamé}
\SectionHead{XLIV.}
Soit, pour abréger,
\[
\frac{1}{\sn^2\varepsilon} = \frac{1}{\varepsilon^2} + s_0 + s_1 \varepsilon ^2
  + \ldots + s_i \varepsilon^{2i} + \ldots ,
\]
les expressions des premiers coefficients étant
\begin{align*}
  s_0 &= \frac{1+k^2}{3}, \\
  s_1 &= \frac{1-k^2+k^4}{15}, \\
  s_2 &= \frac{2-3k^2-3k^4+2k^6}{189},\\
  s_3 &= \frac{2(1-k^2+k^4)^2}{675}\Sic{116}.
\end{align*}
Je dis qu'on vérifie l'équation
\[
D_{\varepsilon}^2y = \left[\frac{n(n+1)}{\sn^2\varepsilon}+h\right]y,
\]
en posant
\[
y = \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} + \ldots + \frac{h_i}{\varepsilon^{n-2i}} + \ldots .
\]
La substitution donne en effet les conditions
\begin{align*}
  (n-1)(n-2)h_1 &= h\phantom{h_1} + n(n+1)(h_1+s_0), \\
  (n-3)(n-4)h_2 &= hh_1 + n(n+1)(h_2+s_0h_1+s_1), \\
\dotfillalign
\end{align*}
et nous allons voir qu'elles déterminent de proche en proche les coefficients $h_1$, $h_2$, \ldots. Mettons-les d'abord sous une forme plus simple; en éliminant \Pg{121} la quantité $h$ au moyen de la première, on aura, après une réduction facile,
\[
i(2n-2i+1)h_i = (2n-1)h_1h_{i-1}+m(s_1h_{i-2}+s_2h_{i-3}+\ldots+s_{i-1})\Sic{117},
\]
où j'ai écrit, pour abréger, $n(n+1) = 2m$.

Or, le facteur $2n-2i+1$ ne pouvant jamais être nul, on voit que le coefficient de rang quelconque $h_i$ s'obtient au moyen des précédents, $h_{i-1}$, $h_{i-2}$, \ldots. En particulier, on trouve
\begin{align*}
  h_2 &= \frac{(2n-1)h_1^2}{2(2n-3)} - \frac{ms_1}{2(2n-3)},\\
  h_3 &= \frac{(2n-1)^2h_1^3}{6(2n-3)(2n-5)} -
         \frac{m(6n-7)s_1h_1}{6(2n-3)(2n-5)} -
         \frac{ms_2}{3(2n-5)}.
\end{align*}

Ce premier développement obtenu, nous en concluons immédiatement un second. Effectivement, le coefficient $n(n+1)$ ne change pas si l'on remplace $n$ par $-(n + 1)$, de sorte qu'en désignant par $h'_1$, $h'_2$, \ldots\ ce que deviennent $h_1$, $h_2$, \ldots\ par ce changement, l'équation différentielle sera de même satisfaite en prenant
\begin{align*}
y &= \varepsilon^{n+1}+h'_1\varepsilon^{n+3}+h'_2\varepsilon^{n+5}+\ldots,
\\
\intertext{ou bien}
y &= \varepsilon^{n+1}(1+h'_1\varepsilon^2+h'_2\varepsilon^4+\ldots).
\end{align*}
Je remarque enfin qu'en substituant dans l'expression
\[
D_{\varepsilon}^2 y - \left[\frac{n(n+1)}{\sn^2\varepsilon}+h\right]y
\]
la partie de la première série représentée par
\[
y=\frac{1}{\varepsilon^n}+\frac{h_2}{\varepsilon^{n-2}}\Sic{118} +\ldots+\frac{h_i}{\varepsilon^{n-2i}},
\]
tous les termes en $\frac{1}{\varepsilon^{n+2}}$, $\frac{1}{\varepsilon^n}$, \ldots, $\frac{1}{\varepsilon^{n-2i+2}}$ disparaissent, de sorte que le résultat ordonné suivant les puissances croissantes de $\varepsilon$ commence par un terme en $\frac{1}{\varepsilon^{n-2i}}$. On en conclut qu'en supposant $n$ pair et égal à $2\nu$, ou bien $n=2\nu-1$, on n'aura aucun terme en $\frac{1}{\varepsilon}$, si l'on prend dans le premier cas
\[
y = \frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}}+\ldots +\frac{h_{\nu-1}}{\varepsilon^2}+h_{\nu},
\]
\Pg{122} et dans le second
\[
y = \frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}}
  + \ldots + \frac{h_{\nu-1}}{\varepsilon} + h_{\nu} \varepsilon.
\]
Ce point établi, nous obtenons facilement, comme on va le voir, la solution générale de l'équation de Lamé.

\setcounter{footnote}{0}\PaperStart{46}{§ XLV. Solution générale pour n quelconque}
\SectionHead{XLV.}
Je considère l'élément simple des fonctions doublement périodiques de seconde espèce, en le prenant sous la forme suivante:
\[
f(x) = e^{\lambda(x - iK')}\chi(x),
\]
où l'on a, comme au \S~\Go{\Here-6}{V},
\[
\chi(x) = \frac{H'(0)H(x + \omega)}{\Theta(\omega)\Theta(x)} \,
    e^{-\frac{\Theta'(\omega)}{\Theta(\omega)} (x - iK')
      + \frac{i\pi\omega}{2K} }.
\]

Le résidu qui correspond au pôle unique $x = iK'$ sera ainsi égal à l'unité, et nous pourrons écrire
\[
f(iK' + \varepsilon) = \frac{1}{\varepsilon} + H_0 + H_1\varepsilon + \ldots + H_i\varepsilon^i + \ldots.
\]
Cela posé, je dis que les expressions
\begin{align*}
F(x) &= -   \frac{D_x^{2\nu-1} f(x)}{\Gamma(2\nu    )}
    -h_1\frac{D_x^{2\nu-3} f(x)}{\Gamma(2\nu - 2)}
    - \ldots - h_{\nu-1} D_x f(x), \\
F(x) &= +   \frac{D_x^{2\nu-2} f(x)}{\Gamma(2\nu - 1)}
    +h_1\frac{D^{2\nu-4}\Sic{119}   f(x)}{\Gamma(2\nu - 3)}
    + \ldots + h_{\nu-1} f(x)
\end{align*}
satisferont, suivant les cas de $n = 2\nu$ et $n = 2\nu - 1$, à l'équation différentielle en déterminant convenablement les constantes $\omega$ et~$\lambda$.

Pour le démontrer, je remarque que, si l'on pose $x = iK' + \varepsilon$, les parties principales de leurs développements proviendront du seul terme $\frac{1}{\varepsilon}$ qui entre dans $f(iK' + \varepsilon)$, et seront, par conséquent,
\[
\frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots + \frac{h_{\nu-1}}{\varepsilon^2}
\]
et
\[
\frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots + \frac{h_{\nu-1}}{\varepsilon}.
\]

\leavevmode\Pg{123}Disposons maintenant de $\omega$ et $\lambda$, de telle sorte que dans le premier cas le terme constant soit égal à $h_{\nu}$ et le coefficient de $\varepsilon$, dans le suivant, égal à zéro; nous poserons pour cela les conditions
\begin{align*}
H_{2\nu-1} + h_1 H_{2\nu-3} + h_2 H_{2\nu-5} + \ldots + h_{\nu-1} H_1 + h_{\nu} &= 0, \\
2\nu H_{2\nu} + (2\nu-2) h_1 H_{2\nu-2} + (2\nu-4) h_2 H_{2\nu-4} + \ldots + 2 h_{\nu-1} H_2 &= 0.
\end{align*}
Et semblablement, dans le second cas, faisons en sorte que le terme constant soit nul et le coefficient de $\varepsilon$ égal à $h_{\nu}$, en écrivant
\begin{align*}
H_{2\nu-2} + h_1 H_{2\nu-4} + h_2 H_{2\nu-6} + \ldots + h_{\nu-1} H_0 &= 0,\\
(2\nu-1) H_{2\nu-1} + (2\nu-3) h_1 H_{2\nu-3} + \ldots + h_{\nu-1} H_1 - h_{\nu} &= 0.
\end{align*}
On a donc ces deux développements, à savoir:
\[
F(iK' + \varepsilon) = \frac{1}{\varepsilon^{2\nu}}
    + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots
    + \frac{h_{\nu-1}}{\varepsilon^2} + h_{\nu} + \ldots,
\]
puis
\[
F(iK' + \varepsilon) = \frac{1}{\varepsilon^{2\nu-1}}
    + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
    + \frac{h_{\nu-2}}{\varepsilon}\Sic{120} + h_{\nu} \varepsilon + \ldots;
\]
il en résulte que les deux fonctions doublement périodiques de seconde espèce
\[
D_x^2 F(x) - \left[n(n+1) k^2 \sn^2 x + h \right] F(x),
\]
étant finies pour $x=iK'$, sont par conséquent nulles. Nous avons ainsi démontré que l'équation se trouve vérifiée en faisant $y=F(x)$, de sorte que l'expression
\[
y = CF(x) + C'F(-x)
\]
en donne l'intégrale générale.

\setcounter{footnote}{0}\PaperStart{47}{§ XLVI. Équations algébriques en snω et λ}
\SectionHead{XLVI.}
La question qui s'offre maintenant est d'obtenir $\omega$ et $\lambda$ au moyen des relations précédentes, qui sont algébriques en $\sn\omega$ et $\lambda$. Or, on est de la sorte amené à un problème d'Algèbre dont la difficulté se montre au premier coup d'œil et résulte de la complication des coefficients $H_0$, $H_1$, \ldots.

Revenons, en effet, au développement déjà donné \S~\Go{\Here-6}{V}, à savoir:
\[
\chi(iK' + \varepsilon) = \frac{1}{\varepsilon} -
\frac{1}{2}\Omega\varepsilon
    - \frac{1}{3} \Omega_1\varepsilon^2
    - \frac{1}{8} \Omega_2\varepsilon^3
    - \frac{1}{30}\Omega_3\varepsilon^4 - \ldots,
\]
\Pg{124} où l'on a
\begin{alignat*}{2}
  &\Omega &&= k^2 \sn^2 \omega - \frac{1+k^2}{3}, \\
  &\Omega_1 &&= k^2 \sn \omega \cn \omega \dn \omega, \\
  &\Omega_2 &&= k^4 \sn^4 \omega -
              \frac{2(k^2+k^4)}{3} \sn^2\omega -
              \frac{7-22k^2+7k^4}{45}, \\
  &\Omega_3 &&= k^2 \sn \omega \cn \omega \dn \omega
              \left( k^2 \sn^2 \omega - \frac{1+k^2}{3}\right),\\
\dotfillalignat
\end{alignat*}

Les coefficients $H_0$, $H_1$, \ldots\ résultant de l'identité
\[
\frac{1}{\varepsilon} + H_0 + H_0\varepsilon\Sic{121} + \ldots =
  \left( 1+\lambda\varepsilon + \frac{\lambda^2\varepsilon}{2}\Sic{122} + \ldots\right)
  \left( \frac{1}{\varepsilon}-\frac{1}{2}\Omega\varepsilon - \ldots\right)
\]
seront
\begin{align*}
H_0 &= \lambda, \\
H_1 &= \tfrac{1}{2}(\lambda^2 - \Omega), \\
H_2 &= \tfrac{1}{6}(\lambda^3 - 3\Omega\lambda - 2\Omega_1), \\
H_3 &= \tfrac{1}{24}(\lambda^4 - 6\Omega\lambda^2 - 8\Omega_1\lambda - 3\Omega_2), \\
\dotfillalign,
\end{align*}
et l'on voit que, $H_n$ étant du degré $n+1$ en $\lambda$, l'une de nos deux équations est, par rapport à cette quantité, du degré $n$, et la seconde du degré $n+1$. A l'égard de $\sn\omega$, une nouvelle complication se présente en raison du facteur irrationnel $\cn\omega\dn\omega$, qui entre dans $\Omega_1$, $\Omega_3$, $\Omega_5$, \ldots; aussi paraît-il impossible de conclure de leur forme actuelle qu'elles ne donnent pour $\lambda^2$ et $\sn^2\omega$ qu'une seule et unique détermination. Et si l'on considère ces quantités comme des coordonnées, en se plaçant au point de vue de la Géométrie, on verra aisément que les courbes représentées par nos deux équations n'ont aucun point d'intersection indépendant de la constante $h$ qui entre sous forme \Example{67}rationnelle et entière dans les coefficients. Il n'est donc pas possible d'employer les méthodes si simples de Clebsch et de Chasles qui permettent de reconnaître, \emph{a priori} et sans calcul, que les points d'un lieu géométrique se déterminent individuellement en fonction d'un paramètre. Le cas de $n = 3$, qui sera traité tout à l'heure, fera voir en effet que les intersections des deux courbes se trouvent, à l'exception d'une seule, rejetées à l'infini. Mais, avant d'y arriver, je ferai encore cette remarque, qu'on peut joindre aux équations déjà obtenues une infinité d'autres, dont voici l'origine.

\leavevmode\Pg{125}Nous avons vu au \S~\Go{\Here-45}{XLIV} que l'équation de Lamé donne, en faisant $x=iR\Sic{123}+\varepsilon$, ces deux développements, à savoir:
\begin{align*}
y &= \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
  \frac{h_2}{\varepsilon^{n-4}} + \ldots, \\
y &= \varepsilon^{n+1} + h'_1\varepsilon^{n+3} +
  h'_2\varepsilon^{n+5} + \ldots.
\end{align*}
Il en résulte que, si l'on pose de même $x=iK'+\varepsilon$ dans la solution représentée par $F(x)$, nous aurons, en désignant par $C$ une constante dont on obtiendra bientôt la valeur,
\[
  F(iK'+\varepsilon) = \frac{1}{\varepsilon^n} +
    \frac{h_1}{\varepsilon^{n-2}} +
    \frac{h_2}{\varepsilon^{n+4}}\Sic{124} + \ldots
  + C\left(\varepsilon^{n+1} + h'_1\varepsilon^{n+3} + h'_2\varepsilon^{n+5} + \ldots\right).
\]
On peut donc identifier ce développement avec celui que donnent l'une ou l'autre des deux formules
\begin{align*}
  F(x) &=   -\frac{D_x^{2\nu-1}f(x)}{\Gamma(2\nu)} -
          h_1\frac{D_x^{2\nu-3}f(x)}{\Gamma(2\nu-2)} - \ldots -
          h_{\nu-1}D_xf(x), \\
  F(x) &=   +\frac{D_x^{2\nu-2}f(x)}{\Gamma(2\nu-1)} +
          h_1\frac{D_x^{2\nu-4}f(x)}{\Gamma(2\nu-3)} + \ldots +
          h_{\nu-1}f(x)
\end{align*}
lorsqu'on pose $x=iK'+\varepsilon$. -Bornonsnous\Sic{125}, pour abréger, au cas de $n=2\nu$, et représentons la partie qui procède, suivant les puissances positives de $\varepsilon$, par
\[
\sum_{0}{}_{i} \mathfrak{H}_i\varepsilon^i.
\]
On trouve facilement, si l'on écrit
\[
m_i = \frac{m(m-1)\ldots(m-i+1)}{1\cntrdot 2\ldots i},
\]
l'expression
\begin{align*}
  \mathfrak{H}_i =& -(i+2\nu-1)_i H_{i+2\nu-1} - (i+2\nu-3)h_1\Sic{126}H_{i+2\nu-3} \\
  & - (i+2\nu-5)_i h_2H_{i+2\nu-5} - \ldots - (i+1)h_{\nu-1}H_{i+1}.
\end{align*}
Nous aurons donc, pour $i = 1, 3, 5, \ldots, 2\nu-1$, les équations
\[
\mathfrak{H}_i = 0;
\]
on trouvera ensuite, pour les valeurs paires de l'indice,
\[
\mathfrak{H}_{2i} = h_{i+\nu},
\]
\Pg{126} et enfin, pour les valeurs impaires supérieures à $2\nu - 1$,
\[
\mathfrak{H}_{2i+2\nu+1} = Ch'_i.
\]
Telles sont les relations, en nombre illimité, qui doivent toutes résulter des deux que nous avons données en premier lieu, à savoir:
\[
\mathfrak{H}_1 = 0, \qquad \mathfrak{H}_0 = -h_{\nu}\Sic{127};
\]
on est amené ainsi à se demander si leurs premiers membres, $\mathfrak{H}_i$, $\mathfrak{H}_{2i} - h_{i+\nu}$, $\mathfrak{H}_{2i+2\nu+1} - Ch'_i$, ne s'exprimeraient point, sous forme rationnelle et entière, par les fonctions $\mathfrak{H}_1$ et $\mathfrak{H}_0-h_{\nu}$. Mais je laisserai entièrement de côté cette question difficile, et j'arrive immédiatement à la résolution des équations relatives au cas de $n = 3$.

\setcounter{footnote}{0}\PaperStart{48}{§ XLVII. Résolution pour n=3; réduction d'une intégrale hyperelliptique}
\SectionHead{XLVII.}
Ces équations ont été données au \S~\Go{\Here-36}{XXXV}\Sic{128}, et sont
\begin{align*}
 H_2 + h_1 H_0 &= 0, \\
3H_3 + h_1 H_1 &= h_2.
\end{align*}

Si l'on met en évidence les quantités $\Omega$, et qu'on fasse $h_1 = \frac{l}{2}$, ce qui donne
\begin{align*}
h &= -4(1 + k^2) - 5l,\\
h_2 &= \frac{5l^2}{24} - s_1,
\end{align*}
elles prennent la forme suivante:
\begin{align*}
\lambda^3 - 3\Omega\lambda   - 2\Omega_1 + 3l\lambda &= 0, \\
\lambda^4 - 8\Omega\lambda^2 - 8\Omega_1\lambda - 3\Omega_2 + 2l\lambda^2\Sic{129} &= \frac{5l^2}{3} - 8s_1.
\end{align*}

Cela étant, j'emploie ces identités, à savoir:
\begin{align*}
\Omega^2 - \Omega_2 &= 4s_1, \\
\Omega\Omega_2 - \Omega_1^2 &= \Omega s_1 + 7s_2,
\end{align*}
et je remarque qu'on en tire, par l'élimination de $\Omega_1$ et $\Omega_2$, deux équations du second degré en $\Omega$. Mais il convient d'introduire $H_1$ au lieu de $\Omega$; en \Pg{127} faisant alors, pour un moment,
\begin{align*}
a &= 1 - k^2 + k^4, \\
b &= 2 - 3k^2 - 3k^4 + 2k^6,
\end{align*}
ces relations seront
\begin{align*}
36H_1^2 - 12l H_1 + 36l\lambda^2 + 5l^2 - 4a      &= 0, \\
72l H_1^2 - 6(5l^2 - a) H_1 + 72l^2 \lambda^2 - b\Sic{130} &= 0.
\end{align*}

Éliminons $\lambda^2$, elles donnent immédiatement
\[
H_1 = -\frac{10l^3 - 3al - b}{6(l^2-a)}\Sic{131};
\]
nous obtenons ensuite
\[
\lambda^2 = -\frac{4(l^2 - a)^3 + (11 l^3 - 9al - b)^2}{36 l (l^2-a)^2},
\]
ou bien
\[
\lambda^2 = -\frac{\varphi(l)}{36 l(l^2 -a)^2},
\]
si l'on pose, pour abréger,
\[
\varphi(l) = 125l^6 - 210al^4 - 22bl^3 + 93a^2l^2 + 18abl + b^2 - 4a^3,
\]
soit encore
\begin{align*}
\psi(l) &= 5l^6 + 6al^4 - 10bl^3 - 3a^2l^2 + 6abl + b^2 - 4a^3 \\
        &= \varphi(l) - 12l(l^2 - a)(10l^3 - 8al - b);
\end{align*}
de la relation $\lambda^2 - 2H_1 = \Omega$ on conclura:
\[
\Omega = k^2 \sn^2 \omega - \frac{1+k^2}{3} = -\frac{\psi(l)}{36l(l^2 - a)^2}.
\]

Enfin j'observe qu'on déduit des équations proposées la valeur de $\Omega_1$ exprimée en $\Omega$ et $\lambda$, par cette formule,
\[
2\Omega_1 = (\lambda^2 - 3\Omega + 3l) \lambda;
\]
faisant donc
\[
\chi(l) = l^6 - 6al^4 + 4bl^3 - 3a^2l^2 - b^2 + 4a^2\Sic{132},
\]
nous parvenons encore à la relation
\[
\Omega_1 = k^2 \sn \omega \cn \omega \dn \omega = -\frac{\chi(l)\lambda}{36l(l^2-a)^2}.
\]

Le signe de $\lambda$ se trouve ainsi déterminé par celui de $\omega$, et la solution \Pg{128} complète de l'équation de Lamé dans le cas de $n = 3$ est obtenue sans aucune ambiguïté au moyen de la fonction
\[
\frac{H(x + \omega)}{\Theta(x)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x}.
\]

On n'a toutefois pas mis en évidence dans les formules précédentes les valeurs de la constante $l$ qui donnent les solutions doublement périodiques, ou les fonctions particulières de seconde espèce de M.~Mittag-Leffler, comme nous l'avons fait dans le cas de $n = 2$.

Voici, dans ce but, les nouvelles expressions qu'on en déduit.

Posons, en premier lieu,
\begin{align*}
P &= 5l^2 - 2(1+k^2)l - 3(1-k^2)^2, \\
Q &= 5l^2 - 2(1-2k^2)l - 3,\\
R &= 5l^2 - 2(k^2-2)l - 3k^4,\\
S &= 36l,
\end{align*}
et, d'autre part,
\begin{align*}
A &= l^2 - (1+k^2)l - 3k^2,\\
B &= l^2 - (1-2k^2)l + 3(k^2-k^4),\\
C &= l^2 - (k^2-2)l - 3(1-k^2),\\
D &= l^2 - 1 + k^2 - k^4,
\end{align*}
on aura
\begin{align*}
\lambda^2        &= -\frac{PQR}{SD^2},  \\
k^2 \sn^2 \omega &= -\frac{PA^2}{SD^2}, \\
k^2 \cn^2 \omega &= +\frac{QB^2}{SD^2}, \\
\dn^2 \omega     &= +\frac{RC^2}{SD^2},
\end{align*}
et enfin, pour établir la correspondance des signes entre $\omega$ et $\lambda$, l'équation
\[
k^2 \sn \omega \cn \omega \dn \omega = -\frac{ABC \lambda}{SD^2}.
\]

Cela étant, ce sont les conditions $P = 0$, $Q = 0$, $R = 0$, $S = 0$ qui donnent les solutions doublement périodiques, au nombre de sept, tandis qu'on obtient les fonctions de M.~Mittag-Leffler en posant $A = 0$, $B = 0$, $C = 0$, $D = 0$. Mais je laisse de côté l'étude détaillée de ces formules, en \Pg{129} me bornant à la remarque suivante, sur laquelle je reviendrai plus tard. Exprimons les quantités $k^2\sn^2\omega$, $k^2\cn^2\omega$, $\dn^2\omega$, en partant de l'équation
\[
k^2\sn^2\omega - \frac{1+k^2}{3} = -\frac{\psi(l)}{36l(l^2-a)^2},
\]
de cette nouvelle manière, à savoir:
\begin{align*}
  k^2\sn^2\omega &= \frac{12l(l^2-a)^2(1+k^2)-\psi(l)}{36l(l^2-a)^2},\\
  k^2\cn^2\omega &= \frac{12l(l^2-a)^2(2k^2-1)+\psi(l)}{36l(l^2-a)^3\Sic{133}},\\
  \dn^2\omega &= \frac{12l(l^2-a)^2(2-k^2)+\psi(l)}{36l(l^2-a)^2}.
\end{align*}
On conclura facilement de l'égalité
\[
k^4\sn^2\omega\cn^2\omega\dn^2\omega =
  \frac{\varphi(l)\chi^2(l)}{\left[36l(l^2-a)^2\right]^3}\Sic{134}
\]
la relation que voici:
\[
\psi^3(l) - 3\cntrdot 12^2al^2(l^2-a)^4\psi(l)+12^3bl^3(l^2-a)^6 = \varphi(l)\chi^2(l).
\]
Or elle conduit à cette conséquence, qu'en posant
\[
y = \frac{\psi(l)}{12l(l^2-a)^2},
\]
on a
\[
\int\frac{dy}{\sqrt{y^3-3ay+b}} =
  2\sqrt{3}\int\frac{(5l^2-a)\,dl}{\sqrt{l\varphi(l)}};
\]
c'est donc un exemple de réduction d'une \Example{40}intégrale hyperelliptique de seconde classe à l'intégrale elliptique de première espèce.

\setcounter{footnote}{0}\PaperStart{49}{§ XLVIII. Les produits F(x)F(-x) et F'(x)F'(-x)}
\SectionHead{XLVIII.}
\allowdisplaybreaks[4]La méthode générale que je vais exposer maintenant pour la détermination des constantes $\omega$ et $\lambda$ repose principalement sur la considération du produit des solutions de l'équation de Lamé, qui viennent d'être représentées par $F(x)$ et $F(-x)$. Et, d'abord, on remarquera que, ayant
\begin{alignat*}{2}
& F(x+2K)   &&= \mu F(x),\\
& F(x+2iK') &&= \mu'F(x)
\end{alignat*}
\Pg{130} et, par suite,
\begin{alignat*}{2}
& F(-x-2K)   &&= \frac{1}{\mu} F(-x),\\
& F(-x-2iK') &&= \frac{1}{\mu'}F(-x),
\end{alignat*}
ce produit est une fonction doublement périodique de première espèce, qui a pour pôle unique $x = iK'$. Voici, en conséquence, comment s'obtient son expression sous forme entièrement explicite.

Soit
\[
\Phi(x) = (-1)^n \mu' F(x) F(-x),
\]
le facteur $\mu'$ ayant été introduit, pour pouvoir écrire
\begin{align*}
\Phi(iK' + \varepsilon) &= (-1)^n \mu' F(iK' + \varepsilon) F(-iK'-\varepsilon) \\
                        &= (-1)^n      F(iK' + \varepsilon) F( iK'-\varepsilon).
\end{align*}
Cela étant et posant, pour abréger,
\begin{align*}
S   &= \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
  \frac{h_2}{\varepsilon^{n-4}} + \ldots,\\
S_1 &= C \left(\varepsilon^{n+1} + h'_1 \varepsilon^{n+3} +
  h'_2 \varepsilon^{n+5} + \ldots\right),
\end{align*}
nous aurons
\begin{align*}
F(iK' + \varepsilon) &= S + S_1, \\
F(iK' - \varepsilon) &= (-1)^n (S - S_1),
\end{align*}
d'où, par conséquent,
\[
\Phi(iK' + \varepsilon) = S^2 - S_1^2.
\]
On voit ainsi que la partie principale de développement\Sic{135} suivant les puissances croissantes de $\varepsilon$ est donnée par le premier terme $S^2$, et ne dépend point de la constante $C$, entrant dans le second terme, que nous ne connaissons pas encore. Faisons donc
\[
S^2 = \frac{1}{\varepsilon^{2n}}
    + \frac{A_1}{\varepsilon^{2n-2}}
    + \frac{A_2}{\varepsilon^{2n-4}} + \ldots
    + \frac{A_{n-1}}{\varepsilon^2} + \ldots;
\]
les coefficients $A_1$, $A_2$, \ldots\ seront
\begin{align*}
A_1 &= 2h_1, \\
A_2 &= 2h_2 + h^2_1, \\
A_3 &= 2h_3 + 2h_1h_2, \\
\dotfillalign
\end{align*}
et l'on en conclut que, $h_i$ étant un polynôme de degré $i$ en $h_1$, il en est de \Pg{131} même, en général, pour un coefficient de rang quelconque $A_i$. Maintenant l'expression cherchée découle de la formule de décomposition en éléments simples, qui a été donnée au \S~\Go{\Here-3}{II}. Nous obtenons ainsi
\begin{align*}
\Phi(x) = -   \frac{D_x^{2n-1} \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n)}
    &-A_1\frac{D^{2n-3}\Sic{136}   \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n-2)}
     -A_2\frac{D^{2n-5}\Sic{137}   \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n-4)} -\ldots \\
    &-A_{n-1} D_x         \left[ \frac{\Theta'(x)}{\Theta(x)} \right] + \textrm{const.}
\end{align*}
La relation élémentaire
\[
\frac{\Theta'(x)}{\Theta(x)}\Sic{138} = \frac{J}{K} - k^2 \sn^2 x
\]
donnera ensuite, sous une autre forme, en désignant par $A$ une nouvelle constante,
\begin{align*}
\Phi(x) =     \frac{D_x^{2n-2} (k^2 \sn^2 x)}{\Gamma(2n)}
    &+ A_1 \frac{D^{2n-4}   (k^2 \sn^2 x)}{\Gamma(2n-2)}
     + A_2 \frac{D^{2n-6}   (k^2 \sn^2 x)}{\Gamma(2n-4)} + \ldots\\
    &+ A_{n-1}              (k^2 \sn^2 x) + A.
\end{align*}
Pour la déterminer, nous emploierons, en outre de la partie principale de la série $S^2$, le terme indépendant de $\varepsilon$, qui sera désigné par $A_n$. En déduisant ce même terme de l'expression de $\Phi(x)$, et se rappelant qu'on a fait
\[
\frac{1}{\sn^2 \varepsilon} = \frac{1}{\varepsilon^2}
  + s_0 + s_1 \varepsilon^2 + \ldots + s_i \varepsilon^{2i} + \ldots,
\]
nous trouvons immédiatement
\[
A = A_n - A_{n-1} s_0 - A_{n-2} \frac{s_1}{3} - \ldots
  - A_1\frac{s_{n-2}}{2n-3} - \frac{s_{n-1}}{2n - 1}.
\]

Beaucoup d'autres expressions s'obtiennent par un procédé semblable en fonction linéaire de dérivées successives de $k^2 \sn^2 x$, celles-ci, par exemple,
\[
D_x^{\alpha} F(x) \cntrdot D_x^{\beta} F(-x),
\]
que je vais considérer dans le cas particulier de $\alpha = 1$, $\beta = 1$.

Soit alors
\[
\Phi_1(x) = (-1)^{n+1} \mu' F'(x) F'(-x),
\]
et désignons par $S'$ et $S'_1$ les dérivées par rapport à $\varepsilon$ des séries $S$ et $S_1$, de sorte qu'on ait
\begin{align*}
F'(iK' + \varepsilon) &= S' + S'_1, \\
F'(iK' - \varepsilon) &= (-1)^{n+1}(S' - S'_1).
\end{align*}
\Pg{132} De la relation
\[
\Phi_1(iK' + \varepsilon) = (-1)^{n+1} F'(iK' + \varepsilon) F'(iK' - \varepsilon),
\]
on conclura cette expression, savoir
\[
\Phi_1(iK' + \varepsilon) = S'^2 - S'^2_1.
\]
Faisant donc, comme tout à l'heure,
\[
S'^2 = \frac{n^2}{\varepsilon^{2n+2}} + \frac{B_1}{\varepsilon^{2n}}
     + \frac{B_2}{\varepsilon^{2n-2}} + \ldots + \frac{B_n}{\varepsilon^2}
     + B_{n+1} + \ldots,
\]
où le coefficient $B_i$ est encore un polynôme en $h_1$ de degré $i$, nous aurons
\begin{align*}
\Phi_1(x) = n^2 \frac{D_x^{2n}  (k^2 \sn^2 x)}{\Gamma(2n + 2)}
& + B_1 \frac{D_x^{2n-2}(k^2 \sn^2 x)}{\Gamma(2n)}
  + B_2 \frac{D^{2n-4}\Sic{139}  (k^2 \sn^2 x)}{\Gamma(2n - 2)} + \ldots\\
& + B_n                 (k^2 \sn^2 x) + B,
\end{align*}
et la constante sera donnée par la formule
\[
B = B_{n+1} - B_n s_0 - B_{n-1} \frac{s_1}{3} - \ldots
  - B_1\frac{s_{n-1}}{2n-1} - n^2\frac{s_n}{2n+1}.
\]

J'envisage enfin le \Example{15}déterminant fonctionnel formé avec les solutions $F(x)$ et $F(-x)$ de l'équation de Lamé, et je pose
\[
\Phi_2(x) = (-1)^{n+1} \mu' \left[ F(x) F'(-x) + F'(x) F(-x) \right].
\]

La relation suivante, qui s'obtient aisément, et dont le second membre ne contient que des termes entiers en $\varepsilon$, à savoir
\[
\Phi_2(iK' + \varepsilon) = 2(SS'_1 - S'S_1) = 2(2n + 1)C + \ldots,
\]
donne, comme on le voit, la proposition bien connue que cette fonction est constante; nous allons en obtenir la valeur en la mettant sous la forme
\[
(2n + 1)C = \sqrt{N},
\]
que nous garderons désormais.

\setcounter{footnote}{0}\PaperStart{50}{§ XLIX. La condition N=0; énoncé du résultat pour sn²ω}
\SectionHead{XLIX.}
J'observe, à cet effet, que de l'identité
\[
(SS' - S_1 S'_1)^2 = (SS'_1 - S_1 S')^2 + (S^2 - S_1^2)(S'^2 - S'^2_1)
\]
on conclut immédiatement, entre les fonctions dont il vient d'être question, \Pg{133} la relation suivante
\[
\frac{1}{4}\Phi'^2(iK'+\varepsilon) =
  \frac{1}{4}\Phi_2^2(iK'+\varepsilon) +
  \Phi(iK'+\varepsilon)\Phi_1(iK'+\varepsilon)
\]
et, par conséquent,
\[
\tfrac{1}{4}\Phi'^2(x) = N + \Phi(x)\Phi_1(x).
\]

Elle fait voir qu'en attribuant à la variable une valeur particulière, en supposant, par exemple, $x = 0$, $N$ s'obtient comme un polynôme entier en $h_1$ du degré $2n + 1$, puisque cette quantité entre, comme on l'a vu, au degré $n$ dans $\Phi(x)$, et au degré $n + 1$ dans $\Phi_1(x)$. Ce point établi, nous remarquons que, en posant la condition $N = 0$, le déterminant fonctionnel $\Phi_2(x)$ est nul, de sorte que le quotient $\frac{F(x)}{F(-x)}$ se réduit alors à une constante. Désignons-la pour un instant par $A$, on voit que le changement de $x$ en $-x$ donne $A = \frac{1}{A}$; on a donc $A = \pm1$, et, par conséquent,
\[
F(-x) = \pm F(x).
\]

Remplaçons ensuite $x$ par $x + 2K$ et $x + 2iK'$: le quotient se reproduit multiplié par $\mu^2$ et $\mu'^2$; ainsi il faut poser $\mu^2 = 1$, $\mu'^2 = 1$, c'est-à-dire $\mu = \pm1$, $\mu' = \pm1$.

La condition $N = 0$ détermine donc les valeurs de $h$, pour lesquelles l'équation de Lamé est vérifiée par des fonctions doublement périodiques. Ce sont ces solutions, auxquelles est attaché à jamais le nom du grand géomètre, et dont les propriétés lui ont permis de traiter pour la première fois le problème difficile de la détermination des températures d'un ellipsoïde, lorsque l'on donne en chaque point la température de la surface. Elles s'offrent en ce moment comme un cas singulier de l'équation différentielle, où l'intégrale cesse d'être représentée par la formule
\[
y = CF(x) + C'F(-x)
\]
et subit un changement de forme analytique. Je me borne à les signaler sous ce point de vue, devant bientôt y revenir, et je reprends, pour en tirer une nouvelle conséquence, l'équation
\[
\tfrac{1}{4}\Phi'^2(x) = N + \Phi(x)\Phi_1(x).
\]

Introduisons $\sn^2x$ pour variable, en posant $\sn^2x = t$; on voit que $\Phi(x)$ et $\Phi_1(x)$, ne contenant que des dérivées d'ordre pair de $\sn^2x$, deviendront des polynômes entiers en $t$ des degrés $n$ et $n + 1$, que je désignerai \Pg{134} par $\Pi(t)$ et $\Pi_1(t)$. Soit encore
\[
R(t) = t(1-t)(1-k^2t);
\]
la relation considérée prend cette forme
\[
R(t)\Pi'^2(t) = N + \Pi(t)\Pi_1(t);
\]
et voici la remarque, importante pour notre objet, à laquelle elle donne lieu.

Développons la fonction rationnelle $\frac{\Pi'(t)}{\Pi(t)}$ en \Example{32}fraction continue, et distinguons, dans la série des réduites, celle dont le dénominateur est du degré $\nu$, dans les deux cas de $n=2\nu$ et $n=2\nu-1$. Si on la représente par $\frac{\theta(t)}{\varphi(t)}$, le développement, suivant les puissances décroissantes de $t$, de la différence
\[
\frac{\Pi'(t)}{\Pi(t)}\varphi(t)-\theta(t),
\]
commencera ainsi par un terme en $\frac{1}{t^{\nu+1}}$, et, en posant
\[
\Pi'(t)\varphi(t) - \Pi(t)\theta(t) = \psi(t),
\]
on voit que, dans le premier cas, $\psi(t)$ sera un polynôme de degré $\nu - 1$, et, dans le second, de degré $\nu - 2$. Cela étant, je considère l'expression suivante
\[
N\varphi^2(t) - R(t)\psi^2(t);
\]
on trouve d'abord aisément, en employant la relation proposée et la valeur de $\psi(t)$, qu'elle devient
\[
\Pi(t) \left[-\varphi^2(t)\Pi_1(t) + 2\varphi(t)\theta(t)R(t)\Pi'(t)
  - \theta^2(t)R(t)\Pi(t) \right],
\]
et contient, par conséquent, en facteur, le polynôme $\Pi(t)$. On vérifie ensuite qu'elle est de degré $n+1$ en $t$, dans les deux cas de $n= 2\nu$ et $n= 2\nu-1$; nous pouvons ainsi poser
\[
N\varphi^2(t)-R(t)\psi^2(t)=\Pi(t)(gt-g'),
\]
et nous allons voir que $\omega$ est donné par la formule
\[
\sn^2\omega = \frac{g'}{g},
\]
où le second membre est une fonction rationnelle de $h$.

\setcounter{footnote}{0}\PaperStart{51}{§ L. Démonstration; sn²ω et λ exprimés en h}
\SectionHead{L.}
\leavevmode\Pg{135}Considérons dans ce but une nouvelle fonction doublement périodique définie de la manière suivante
\[
\Psi(x) = -\mu' f(-x)F(x),
\]
en faisant toujours
\[
f(x) = e^{\lambda(x-iK')}\chi(x),
\]
de sorte que les deux facteurs $f(-x)$ et $F(x)$ soient encore des fonctions de seconde espèce à multiplicateurs réciproques. Nous aurons d'abord
\[
\Psi(x)\Psi(-x) = \mu'^2 f(x)f(-x)F(x)F(-x),
\]
et, en employant l'égalité, qu'il est facile d'établir:
\[
\mu'f(x)f(-x) = -k^2(\sn^2x - \sn^2\omega),
\]
on parvient à cette relation
\[
\Psi(x)\Psi(-x) = (-1)^{n+1}k^2
  \left(\sn^2x-\sn^2\omega\right) \Phi(x),
\]
dont on va voir l'importance. Formons à cet effet l'expression de $\Psi(x)$ qui s'obtiendra sous forme linéaire au moyen des dérivées successives de $k^2\sn^2 x$, puisque cette fonction, comme celles qui ont été précédemment introduites, a pour seul pôle $x = iK'$. Nous déduirons pour cela un développement, suivant les puissances croissantes de $\varepsilon$, de l'équation
\begin{align*}
\Psi(iK'+\varepsilon) &= -f(iK'-\varepsilon)F(iK'+\varepsilon) \\
  &= \left( \frac{1}{\varepsilon}-H_0+H_1\varepsilon-H_2\varepsilon^2+\ldots\right)
     \left( \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
            \frac{h_2}{\varepsilon^{n-4}} + \ldots \right),
\end{align*}
développement que je représenterai par la formule
\[
\Psi(iK'+\varepsilon) = \frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n} +
  \frac{\alpha_1}{\varepsilon^{n-1}} + \ldots + \frac{\alpha_i}{\varepsilon^{n-i}} + \ldots,
\]
en posant
\[
\alpha_0 = -H_0, \quad \alpha_1 = H_1\Sic{140}, \quad \ldots,
\]
et nous observerons immédiatement que cette série ne contient point le terme $\frac{\alpha_{n-1}}{\varepsilon}$. On a effectivement, pour $n = 2\nu$,
\[
\alpha_{n-1} = H_{2\nu-1} + h_1H_{2\nu-3} + h_2H_{2\nu-5} +
  \ldots + h_{\nu-1}H_1+h_{\nu},
\]
puis, en supposant $n = 2\nu-1$,
\[
\alpha_{n-1} = -(H_{2\nu-2} + h_1H_{2\nu-4} + h_2H_{2\nu-6} + \ldots + h_{\nu-1}H_0).
\]
\Pg{136} Or on voit que, d'après les équations obtenues pour la détermination de $\omega$ et $\lambda$, au \S~\Go{\Here-46}{XLV}, le coefficient $\alpha_{n-1}$ est nul dans les deux cas. La partie principale du développement de $\Psi(iK'+\varepsilon)$, à laquelle nous joindrons le terme indépendant de $\varepsilon$, est donc
\[
\frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n}
  +\frac{\alpha_1}{\varepsilon^{n-1}} + \ldots +
  \frac{\alpha_{n-2}}{\varepsilon^2} + \alpha_n.
\]
On en conclut, quand $n = 2\nu$,
\begin{align*}
  \Psi(x) = &-\frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)} +
            \alpha_0\frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)} \\
            &-\alpha_1\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} + \ldots +
            \alpha_{2\nu-2}(k^2\sn^2x)+ \alpha,
\end{align*}
la constante ayant pour valeur
\[
\alpha = \alpha_{2\nu} - \alpha_{2\nu-2}s_0 - \alpha_{2\nu-4}\frac{s_1}{3}
         - \ldots - \alpha_0\frac{s_{\nu-1}}{2\nu-1},
\]
puis, dans le cas de $n = 2\nu-1$,
\begin{align*}
  \Psi(x) = & + \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)} -
            \alpha_0\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} \\
            & + \alpha_1\frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-3)\Sic{141}} - \ldots +
            \alpha_{2\nu-3}(k^2\sn^2x) + \alpha,
\end{align*}
en posant
\[
\alpha = \alpha_{2\nu-1} - \alpha_{2\nu-3}s_0 - \alpha_{2\nu-5}\frac{s_1}{3}
         - \ldots - \alpha_1\frac{s_{\nu-2}}{2\nu-3} - \frac{s_{\nu-1}}{2\nu-1}.
\]
Soit maintenant $\sn^2x=t$; les expressions auxquelles nous venons de parvenir prendront cette nouvelle forme, à savoir
\[
\Psi(x) = G(t) + \sqrt{R(t)}G_1(t),
\]
où $G(t)$ et $G_1(t)$ sont des polynômes entiers en $t$ des degrés $\nu$ et $\nu-1$ dans le premier cas, $\nu$ et $\nu-2$ dans le second. Observons aussi que, le radical $\sqrt{R(t)}$ changeant de signe avec $x$, d'après la condition
\[
\sqrt{R(t)} = \sn x\cn x\dn x,
\]
on aura
\[
\Psi(-x) = G(t) - \sqrt{R(t)}G_1(t);
\]
nous concluons donc de l'égalité donnée plus haut
\[
\Psi(x)\Psi(-x) = (-1)^{n+1}k^2
  \left(\sn^2x-\sn^2\omega\right) \Phi(x),
\]
\Pg{137} la suivante:
\[
G^2(t) - R(t)G_1^2(t) = (-1)^{n+1}k^2
  \left(t-\sn^2\omega\right) \Pi(t).
\]
Cette forme de relation est bien connue par le théorème d'Abel pour l'addition des intégrales elliptiques, et l'on sait que les polynômes $G(t)$, $G_1(t)$, étant des degrés donnés tout à l'heure, se trouvent, à un facteur constant près, déterminés par la condition que l'expression
\[
G^2(t) - R(t)G_1^2(t)
\]
soit divisible par $\Pi(t)$. Il suffit, par conséquent, de nous reporter à l'équation obtenue au \S~\Go{\Here-50}{XLIX}, à savoir:
\[
N\varphi^2(t) - R(t)\psi^2(t) = \Pi(t) \left(gt-g'\right),
\]
pour en conclure le résultat que nous avons annoncé
\[
\sn^2\omega = \frac{g'}{g}.
\]
Mais nous voyons, de plus, qu'on peut poser
\[
\rho\left[G(t) + \sqrt{R(t)}G_1(t)\right] =
  \sqrt{N}\varphi(t) + \sqrt{R(t)}\psi(t),
\]
$\rho$ désignant une constante. Voici maintenant les conséquences à tirer de cette relation.

Je supposerai que l'on ait $n = 2\nu$; les polynômes $\varphi(t)$ et $\psi(t)$, dont les coefficients doivent être regardés comme connus et, si l'on veut, exprimés sous forme entière en $h$, seront alors des degrés $\nu$ et $\nu-1$. Cela étant, revenons à la variable primitive en faisant $t=\sn^2x$, on pourra mettre $\sqrt{R(t)}\psi(t)$ et $\varphi(t)$ sous la forme suivante, à savoir:
\begin{align*}
  \sqrt{R(t)}\psi(t) &= {}- a \frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)}
                        - a' \frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} - \ldots \\
          \varphi(t) &= {}+ b \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)}
                        + b' \frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-2)} + \ldots.
\end{align*}
Nous aurons donc cette expression de la fonction $\Psi(x)$:
\begin{multline*}
\rho\Psi(x) =
  - a \frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)}
  - a'\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} - \ldots \\
+ \sqrt{N}\left[
    b \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)}
  + b'\frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-2)} + \ldots
\right],
\end{multline*}
où les constantes $a$, $a'$, \ldots, $b$, $b'$, \ldots\ sont déterminées linéairement par les coefficients de $\varphi(t)$ et $\psi(t)$.

\leavevmode\Pg{138}Or on en déduit, en faisant $x=iK'+\varepsilon$ et se rappelant qu'on a supposé $n = 2\nu$, l'égalité suivante:
\[
\rho\left( \frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n} +
  \frac{\alpha_1}{\varepsilon^{n-1}} + \ldots \right) =
  \frac{a}{\varepsilon^{n+1}} + \frac{a'}{\varepsilon^{n-1}} + \ldots + \sqrt{N}
  \left( \frac{b}{\varepsilon^n} + \frac{b'}{\varepsilon^{n-2}} + \ldots\right),
\]
d'où nous tirons
\begin{alignat*}{2}
  & \rho &&= a, \\
  & \rho \alpha_0 &&= b \rlap{$\sqrt{N},$} \\
  & \rho \alpha_1 &&= a', \\
\dotfillalignat
\end{alignat*}
Éliminons l'indéterminée $\rho$ et remplaçons les coefficients $\alpha_0$, $\alpha_1$, \ldots\ par leurs valeurs \S~\Go{\Here-51}{L} (p.~\Go{\Here-p-135}{135}); on aura ces relations
\begin{gather*}
\lambda = - \frac{b\sqrt{N}}{a}, \\
h_1 + \tfrac{1}{2}(\lambda^2 - \Omega) = \frac{a'}{a},\\
\dotfillgather
\end{gather*}
La première donne l'expression de $\lambda$, et nous reconnaissons, par cette voie, qu'elle ne contient d'autre irrationalité que $\sqrt{N}$. On obtiendrait la même conclusion dans le cas de $n = 2\nu-1$, et c'est le résultat que j'avais principalement en vue d'établir, après avoir démontré que $\sn^2\omega$ est une fonction rationnelle de $h$. L'étude des solutions de Lamé qui correspondent aux racines de l'équation $N = 0$ nous permettra, comme on va le voir, d'aller plus loin et d'approfondir davantage la nature de ces expressions de $\lambda$ et $\sn^2\omega$.

\setcounter{footnote}{0}\PaperStart{52}{§ LI. Les quatre espèces de solutions doublement périodiques}
\SectionHead{LI.}
On a vu au \S~\Go{\Here-50}{XLIX} (p.~\Go{\Here-p-133}{133}) que l'intégrale générale de l'équation différentielle n'est plus représentée, lorsqu'on a $N = 0$, par la formule
\[
y = CF(x) + C'F(-x),
\]
le rapport $\frac{F(x)}{F(-x)}$ se réduisant alors à une constante, et, comme conséquence, nous avons établi que les multiplicateurs de la fonction de seconde espèce deviennent, au signe près, égaux à l'unité. Suivant les diverses combinaisons des signes de $\mu$ et $\mu'$, nous pouvons donc avoir des solutions \Pg{139} particulières de quatre espèces, caractérisées par les relations suivantes:
\begin{align*}
\tag*{(I)}  F(x+2K) &= -F(x),  & F(x+2iK') &= +F(x), \\
\tag*{(II)} F(x+2K) &= -F(x),  & F(x+2iK') &= -F(x), \\
\tag*{(III)}F(x+2K) &= +F(x),  & F(x+2iK') &= -F(x), \\
\tag*{(IV)} F(x+2K) &= +F(x),  & F(x+2iK') &= +F(x).
\end{align*}
Toutes existent en effet, et les trois premières, où $F(x)$ a successivement la périodicité de $\sn x$, $\cn x$, $\dn x$, s'obtiennent en faisant, dans l'expression générale de cette formule, $\lambda = 0$, conjointement avec $\omega=0$, $\omega=K$, $\omega=K+iK'$. Nous remarquerons, pour l'établir, que, les valeurs de l'élément simple
\[
f(x) = e^{\lambda(x-iK')} \chi(x)
\]
étant alors $f(x) = k\sn x, ik\cn x, i\dn x$, dans ces trois cas, les développements en série de $f(iK'+ \varepsilon)$ ne contiennent que des puissances impaires de $\varepsilon$, de sorte que les coefficients désignés par $H_i$ s'évanouissent tous pour des valeurs paires de l'indice. Des deux conditions obtenues au \S~\Go{\Here-46}{XLV} (p.~\Go{\Here-p-123}{123}), pour la détermination de $\omega$ et $\lambda$, à savoir:
\begin{align*}
H_{2\nu-1} + h_1 H_{2\nu-3} + h_2 H_{2\nu-5} + \ldots + h_{\nu-1} H_1 + h_{\nu} &= 0,\\
2\nu H_{2\nu} + (2\nu - 2)h_1 H_{2\nu-2} + (2\nu-4)h_2 H_{2\nu-4} + \ldots + 2h_{\nu-1} H_2 &= 0,
\end{align*}
dans le cas de $n=2\nu$; puis, en supposant $n=2\nu - 1$,
\begin{align*}
H_{2\nu-2} + h_1 H_{2\nu-4} + h_2 H_{2\nu-6} + \ldots + h_{\nu-1} H_0 &= 0,\\
(2\nu-1) H_{2\nu-1} + (2\nu-3) h_1 H_{2\nu-3} + \ldots + h_{\nu-1} H_1 - h_{\nu} &= 0;
\end{align*}
on voit ainsi qu'une seule subsiste et détermine la constante $h$, l'autre étant satisfaite d'elle-même.

Mais soit, pour plus de précision,
\begin{align*}
k\sn(iK' + \varepsilon)  &= \frac{1}{\varepsilon} + p_1 \varepsilon + p_2 \varepsilon^3 + \ldots + p_i \varepsilon^{2i-1} + \ldots,\\
ik\cn(iK' + \varepsilon) &= \frac{1}{\varepsilon} + q_1 \varepsilon + q_2 \varepsilon^3 + \ldots + q_i \varepsilon^{2i-1} + \ldots,\\
i\dn(iK' + \varepsilon)  &= \frac{1}{\varepsilon} + r_1 \varepsilon + r_2 \varepsilon^2\Sic{142} + \ldots + r_i \varepsilon^{2i-1} + \ldots;
\end{align*}
je poserai, dans le cas de $n = 2\nu$,
\begin{alignat*}{5}
P &= p_{\nu} &&+ h_1 p_{\nu-1} &&+ h_2 p_{\nu-2} &&+ \ldots + h_{\nu-1} p_1 &&+ h_{\nu},\\
Q &= q_{\nu} &&+ h_1 q_{\nu-1} &&+ h_2 q_{\nu-2} &&+ \ldots + h_{\nu-1} q_1 &&+ h_{\nu},\\
R &= r_{\nu} &&+ h_1 r_{\nu-1} &&+ h_2 r_{\nu-2} &&+ \ldots + h_{\nu-1} r_1 &&+ h_{\nu};
\end{alignat*}
\Pg{140} puis, en supposant $n=2\nu - 1$,
\begin{alignat*}{4}
P &= (2\nu-1) p_{\nu} &&+ (2\nu-3) h_1 p_{\nu-1} &&+ \ldots + h_{\nu-1} p_1 &&- h_{\nu},\\
Q &= (2\nu-1) q_{\nu} &&+ (2\nu-3) h_1 q_{\nu-1} &&+ \ldots + h_{\nu-1} q_1 &&- h_{\nu},\\
R &= (2\nu-1) r_{\nu} &&+ (2\nu-3) h_1 r_{\nu-1} &&+ \ldots + h_{\nu-1} r_1 &&- h_{\nu};
\end{alignat*}
cela étant, les équations
\[
P=0, \quad Q=0, \quad R=0
\]
détermineront les valeurs particulières de $h$ auxquelles correspondent les trois espèces de solutions que nous avons considérées, et l'on voit que dans les deux cas elles sont toutes du degré $\nu$.

Il ne nous reste plus maintenant qu'à obtenir les solutions de la quatrième espèce dont la périodicité est celle de $\sn^2x$, mais elles se déduisent moins immédiatement que les précédentes de l'expression générale de $F(x)$; il est nécessaire, en effet, de supposer alors la constante $\lambda$ et $\sn \omega$ infinis; je donnerai en premier lieu une méthode plus directe et plus facile pour y parvenir.

Soit d'abord $n=2\nu$; je remarque que toute solution de l'équation différentielle par une fonction doublement périodique de première espèce résulte du développement
\[
y = \frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots + \frac{h_{\nu-1}}{\varepsilon^2} + h_{\nu},
\]
et sera donnée par l'expression
\begin{multline*}
F(x) =     \frac{D_x^{2\nu-2} (k^2\sn^2 x)}{\Gamma(2\nu)}
     + h_1 \frac{D_x^{2\nu-4} (k^2\sn^2 x)}{\Gamma(2\nu-2)} + \ldots
     + h_{\nu-1}              (k^2\sn^2 x) \\
     + h_{\nu} - h_{\nu-1} s_0 - h_{\nu-2} \frac{s_1}{3} - \ldots
     - h_1\frac{s_{\nu-2}}{2\nu-3} - \frac{s_{\nu-1}}{2\nu-1}.
\end{multline*}

Cela étant, disposons de $h$ de manière à avoir
\[
F(iK' + \varepsilon) = \frac{1}        {\varepsilon^{2\nu}}
                     + \frac{h_1}      {\varepsilon^{2\nu-2}} + \ldots
                     + \frac{h_{\nu-1}}{\varepsilon^{2}} + h_{\nu}
                     + h_{\nu+1} \varepsilon^2,
\]
ce qui donne la condition
\[
\nu s_{\nu} + (\nu-1)h_1 s_{\nu-1} + (\nu-2)h_2 s_{\nu-2} + \ldots + h_{\nu-1} s_1 = h_{\nu+1};
\]
je dis que la fonction doublement périodique
\[
D_x^2 F(x) - \left[n(n+1)k^2 \sn^2 x + h\right] F(x)
\]
\Pg{141} est nécessairement nulle. Si, après avoir posé $x=iK'+\varepsilon$, on la développe en effet suivant les puissances croissantes de $\varepsilon$, non seulement la partie principale, mais le \Example{70}terme indépendant disparaîtront, comme on l'a vu au \S~\Go{\Here-45}{XLIV}, p.~\Go{\Here-p-121}{121}. De ce que la partie principale n'existe pas, on conclut que la fonction est constante; enfin cette constante elle-même est nulle, puisqu'elle s'exprime linéairement et sous forme homogène par le terme indépendant de $\varepsilon$, et les coefficients des divers termes en $\frac{1}{\varepsilon}$.

Soit ensuite $n=2\nu-1$; le développement qu'on tire de l'équation différentielle, à savoir
\[
y = \frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-1}}{\varepsilon} + \ldots,
\]
contenant un terme en $\frac{1}{\varepsilon}$, on doit tout d'abord le faire disparaître en posant $h_{\nu-1} = 0$, pour en déduire une fonction doublement périodique de première espèce, qui sera de cette manière
\[
F(x) =  -\frac{D_x^{2\nu-3} (k^2 \sn^2 x)}{\Gamma(2\nu-1)}
  -h_1\frac{D_x^{2\nu-5} (k^2 \sn^2 x)}{\Gamma(2\nu-3)} - \ldots
  -h_{\nu-2}D_x          (k^2 \sn^2 x).
\]
Cela étant, et en nous bornant à la partie principale, on aura
\[
F(iK' + \varepsilon) =
    \frac{1}{\varepsilon^{2\nu-1}}
  + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-2}}{\varepsilon^3};
\]
il en résulte que, si on laisse indéterminée la constante $h$, le développement de l'expression
\[
D_x^2 F(x) - \left[ n(n+1)k^2 \sn^2 x + h \right] F(x),
\]
après avoir posé $x=iK'+\varepsilon$, commencera par un terme en $\frac{1}{\varepsilon^3}$. Mais faisons $h_{\nu-1} = 0$; comme on peut écrire alors
\[
F(iK' + \varepsilon) =
    \frac{1}{\varepsilon^{2\nu-1}}
  + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-2}}{\varepsilon^3}
  + \frac{h_{\nu-1}}{\varepsilon},
\]
on voit que ce développement commencera par un terme en $\frac{1}{\varepsilon}$, qui lui-même doit nécessairement s'évanouir, et il est ainsi prouvé que, sous la condition posée, le résultat de la substitution de la fonction $F(x)$, dans le premier membre de l'équation différentielle, ne peut être qu'une constante. J'ajoute que cette constante est nulle, le résultat de la substitution étant, comme $F(x)$, une fonction qui change de signe avec la variable. Soit \Pg{142} donc, dans le cas de $n = 2\nu$,
\[
S = \nu s_{\nu} + (\nu-1) h_1 s_{\nu-1} + (\nu-2) h_2 s_{\nu-2} + \ldots
  + h_{\nu-1} s_1 - h_{\nu+1};
\]
puis, en supposant $n = 2\nu-1$,
\[
S = h_{\nu-1},
\]
on voit que les équations
\[
P = 0, \quad Q = 0, \quad R = 0, \quad S=0
\]
déterminent les valeurs de $h$ auxquelles correspondent les quatre espèces de solutions doublement périodiques découvertes par Lamé, ces solutions ne se trouvant plus distinguées par leur expression algébrique, comme l'a fait l'illustre auteur, mais d'après la nature de leur périodicité. On voit aussi que la condition $N = 0$, d'où elles ont été tirées, se présente sous la forme
\[
PQRS = 0,
\]
et l'on vérifie immédiatement que le produit des quatre facteurs, dans les deux cas de $n = 2\nu$ et $n = 2\nu-1$, est bien du degré $2n+1$ et\Sic{143} $h$, comme nous l'avons établi pour $N$ au \S~\Go{\Here-50}{XLIX}, page~\Go{\Here-p-133}{133}.

Voici maintenant le procédé que j'ai annoncé pour déduire les solutions de la quatrième espèce de la solution générale.

\setcounter{footnote}{0}\PaperStart{53}{§ LII. Solutions de la quatrième espèce déduites de la solution générale}
\SectionHead{LII.}
Je reviens à l'élément simple
\[
f(x) = \frac{H'(0) H(x+\omega)}{\Theta(x)\Theta(\omega)} \,
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right]
        (x-iK') + \frac{i\pi\omega}{2K} },
\]
où $\lambda$ et $\sn\omega$ sont des fonctions déterminées de $h$; je les suppose infinies l'une et l'autre pour une certaine valeur de cette constante, et je me propose de reconnaître ce que devient, lorsqu'on attribue à $h$ cette valeur, l'expression de $f(x)$. Concevons, à cet effet, que $\lambda$ soit exprimé au moyen de $\omega$; je ferai
\[
\omega = iK' + \delta,
\]
ce qui donne, après une réduction facile,
\[
f(x) = \frac{H'(0) \Theta(x+\delta)}{\Theta(x) H(\delta)} \,
    e^{ \left[ \lambda - \frac{H'(\delta)}{H(\delta)} \right]
       (x-iK') + \frac{i\pi\delta}{K}\Sic{144} }.
\]
\Pg{143} Or nous avons, en développant suivant les puissances croissantes de~$\delta$
\[
\frac{H'(\delta)}{H(\delta)} = \frac{1}{\delta} - \left( s_0 - \frac{J}{K} \right) \delta
  - \frac{s_1 \delta^3}{3} - \frac{s_2 \delta^5}{5} - \ldots;
\]
cela étant, pour que l'exponentielle
\[
e^{\left[ \lambda - \frac{H'(\delta)}{H(\delta)} \right] (x-iK') }
\]
soit finie lorsqu'on fera $\delta = 0$, on voit que $\lambda$ doit s'exprimer de telle manière en $\omega$ qu'on ait, en supposant $\omega = iK' + \delta$,
\[
\lambda = \frac{1}{\delta} + \lambda_0 + \lambda_1\delta + \ldots.
\]
Cette forme de développement nous donne, en effet,
\[
\lambda - \frac{H'(\delta)}{H(\delta)} = \lambda_0
      + \left( \lambda_1 + s_0 - \frac{J}{K} \right) \delta + \ldots;
\]
on a d'ailleurs immédiatement
\begin{gather*}
\frac{H'(0)}{H(\delta)} = \frac{1}{\delta}
  + \left( s_0 - \frac{J}{K} \right) \frac{\delta}{2} + \ldots,\\
\frac{\Theta(x+\delta)}{\Theta(x)} = 1 + \frac{\Theta'(x)}{\Theta(x)} \delta + \ldots,
\end{gather*}
et nous en concluons l'expression
\[
f(x) = e^{\lambda_0 (x-iK')}
\left( \frac{1}{\delta} + X + X_1 \delta + \ldots \right),
\]
ou\Sic{145} le terme indépendant de $\delta$, qui sera seul à considérer, est
\[
X = \left( \lambda_1 + s_0 - \frac{J}{K} \right) (x-iK')
  + \frac{i\pi}{2K} + \frac{\Theta'(x)}{\Theta(x)}.
\]
Elle fait voir que les formules, pour $n = 2\nu$ et $n = 2\nu-1$,
\begin{align*}
F(x) &= -   \frac{D_x^{2\nu-1} f(x)}{\Gamma(2\nu)}
       -h_1\frac{D^{2\nu-3}\Sic{146} f(x)}{\Gamma(2\nu-2)} - \ldots
       -h_{\nu-1} D_x f(x),
\intertext{puis}
F(x) &= +\frac{D_x^{2\nu-2} f(x)}{\Gamma(2\nu-1)}
       +h_1 \frac{D^{2\nu-4}\Sic{147} f(x)}{\Gamma(2\nu-3)} + \ldots
       +h_{\nu-1} f(x),
\end{align*}
contiennent chacune un terme en $\frac{1}{\delta}$, qui est, pour la première,
\[
-e^{\lambda_0 (x-iK')}
  \left[ \frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu)}
    + h_1 \frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots + h_{\nu-1} \lambda_0 \right],
\]
\Pg{144} et dans la seconde
\[
e^{\lambda_0 (x-iK')}\left[ \frac{\lambda_0^{2\nu-2}}{\Gamma(2\nu-1)}
                         +h_1\frac{\lambda_0^{2\nu-4}}{\Gamma(2\nu-3)} + \ldots
                         +h_{\nu-1} \right].
\]
Il est donc nécessaire, afin d'obtenir des quantités finies en faisant $\delta = 0$, que $\lambda_0$ satisfasse à ces équations
\begin{align*}
\frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu)}
  + h_1\frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots + h_{\nu-1}\lambda_0 &= 0,\\
\frac{\lambda_0^{2\nu-2}}{\Gamma(2\nu-1)} + h_1\frac{\lambda_0^{2\nu-4}}{\Gamma(2\nu-3)}
  + \ldots + h_{\nu-1} &= 0.
\end{align*}
Cela étant, les expressions de $F(x)$ se transforment de la manière suivante.

Soit, en général,
\[
f(x) = e^{\lambda x} X,
\]
en désignant par $\lambda$ et $X$ une constante et une fonction quelconques. On voit aisément que la quantité
\[
AD^n_x f(x) + A_1 D_x^{n-1} f(x) + \ldots + A_n f(x),
\]
si l'on admet la relation
\[
A \lambda^n + A_1 \lambda^{n-1} + \ldots + A_n = 0,
\]
s'exprime, au moyen de la nouvelle fonction
\[
f_1(x) = e^{\lambda x} D_x X,
\]
par la formule
\begin{align*}
AD_x^{n-1} f_1(x) &+ (A\lambda + A_1) D_x^{n-2} f_1(x) + \ldots\\
  &+(A \lambda^{n-1} + A_1 \lambda^{n-2} + \ldots + A_{n-1}) f_1(x).
\end{align*}

Dans le cas auquel nous avons été conduit, on tire immédiatement de la valeur de $X$ l'expression
\[
f_1(x) = e^{\lambda_0 (x-iK')} (\lambda_1 + s_0 - k^2 \sn^2 x),
\]
et nous obtenons par conséquent pour $F(x)$ le produit, par l'exponentielle $e^{\lambda_0 x}$, d'une fonction doublement périodique de première espèce, composée linéairement avec les dérivées de $\sn^2x$. L'analyse précédente, en établissant l'existence de ce genre de solutions de l'équation différentielle, les rattache aux valeurs de $h$ qui rendent à la fois infinies les constantes $\lambda$ et $\sn\omega$; on voit aussi que, dans le cas particulier où $\lambda_0$ est nul, elles donnent bien les fonctions que je me suis proposé de déduire de la \Pg{145} solution générale. Mais revenons à la première forme qui a été obtenue au moyen de la fonction
\[
f(x) = e^{\lambda_0 (x-iK')} \left( \frac{1}{\delta} + X + X_1\delta + \ldots \right).
\]

Le terme $\frac{e^{\lambda_0(x-iK')}}{\delta}$ disparaissant, comme nous l'avons vu dans l'expression de $F(x)$, il est permis de prendre plus simplement à la limite, pour $\delta = 0$,
\[
f(x) = e^{\lambda_0(x-iK')} X.
\]

Cette fonction joue donc le rôle d'élément simple; il est facile, lorsqu'on fait $x = iK'+\varepsilon$, d'obtenir son développement et d'avoir ainsi les quantités qui remplacent, dans le cas présent, les coefficients désignés en général par $H_0$, $H_1$, etc. Nous avons en effet, pour $x = iK'+\varepsilon$,
\[
X = \left( \lambda_1 + s_0 - \frac{J}{K} \right) \varepsilon
  + \frac{H'(\varepsilon)}{H(\varepsilon)} = \frac{1}{\varepsilon}
  + \lambda_1 \varepsilon - \frac{s_1 \varepsilon^3}{3} - \frac{s_2 \varepsilon^5}{5}
  - \ldots.
\]
Multiplions par $e^{\lambda_0 \varepsilon}$ les deux membres, et soit
\[
e^{\lambda_0\varepsilon} X = \tfrac{1}{2}\Sic{148} + S_0 + S_1\varepsilon + \ldots + S_i\varepsilon^i,
\]
nous trouverons
\begin{align*}
S_0 &= \lambda_0,    \\
S_1 &= \frac{\lambda^2_0}{1 \cntrdot 2} + \lambda_1,\\
S_2 &= \frac{\lambda^3_0}{1 \cntrdot 2 \cntrdot 3} + \lambda_1 \lambda_0, \\
S_3 &= \frac{\lambda^4_0}{1\cntrdot 2\cntrdot 3\cntrdot 4}
     + \lambda_1\frac{\lambda^2_0}{1 \cntrdot 2} - \frac{s_1}{3},\\
\dotfillalign,
\end{align*}
$S_i$ étant, en général, un polynôme du degré $i + 1$ en $\lambda_0$, où n'entrent que des puissances impaires ou des puissances paires, suivant que l'indice est pair ou impair. Les conditions données au \S~\Go{\Here-46}{XLV} (p.~\Go{\Here-p-123}{123}) conduisent donc, dans les deux cas de $n=2\nu$, $n = 2\nu-1$, en y joignant l'équation en $\lambda_0$ précédemment trouvée, à ces trois relations
\begin{align*}
     \frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu  )}
+ h_1\frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots
   + h_{\nu-1} \lambda_0 &= 0, \\
S_{2\nu-1} + h_1 S_{2\nu-3} + h_2 S_{2\nu-5} + \ldots + 2h_{\nu-1}S_1\Sic{149} + h_{\nu} &= 0,\\
2\nu S_{2\nu} + (2\nu-2)h_1 S_{2\nu-2} + (2\nu-4)h_2 S_{2\nu-4} + \ldots
  + 2h_{\nu-1} S_2 &=0,
\end{align*}
\Pg{146} lorsque l'on suppose $n=2\nu$, puis
\begin{gather*}
         \frac{\lambda^{2\nu-2}_0}{\Gamma(2\nu-1)}
   + h_1 \frac{\lambda^{2\nu-4}_0}{\Gamma(2\nu-3)} + \ldots + h_{\nu-1} = 0, \\
S_{2\nu-2} + h_1 S_{2\nu-4} + h_2 S_{2\nu-6} + \ldots + h_{\nu-1} S_0 = 0,\\
(2\nu-1)S_{2\nu-1} + (2\nu-3)h_1 S_{2\nu-3} + \ldots + h_{\nu-1} S_1 - h_{\nu} = 0
\end{gather*}
pour $n = 2\nu-1$. Elles donnent le moyen d'obtenir directement, et sans supposer la connaissance de la solution générale, les trois quantités $\lambda_0$, $\lambda_1$ et $h$. Elles montrent aussi qu'on a en particulier la valeur $\lambda_0=0$, à laquelle correspondent les solutions de Lamé. Effectivement, lorsque $\lambda_0$ est supposé nul, on obtient
\[
S_{2i} = 0, \quad S_1 = \lambda_1, \quad S_{2i+1} = -\frac{s_i}{2i+1};
\]
cela étant, dans le cas de $n = 2\nu$, la première et la troisième équation sont satisfaites d'elles-mêmes; la deuxième, devenant
\[
-\frac{s_{\nu-1}}{2\nu-1} - h_1\frac{s_{\nu-2}}{2\nu-3} - h_2\frac{s_{\nu-3}}{2\nu-5}
  + \ldots + h_{\nu-1} \lambda_1 + h_{\nu} = 0,
\]
ne détermine que $\lambda_1$. Il est donc nécessaire de recourir à l'une des relations en nombre infini qui ont été données au \S~\Go{\Here-47}{XLVI} (p.~\Go{\Here-p-125}{125}), sous ces formes:
\[
\mathfrak{H}_i = 0, \quad \mathfrak{H}_{2i} = h_{i+\nu}, \quad
   \mathfrak{H}_{2i+2\nu+1} = Ch'_i.
\]

La plus simple est
\[
\mathfrak{H}_2 = h_{\nu+1},
\]
ou bien
\begin{multline*}
-\nu(2\nu+1) H_{2\nu+1}\Sic{150} + (\nu-1)(2\nu-1) h_1 H_{2\nu-1} \\
+ (\nu-2)(2\nu-3) h_2 H_{2\nu-3} + \ldots + 3h_{\nu-1} H_3 + h_{\nu+1} = 0,
\end{multline*}
et nous en tirons immédiatement
\[
-\nu s_{\nu} - (\nu-1)h_1 s_{\nu-1} - (\nu-2)h_2 s_{\nu-2} - \ldots - h_{\nu-1} s_1
   +h_{\nu+1} = 0,
\]
ce qui est l'équation en $h$ précédemment trouvée.

En dernier lieu et pour le cas de $n = 2\nu-1$, nos trois relations se trouvent vérifiées si l'on fait $h_{\nu-1}=0$; on retrouve donc encore de cette manière le résultat auquel nous étions précédemment parvenu par une méthode toute différente.

\LastLine{Fin du premier fascicule.}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Title, dedication, introduction}
\TitleOfPrint{On Some Applications}{of}{Elliptic Functions}{by Mr.\ Ch.\ Hermite}{Paris}{Gauthier-Villars, printer and bookseller}{of the Comptes rendus of the sessions of the Academy of Sciences,\\successor to Mallet-Bachelier}{Quai des Augustins, 55}{1885}
\Dedication{To the memory of C.~W.\ Borchardt}
\HEAD{\Pg{1}On some applications of elliptic functions}
The analytical theory of heat gives a \Example{20}partial differential equation for the important question of the equilibrium of temperatures in a homogeneous solid body subject to constant heat sources, and the integration of this equation in the case of the ellipsoid was one of the beautiful discoveries to which the name of Lamé is attached. The results of the illustrious \Example{34}geometer come chiefly from a thorough study of a \Example{22}linear differential equation of the second order, which I will write in the notation of the theory of \Example{26}elliptic functions as follows:
\[
\frac{d^2 y}{dx^2} = \left[ n(n+1) k^2 \sn^2 x + h \right] y,
\]
where $k$ is the \Example{42}modulus, $n$ an integer, and $h$ a constant. Lamé showed that, for suitable values of this constant, the equation is satisfied by \Example{57}polynomials in $\sn x$:
\[
y = \sn^n x + h_1 \sn^{n-2} x + h_2 \sn^{n-4} x + \ldots,
\]
whose terms are all of the same parity, and also by the following expressions:
\begin{alignat*}{4}
&y &&= (\sn^{n-1} x + h_1' \sn^{n-3} x &&+ h_2' \sn^{n-5} x &&+ \ldots) \cn x, \\
&y &&= (\sn^{n-1} x + h_1'' \sn^{n-3} x &&+ h_2'' \sn^{n-5} x &&+ \ldots) \dn x, \\
&y &&= (\sn^{n-2} x + h_1''' \sn^{n-4} x &&+ h_2''' \sn^{n-6} x &&+ \ldots) \cn x \dn x.
\end{alignat*}

Mr. Liouville then brought the second solution of the differential equation into the physical problem, and from it he drew theorems of the greatest interest\footnote{\textit{Comptes rendus}, 1845, first half, pp.~1386 and 1609; \textit{Journal de Mathématiques}, vol.~XI, pp.~217 and 261.}. It was this same second solution, whose nature and properties Mr. Heine studied in depth, that showed how these two kinds of \Example{27}Lamé functions are analogous to \Pg{2} \Example{29}spherical harmonics and how they are related to the theory of algebraic continued fractions. We also owe to the eminent geometer the extension of his profound investigations to much more general linear differential equations of the second order, which are related to \Example{37}Abelian integrals as Lamé's is to elliptic functions\footnote{\textit{Journal de Crelle} (\textit{Beitrag zur Theorie der Anziehung und der Wärme}, vol.~29); \textit{Journal de M.~Borchardt} (\textit{Ueber die Laméschen Functionen; Einige Eigenschaften der Laméschen Functionen}, in vol.~56, and \textit{Die Laméschen Functionen verschiedener Ordnungen}, vol.~57). The first of these memoirs, published in 1845 but dated April~19, 1844, contains an application of the second solution of Lamé's equation; Mr.~Heine therefore discovered this second solution independently of Mr.~Liouville's work and at the same time.}.

I have taken a different point of view, setting out to find the \Example{39}general integral of this equation, whatever $h$ may be, and that is the main purpose of the investigations that follow. We will see that the solution is always, as in the special cases considered by Lamé, a \Example{30}single-valued function of the variable, but that it is no longer doubly periodic. It is in fact given by the formula
\[
y = C F(x) + C' F(-x),
\]
where the function $F(x)$, which satisfies these two conditions
\begin{alignat*}{2}
&F(x + 2 K) &&= \mu F(x),\\
&F(x + 2iK') &&= \mu' F(x),
\end{alignat*}
in which the factors $\mu$ and $\mu'$ are constants, can be expressed as follows. Let us put, for the moment,
\[
\Phi(x) = \frac{H(x+\omega)}{\Theta(x)}\,
e^{\left[\lambda-\frac{\Theta'(\omega)}{\Theta(\omega)} \right] x}.
\]
We will then have
\[
F(x) = D^{n-1}_{x} \Phi(x)
- A_1 D^{n-3}_{x} \Phi(x)
+ A_2 D^{n-5}_{x} \Phi(x)
- \ldots;
\]
the quantities $\sn^2 \omega$ and $\lambda^2$ are rational functions of the modulus and of $h$, and the coefficients $A_1$, $A_2$, \ldots, are integral functions. For example, we have
\begin{align*}
A_1 &= \dfrac{(n-1)(n-2)}{2(2n-1)}
\left[ h + \dfrac{n(n+1)(1+k^2)}{3} \right], \\
A_2 &= \dfrac{ (n-1) (n-2) (n-3) (n-4) }{ 8 (2n-1) (2n-3) } \\
\times& \left[ h^2 + \dfrac{2n (n+1) (1+k^2)}{3} h
 + \dfrac{n^2 (n+1)^2}{9} (1+k^2)^2
  - \dfrac{2n (n+1) (2n-1)}{15} (1-k^2+k^4) \right],\\
&\qquad\dotfillgather.
\end{align*}

\leavevmode\Pg{3}Before treating the general case in which the number $n$ is arbitrary, I will take up the particular cases $n=1$ and $n=2$. The first applies to the rotation of a \Example{6}rigid body about a fixed point when there are no \Example{31}accelerating forces, and will lead us to the formulas given by Jacobi in his admirable memoir on this question (\textit{Œuvres complètes}, vol.~II, p.~139, and \textit{Comptes rendus}, July~30, 1849). In connection with this case I will also take up the problem of finding the equilibrium shape of a spring, on which Binet and Wantzel have worked (\textit{Comptes rendus}, 1844, first half, pp.~1115 and 1197). The second concerns the \Example{51}spherical pendulum, and so I will have brought together some of the most important applications of the theory of elliptic functions that have been made so far.

\setcounter{footnote}{0}\PaperStart{2}{§ I. Functions F(x) with constant multipliers; simple elements}
\SectionHead{I.}
The method I am going to present for integrating \Example{21}Lamé's equation rests chiefly on expressing, in terms of the quantities $\Theta(x)$, $H(x)$, \ldots, the functions $F(x)$ that satisfy the conditions stated a moment ago:
\begin{alignat*}{3}
&F(x + 2 K) &&= \mu && F(x),\\
&F(x + 2iK') &&= \mu' && F(x).
\end{alignat*}
These expressions are found as follows:

Let us put, with $A$ denoting a constant factor,
\[
f(x) = A \frac{H(x+\omega) e^{\lambda x}}{H(x)};
\]
the fundamental relations
\begin{alignat*}{2}
&H(x+2 K) &&= -H(x),\\
&H(x+2iK') &&= -H(x) e^{-\frac{i\pi}{K} (x+iK')}
\end{alignat*}
will give us these:
\begin{alignat*}{2}
&f(x+2 K) &&= f(x) e^{2\lambda K},\\
&f(x+2iK') &&= f(x) e^{-\frac{i\pi\omega}{K} + 2i\lambda K'}.
\end{alignat*}

Choosing $\omega$ and $\lambda$, then, so that
\begin{alignat*}{2}
&\mu &&= e^{2\lambda K} ,\\
&\mu' &&= e^{-\frac{i\pi\omega}{K} + 2i\lambda K' },
\end{alignat*}
\Pg{4} we see that the quotient $\frac{F(x)}{f(x)}$ belongs to the class of \Example{24}doubly periodic functions, whence this first general form, which we will often use:
\[
F(x) = f(x) \Phi(x),
\]
the function $\Phi(x)$ being subject only to the conditions
\[
\Phi(x + 2 K ) = \Phi(x), \qquad
\Phi(x + 2iK') = \Phi(x).
\]

Here is a second form, fundamental to our purpose. I note that the relations
\begin{alignat*}{3}
& f(x + 2K ) &&= \mu && f(x),\\
& f(x + 2iK') &&= \mu' && f(x),
\end{alignat*}
imply
\begin{alignat*}{3}
& f(x - 2K) &&= \tfrac{1}{\mu } && f(x),\\
& f(x - 2iK') &&= \dfrac{1}{\mu'} && f(x),
\end{alignat*}
so that the product
\[
\Phi(z) = F(z) f(x-z)
\]
will, whatever $x$ may be, be a doubly periodic function of $z$. This being so, we will calculate the \Example{63}residues of $\Phi(z)$ at the various values of the argument at which it becomes infinite inside the \Example{62}rectangle of periods; and by setting their sum equal to zero, we will immediately get the expression we are looking for. For this, notice that $f(x)$ becomes infinite only once, at $x = 0$, and that its residue has the value
\[
  \frac{AH(\omega)}{H'(0)},
\]
so we may choose $A$ to make it equal to one. With this choice, then, let us put
\[
  f(x) = \frac{ H'(0) H(x+\omega)e^{\lambda x} }{ H(\omega) H(x) }.
\]
We see that the residue of $\Phi(z)$ corresponding to the value $z = x$ will be $-F(x)$. We next find those arising from the \Example{56}poles of $F(z)$ \Pg{5} in the following form. Let $z = a$ be one of them, and accordingly, for infinitesimal $\varepsilon$, put
\begin{align*}
F(a+\varepsilon) &=
  A \varepsilon^{-1} +
  A_1 D_{\varepsilon} \varepsilon^{-1} +
  A_2 D_{\varepsilon}^2 \varepsilon^{-1} +
  \ldots +
  A_{\alpha} D_{\varepsilon}^{\alpha} \varepsilon^{-1} \\
  &\quad\ + a_0 + a_1 \varepsilon + a_2 \varepsilon^2 + \ldots, \\
f(x-a-\varepsilon) &=
  f(x-a) - \frac{\varepsilon}{1} D_x f(x-a) \\
&\quad\ +\frac{\varepsilon^2}{1 \cntrdot 2} D_x^2 f(x-a) -
  \ldots +
  \frac{(-1)^{\alpha} \varepsilon^{\alpha}}{1 \cntrdot 2 \ldots \alpha} D_x^{\alpha} f(x-a) + \ldots.
\end{align*}
The coefficient of the term in $\frac{1}{\varepsilon}$ in the product of the right-hand sides, which is the quantity we are looking for, is found at once by noting that
\[
D_{\varepsilon}^n \varepsilon^{-1} = (-1)^n \frac{1\cntrdot 2\ldots n}{\varepsilon^{n+1}},
\]
and is given by
\[
A f(x-a) + A_1 D_x f(x-a) +
A_2 D_x^2 f(x-a) + \ldots +
A_{\alpha} D_x^{\alpha} f(x-a).
\]
Setting the sum of the residues of the function $\Phi(z)$ equal to zero thus leads us to the relation
\[
F(x) = \sum \left[
A f(x-a) + A_1 D_x f(x-a) + \ldots +
A_{\alpha} D_x^{\alpha} f(x-a) \right],
\]
where, as we have said, the sign $\sum$ ranges over all the poles of $F(z)$ inside the rectangle of periods.

\setcounter{footnote}{0}\PaperStart{3}{§ II. The case of doubly periodic functions}
\SectionHead{II.}
The function $F(x)$ includes the doubly periodic functions. Taking the \Example{46}multipliers $\mu$ and $\mu'$ equal to one, I will now see what the result we have just reached gives under this assumption. First of all, the relations
\[
\mu = e^{2\lambda K}, \qquad
\mu' = e^{-\frac{i\pi\omega}{K} + 2i\lambda K' }
\]
necessarily give $\lambda=0$ and $\omega=2mK$, or, what comes to the same thing, $\omega=0$, with $m$ an integer; thus the quantity $f(x) = \frac{H'(0) H(x+\omega) }{ H(\omega) H(x)} e^{\lambda x}$ becomes infinite, and the formula seems inapplicable. But all that happens is that its analytical form changes, and the change is very easy to find, as we will see. In fact, if we suppose that $\lambda=0$ and that $\omega$ is infinitely \Pg{6} small, we have, on expanding in \Example{16}increasing powers of $\omega$,
\begin{gather*}
  \frac{H'(0)}{H(\omega)}
= \frac{1}{\omega}
+ \left( \frac{1+k^2}{6} - \frac{J}{2K}\right) \omega
+ \ldots,
\\
  \frac{H(x+\omega)}{H(x)}
= 1 + \frac{H'(x)}{H(x)}\omega + \ldots,
\end{gather*}
whence
\[
  f(x)
= \frac{1}{\omega} + \frac{H'(x)}{H(x)}
+ \left( \frac{1+k^2}{6} - \frac{J}{2K} \right) \omega
+ \ldots.
\]

On the other hand, note that the coefficients $A$, $A_1$, \ldots\ must be treated as depending on $\omega$, and in particular we will have
\[
  A = \mathrm{a} + \mathrm{a}'\omega + \ldots,
\]
where $\mathrm{a}$, $\mathrm{a}'$, \ldots\ denote the values of $A$ and its derivatives with respect to $\omega$ at $\omega = 0$. Leaving out the terms that contain $\omega$ as a factor, we therefore get
\[
  A f(x-a) = \frac{\mathrm{a}}{\omega} + \mathrm{a}'
+ \mathrm{a}\frac{H'(x-a)}{H(x-a)} + \ldots,
\]
and consequently
\[
  \sum A f(x-a)
= \frac{1}{\omega}\sum\mathrm{a} + \sum\mathrm{a}'
+ \sum\mathrm{a}\,\frac{H'(x-a)}{H(x-a)} + \ldots.
\]

Now we see that the coefficient of $\frac{1}{\omega}$ drops out, since the quantities $\mathrm{a}$ sum to zero as the residues of a doubly periodic function; and since differentiation gives at once, for $\omega = 0$,
\[
  D_x f(x)  = D_x  \frac{H'(x)}{H(x)}, \qquad
  D^2_x f(x) = D^2_x \frac{H'(x)}{H(x)}, \qquad\ldots,
\]
we arrive at the following expression, where $\mathrm{a}$, $\mathrm{a}_1$, \ldots, $\mathrm{a}_{\alpha}$ are the values of $A$, $A_1$, \ldots, $A_{\alpha}$ at $\omega = 0$:
\[
  F(x)
= \sum\mathrm{a}' + \sum\left[
  \mathrm{a}                   \dfrac{H'(x-a)}{H(x-a)}
+ \mathrm{a}_1      D_x        \dfrac{H'(x-a)}{H(x-a)} + \ldots
+ \mathrm{a}_{\alpha} D_x^{\alpha} \dfrac{H'(x-a)}{H(x-a)}
  \right].
\]

This is the formula that I established directly for doubly periodic functions in a \textit{Note sur la théorie des fonctions elliptiques} added to the sixth edition of Lacroix's \textit{Traité de Calcul différentiel et de Calcul intégral}.

\setcounter{footnote}{0}\PaperStart{4}{§ III. Quotients of products of Θ and H; the functions φ(x) and χ(x)}
\SectionHead{III.}
\leavevmode\Pg{7}To return to the general case and give some examples of how to determine the function $f(x)$, which serves as a \Example{18}simple element, and how to calculate the coefficients $A$, $A_1$, $A_2$, \ldots, I will consider these two expressions:
\begin{align*}
F(x)   &= \frac{\Theta (x+a) \Theta (x+b) \ldots \Theta(x+l) e^{\lambda x}}{\Theta^n(x)}, \\
F_1(x) &= \frac{H(x+a) H(x+b) \ldots H(x+l) e^{\lambda x}}{\Theta^n(x)},
\end{align*}
where $a$, $b$, \ldots, $l$ are $n$ constants. Their multipliers are easily found first, using the relations
\begin{alignat*}{2}
&\Theta(x+2K)  &&= +\Theta(x),\\
&H(x+2K)       &&= -H(x),     \\
&\Theta(x+2iK')&&= -\Theta(x) e^{-\frac{i\pi}{K}(x+iK')}, \\
&H(x+2iK')     &&= -H(x)      e^{-\frac{i\pi}{K}(x+iK')}.
\end{alignat*}
These show that if we put
\[
\omega = a + b + \ldots + l, \\
\]
and then, as before,
\begin{align*}
\mu &= e^{2\lambda K} , \\
\mu'&= e^{-\frac{i\pi\omega}{K} + 2i\lambda K'},
\end{align*}
we will have
\begin{alignat*}{5}
&F(x+2K ) &&= \mu &&F(x), &&\qquad F_1(x+2K ) &&= (-1)^n \mu F_1(x), \\
&F(x+2iK') &&= \mu'&&F(x), &&\qquad F_1(x+2iK') &&= \mu' \, F_1(x).
\end{alignat*}

It follows that when $n$ is even, the function
\[
f(x) = \frac{ H'(0) H(x+\omega) e^{\lambda x}}{H(\omega) H(x) },
\]
which has these quantities $\mu$ and $\mu'$ as its multipliers, can serve as a simple element for both our expressions. But this is no longer true of the second, $F_1(x)$, when $n$ is odd: we readily see that we \Pg{8} must then take as our simple element the function
\[
f_1(x) =
\frac{H'(0) \Theta(x+\omega) e^{\lambda x}}{\Theta(\omega) H(x)},
\]
so as to change the sign of the first multiplier, while the residue corresponding to $x = 0$ is still equal to one. This granted, since $F(x)$ and $F_1(x)$ become infinite only at $x = iK'$, it is the quantities $f(x-iK')$ and $f_1(x-iK')$ that will enter our formula. It is convenient to give them a notation of their own, and from now on we will denote the first by $\varphi(x)$ and the second by $\chi(x)$, noting that the relations
\begin{align*}
\Theta(x+iK') &=
iH(x) e^{-\frac{i\pi}{4K}(2x+iK')} ,\\
H(x+iK') &=
i\Theta(x) e^{-\frac{i\pi}{4K}(2x+iK')},
\end{align*}
once we replace $x$ in them by $-x$, readily give these values:
\begin{align*}
\varphi(x) &=
\frac{H'(0) \Theta(x+\omega) e^{\lambda x}}{\sqrt{\mu'} H(\omega) \Theta(x)}, \\
\chi(x) &=
\frac{H'(0) H(x+\omega) e^{\lambda x}}{\sqrt{\mu'} \Theta(\omega) \Theta(x)}.
\end{align*}

We now have to calculate, in the expansions of $F(iK'+\varepsilon)$ and $F_1(iK' + \varepsilon)$ in increasing powers of $\varepsilon$, the part that contains the negative powers of that quantity, which for short we might call the \Example{49}principal part. To this end, I note that if we put, for a moment,
\[
F(x) = \frac{\Pi(x)}{\Theta^n(x)}, \qquad
F_1(x) = \frac{\Pi_1(x)}{\Theta^n(x)},
\]
we will have
\[
F(iK' +\varepsilon) = \frac{\sqrt{\mu'} \Pi_1(\varepsilon)}{H^n(\varepsilon)}, \qquad
F_1(iK' +\varepsilon) = \frac{\sqrt{\mu'} \Pi(\varepsilon)}{H^n(\varepsilon)}.
\]

We will therefore expand $\Pi(\varepsilon)$ and $\Pi_1(\varepsilon)$ by Maclaurin's formula through the terms in $\varepsilon^{n-1}$, and multiply by the principal part of $\frac{1}{H^n(\varepsilon)}$, which, as we will see, is found by means of Mr.~Weierstrass's function:
\[
\Al(x)_1 = x - \frac{1+k^2}{6} x^3 + \frac{1+4k^2+k^4}{120} x^5 - \ldots.
\]

\leavevmode\Pg{9}Indeed, by the illustrious analyst's own definition, we have
\[
H(x) =
H'(0) e^{\frac{J x^2}{2K}} \Al(x)_1,
\]
and from it we deduce
\begin{align*}
\left[ \frac{H'(0)}{H(\varepsilon)} \right]^n
&=
e^{-\frac{n J \varepsilon^2}{2K}}
\left[ \varepsilon - \frac{1+k^2}{6} \varepsilon^3 +
\frac{1+4k^2+k^4}{120} \varepsilon^5 - \ldots \right]^{-n} \\
&=
e^{-\frac{n J \varepsilon^2}{2K}}
\left[ \frac{1}{\varepsilon^n} + \frac{n(1+k^2)}{6} \frac{1}{\varepsilon^{n-2}} + \ldots \right] \\
&=
\frac{1}{\varepsilon^n} +
n \left( \frac{1+k^2}{6} - \frac{J}{2K} \right) \frac{1}{\varepsilon^{n-2}} + \ldots.
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{§ IV. The case of two factors; integrals of products φ(x,a)φ(x,b)}
\SectionHead{IV.}
I will apply what precedes to the simplest case, taking $n = 2$ and $\lambda = 0$, which gives
\begin{align*}
F(x) &=
\frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)} ,\\
F_1(x) &=
\frac{H(x+a) H(x+b)}{\Theta^2(x)},
\end{align*}
and consequently
\begin{alignat*}{3}
\Pi_1(\varepsilon)\Sic{3} &=
H(a) H(b) &&+
\left[H(a) H'(b) + H(b) H'(a)\right] \varepsilon &&+ \ldots, \\
\Pi(\varepsilon)\Sic{4} &=
\Theta(a) \Theta(b) &&+
\left[\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a)\right] \varepsilon &&+ \ldots.
\end{alignat*}
Now the principal part of $\frac{1}{H^2(\varepsilon)}$ contains only the term $\frac{1}{H'^2(0)}\frac{1}{\varepsilon^2}$, so we have at once
\begin{alignat*}{4}
&\frac{H'^2(0)}{\sqrt{\mu'}} F(iK'+\varepsilon)
&&=
\frac{H(a) H(b)}{\varepsilon^2} &&+
\frac{H(a) H'(b) + H(b) H'(a)}{\varepsilon} &&+ \ldots, \\
&\frac{H'^2(0)}{\sqrt{\mu'}} F_1(iK'+\varepsilon)
&&=
\frac{\Theta(a) \Theta(b)}{\varepsilon^2} &&+
\frac{\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a)}{\varepsilon} &&+ \ldots,
\end{alignat*}
and consequently these two relations:
\begin{multline*}
\frac{H'^2(0) \Theta(x+a) \Theta(x+b)}{\sqrt{\mu'} \Theta^2(x)} \\
\shoveright{
= -H(a) H(b) \varphi'(x) +
\left[H(a) H'(b) + H(b) H'(a) \right] \varphi(x), }\\
\shoveleft{
\frac{H'^2(0) H(x+a) H(x+b)}{\sqrt{\mu'} \Theta^2(x)} } \\
=
-\Theta(a) \Theta(b) \varphi'(x) +
\left[\Theta(a) \Theta'(b) + \Theta(b) \Theta'(a) \right] \varphi(x).
\end{multline*}

\leavevmode\Pg{10}Replacing $\varphi(x)$ in them by its value
\[
\frac{H'(0) \Theta(x+a+b)}{\sqrt{\mu'}H(a+b)\Theta(x)},
\]
I will write them in the following, simpler form:
\begin{multline*}
\frac{H'(0) H(a+b) \Theta(x+a) \Theta(x+b)}{H(a)H(b)\Theta^2(x)} \\
\shoveright{=
- D_x \frac{\Theta(x+a+b)}{\Theta(x)}
+ \left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)} \right]
\frac{\Theta(x+a+b)}{\Theta(x)}, }
\\
\shoveleft{
\frac{H'(0) H(a+b) H(x+a) H(x+b)}{\Theta(a)\Theta(b)\Theta^2(x)} }\\
=
- D_x \frac{\Theta(x+a+b)}{\Theta(x)}
+ \left[ \frac{\Theta'(a)}{\Theta(a)} + \frac{\Theta'(b)}{\Theta(b)} \right]
\frac{\Theta(x+a+b)}{\Theta(x)}.
\end{multline*}
From this we first get the following observation about the functions $\Theta$: under the condition
\[
a+b+c+d=0,
\]
we have the equality\footnote{It was given by Jacobi, \textit{Journal de Crelle} (\textit{Formulæ novæ in theoria transcendentium ellipticarum fundamentales}, vol.~15, p.~199).}
\begin{align*}
H'(0) H(a+b) H(a+c) H(b+c)
&= \Theta'(a) \Theta(b) \Theta(c) \Theta(d) \\
&+\, \Theta'(b) \Theta(c) \Theta(d) \Theta(a) \\
&+\, \Theta'(c) \Theta(d) \Theta(a) \Theta(b) \\
&+\, \Theta'(d) \Theta(a) \Theta(b) \Theta(c).
\end{align*}

But I have another consequence in mind, which we get by putting the first relation, for example, in the form
\[
\Phi(x) = py - y',
\]
where $\Phi(x)$ denotes the \Example{58}left-hand side, $y$ the function $\frac{\Theta(x+a+b)}{\Theta(x)}$, and $p$ the constant $\frac{H'(a)}{H(a)}+\frac{H'(b)}{H(b)}$.

If we multiply by $e^{-px}$, it does indeed become
\[
\Phi(x)e^{-px} = -D_x (y e^{-px}),
\]
whence
\[
\int \Phi(x) e^{-px}\, dx = -y e^{-px}.
\]

This result draws attention to a special case of the functions $\varphi(x)$, \Pg{11} in which, with a certain choice of $\lambda$, they contain only one parameter. We see that if we put
\[
\varphi(x,a)
= \frac{H'(0) \Theta(x+a)}{\sqrt{\mu'} H(a) \Theta(x)}\:
e^{-\frac{H'(a)}{H(a)}x},
\]
which gives the multiplier $\mu'$ the value
\[
\mu' = e^{ -\frac{i\pi a}{K} - 2iK' \frac{H'(a)}{H(a)} },
\]
the integral $\int\varphi(x, a)\varphi(x, b)\, dx$ can be found \Example{66}in explicit finite form. A simple calculation in fact leads to the relation
\[
\int\varphi(x, a)\varphi(x, b)\, dx
= -\varphi(x,a+b)
e^{ \left[ \frac{H'(a+b)}{H(a+b)} - \frac{H'(a  )}{H(a  )}
  - \frac{H'(b  )}{H(b  )} \right](x-iK')}.
\]
Next let us put
\[
\chi(x,a) = \frac{ H'(0) H(x+a)  }{ \sqrt{\mu'} \Theta(a) \Theta(x) }\,
e^{ -\frac{\Theta'(a)}{\Theta(a)} x },
\]
now denoting by $\mu'$ the quantity
\[
\mu' = e^{ -\frac{i\pi a}{K} - 2iK'\frac{\Theta'(a)}{\Theta(a) }},
\]
and we will similarly have
\[
\int\chi(x, a)\chi(x, b)\, dx
= -\varphi(x,a+b)
e^{ \left[ \frac{H'(a+b)}{H(a+b)} - \frac{\Theta'(a  )}{\Theta(a  )}
  - \frac{\Theta'(b  )}{\Theta(b  )} \right](x-iK') }.
\]
It follows easily that if we take $a$ and $b$ to be two roots, first of the equation $H'(x) = 0$ and then of the equation $\Theta'(x) = 0$, we will have in the first case
\[
\int_0^{2K} \varphi(x,a)\varphi(x,b)\, dx = 0,
\]
and in the second
\[
\int_0^{2K} \chi(x,a)\chi(x,b)\, dx = 0,
\]
provided the two roots are not equal in magnitude and opposite in sign. If we suppose that $b = -a$, we will get
\begin{align*}
\int_0^{2K} \varphi(x,a) \varphi(x,-a)\, dx
&= 2\left( J - \frac{K}{\sn^2 a} \right),
\\
\int_0^{2K} \chi(x,a) \chi(x,-a)\, dx
&= 2\left( J - k^2 K \sn^2 a \right).
\end{align*}
\Pg{12} You see the lines of inquiry to which these theorems open the way and which I mean to pursue later; I confine myself to indicating them briefly, to show the importance of the functions $\varphi(x)$ and $\chi(x)$. Here now is how we can define them by differential equations.

\setcounter{footnote}{0}\PaperStart{6}{§ V. Relation between φ(x) and χ(x); expansion of χ(iK'+ε)}
\SectionHead{V.}
First we will note that the functions $\varphi(x)$ and $\chi(x)$ can be reduced to one another. In fact, if we replace the multiplier $\mu'$ by its value in their expressions, we get
\begin{align*}
  \varphi(x,\omega) &=
  \frac{ H'(0)\,\Theta(x+\omega) }{ H(\omega)\,\Theta(x) }\,
  e^{- \frac{ H'(\omega) }{ H(\omega) }(x-iK')
     + \frac{ i\pi\omega }{ 2K }} ,
\\
  \chi(x,\omega) &=
  \frac{ H'(0)\,H(x+\omega) }{ \Theta(\omega)\,\Theta(x) }\,
  e^{- \frac{\Theta'(\omega) }{ \Theta(\omega) }(x-iK')
     + \frac{ i\pi\omega }{ 2K }},
\end{align*}
from which we readily deduce the following relations:
\begin{align*}
  \varphi(x,\omega+iK') &= \chi(x,\omega), \\
  \chi(x,\omega+iK') &= \varphi(x,\omega),
\end{align*}
which we will often use. With this property established, we will look for the expansion of $\chi(iK'+\varepsilon)$ in increasing powers of $\varepsilon$. It will play an important part later, and from it, as we will see, we will now derive the differential equation we have in mind. To form this expansion I will start from the equality
\[
  D_x \log\chi(x)
= \frac{ H'(x+\omega) }{ H(x+\omega) }
- \frac{ \Theta'(x) }{ \Theta(x) }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) },
\]
whence we deduce
\[
 D_{\varepsilon} \log\chi(iK' + \varepsilon)
= \frac{ \Theta'(\omega+\varepsilon) }{ \Theta(\omega+\varepsilon) }
- \frac{ H'(\varepsilon) }{ H(\varepsilon) }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) }.
\]
This granted, we will first have
\[
  \frac{ \Theta'(\omega+\varepsilon) }{ \Theta(\omega+\varepsilon)\Sic{5} }
- \frac{ \Theta'(\omega) }{ \Theta(\omega) }
= \varepsilon D_{\omega}
  \frac{ \Theta'(\omega) }{ \Theta(\omega) }
+ \frac{ \varepsilon^2 }{ 1\cntrdot 2 } D_{\omega}^2
  \frac{ \Theta'(\omega) }{ \Theta(\omega) } + \cdots;
\]
but since Jacobi's equation
\[
  D_x \frac{ \Theta'(x) }{ \Theta(x) }
= \frac{J}{K} - k^2 \sn^2 x
\]
gives, in general,
\[
   D_x^{n+1} \frac{ \Theta'(x) }{ \Theta(x) }
=- D_x^n k^2 \sn^2 x,
\]
\Pg{13} this expansion takes the new form
\begin{multline*}
  \frac{\Theta'(\omega+\varepsilon)}{\Theta(\omega+\varepsilon)}
- \frac{\Theta'(\omega)}{\Theta(\omega)} \\
= \varepsilon \left( \frac{J}{K} - k^2\sn^2\omega \right)
- \frac{\varepsilon^2}{1\cntrdot 2}
  D_{\omega} k^2 \sn^2\omega
- \frac{\varepsilon^3}{1\cntrdot 2\cntrdot 3}
  D_{\omega}^2 k^2 \sn^2\omega - \ldots.
\end{multline*}
Let us add the result we get from Weierstrass's equation
\[
  H(\varepsilon)
= H'(0)
  e^{ \frac{J\varepsilon^2}{2K} }
  \Al(\varepsilon)_1,
\]
by taking the \Example{14}logarithmic derivative of both sides:
\[
  \frac{H'(\varepsilon)}{H(\varepsilon)}
= \varepsilon \frac{J}{K}
+ \frac{\Al'(\varepsilon)_1}{\Al(\varepsilon)_1}.
\]
We will then have
\[
  D_{\varepsilon} \log \chi(iK' + \varepsilon)
= -\varepsilon k^2 \sn^2\omega
- \frac{\varepsilon^2}{1\cntrdot 2} D_{\omega} k^2 \sn^2\omega
- \cdots - \frac{\Al'(\varepsilon)_1}{\Al(\varepsilon)_1},
\]
and consequently
\begin{multline*}
\chi(iK' + \varepsilon)
= \frac{e^{- \frac{\varepsilon^2}{2} k^2\sn^2\omega
            - \frac{\varepsilon^3}{2\cntrdot 3}
     D_{\omega} k^2\sn^2\omega - \ldots }}{\Al(\varepsilon)_1}
\\
= e^{- \frac{\varepsilon^2}{2} k^2\sn^2\omega
      - \frac{\varepsilon^3}{2\cntrdot 3}
        D_{\omega} k^2\sn^2\omega - \ldots }
   \left( \frac{1}{\varepsilon} + \frac{1+k^2}{6}\varepsilon
        + \frac{7+8k^2+7k^4}{360}\varepsilon^3 + \cdots \right),
\end{multline*}
with no need to introduce a constant factor on the right-hand side, since the first term of its expansion is $\frac{1}{\varepsilon}$, as it must be from the nature of the function $\chi(x)$. This formula gives the result we are looking for by a simple calculation: it shows that if we put
\[
  \chi(iK' + \varepsilon)
= \frac{1}{\varepsilon} - \frac{1}{2}\Omega \varepsilon
- \frac{1}{3}\Omega_1 \varepsilon^2
- \frac{1}{8}\Omega_2 \varepsilon^3 + \ldots,
\]
we will have
\begin{align*}
  \Omega\  &= k^2 \sn^2\omega - \frac{1+k^2}{3},  \\
  \Omega_1 &= k^2 \sn\omega\cn\omega\dn\omega,  \\
  \Omega_2 &= k^4 \sn^4\omega - \frac{2(k^2+k^4)}{3}\sn^2\omega
            - \frac{7-22k^2+7k^4}{45},  \\
  \dotfillalign.
\end{align*}
Here is a first application.

\setcounter{footnote}{0}\PaperStart{7}{§ VI. Integration of Lamé's equation for n=1}
\SectionHead{VI.}
\leavevmode\Pg{14}Let us consider, with a view to decomposing it into simple elements, the function
\[
k^2\sn^2 x\chi(x),
\]
which has the multipliers of $\chi(x)$ and becomes infinite only at $x = iK'$. To do this, we will have to put $x = iK' + \varepsilon$ and form the principal part of its expansion in increasing powers of $\varepsilon$. We get it at once by multiplying the two equalities \Example{41}side by side:
\begin{align*}
\chi(iK' + \varepsilon) & =
\frac{1}{\varepsilon} - \frac{1}{2} \Omega \varepsilon + \ldots, \\
\frac{1}{\sn^2 \varepsilon} & =
\frac{1}{\varepsilon^2} + \frac{1}{3} \left(1 + k^2\right) + \ldots.
\end{align*}
This gives
\begin{align*}
k^2 \sn^2 (iK' + \varepsilon) \chi (iK' + \varepsilon) & =
\frac{1}{\varepsilon^3} + \left[\frac{1}{3}\left(1+k^{2}\right) - \frac{1}{2} \Omega \right] \frac{1}{\varepsilon} + \ldots \\
& = \frac{1}{2} D^2_{\varepsilon} \varepsilon^{-1} + \left[\frac{1}{2}\left( 1+k^2 \right) - \frac{1}{2} k^2 \sn^2 \omega \right] \varepsilon^{-1} + \ldots,
\end{align*}
from which we deduce the following formula:
\[
k^2 \sn^2 (x) \chi (x) = \frac{1}{2} D^2_x \chi (x) + \left[\frac{1}{2}\left( 1+k^2 \right) - \frac{1}{2} k^2 \sn^2 \omega \right] \chi (x).
\]
It shows that if we put $y = \chi (x)$, we get a solution of the linear equation of the second order
\[
\frac{d^2 y}{dx^2} = \left(2k^2 \sn^2 x - 1 - k^2 + k^2 \sn^2 \omega \right)y,
\]
which is Lamé's equation in the simplest case, where we take $n = 1$. The constant $h = -1-k^2 + k^2 \sn^2 \omega$ can be arbitrary, since $\omega$ is arbitrary; and since the equation is unchanged when we change $x$ to $-x$, the solution we have found gives us a second one, $y = \chi(-x)$, whence the complete integral in the form
\[
y = C \chi(x) + C' \chi(-x).
\]
To this result we must add those we get when we successively replace $\omega$ by $\omega + iK'$, $\omega + K$, $\omega + K + iK'$, which leads to the equations
\begin{align*}
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{1}{\sn^2 \omega} \right) y, \\
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{k^2 \cn^2 \omega}{\dn^2 \omega} \right) y, \\
\frac{d^2 y}{dx^2} & =  \left( 2k^2 \sn^2 x - 1 - k^2 + \frac{\dn^2 \omega}{\cn^2 \omega} \right) y.
\end{align*}
\Pg{15} By the equality $\chi(x,\omega + iK') = \varphi (x,\omega)$, the first has the integral
\[
y = C \varphi (x) + C' \varphi (-x);
\]
and if we introduce these new functions, namely
\begin{align*}
i \chi_1 (x,\omega) & =  \chi (x,\omega + K), \\
i \varphi_1 (x,\omega) & =  \varphi (x,\omega + K),
\end{align*}
we will have, in a similar form, for the second and third,
\begin{align*}
y & = C \chi_1 (x) + C'  \chi_1 (-x),\\
y & = C \varphi_1 (x) + C' \varphi_1 (-x).
\end{align*}
The expressions for $\varphi_1 (x)$ and $\chi_1 (x)$ are easily found with the help of the functions $\Theta_1(x) = \Theta (x + K)$, $H_1 (x) = H(x + K)$; we thus find
\begin{align*}
\varphi_1(x,\omega) & =
\frac{H'(0)\Theta_1 (x+\omega)}{H_1(\omega)\Theta(x)}\,
e^{ -\frac{H'_1(\omega)}{H_1(\omega)} (x-iK')
    + \frac{i\pi \omega}{2K} } ,
\\
\chi_1(x,\omega) & =
\frac{H'(0) H_1(x+\omega)}{\Theta_1(\omega)\Theta(x)}\,
e^{ -\frac{\Theta'_1(\omega)}{\Theta_1(\omega)} (x-iK')
    + \frac{i\pi \omega}{2K}}.
\end{align*}
We will now see a first use for them in looking for solutions of Lamé's equation in terms of doubly periodic functions.

\setcounter{footnote}{0}\PaperStart{8}{§ VII. The doubly periodic solutions for n=1; complete integral}
\SectionHead{VII.}
To this end we put $\omega = 0$ in the preceding equations, except of course for the one containing the term $\frac{1}{\sn^2 \omega}$, which would become infinite. We thus get the following values for the constant $h$:
\[
h = -1 - k^2, \quad h = -1, \quad h = -k^2.
\]
These are precisely the quantities found by applying Lamé's method; and at the same time, from the values of the functions $\chi(x)$, $\chi_1(x)$, $\varphi_1(x)$ at $\omega = 0$, we get the solutions his analysis leads to:
\[
y = \sqrt{k  } \frac{     H   (x)}{\Theta (x)}, \quad
y = \sqrt{kk'} \frac{     H_1 (x)}{\Theta (x)}, \quad
y = \sqrt{k' } \frac{\Theta_1 (x)}{\Theta (x)},
\]
or, more simply, since we can multiply them by constant factors,
\[
y = \sn x, \quad y = \cn x , \quad  y =\dn x.
\]
\Pg{16} But a circumstance now arises that calls for careful examination. We can in fact no longer get expressions distinct from these by changing the sign of the variable, so we must use a new method to find the complete integral. To this end, let us represent the general solution of any one of our three equations, leaving $\omega$ undetermined, by the formula
\[
  y = CF(x,\omega) + C'F(-x,\omega).
\]
I will first put it in this equivalent form:
\[
  y = CF(x,\omega) + C'F(x,-\omega).
\]
Then, by expanding in increasing powers of $\omega$, I will put
\[
  F(x,\omega) = F_0(x) + \omega F_1(x) + \omega^2 F_2(x) + \ldots,
\]
which will let us write
\[
y =         (C + C')F_0(x)
  + \omega  (C - C')F_1(x)
  + \omega^2(C + C')F_2(x) + \ldots,
\]
or again
\[
y = C_0F_0(x) + C_1F_1(x) + \omega^2 C_0F_2(x)\Sic{6} + \ldots,
\]
putting, by d'Alembert's method,
\[
C_0 = C + C',\qquad  C_1 = \omega(C - C').
\]

If we now put $\omega = 0$, we arrive at the formula
\[
y = C_0F_0(x) + C_1F_1(x),
\]
which we will apply by putting successively
\[
F(x,\omega) = \chi(x),\quad
F(x,\omega) = \chi_1(x), \quad
F(x,\omega) = \varphi_1(x);
\]
but the calculation will be simpler if we take
\begin{align*}
   F(x,\omega)
&= \frac{ H(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ \Theta'(\omega) }{ \Theta(\omega) }x} ,
\\
   F(x,\omega)
&= \frac{ H_1(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ \Theta_1'(\omega) }{ \Theta_1(\omega) }x} ,
\\
   F(x,\omega)
&= \frac{ \Theta_1(x+\omega) }{ \Theta(x) }\,
   e^{-\frac{ H_1'(\omega) }{ H_1(\omega) }x},
\end{align*}
\Pg{17} since these quantities differ from the preceding ones only by constant factors. Noting, then, that at $\omega = 0$ we have
\[
D_{\omega} \frac{\Theta' (\omega)}{\Theta (\omega)} = \frac{J}{K},\quad
D_{\omega} \frac{\Theta'_1 (\omega)}{\Theta_1 (\omega)} = \frac{J}{K} - k^2,\quad
D_{\omega} \frac{H'_1 (\omega)}{H_1 (\omega)}\Sic{7} = \frac{J}{K} - 1,
\]
we immediately find the values their derivatives with respect to $\omega$ take under this assumption that $\omega = 0$:
\begin{align*}
F_1 (x) & = \frac{H' (x)}{\Theta (x)} - \frac{J H (x)}{K \Theta (x)} x,\\
F_1 (x) & = \frac{H'_1 (x)}{\Theta (x)} - \frac{(J - k^2 K) H_1 (x)}{K \Theta (x)} x,\\
F_1 (x) & = \frac{\Theta'_1 (x)}{\Theta (x)} - \frac{(J - K) \Theta_1 (x)}{K \Theta (x)} x.
\end{align*}

The general solution of Lamé's equation, in the special cases we have just considered, can therefore be represented by the following formulas:
\begin{align*}
\tag*{\primo} h &= -1 - k^2, &
  y &= C \sn x + C' \sn x \left[ \frac{H'(x)}{H(x)} - \frac{J}{K} x \right],
\\
\tag*{\secundo} h &= -1, &
  y &= C \cn x + C' \cn x \left[ \frac{H'_1 (x)}{H_1 (x)} - \frac{J-k^2 K}{K} x \right],
\\
\tag*{\tertio} h &= - k^2, &
  y &= C \dn x + C' \dn x \left[ \frac{\Theta'_1 (x)}{\Theta_1 (x)} - \frac{J-K}{K} x \right].
\end{align*}

\setcounter{footnote}{0}\PaperStart{9}{§ VIII. Expansion of quotients of the functions Θ and H in single series}
\SectionHead{VIII.}
One point remains for me to deal with before I turn, using the results we have just found, to the problem of the \Example{64}rotation of a body about a fixed point in the absence of accelerating forces. We have seen that the quantities $\varphi (x)$, $\chi (x)$, $\varphi_1 (x)$, $\chi_1 (x)$ are the products of an exponential and the periodic functions
\[
\frac{H'(0) \Theta  (x + \omega)}{H      (\omega) \Theta (x)},\quad
\frac{H'(0) H       (x + \omega)}{\Theta (\omega) \Theta (x)},\quad
\frac{H'(0) \Theta_1(x + \omega)}{H_1    (\omega)\Sic{8} \Theta (x)},\quad
\frac{H'(0) H_1     (x + \omega)}{\Theta_1 (\omega)\Sic{9} \Theta (x)},
\]
which can therefore be expanded in simple series of sines and cosines of integer multiples of $\frac{\pi x}{2K}\Sic{10}$. Jacobi first gave these series in the very course of his work on rotation; and, as the illustrious author observes, they are of great importance in the \Pg{18} theory of elliptic functions. I will show how to arrive at them by means of the following equation:
\begin{multline*}
\int_0^{2K} F(x_0+x)\, dx + \int_0^{2iK'} F(x_0+2K+x)\, dx \\
-\int_0^{2K} F(x_0+2iK'+x)\, dx - \int_0^{2iK'} F(x_0+x)\, dx
=2i\pi S,
\end{multline*}
where the four integrals are taken along straight lines and $S$ is the sum of the residues of the function $F(x)$ at the poles inside the rectangle whose vertices have the quantities $x_0$, $x_0+2K$, $x_0+2K+2iK'$, $x_0+2iK'$ as their \Example{2}complex coordinates. For this purpose suppose we have
\begin{alignat*}{3}
&F(x+ 2K) &&= \mu &&F(x),\\
&F(x + 2iK') &&= \mu' &&F(x).
\end{alignat*}
We will get the relation
\[
(1-\mu') \int_0^{2K} F(x_0+x)\, dx -
(1-\mu) \int_0^{2iK'}F(x_0+x)\, dx = 2i\pi S,
\]
and if we also assume that the multiplier $\mu$ equals one, we deduce the following result:
\[
\int_0^{2K} F(x_0+x)\, dx = \frac{2i\pi S}{1-\mu'}.
\]
This granted, let $n$ be any integer and put
\[
F(x)= \frac{H'(0)\Theta(x+\omega)}{H(\omega)\Theta(x)}\,
e^{-\frac{i\pi n x}{K}}.
\]
We will have
\[
\mu=1, \qquad
\mu' = e^{-\frac{i\pi}{K}(\omega+2niK')},
\]
and by restricting the constant $x_0$ so that the single pole of $F(x)$ inside the rectangle is $x=iK'$, we will find for the corresponding residue, and consequently for $S$, the value
\[
S= e^{-\frac{i\pi}{2K}(\omega+2niK')}.
\]

\leavevmode\Pg{19}This gives the following expression for the definite integral:
\[
  \int_0^{2K} F(x_0+x)dx
= \frac{ 2i\pi e^{-\frac{i\pi}{2K} (\omega+2niK')} }{
           1 - e^{-\frac{i\pi}{K} (\omega+2niK')} }
= \frac{\pi }{ \sin \frac{\pi}{2K} (\omega+2niK')},
\]
and we see that, if we write the equation
\[
  \frac{H'(0) \Theta(x_0+x+\omega)}{H(\omega) \Theta(x_0+x)}
= \sum A_n e^{ \frac{i\pi n(x_0+x)}{K} },
\]
we can immediately determine $A_n$. For we have
\[
  2KA_n = \int_0^{2K} F(x_0+x)\, dx,
\]
and consequently
\[
  \frac{2K}{\pi} A_n
= \frac{1}{\sin\frac{\pi}{2K} (\omega+2niK')}.
\]

I introduced the constant $x_0$ for greater generality and also to keep a pole of $F(x)$ off the contour of integration. We may now set it equal to zero without difficulty. Thus we arrive at a first expansion formula:
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) \Theta(x+\omega)}{H(\omega) \Theta(x)}
= \sum \frac{ e^{\frac{i\pi nx}{K}} }{
              \sin\frac{\pi}{2K} (\omega+2niK') },
\]
from which the other three follow, as we will see. If we change $\omega$ to $\omega+iK'$, we first deduce
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) H(x+\omega)}{\Theta(\omega) \Theta(x)}\,
  e^{-\frac{i\pi x}{2K}}
= \sum \frac{ e^{\frac{i\pi nx}{K}} }{
    \sin\frac{\pi}{2K} \left[\omega+(2n+1)iK'\right] };
\]
and then, on multiplying both sides by the exponential and putting $m = 2n+1$,
\[
  \frac{2K}{\pi}\,
  \frac{H'(0) H(x+\omega)}{\Theta(\omega) \Theta(x)}
= \sum
  \frac{ e^{\frac{i\pi mx}{2K}}\Sic{12} }{ \sin\frac{\pi}{2K} (\omega+miK') }.
\]

Finally, in the two formulas we have just established, let us put \Pg{20} $\omega + K$ in place of $\omega\Sic{13}$. We will get the following formulas, which were the ones left to find:
\begin{align*}
& \frac{2K}{\pi}\,
  \frac{ H'(0) \Theta_1(x+\omega) }{ H_1(\omega) \Theta(x) }
= \sum \frac{ e^{\frac{ i\pi nx }{K}} }{
    \cos\frac{\pi}{2K} (\omega+2niK')} ,
\\
& \frac{2K}{\pi}\,
  \frac{ H'(0) H_1(x+\omega) }{ \Theta_1(\omega) \Theta(x) }
= \sum \frac{ e^{\frac{ i\pi mx }{ 2K }} }{
    \cos\frac{\pi}{2K} (\omega+ miK')}.
\end{align*}

Here are a few remarks about them.

\setcounter{footnote}{0}\PaperStart{10}{§ IX. Sums of series; comparison with Jacobi's formulas}
\SectionHead{IX.}
They differ in form from Jacobi's, and can be used to good effect in many questions that I cannot take up at present. Without studying them, I will content myself with indicating briefly how they give the sums of the following series:
\[
  \sum f(2niK') e^{\frac{i\pi nx}{ K}}, \qquad
  \sum f( miK') e^{\frac{i\pi mx}{2K}},
\]
where $f(z)$ is a rational function of $\sin \frac{\pi z}{2K}$ and $\cos \frac{\pi z}{2K}$, with no polynomial part and subject to the condition $f(z+2K) = - f(z)$. Indeed, all we need do is use the decomposition of this function into simple elements, that is, into terms such as $D_z^{\alpha} \dfrac{1}{\sin\frac{\pi}{2K}(z+\omega)}$, and these two expressions immediately give the values of the series in question:
\begin{align*}
& \sum D_{\omega}^{\alpha}
  \left[ \frac{1}{ \sin\frac{\pi}{2K} (\omega+2niK') } \right]
  e^{\frac{i\pi nx}{K}}
=  D_{\omega}^{\alpha} \frac{2K}{\pi}
   \frac{ H'(0) \Theta(x+\omega) }{ H(\omega) \Theta(x) } ,
\\
& \sum D_{\omega}^{\alpha}
  \left[ \frac{1}{ \sin\frac{\pi}{2K} (\omega+ miK') } \right]
  e^{\frac{i\pi mx}{2K}}
=  D_{\omega}^{\alpha} \frac{2K}{\pi}
   \frac{ H'(0) H(x+\omega) }{ \Theta(\omega) \Theta(x) }.
\end{align*}

I will add that we recover Jacobi's results if we combine the terms corresponding to values of the index that are equal in magnitude and of \Pg{21} opposite sign. Indeed, denoting by $m$ a number we will take in turn to be even and odd, we get
\begin{multline*}
  \frac{ e^{ \frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega+m i K') }
+ \frac{ e^{-\frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega-m i K') }
\\
=
  \frac{ 2\cos\frac{m\pi x}{2K}
    \cos\frac{m\pi iK'}{2K}
    \sin\frac{\pi\omega}{2K} }{ \sin\frac{\pi}{2K}(\omega+m i K')
    \sin\frac{\pi}{2K}(\omega-m i K')} \\
- i
  \frac{ 2\sin\frac{m\pi x}{2K}
    \sin\frac{m\pi iK'}{2K}
    \cos\frac{\pi\omega}{2K} }{ \sin\frac{\pi}{2K}(\omega+m i K')
    \sin\frac{\pi}{2K}(\omega-m i K')}.
\end{multline*}
Let us now use the equations on page 85 of the \textit{Fundamenta}, which give
\begin{align*}
  &\cos\frac{m\pi iK'}{2K} =  \frac{1+q^m}{2\sqrt{q^m}},\\
  &\sin\frac{m\pi iK'}{2K} = i\frac{1-q^m}{2\sqrt{q^m}},
\end{align*}
\[
  \sin\frac{\pi}{2K}(\omega+m i K')
  \sin\frac{\pi}{2K}(\omega-m i K')
= \frac{1-2q^m\cos\frac{\pi\omega}{K}+q^{2m}}{4q^m},
\]
and we will arrive at this new form:
\begin{multline*}
  \frac{ e^{ \frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega+m i K')}
+ \frac{ e^{-\frac{i\pi m x}{2K}} }{ \sin\frac{\pi}{2K}(\omega-m i K') }
\\[1ex]
 =
  \frac{ 4\sqrt{q^m}(1+q^m) \sin\frac{\pi\omega}{2K} }{ 1-2q^m\cos\frac{\pi\omega}{K} + q^{2m} }
  \cos\frac{m\pi x}{2K}
+
  \frac{ 4\sqrt{q^m}(1-q^m) \cos\frac{\pi\omega}{2K} }{
         1-2q^m\cos\frac{\pi\omega}{K} + q^{2m} }
  \sin\frac{m\pi x}{2K}.
\end{multline*}
This is the form we find in the letter addressed to the Academy of Sciences and published in the \textit{Comptes rendus} of July 30, 1849; for by introducing the constant $b=\frac{i\omega}{K'}$, we can write
\begin{align*}
  \sin\frac{\pi\omega}{2K}
&= \frac{-q^{\frac{1}{2}b} + q^{-\frac{1}{2}b}\Sic{14} }{2i},
\\
  \cos\frac{\pi\omega}{2K}
&= \frac{q^{\frac{1}{2}b} + q^{-\frac{1}{2}b} }{2}
\end{align*}
and
\[
1-2q^m\cos\frac{\pi\omega}{K}+q^{2m} = (1-q^{m+b})(1-q^{m-b}).
\]
\Pg{22} But a misprint has slipped into these formulas and has been reproduced in the \textit{Œuvres complètes}, vol.~II, p.~143, and in the \textit{Journal de Crelle}, vol.~XXXIX, p.~297. Equations (3), (4), (5), (6) in fact contain the quantities $\sqrt{q(1+q)}$, $\sqrt{q^3(1+q^3)}$, \ldots\ and $\sqrt{q(1-q)}$, $\sqrt{q^3(1-q^3)}$, \ldots, which must be replaced by $\sqrt{q}(1+q)$, $\sqrt{q^3}(1+q^3)$, \ldots\ and $\sqrt{q}(1-q)$, $\sqrt{q^3}(1-q^3)$, \ldots. These important results can also be reached by other methods. Mr.~Somov gets them by decomposing the quantity
\[
\dfrac{ (1-qvz) (1-q^3vz) (1-q^5vz)\ldots
  (1-qv^{-1}z^{-1}) (1-q^3v^{-1}z^{-1}) (1-q^5v^{-1}z^{-1}) \ldots}{
  (z-1) (1-q^2z) (1-q^4z)\ldots (1-q^2z^{-1}) (1-q^4z^{-1})\ldots }
\]
into \Example{33}partial fractions:
\[
      \frac{A_0}{z-1}
+ \sum\frac{A_m}{1-q^{2m}z}
+ \sum\frac{B_m}{z-q^{2m}}.
\]
Father~Joubert has pointed out to me that by following the same course we can start from these finite expressions:
\begin{gather*}
\dfrac{ z(z-q^{1-b} ) (z-q^{3-b} ) \ldots (z-q^{2n-1-b} )
  (1-q^{1+b}z) (1-q^{3+b}z) \ldots (1-q^{2n-1+b}z) }{
  (z-q ) (z-q^3 ) \ldots (z-q^{2n+1} )
  (1-qz) (1-q^3z) \ldots (1-q^{2n+1}z) },
\\[1ex]
\dfrac{ z(z-q^{2-b} ) (z-q^{4-b} ) \ldots (z-q^{2n  -b} )
  (1-q^{2+b}z) (1-q^{4+b}z) \ldots (1-q^{2n  +b}z) }{
  (z-q ) (z-q^3 ) \ldots (z-q^{2n+1} )
  (1-qz) (1-q^3z) \ldots (1-q^{2n+1}z) },
\end{gather*}
and then let the number $n$ increase indefinitely.

Finally, I note one last point: by means of the formula
\[
  \int_0^{2K} F(x_0+x)\, dx = \frac{2i\pi S}{1-\mu'},
\]
which was the starting point of my method, we can prove very simply the relations established in \S~\Go{\Here-5}{IV}, p.~\Go{\Here-p-11}{11}:
\begin{align*}
  \int_0^{2K} \frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)}\, dx &= 0,  \\
  \int_0^{2K} \frac{H(x+a)H(x+b)}{\Theta^2(x)}\, dx &= 0,
\end{align*}
where $a$ and $b$ stand, in the first, for two roots of the equation $H'(x) = 0$, and in the second, for two roots of the equation $\Theta'(x) = 0$. For if we take, in turn,
\begin{align*}
  F(x) &= \frac{\Theta(x+a) \Theta(x+b)}{\Theta^2(x)},\\
  F(x) &= \frac{H(x+a)H(x+b)}{\Theta^2(x)},
\end{align*}
\Pg{23} we will have $\mu=1$ and $\mu'$ different from one, except under the assumption, which we are excluding, that $b=-a$. Moreover, we get in the first case
\[
  S = \frac{H(a) H'(b) + H(b) H'(a)}{H'^2(0)} \sqrt{\mu'},
\]
and in the second
\[
  S = \frac{\Theta(a)\Theta'(b) + \Theta(b)\Theta'(a)}{H'^2(0)} \sqrt{\mu'},
\]
so that under our assumptions both values of $S$ vanish. This being so, in the relation just proved,
\[
  \int_0^{2K} F(x_0+x)\, dx = 0,
\]
we may take $x_0 = 0$, for the integral is a continuous function of $x_0$, not only in a neighborhood of this particular value but throughout the strip between the two lines parallel to the axis of abscissas, drawn at the same distance $K'$ above and below it.

\setcounter{footnote}{0}\PaperStart{11}{§ X. Rotation of a body about a fixed point: equations of the problem}
\SectionHead{X.}
In the theory of the rotation of a body about a fixed point $O$, we determine the motion of any point of the rigid body by referring the point to the \Example{4}principal axes of inertia $Ox'$, $Oy'$, $Oz'$, which are fixed in the body but carried along by it, and by giving the position of these axes at any instant relative to fixed axes $Ox$, $Oy$, $Oz$, the $xy$-plane being the \Example{53}invariable plane and the axis $Oz$ the perpendicular to that plane. Let $x$, $y$, $z$, then, be the coordinates of a point of the body relative to the fixed axes, and $\xi$, $\eta$, $\zeta$ its coordinates relative to the moving axes; these quantities are related by
\begin{alignat*}{3}
  x &= a  \xi &&+ b  \eta &&+ c  \zeta,\\
  y &= a' \xi &&+ b' \eta &&+ c' \zeta,\\
  z &= a''\xi &&+ b''\eta &&+ c''\zeta,
\end{alignat*}
and the question is to find, as functions of time, the nine coefficients $a$, $b$, $c$, \ldots. Jacobi was the first to give a complete and definitive solution, which offers one of the most beautiful applications of the calculus to mechanics and at the same time opens new paths in the theory of elliptic functions. It is to the study of the very important results discovered by the immortal \Pg{24} geometer that I owe the investigations set out in this work, beginning with the integration of Lamé's equation in the case I have just considered, where we suppose $n = 1$; for we will see how closely the theory of rotation, when there are no accelerating forces, is bound up with this equation.

For this I will start from the following relations, given in vol.~II of Poisson's \textit{Traité de Mécanique}, p.~135:
\begin{align*}
  \frac{da  }{dt} &= b  r - c  q,\quad
& \frac{da' }{dt} &= b' r - c' q,\quad
& \frac{da''}{dt} &= b''r - c''q,
\\
  \frac{db  }{dt} &= c  p - a  r,\quad
& \frac{db' }{dt} &= c' p - a' r,\quad
& \frac{db''}{dt} &= c''p - a''r,
\\
  \frac{dc  }{dt} &= a  q - b  p,\quad
& \frac{dc' }{dt} &= a' q - b' p,\quad
& \frac{dc''}{dt} &= a''q - b''p,
\end{align*}
in which $p$, $q$, $r$ are the rectangular components of the \Example{72}velocity of rotation relative to the moving axes $Ox'$, $Oy'$, $Oz'$. This being so, from the known conditions
\[
  p = \alpha a'', \quad  q = \beta b'', \quad  r = \gamma c'',
\]
where $\alpha$, $\beta$, $\gamma$ are constants, we immediately deduce the equations
\[
  \frac{da''}{dt} = (\gamma - \beta )b''c'',\quad
  \frac{db''}{dt} = (\alpha - \gamma)c''a'',\quad
  \frac{dc''}{dt} = (\beta  - \alpha)a''b'',
\]
of which a first algebraic integral is given by the equality
\[
  a''^2 + b''^2 + c''^2 = 1,
\]
and a second integral by this one:
\[
  \alpha a''^2 + \beta b''^2 + \gamma c''^2 = \delta,
\]
with $\delta$ an \Example{5}arbitrary constant. These quantities $\alpha$, $\beta$, $\gamma$, $\delta$ are related to the constants $A$, $B$, $C$, $h$, $l$ in Jacobi's memoir by the relations
\[
  \alpha = \frac{l}{A},\quad
  \beta  = \frac{l}{B},\quad
  \gamma = \frac{l}{C},\quad
  \delta = \frac{h}{l}.
\]
They therefore have the sign of $l$, which can be positive or negative, since it represents the \Example{43}moment of impulse in the invariable plane. In either case $\beta$ will lie between $\alpha$ and $\gamma$, since we suppose $B$ lies between $A$ and $C$; \Pg{25} but for definiteness I will take $l$ to be positive. We also see that since $\delta$ is a mean of $\alpha$, $\beta$, $\gamma$, it can be greater or less than $\beta$: the first assumption gives $Bh > l^2$, and Jacobi then supposes $A > B > C$; under the second, we have $Bh < l^2$, with $A < B < C$. With our constants these conditions take the following form:
\begin{align*}
\tag*{\AtKey{\Here-e-x1}I.} \alpha < \beta &< \delta < \gamma,\\
\tag*{\AtKey{\Here-e-x2}II.} \alpha > \beta &> \delta > \gamma,
\end{align*}
and we will use them at once to find expressions for the coefficients $a''$, $b''$, $c''$ in terms of elliptic functions of time.

\setcounter{footnote}{0}\PaperStart{12}{§ XI. The cosines a'', b'', c'' as functions of time}
\SectionHead{XI.}
First I note that if we express $a''$ and $c''$ in terms of $b''$, we get the values
\[
  (\gamma-\alpha)a''^2 = \gamma - \delta - (\gamma-\beta) b''^2,\qquad
  (\gamma-\alpha)c''^2 = \delta - \alpha - (\beta-\alpha) b''^2.
\]
Now put
\[
  a''^2 = \frac{\gamma-\delta}{\gamma-\alpha} V^2,\quad
  b''^2 = \frac{\gamma-\delta}{\gamma-\beta } U^2,\quad
  c''^2 = \frac{\delta-\alpha}{\gamma-\alpha} W^2,
\]
and then
\[
k^2 = \frac{(\beta -\alpha)(\gamma-\delta)}{(\delta-\alpha)(\gamma- \beta)};
\]
what we get is the simpler form
\[
  V^2 = 1 - U^2, \qquad W^2 = 1 - k^2 U^2.
\]
Let us also introduce the quantity $n^2 = (\delta-\alpha)(\gamma-\beta)$; the equation
\[
\frac{db''}{dt} = (\alpha-\gamma)c''a''
\]
takes the form
\[
\frac{dU}{dt} = nVW,
\]
whence we deduce, with $t_0$ denoting an arbitrary constant,
\[
  U = \sn\left[n(t-t_0), k\right], \quad
  V = \cn\left[n(t-t_0), k\right], \quad
  W = \dn\left[n(t-t_0), k\right].
\]

I would add that the quantities $\frac{\gamma-\delta}{\gamma-\alpha}$, $\frac{\gamma-\delta}{\gamma- \beta}$, $\frac{\delta-\alpha}{\gamma-\alpha}$, $(\delta-\alpha)(\gamma-\beta)$ are all positive and that $k^2$ is positive and less than one under conditions \Go{\Here-e-x1}{I} and~\Go{\Here-e-x2}{II}. For the modulus, it is enough to note that the identity
\[
  (\delta-\alpha)(\gamma- \beta)
= (\gamma-\alpha)(\delta- \beta)
+ ( \beta-\alpha)(\gamma-\delta)
\]
\Pg{26} gives
\[
k'^2 = \frac{(\gamma-\alpha)(\delta-\beta)}{(\delta-\alpha)(\gamma-\beta)},
\]
so that $k^2$ and $k'^2$, being obviously positive, are for that very reason both less than one. With this established, let $\varepsilon$, $\varepsilon'$, $\varepsilon''$ denote factors equal to $\pm 1$; agreeing from now on to take square roots with the sign $+$, we can write
\[
  a'' = \varepsilon  \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}}V,\quad
  b'' = \varepsilon' \sqrt{\frac{\gamma-\delta}{\gamma-\beta }}U,\quad
  c'' = \varepsilon''\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}W,
\]
and \Example{68}substitution in the equations
\[
  \frac{da''}{dt} = (\gamma-\beta ) b''c'',\quad
  \frac{db''}{dt} = (\alpha-\gamma) c''a'',\quad
  \frac{dc''}{dt} = (\beta -\alpha) a''b''
\]
will lead to the following conclusions. Let us first assume conditions~\Go{\Here-e-x1}{I}: the three differences $\gamma-\beta$, $\alpha-\gamma$, $\beta-\alpha$ will be negative, and we will find $\varepsilon = -\varepsilon' \varepsilon''$, $\varepsilon' = -\varepsilon''\varepsilon $, $\varepsilon''= -\varepsilon \varepsilon'$; but under conditions~\Go{\Here-e-x2}{II}, these same quantities being positive, we will have $\varepsilon = \varepsilon' \varepsilon''$, $\varepsilon' = \varepsilon''\varepsilon $, $\varepsilon''= \varepsilon \varepsilon' $. Thus, taking, with Jacobi, $\varepsilon = -1$ and $\varepsilon' = +1$, we see that we must take $\varepsilon'' = +1$ in the first case and the opposite value $\varepsilon'' = -1$ in the second. This granted, and still agreeing to take the positive square roots, I say that we can determine an argument $\omega$ by the two conditions
\[
  \cn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\delta}},\qquad
  \dn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\beta }},
\]
whence we get $\frac{\dn\omega}{\cn\omega} = \sqrt{\frac{\gamma-\delta}{\gamma-\beta}}$; for these quantities satisfy the relation
\[
  \dn^2\omega - k^2\cn^2\omega = k'^2,
\]
as one readily checks. I note, moreover, that since $\cn\omega$ and $\dn\omega$ are even functions, we are still free to choose the sign of $\omega$. Now, since we have $\frac{\sn^2\omega}{\cn^2\omega} = \frac{\alpha-\delta}{\gamma-\alpha}$, we will fix this sign so that, under conditions \Go{\Here-e-x1}{I} or~\Go{\Here-e-x2}{II}, $\frac{\sn\omega}{i\cn\omega}$, which is an odd function, equals $+\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}$ or $-\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}$. By defining the constant $\omega$ as we have just done, we will avoid the double signs that occur in Jacobi's \Pg{27} relations. Thus for $a''$, $b''$, $c''$ we will have, in every case, the following formulas, where for brevity I write $u = n(t-t_0)$:
\[
  a'' = -\frac{\cn u}{ \cn\omega},\quad
  b'' =  \frac{\dn\omega \sn u}{\cn\omega},\quad
  c'' =  \frac{\sn\omega \dn u}{i\cn\omega}.
\]
Finally, it is easy to see that $\omega = i\upsilon$, with $\upsilon$ real. In fact, from the formula $\cn(i\upsilon, k) = \frac{1}{\cn(\upsilon, k')}$ we deduce
\[
\cn(\upsilon, k') = \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}},
\]
a value which in both cases is not only real but less than one.

\setcounter{footnote}{0}\PaperStart{13}{§ XII. Differential equations for the other six cosines}
\SectionHead{XII.}
I turn now to finding the six coefficients $a$, $b$, $c$, $a'$, $b'$, $c'$, introducing the quantities
\[
  A = a + ia', \quad  B = b + ib', \quad  C = c + ic',
\]
and starting from the following relations, which are easy to prove:
\begin{align*}
  Aa'' + Bb'' + Cc'' &= 0, \\
  iA   - Bc'' + Cb'' &= 0.
\end{align*}
The first follows from the equalities
\[
  aa'' + bb'' + cc'' = 0, \qquad
  a'a''+ b'b''+c'c'' = 0,
\]
and the second from these:
\[
  a  = b' c'' - c' b'', \quad
  a' = b''c   - c''b  , \quad
  a''= b  c'  - c  b' , \quad\ldots.
\]
Indeed, if we take the values of $a$ and $a'$, we deduce
\[
  a + ia' = (b' - ib)c'' - b''(c' - ic),
\]
which is just the stated relation. This granted, I use Poisson's equations recalled above, which give
\[
  D_t A = Br - Cq, \quad D_t B = Cp - Ar, \quad D_t C = Aq - Bp,
\]
and then, replacing $p$, $q$, $r$ by $\alpha a''$, $\beta b''$, $\gamma c''$, we have
\[
  D_t A = Bc''\gamma - Cb''\beta,  \quad
  D_t B = Ca''\alpha - Ac''\gamma, \quad
  D_t C = Ab''\beta  - Ba''\alpha.
\]

\leavevmode\Pg{28}Let us now put into the first equation the expressions for $B$ and $C$ in terms of $A$ that we get from our two relations, namely
\[
  B=\frac{a''b'' - ic''}{a''^2-1}A, \qquad
  C=\frac{a''c'' + ib''}{a''^2-1}A.
\]
We readily find
\[
  \frac{D_t A}{A} =
  \frac{ (\gamma-\beta) a''b''c'' - i (\gamma c''^2 + \beta b''^2)}{a''^2 -1},
\]
or again
\[
  \frac{D_t A}{A} =
  \frac{a'' D_t a'' + i(\alpha a''^2 - \delta)}{a''^2 - 1},
\]
from which, by a simple change of letters, we deduce without further calculation
\begin{align*}
  \frac{D_t B}{B} &=
  \frac{b'' D_t b'' + i(\beta b''^2 - \delta)}{b''^2 - 1}, \\
  \frac{D_t C}{C} &=
  \frac{c'' D_t c'' + i(\gamma c''^2 - \delta)}{c''^2 - 1}.
\end{align*}
These formulas will be simpler if we put
\[
  A = \mathrm{a} e^{i\alpha t},\quad
  B = \mathrm{b} e^{i\beta  t},\quad
  C = \mathrm{c} e^{i\gamma t},
\]
for then we have
\begin{align*}
  \frac{D_t \mathrm{a}}{\mathrm{a}} &=
  \frac{a'' D_t a'' + i(\alpha - \delta)}{a''^2 - 1}, \\
  \frac{D_t \mathrm{b}}{\mathrm{b}} &=
  \frac{b'' D_t b'' + i(\beta  - \delta)}{b''^2 - 1}, \\
  \frac{D_t \mathrm{c}}{\mathrm{c}} &=
  \frac{c'' D_t c'' + i(\gamma - \delta)}{c''^2 - 1}.
\end{align*}
This being so, I consider the first, and for a moment put $a''^2 -1 = \mathfrak{a}^2$, which gives
\[
  \frac{D_t \mathrm{a}}{\mathrm{a}}
  =
  \frac{\mathfrak{a} D_t \mathfrak{a} + i (\alpha-\delta)}{\mathfrak{a}^2}
  =
  \frac{D_t \mathfrak{a}}{\mathfrak{a}} + i \frac{\alpha-\delta}{\mathfrak{a}^2}.
\]
We then deduce, by differentiating,
\[
  \frac{D_t^2 \mathrm{a}}{\mathrm{a}} - \left( \frac{D_t\mathrm{a}}{\mathrm{a}} \right)^2
  =
  \frac{D_t^2 \mathfrak{a}}{\mathfrak{a}} - \left( \frac{D_t\mathfrak{a}}{\mathfrak{a}} \right)^2
  - 2i \frac{(\alpha-\delta) D_t\mathfrak{a}}{\mathfrak{a}^{3}},
\]
and then again, by eliminating $\frac{D_t\mathrm{a}}{\mathrm{a}}$,
\[
  \frac{D_t^2\mathrm{a}}{\mathrm{a}} =
  \frac{D_t^2\mathfrak{a}}{\mathfrak{a}} - \frac{(\alpha-\delta)^2}{\mathfrak{a}^{4}};
\]
\Pg{29} but the differential equation
\[
(D_t a'')^2 = (\gamma-\beta)^2 b''^2c''^2
= \left[ \delta - \beta  - (\alpha-\beta )a''^2 \right]
\left[ \gamma - \delta - (\gamma-\alpha)a''^2 \right],
\]
gives us the following consequence:
\[
  \frac{\mathfrak{a}^2}{1+\mathfrak{a}^2} (D_t\mathfrak{a})^2
= - (\delta-\alpha)^2
  - (\delta-\alpha)(\beta+\gamma-2\alpha)\mathfrak{a}^2
  - (\beta-\alpha)\Sic{16}(\gamma-\alpha)\mathfrak{a}^4,
\]
which can be written
\begin{multline*}
  (D_t\mathfrak{a})^2 + \frac{(\delta-\alpha)^2}{\mathfrak{a}^2}  \\
= - (\delta-\alpha)^2
  - (\delta-\alpha)(\beta+\gamma-2\alpha)(1+\mathfrak{a}^2)
  - (\beta-\alpha)\Sic{17}(\gamma-\alpha)(\mathfrak{a}^2+\mathfrak{a}^4).
\end{multline*}
Now, by differentiating it and then dividing both sides by $2\mathfrak{a}D_t\mathfrak{a}$, we get
\begin{multline*}
  \frac{D_t^2\mathfrak{a}}{\mathfrak{a}}
- \frac{(\delta-\alpha)^2}{\mathfrak{a}^4}
\\
= -[ (\delta-\alpha)(\beta+\gamma-2\alpha)
   + (\beta-\alpha)(\gamma-\alpha) ]
  - 2(\beta-\alpha)(\gamma-\alpha)\mathfrak{a}^2.
\end{multline*}
Thus, after replacing $\mathfrak{a}^2$ by $a''^2-1$, we have
\[
  \frac{D_t^2 \mathrm{a}}{\mathrm{a}}
= (\beta -\alpha)(\gamma-\delta)
- (\delta-\alpha)(\gamma-\alpha)
-2(\beta -\alpha)(\gamma-\alpha)a''^2.
\]
This is the result I set out to find.

\setcounter{footnote}{0}\PaperStart{14}{§ XIII. First calculation of A, B, C, by the addition of arguments}
\SectionHead{XIII.}
There are now two routes to the expressions for $A$, $B$, $C$; here is the more elementary one first. Returning to the formulas
\[
  B = \frac{a''b''-ic''}{a''^2-1} A, \qquad
  C = \frac{a''c''+ib''}{a''^2-1} A,
\]
I replace $a''$, $b''$, $c''$ by the values found in \S~\Go{\Here-12}{XI}, page~\Go{\Here-p-27}{27}:
\[
  a'' = -\frac{          \cn u}{ \cn\omega}, \quad
  b'' =  \frac{\dn\omega \sn u}{ \cn\omega}, \quad
  c'' =  \frac{\sn\omega \dn u}{i\cn\omega}.
\]
Using the relations for the \Example{1}addition of arguments, I get \Pg{30} these results:
\begin{align*}
  \frac{a'' b'' - ic''}{a''^2-1} &=
  \frac{\sn u \cn u \dn\omega + \sn\omega\cn\omega\dn u}{\sn^2 u - \sn^2\omega}
  = \frac{\cn(u-\omega)}{\sn(u-\omega)}, \\
  \frac{a'' c'' + ib''}{a''^2-1} &=
  \frac{\sn u \cn\omega\dn\omega + \sn\omega\cn u \dn u}{i(\sn^2 u - \sn^2\omega)}
  = \frac{1}{i\sn(u-\omega)},
\end{align*}
so that we can write
\[
  B=\frac{\cn(u-\omega)}{\sn(u-\omega)} A, \qquad
  C=\frac{A}{i\sn(u-\omega)}.
\]
This granted, I consider the expression
\[
  \frac{D_t\mathrm{a}}{\mathrm{a}} =
  \frac{a'' D_t a'' + i(\alpha-\delta)}{a''^2-1} =
  \frac{(\gamma-\beta)a''b''c'' + i(\alpha-\delta)}{a''^2 - 1}
\]
and make the same calculation, after replacing $\gamma-\beta$ and $\alpha-\delta$ by the following values:
\[
  \gamma-\beta = in\frac{\cn\omega}{\sn\omega\dn\omega}, \qquad
  \alpha-\delta= in\frac{\sn\omega\dn\omega}{\cn\omega},
\]
which follow easily from the equations set down on page~\Go{\Here-p-26}{26},
\[
  \cn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\delta}}, \quad
  \dn\omega = \sqrt{\frac{\gamma-\alpha}{\gamma-\beta}},  \quad
  \sn\omega =i\sqrt{\frac{\delta-\alpha}{\gamma-\delta}},
\]
and from $n=\sqrt{(\delta-\alpha)(\gamma-\beta)}$. The expression we arrive at in this way,
\[
  \frac{D_t\mathrm{a}}{\mathrm{a}} =
  n \frac{\sn u \cn u \dn u + \sn\omega\cn\omega\dn\omega}{\sn^2 u - \sn^2 \omega},
\]
gives us a doubly periodic function whose periods are $2K$ and $2iK'$, and which has two poles, $u = \omega$ and $u = iK'$. Since the residues corresponding to these poles are $+1$ and $-1$, \Example{12}decomposition into simple elements immediately gives
\[
  \frac{\sn u \cn u \dn u + \sn\omega\cn\omega\dn\omega}{\sn^2 u - \sn^2 \omega}
  =  \frac{H'(u-\omega)}{H(u-\omega)} - \frac{\Theta'(u)}{\Theta(u)} + C,
\]
and we can determine the constant by setting, for instance, $u=0$; this gives
\[
  C =
  \frac{H'(\omega)}{H(\omega)} - \frac{\cn\omega\dn\omega}{\sn\omega} =
  \frac{\Theta'(\omega)}{\Theta(\omega)}.
\]
\Pg{31} We can therefore write, taking $u=n(t-t_0)$ as our variable,
\[
  \frac{D_u\mathrm{a}}{\mathrm{a}} = \frac{H'(u-\omega)}{H(u-\omega)}
  - \frac{\Theta'(u)}{\Theta(u)} + \frac{\Theta'(\omega)}{\Theta(\omega)},
\]
and if we denote a new constant by $Ne^{i\nu}$, giving it this form because it must in general be assumed to be imaginary, we will have
\[
  \mathrm{a} = Ne^{i\nu} \frac{H(u-\omega)}{\Theta(u)} \,
    e^{\frac{\Theta'(\omega)}{\Theta(\omega)}u}.
\]
This formula then gives
\[
  A= Ne^{i(\nu+\alpha t_0)}
  \frac{H(u-\omega)}{\Theta(u)}\, e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u},
\]
or, more simply, putting $\nu-\alpha t_0$ in place of $\nu$,
\[
  A= Ne^{i\nu}
  \frac{H(u-\omega)}{\Theta(u)}\, e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u},
\]
and we immediately deduce
\begin{alignat*}{2}
  B &= \frac{\cn(u-\omega)}{\sn(u-\omega)}\: A &&=
    \sqrt{k'} Ne^{i\nu} \frac{H_1(u-\omega)}{\Theta(u)}\,
    e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u} , \\
  C &= \frac{1}{i\sn(u-\omega)} A &&=
    \sqrt{k}  Ne^{i\nu} \frac{\Theta(u-\omega)}{i\Theta(u)}\,
    e^{\left[\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u}.
\end{alignat*}
Of the two undetermined quantities $N$ and $\nu$ that appear in these expressions, only the latter will remain an arbitrary quantity. We determine $N$, which is real and positive, as follows.

\setcounter{footnote}{0}\PaperStart{15}{§ XIV. Verification; Jacobi's formulas; angular velocities about the fixed axes}
\SectionHead{XIV.}
For this, to simplify the preceding expressions, I put
\[
\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} = i\lambda,
\]
noting that the quantity $\lambda$ is real, since $\omega=i\upsilon$, as \Pg{32} we showed (p.~\Go{\Here-p-27}{27}). This being so, we can write
\begin{align*}
  A &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{\Theta(u)} \sn(u-\omega),
\\
  B &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{\Theta(u)} \cn(u-\omega),
\\
  C &= \sqrt{k} N \frac{\Theta(u-\omega)
       e^{i(\lambda u+\nu)}}{i\Theta(u)},
\end{align*}
and the first thing I note is that these formulas make it easy to check the conditions that must be satisfied by the nine coefficients $a$, $b$, $c$,~\ldots. First of all, we deduce from them
\begin{multline*}
  Aa'' + Bb'' + Cc''
= \sqrt{k} N \frac{\Theta(u-\omega)e^{i(\lambda u+\nu)}}{\cn\omega\,\Theta(u)}
  [-\cn u \sn(u-\omega)
\\
+ \dn\omega \sn u \cn(u-\omega) - \sn\omega \dn u].
\end{multline*}
Now we have
\[
\cn u \sn(u-\omega)
- \dn\omega \sn u \cn(u-\omega)
+ \sn\omega \dn u = 0,
\]
this equation being one of the fundamental relations for the addition of arguments [\textsc{Jacobi}, \textit{Œuvres complètes}, vol.~II, p.~171, equation~(16)], and we thus get
\[
  a a'' + b b'' + c c'' = 0, \qquad
  a'a'' + b'b'' + c'c'' = 0.
\]
I note next that the sum of the squares $A^2 + B^2 + C^2$ vanishes because it contains the factor $\sn^2(u-\omega) + \cn^2(u-\omega) - 1$, and we deduce
\[
  a^2 + b^2 + c^2 = a'^2 + b'^2+ c'^2, \qquad
  aa' + bb' + cc' = 0.
\]

Since we also have
\begin{multline*}
  a''^2 + b''^2 + c''^2
= \left( \frac{          \cn u}{\cn\omega} \right)^2
 + \left( \frac{\dn\omega \sn u}{\cn\omega} \right)^2
 - \left( \frac{\sn\omega \dn u}{\cn\omega} \right)^2
\\
= \frac{ 1-                \sn^2 u}{\cn^2\omega}
 + \frac{(1-k^2\sn^2\omega) \sn^2 u}{\cn^2\omega}
 - \frac{(1-k^2\sn^2 u) \sn^2\omega}{\cn^2\omega} = 1,
\end{multline*}
the six relations we have in view will all be verified as soon as $N$ has been determined so as to give $a^2 + b^2 + c^2 = 1$\footnote{\allowdisplaybreaks[4]The equations
\[
  iA = Bc'' - Cb'', \qquad iB = Ca'' - Ac'', \qquad iC = Ab'' - Ba'',
\]
the first of which was used earlier, on page~\Go{\Here-p-27}{27}, and which contain the following:
\begin{align*}
  a &= b'c'' - c'b'', &
  b &= c'a'' - a'c'', &
  c &= a'b'' - b'a'';
\\
  a'&= b''c - c''b, &
  b'&= c''a - a''c, &
  c'&= a''b - b''a,
\end{align*}
are also very easy to verify. For the relations they lead to, namely
\begin{alignat*}{2}
   \cn\omega
&= \cn u      \cn(u-\omega) &&+ \dn\omega\sn u \sn (u-\omega),
\\
   \cn u
&= \cn \omega \cn(u-\omega) &&- \sn\omega\dn u\Sic{18} \sn (u-\omega),
\\
   \dn\omega\sn u
&= \cn \omega \sn(u-\omega) &&+ \sn\omega\dn u \cn (u-\omega),
\end{alignat*}
appear in Jacobi's table under nos. 9, 10, and 11. Finally, \postdisplaypenalty=-10000 let us form the three products
\[
(b-ib')(c + ic'),\quad (c-ic')(a + ia'),\quad (a-ia')(b+ib').
\]
\postdisplaypenalty=0 We will find
\begin{align*}
   (b-ib')(c+ic')
&= \frac{ \Theta(0)H_1(0)H_1(u+\omega)\Theta(u-\omega) }
        {  H_1^2(\omega)\Theta^2(u) } i,
\\
   (c-ic')(a+ia')
&= \frac{ \Theta_1(0)H_1(0)\Theta(u+\omega)H(u-\omega) }
        { iH_1^2(\omega)\Theta^2(u) },
\\
   (a-ia')(b+ib')
&= \frac{ \Theta(0)\Theta_1(0)H(u+\omega)H_1(u-\omega) }
        {  H_1^2(\omega)\Theta^2(u) };
\end{align*}
now the elementary relations
\begin{align*}
   \Theta(0)H_1(0)H_1(u+\omega)\Theta(u-\omega)
&= H(\omega)\Theta_1(\omega)H(u)\Theta_1(u)
 - H_1(\omega)\Theta(\omega)\Theta(u)H_1(u),
\\
   \Theta_1(0)H_1(0)\Theta(u+\omega)H(u-\omega)
&= H(\omega)\Theta(\omega)H_1(u)\Theta_1(u)
 - H_1(\omega)\Theta_1(\omega)\Theta(u)H(u),
\\
   \Theta(0)\Theta_1(0)\Sic{19}H(u+\omega)H_1(u-\omega)
&= \Theta(\omega)\Theta_1(\omega)H(u)H_1(u)
 + H(\omega)H_1(\omega)\Theta(u)\Theta_1(u)
\end{align*}
lead readily to the equalities
\begin{align*}
(b-ib')(c + ic') & = -b''c''+ia'',\\
(c-ic')(a + ia') & = -c''a''+ib'',\\
(a-ia')(b + ib') & = -a''b''+ic'',
\end{align*}
whence we deduce this new system of conditions:
\begin{align*}
bc+b'c'+b''c'' &= 0, &
bc' - cb' &= a'',\\
ca+c'a'+c''a'' &= 0, &
ca' - ac' &= b'',\\
ab+a'b'+a''b'' &= 0, &
ab' - ba' &= c''.
\end{align*}
}. To do this, let us form \Pg{33}the squares of the moduli of $A$, $B$, $C$; noting that when $i$ is changed to $-i$, $\omega$ changes to $-\omega$, we immediately find
\begin{align*}
   a^2 + a'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)}
   \sn(u+\omega)\sn(u-\omega),
\\
   b^2 + b'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)}
   \cn(u+\omega)\cn(u-\omega),
\\
   c^2 + c'^2
&= kN^2\frac{\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)},
\end{align*}
\Pg{34} whence, by adding side by side,
\[
  2=
  kN^2 \frac{\Theta(u+\omega) \Theta(u-\omega)}{\Theta^2(u)}
  [\sn(u+\omega)\sn(u-\omega) + \cn(u+\omega)\cn(u-\omega) + 1].
\]
Now the elementary formulas
\begin{align*}
  \sn(u+\omega)\sn(u-\omega) &=
  \frac{\sn^2 u - \sn^2 \omega}{1-k^2\sn^2 u\sn^2 \omega},\\
  \cn(u+\omega)\cn(u-\omega) &=
  -1+\frac{\cn^2 u + \cn^2 \omega}{1-k^2\sn^2 u\sn^2 \omega}
\end{align*}
give
\[
  \sn(u+\omega)\sn(u-\omega) + \cn(u+\omega)\cn(u-\omega) + 1
  = \frac{2\cn^2 \omega}{1-k^2 \sn^2 u \sn^2 \omega};
\]
we also have
\[
\frac{\Theta^2(0)\Theta(u+\omega)\Theta(u-\omega)}{\Theta^2(u)\Theta^2(\omega)}
  = 1- k^2\sn^2 u \sn^2 \omega.
\]
We therefore find
\[
  1 = kN^2 \frac{\Theta^2(\omega) \cn^2 \omega}{\Theta^2 (0)},
\]
and consequently, after a simple reduction,
\[
  N = \frac{\Theta_1(0)}{H_1(\omega)}.
\]
We thus recover Jacobi's results, which we keep in the following form:
\begin{align*}
  a+ia' &=
\frac{ \Theta_1(0) H(u-\omega) e^{i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u) },
\\
  b+ib' &=
\frac{ \Theta(0) H_1(u-\omega) e^{i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u) },
\\
  c+ic' &=
\frac{ H_1(0) \Theta(u-\omega) e^{i(\lambda u+\nu)} }{ i H_1(\omega) \Theta(u) }.
\end{align*}
All that remains is to add to them the expressions for the velocities of rotation about the fixed axes $Ox$, $Oy$, $Oz$.

These quantities, which I will denote by $v$, $v'$, $v''$, have the values
\begin{alignat*}{3}
  v  &= ap  &&+ bq  &&+ cr, \\
  v' &= a'p &&+ b'q &&+ c'r, \\
  v''&= a''p&&+ b''q&&+ c''r,
\end{alignat*}
\Pg{35} or again, on replacing $p$, $q$, $r$ by $\alpha a''$, $\beta b''$, $\gamma c''$,
\begin{alignat*}{3}
  v  &= aa'' \alpha &&+ bb'' \beta &&+ cc''\gamma, \\
  v' &= a'a'' \alpha &&+ b'b'' \beta &&+ c'c'' \gamma , \\
  v''&= a''^2 \alpha &&+ b''^2 \beta &&+ c''^2 \gamma = \delta.
\end{alignat*}

This granted, let $v+iv' = V$. We can write
\[
  V = A a'' \alpha + B b'' \beta + C c'' \gamma,
\]
and if we use the equalities
\[
  B = \frac{a'' b'' -ic''}{a''^2-1\Sic{20}} A, \qquad
  C = \frac{a'' c'' +ib''}{a''^2-1} A,
\]
again, we find the formula
\[
  V = \frac{(\delta-\alpha)a'' + i(\gamma-\beta)b''c''}{a''^2-1} A.
\]
Now, using the relations
\[
  \delta-\alpha = -in \frac{\sn\omega\dn\omega}{\cn\omega}, \qquad
  \gamma-\beta  = in \frac{\cn\omega}{\sn\omega\dn\omega}
\]
and the values of $a''$, $b''$, $c''$, we get
\begin{align*}
  \frac{(\delta-\alpha)a'' + i(\gamma-\beta)b''c''}{a''^2-1} &=
  -in \frac{\sn u\dn u\cn\omega + \sn\omega\dn\omega\cn u\Sic{21}}{\sn^2 u - \sn^2\omega} \\
  &= -in \frac{\dn(u-\omega)}{\sn(u-\omega)};
\end{align*}
the preceding expression for $A$ therefore gives us at once
\[
  V= -in \frac{H'(0)\Theta_1(u-\omega) e^{i(\lambda u+\nu)} }{H_1(\omega)\Theta(u)}.
\]

Here, now, is the second method I announced for determining the quantities $A$, $B$, $C$.

\setcounter{footnote}{0}\PaperStart{16}{§ XV. Second calculation of A, B, C, by Lamé's equation}
\SectionHead{XV.}
I return to the differential equation of the second order found in \S~\Go{\Here-13}{XII}, p.~\Go{\Here-p-29}{29}, namely
\[
  D_t^2 \mathrm{a} =
  \left[(\beta-\alpha)(\gamma-\delta) - (\delta-\alpha)(\gamma-\alpha)
   - 2(\beta-\alpha)(\gamma-\alpha) a''^2 \right] \mathrm{a},
\]
\Pg{36} and add the following two, which follow from it by a change of letters:
\begin{align*}
D^2_t\mathrm{b} &= \left[ (\gamma-\beta)(\alpha-\delta) -(\delta-\beta)(\alpha-\beta) -2(\gamma-\beta)(\alpha-\beta)b''^2 \right] \mathrm{b},\\
D^2_t\mathrm{c} &= \left[ (\alpha-\gamma)(\beta-\delta) -(\delta-\gamma)(\beta-\gamma) -2(\alpha-\gamma)(\beta-\gamma)c''^2 \right] \mathrm{c}.
\end{align*}
This granted, using the expressions for $a''$, $b''$, $c''$ as functions of $u$, and these formulas, which are easily established,
\begin{align*}
\alpha-\beta  &= in \frac{k^2\sn\omega\cn\omega}{\dn\omega},&
\beta -\delta &= in \frac{k'^2\sn\omega}{\cn\omega\dn\omega},\\
\alpha-\delta &= in \frac{\sn\omega\dn\omega}{\cn\omega},&
\gamma -\beta &= in \frac{\cn\omega}{\sn\omega\dn\omega},\\
\gamma-\alpha &= in \frac{\cn\omega\dn\omega}{\sn\omega},&
\gamma-\delta &= in \frac{\dn\omega}{\sn\omega\cn\omega},
\end{align*}
we find by a simple calculation
\begin{align*}
&(\beta-\alpha)(\gamma-\delta) -(\delta-\alpha)(\gamma-\alpha) -2(\beta-\alpha)(\gamma -\alpha)a''^2 \\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+k^2{\sn}^2\omega\right],\\[1ex]
&(\gamma-\beta)(\alpha-\delta) -(\delta-\beta)(\alpha-\beta) -2(\gamma-\beta)(\alpha-\beta)b''^2 \\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+k^2\frac{\cn^2\omega}{\dn^2\omega} \right],\\[1ex]
&(\alpha-\gamma)(\beta-\delta) -(\delta-\gamma)(\beta-\gamma) -2(\alpha-\gamma)(\beta-\gamma)c''^2\\
& \qquad = n^2\left[2k^2{\sn}^2u-1-k^2+\frac{1}{\sn^2\omega}\right].
\end{align*}
Taking $u$ as the independent variable instead of $t$, we will therefore have
\begin{align*}
D^2_u\mathrm{a} & = \left[2k^2{\sn}^2u-1-k^2+k^2{\sn}^2\omega\right]\mathrm{a},\\
D^2_u\mathrm{b} & = \left[2k^2{\sn}^2u-1-k^2+k^2\frac{\cn^2\omega}{\dn^2\omega}\right] \mathrm{b},\\
D^2_u\mathrm{c} & = \left[2k^2{\sn}^2u-1-k^2 + \frac{1}{\sn^2\omega}\right]\mathrm{c},
\end{align*}
and so we arrive at three of the four canonical forms of Lamé's equation considered in \S~\Go{\Here-7}{VI}, p.~\Go{\Here-p-14}{14}. The general solution of these equations thus gives us, denoting the arbitrary constants by $P$, $Q$, $R$, $P'$, $Q'$, $R'$,
\begin{alignat*}{2}
\mathrm{a} & = P\frac{H(u-\omega) e^{\frac{\Theta'(\omega)}{\Theta(\omega)}u}}{\Theta(u)} &&+
P'\frac{H(u+\omega) e^{-\frac{\Theta'(\omega)}{\Theta(\omega)}u}}{\Theta(u)},\\
\mathrm{b} & = Q\frac{H_1(u-\omega) e^{\frac{\Theta'_1(\omega)}{\Theta_1(\omega)}u}}{\Theta(u)} &&+
Q'\frac{H_1(u+\omega) e^{-\frac{\Theta'_1(\omega)}{\Theta_1(\omega)}u}}{\Theta(u)},\\
\mathrm{c} & = R\frac{\Theta(u-\omega) e^{\frac{H'(\omega)}{H(\omega)}u}}{\Theta(u)} &&+
R'\frac{\Theta(u+\omega) e^{-\frac{H'(\omega)}{H(\omega)}u}}{\Theta(u)},
\end{alignat*}
\Pg{37} and from this we deduce, writing, for simplicity, $P$, $Q$, $R$,~\ldots\ in place of $Pe^{i\alpha t_0}$, $Qe^{i\beta t_0}$, $Re^{i\gamma t_0}$,~\ldots,
\begin{alignat*}{4}
  A &= P \frac{H(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\alpha}{n}
               + \frac{\Theta'(\omega)}{\Theta(\omega)} \right]u}
&&     + P'\frac{H(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\alpha}{n}
               - \frac{\Theta'(\omega)}{\Theta(\omega)} \right]u},
\\
  B &= Q \frac{H_1(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i \beta}{n}
               + \frac{\Theta_1'(\omega)}{\Theta_1(\omega)} \right]u}
&&     + Q'\frac{H_1(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i \beta}{n}
               - \frac{\Theta_1'(\omega)}{\Theta_1(\omega)} \right]u},
\\
  C &= R \frac{\Theta(u-\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\gamma}{n}
               + \frac{H'(\omega)}{H(\omega)} \right]u}
&&     + R'\frac{\Theta(u+\omega)}{\Theta(u)}
&&       e^{\left[ \frac{i\gamma}{n}
               - \frac{H'(\omega)}{H(\omega)} \right]u}.
\end{alignat*}
The six constants that enter these expressions are very easily determined, as we will see.

I note first that we can put
\[
  \frac{i\alpha}{n} + \frac{\Theta'  (\omega)}{\Theta  (\omega)}
= \frac{i \beta}{n} + \frac{\Theta'_1(\omega)}{\Theta_1(\omega)}
= \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)}
= i\lambda,
\]
where $\lambda$ denotes the quantity already considered in \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}. For we have
\begin{alignat*}{2}
  \frac{\Theta'_1(\omega)}{\Theta_1(\omega)}
- \frac{\Theta'  (\omega)}{\Theta  (\omega)}
&= D_{\omega} \log\dn\omega
&&= -\frac{k^2 \sn\omega \cn\omega}{\dn\omega},
\\
  \frac{H'(\omega)}{H(\omega)}
- \frac{\Theta'  (\omega)}{\Theta  (\omega)}
&= D_{\omega} \log\sn\omega
&&= \frac{ \cn\omega \dn\omega}{\sn\omega},
\end{alignat*}
and the preceding equalities are verified by means of the relations
\[
  \alpha - \beta = in\frac{k^2 \sn\omega \cn\omega}{\dn\omega},
\qquad
  \gamma -\alpha = in\frac{    \cn\omega \dn\omega}{\sn\omega},
\]
that we gave above. An important consequence follows: when $u$ is changed to $u + 4K$, the functions
\[
\frac{H     (u-\omega) e^{i\lambda u}}{\Theta(u)},\quad
\frac{H_1   (u-\omega) e^{\lambda iu}}{\Theta(u)},\quad
\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)}
\]
reappear multiplied by the same factor $e^{4i\lambda K}$, whereas the quantities
\[
\frac{H(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i\alpha}{n}
        - \frac{\Theta'  (\omega)}{\Theta  (\omega)} \right]u},
\
\frac{H_1(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i \beta}{n}
        - \frac{\Theta'_1(\omega)}{\Theta_1(\omega)} \right]u},
\
\frac{\Theta(u+\omega)}{\Theta(u)}\,
e^{\left[ \frac{i\gamma}{n}
        - \frac{H'(\omega)}{H(\omega)} \right]u},
\]
take the factors $e^{4i\left( \frac{\alpha}{n} - \lambda K \right)}$, $e^{4i\left( \frac{\beta }{n} - \lambda K \right)}$, $e^{4i\left( \frac{\gamma}{n} - \lambda K \right)}$, which are essentially unequal. Now for the quotients $\frac{B}{A}$, $\frac{C}{A}$ we found doubly periodic functions, unchanged when $u + 4K$ is put \Pg{38} in place of $u$. The factors that multiply $A$, $B$, $C$ when we replace $u$ by $u + 4K$ must therefore be the same, which requires us to put $P'= 0$, $Q'= 0$, $R' = 0$. With this established, I write, changing the form of the constants $P$, $Q$,~$R$ to suit,
\begin{align*}
A &= P\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)} \sn(u-\omega),
\\
B &= Q\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)} \cn(u-\omega),
\\
C &= R\frac{\Theta(u-\omega) e^{i\lambda u}}{\Theta(u)},
\end{align*}
and use the condition $Aa'' + Bb'' + Cc'' = 0$, which leads to the equality
\[
  -P \cn u \sn(u-\omega)
+  Q \dn\omega \sn u \cn (u-\omega)
- iR \sn\omega \dn u = 0.
\]
Now, by putting $u = 0\Sic{22}$ and $u = \omega$, we deduce
\[
  P = Q = iR,
\]
so that we can put
\[
  P = \sqrt{k}Ne^{i\nu}, \quad
  Q = \sqrt{k}Ne^{i\nu}, \quad
  R = \frac{\sqrt{k}Ne^{i\nu}}{i}.
\]
This gives us the expressions for $A$, $B$, $C$ found in \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}. The calculation is thus completed by determining the value of the factor $N$ as we did above.

\setcounter{footnote}{0}\PaperStart{17}{§ XVI. Other work on rotation; a letter from Siacci}
\SectionHead{XVI.}
The formulas we have just established have been the subject of work by several geometers; Mr.~Somov, in a memoir in the \textit{Journal de Crelle}\footnote{\textit{Démonstration des formules de M.~Jacobi relatives à la théorie de la rotation d'un corps solide}, vol.~42, p.~95.}, gave a proof that differs little from Jacobi's and also rests on the use of the three Euler angles. Mr.~Brill, in an excellent work entitled \textit{Sul problema della rotazione dei corpi} (\textit{Annali di Matematica}, series~II, vol.~III, p.~33), was the first to use Poisson's differential equations and the quantities $a + ia'$, $b + ib'$, $c + ic'$ that I have used, but his analysis is entirely different from mine. Mr.~Chelini\footnote{\textit{Determinazione analitica della rotazione dei corpi liberi secundo i concetti del signor Poinsot} (\textit{Memorie dell'Accademia delle Scienze dell'Istituto di Bologna}, vol.~X).} took a different point of view in drawing for the first \Pg{39} time the analytical consequences of Poinsot's beautiful theory, consequences that neither its author nor anyone else had yet set out in such depth. Finally I will mention two recent memoirs by Mr.~Siacci, a professor at the University of Turin, who has been kind enough to point out to me in the following letter what is most essential in them:
\par\addvspace{10pt}

{\small\hfill“Turin, December 24, 1877.\indent}

“At the end of his \textit{Mémoire sur la rotation des corps}, Poinsot proves that the diametral section of the \Example{19}central ellipsoid cut by the plane parallel to the \Example{8}impulsive couple has constant area. This theorem was the starting point of a memoir\footnote{\textit{Memorie della Società italiana delle Scienze}, series~III, vol.~III.} whose results belong to the theory of elliptic functions as well as to the theory of rotation. I first set myself the problem of determining the motion of the axes of this section. For short, I will call it the \textit{invariable section}, and its plane the \textit{invariable plane}. A first solution to the problem is suggested by the homothety between the invariable section and Dupin's indicatrix at the end of the \Example{3}instantaneous axis (the pole). The rotation of a system of three rectangular axes, the first two of which coincide with the axes of the section, is just the resultant of two rotations, one due to the motion of the pole along the polhode, the other to the motion of the ellipsoid. Let $P_1$, $P_2$, $P_3$ be the components of the first angular velocity along these axes, and $m_1$, $m_2$, $m_3$ those of the second. The resultant will have the components $P_1+m_1$, $P_2+m_2$, $P_3+m_3$; and since the pole remains in a plane, we will have
\[
\tag*{\AtKey{\Here-e-s1}(1)}
  P_1+m_1 = 0,\quad
  P_2+m_2 = 0,\quad
  P_3+m_3 = d\psi:dt,
\]
where $\psi$ is the longitude of one of the axes of the section. Let $\sqrt{a_1}$, $\sqrt{a_2}$, $\sqrt{a_3}$ be the semiaxes of the ellipsoid (the third is the one that never comes to lie in the invariable plane); let $x_1$, $x_2$, $x_3$ be the coordinates of the pole; and let $\lambda_1$, $\lambda_2$, $\lambda_3$ (with ${\lambda_3=0}$ and $\lambda_1$, $\lambda_2$ the squares of the semiaxes of the section) be the roots of the equation
\[
(\lambda) \equiv
\frac{x_1^2}{a_1-\lambda} +\frac{x_2^2}{a_2-\lambda} +\frac{x_3^2}{a_3-\lambda}-1=0.
\]
We will have
\[
m_r^2= \frac{(a_1-\lambda_r)(a_2-\lambda_r)(a_3-\lambda_r)
  }{(\lambda_r-\lambda_s)(\lambda_r-\lambda_{s'})},
\quad
2P_r dt=\frac{m_s m_{s'}}{\lambda_s-\lambda_{s'}}
\left(\frac{d\lambda_s}{m^2_s} +\frac{d\lambda_{s'}}{m^2_{s'}}\right)
\]
($r$, $s$, $s'$ being three numbers from the list 1, 2, 3). Since $\lambda_1\lambda_2 = \textrm{const.}= c^2$, we have ${m_3 = \textrm{const}}$. This is, in fact, the distance from the center $O$ to the fixed plane of contact; \Pg{40} similarly, $m_1$, $m_2$ are the distances from $O$ to the planes tangent to the surfaces $(\lambda_1\Sic{24})$ and $(\lambda_2)$. With these values, equations~\Go{\Here-e-s1}{(1)}, which are in substance Euler's equations, give $t$ and $\psi$ as functions of $x = \lambda_1 + \lambda_2$. Putting $t = nu$ ($n$ is a known expression), we find
\begin{align*}
\tag*{\AtKey{\Here-e-s2}(2)}
  \psi
&= \mp \frac{u}{2} \left( \frac{d\log\sn i\sigma}{d\sigma}
                        + \frac{d\log\sn i\tau  }{d\tau  } \right)
   \pm \frac{1}{2i} \left[\Pi(u, i\sigma) + \Pi(u, i\tau) \right],
\\
\tag*{\AtKey{\Here-e-s3}(3)}
  \psi
&= \mp \frac{u}{2} \left[ \frac{d\log H(i\sigma)}{d\sigma}
                        + \frac{d\log H(i\tau  )}{d\tau  } \right]
   \pm \frac{1}{4i} \log
          \frac{\Theta(u-i\sigma) \Theta(u-i\tau)}{\Theta(u+i\sigma) \Theta(u+i\tau)},
\end{align*}
taking the upper or lower sign according as $m_3^2 >$ or $< a_2$. The modulus is
\[
k = \sqrt{ \frac{a_3(a_2-a_1)(c^2-a_1a_2)}{a_1(a_2-a_3)(c^2-a_2a_3)} },
\]
and $\sigma$ and $\tau$ are given as follows:
\begin{gather*}
  \tau   = \int_0^F \frac{d\varphi}{\sqrt{1-k'^2\sin^2\varphi}}, \qquad
  \sigma = \int_0^G \frac{d\varphi}{\sqrt{1-k'^2\sin^2\varphi}},
\\[0.7ex]
  \cos\begin{pmatrix}F\\G\end{pmatrix} = \frac{c\pm a_2\Sic{25}}{a_3\pm c}
  \sqrt{\frac{a_3}{a_2}},
\end{gather*}
where $F$ is a negative or positive acute angle according as $m_3^2 \gtrless a_2$, and $G$ is a positive angle, which will be $<$ or $> \frac{1}{2}\pi$ according as the region enclosed by the polhode contains two umbilics or none. This does, in fact, come down to the cases $G \lessgtr \frac{1}{2}\pi$ or $\sigma \lessgtr K'$. The double expression
\[
c\,\frac{    H(i\sigma) \sqrt{ \Theta(u+i\tau  ) \Theta(u-i\tau  ) }
       \pm H(i\tau  ) \sqrt{ \Theta(u+i\sigma) \Theta(u-i\sigma) }}{
           H(i\sigma) \sqrt{ \Theta(u+i\tau  ) \Theta(u-i\tau  ) }
       \mp H(i\tau  ) \sqrt{ \Theta(u+i\sigma) \Theta(u-i\sigma) }}
\]
gives $\lambda_1$ and $\lambda_2$. Studying expression~\Go{\Here-e-s3}{(3)} shows that the \Example{45}mean motion of the semiaxes of the section is given by the term multiplied by $u$, and the inequality by the other, when $\sigma < K'$; when $\sigma > K'$, the mean motion and the inequality are given by the same terms with $\sigma$ changed to $\sigma - 2K'$. We find that in the second case the mean motion coincides with that of the projections of the semiaxes $\sqrt{a_1}$ and $\sqrt{a_2}$, and in the first with that of the projections of $\sqrt{a_3}$ and of the instantaneous axis.

“We can derive $\psi$ from the expression for the longitude $(\mu)$ of any line $OR$ whose endpoint has coordinates $\xi_1$, $\xi_2$, $\xi_3$. I thus find
\[
\psi + \arctang \left[
  \left( \dfrac{m_2 x_1 \xi_1}{a_1 - \lambda_2}
       + \dfrac{m_2 x_2 \xi_2}{a_2 - \lambda_2}
       + \dfrac{m_2 x_3 \xi_3}{a_3 - \lambda_2}
  \right) :
  \left( \dfrac{m_1 x_1 \xi_1}{a_1 - \lambda_1}
       + \dfrac{m_1 x_2 \xi_2}{a_2 - \lambda_1}
       + \dfrac{m_1 x_3 \xi_3}{a_3 - \lambda_1}
  \right)
\right] = (\mu),
\]
and I also give the expanded expression for $(\mu)$. Since $\xi_1$, $\xi_2$, $\xi_3$ are arbitrary functions of $u$, we see the infinitely many forms we can give to expression~\Go{\Here-e-s2}{(2)} for~$\psi$.

\leavevmode\Pg{41}If we let $OR$ coincide with $\sqrt{a_1}$, $\sqrt{a_2}$, $\sqrt{a_3}$ and with the instantaneous axis, we find their longitudes $\mu_1$, $\mu_2$, $\mu_3$, $\mu$ and have
\[
\tag*{\AtKey{\Here-e-s4}(4)}
\psi =\mu_r-\arctang\frac{m_2}{m_1}\frac{a_r-\lambda_1}{a_r-\lambda_2}
=\mu-\arctang\frac{m_2}{m_1}.
\]

These four expressions for $\psi$ contain the principal theorems on the transformation and on the addition of the parameters of \Example{38}elliptic integrals of the third kind, but in a new form because of the circular terms.

Jacobi determined the motion of the projections of the axes of the body and of the instantaneous axis. Their inequalities are given by means of a constant $a$, which is related to our quantities by the equation $\sigma+\tau = 2a$; but the \Example{44}moments of inertia of the body also enter into the expressions for the mean motions. With the quantities $\sigma$ and $\tau$ these expressions take, as we have seen, a more homogeneous form. If we put $\sigma-\tau = 2b$, the constants $a_1$, $a_2$, $a_3$, $m_3$ of the problem become $a$, $b$, $c$, $k$. Thus we have
\begin{align*}
  \frac{a_1}{c}&=\frac{\sn ia \dn ia \cn ib}{\sn ib \dn ib \cn ia},
& \frac{a_2}{c}&=\frac{\sn ia \cn ib \dn ib}{\sn ib \cn ia \dn ia},
& \frac{a_3}{c}&=\frac{\sn ib \cn ib \dn ia}{\sn ia \cn ia \dn ib},
\\[0.7ex]
  \frac{x_1^2}{a_1}&= \frac{\cn^2  u}{\cn^2 ib},
& \frac{x_2^2}{a_2}&= \frac{\dn^2 ib}{\cn^2 ib}\sn^2 u,
& \frac{x_3^2}{a_3}&=-\frac{\sn^2 ib}{\cn^2 ib}\dn^2 u;
\end{align*}
changing $x_r^2:a_r$ to $m_3^2x_r^2:a_r^2$ changes $b$ to $a$.

I will add to the results of my memoir the \Example{7}direction cosines of the axes of the invariable section relative to the instantaneous axis and to the axes of the body; they are:
\begin{gather*}
\dfrac{m_1}{\sqrt{m_1^2+m_2^2}} =\mp\dfrac{Y\dn(u+ia)-X\dn(u-ia)}{2i\sqrt{XY\dn(u+ia)\dn(u-ia)}},
\\
\dfrac{m_2}{\sqrt{m_1^2+m_2^2}} =-\dfrac{Y\dn(u+ia)+X\dn(u-ia)}{2\sqrt{XY\dn(u+ia)\dn(u-ia)}},
\\[0.7ex]
\begin{aligned}
  \dfrac{m_1x_1}{a_1-\lambda_1\Sic{26}}
&=-\dfrac{Y\sn(u+ia)+X\sn(u-ia)}{2\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_1}{a_1-\lambda_2}
&=\mp\dfrac{Y\sn(u+ia)-X\sn(u-ia)}{2i\cn ia\sqrt{XYZ}},
\\
\dfrac{m_1x_2}{a_2-\lambda_1}
&=-\dfrac{Y\cn(u+ia)+X\cn(u-ia)}{2\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_2}{a_2-\lambda_2}
&=\mp\dfrac{Y\cn(u+ia)-X\cn(u-ia)}{2i\cn ia\sqrt{XYZ}},
\\
\dfrac{m_1x_3}{a_3-\lambda_1}
&=\mp\dfrac{Y-X}{2i\cn ia\sqrt{XYZ}},
& \dfrac{m_2x_3}{a_3-\lambda_2}
&=-\dfrac{Y+X}{2\cn ia\sqrt{XYZ}}.
\end{aligned}
\end{gather*}
\Pg{42} where
\begin{gather*}
  X^2= 1-k^2 \sn^2 ib \sn^2(u + ia),\qquad
  Y^2= 1-k^2 \sn^2 ib \sn^2(u - ia),\\
  Z(1-k^2 \sn^2 ia \sn^2 u) =1, \\
  \frac{n}{\sqrt{c}} =
    \pm\frac{2\sn i\sigma \sn i\tau}{\sqrt{\sn^2 i\tau - \sn^2 i\sigma}}.
\end{gather*}
The double signs refer to the cases $m_3^2\gtrless a_2$, with the convention that, according as $a+b >$ or $<K'$, the \Example{35}complex conjugates $X$, $Y$, or else $X\sn(u-ia)$, $Y\sn(u+ia)$, have positive \Example{50}real parts. These expressions follow from \Go{\Here-e-s4}{(4)}. Direct substitution of the values $x_1$, $x_2$, $x_3$; $m_1$, $m_2$; $\lambda_1$, $\lambda_2$ gives fairly simple expressions, but quite different ones, and comparing them gives rise to some remarkable formulas.”
\par\addvspace{10pt}

The results we have just seen outlined are the first to have been added to Jacobi's work on the theory of rotation; but there is one more point, not mentioned in the preceding summary, that I must draw attention to because of the interest I attach to it. Let us replace the fixed axes $Ox$, $Oy$ in the invariable plane by two other axes, $Ox_1$, $Oy_1$, likewise at right angles but moving, the first of which is always parallel to the direction of the \Example{61}radius vector of the \Example{23}herpolhode; following Poinsot's method, Mr.~Chelini introduced the angles that the axes of inertia form with the lines $Ox_1$, $Oy_1$, $Oz$, and gave the following system of formulas, in which $\iota$ denotes the radius vector of the herpolhode:
\begin{align*}
  \cos(x_1 x') &= \frac{(\alpha-\delta)a''}{\iota}, &
  \cos(y_1 x') &= \frac{(\gamma-\beta )b''c''}{\iota}, &
  \cos(z_1 x') &= a'',\\
  \cos(x_1 y') &= \frac{( \beta-\delta)b''}{\iota}, &
  \cos(y_1 y') &= \frac{(\alpha-\gamma)c''a''}{\iota}, &
  \cos(z_1 y') &= b'',\\
  \cos(x_1 z') &= \frac{(\gamma-\delta)c''}{\iota}, &
  \cos(y_1 z') &= \frac{(\beta -\alpha)a''b''}{\iota}, &
  \cos(z_1 z') &= c''.
\end{align*}
To complete the analytical derivation of Poinsot's theory, it was important to pass from Mr.~Chelini's nine cosines to Jacobi's, even if this is perhaps not the quickest route to them. On this essential point I will refer to Mr.~Siacci's beautiful memoirs and confine myself to noting the following relations, in which $V_1 = v-iv'$:
\begin{align*}
  \cos(x_1 x') +i\cos(y_1 x') &= \frac{1}{\iota}AV_1, \\
  \cos(x_1 y') +i\cos(y_1 y') &= \frac{1}{\iota}BV_1, \\
  \cos(x_1 z') +i\cos(y_1 z') &= \frac{1}{\iota}CV_1;
\end{align*}
to these I will add a few formulas for the herpolhode.

\setcounter{footnote}{0}\PaperStart{18}{§ XVII. The herpolhode: coordinates and expansions in series}
\SectionHead{XVII.}
\leavevmode\Pg{43}If we replace $\xi$, $\eta$, $\zeta$ in the equations of \S~\Go{\Here-11}{X}, p.~\Go{\Here-p-23}{23}, by the following quantities:
\[
  \xi = p\rho, \quad  \eta = q\rho, \quad  \zeta = r\rho,
\]
where $p$, $q$, $r$ are the components of the velocity and $\rho$ is undetermined, we will have, for finding the position of the instantaneous axis of rotation relative to the fixed axes, the formulas
\begin{alignat*}{4}
  x &=  (a  p && + b  q && + c  r) &\rho &= v  \rho, \\
  y &=  (a' p && + b' q && + c' r) &\rho &= v' \rho, \\
  z &=  (a''p && + b''q && + c''r) &\rho &= v''\rho,
\end{alignat*}
the last of which is simply $z = \delta\rho$. Now the herpolhode is the trace of this moving axis on the plane tangent to the central ellipsoid, $z = \delta$; we see, then, that we need only put $\rho = 1$ to find the coordinates of this curve, expressed as functions of time or of the variable $u$. We thus have $x = v$, $y = v'$; but it is better to consider the quantities $x + iy$ and $x - iy$, so I will put
\begin{alignat*}{2}
  x + iy
&= -in\frac{ H'(0) \Theta_1(u-\omega) e^{ i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u)}
&&= \Phi(u),\\
  x - iy
&= +in\frac{ H'(0) \Theta_1(u+\omega) e^{-i(\lambda u+\nu)} }{ H_1(\omega) \Theta(u)}
&&= \Phi_1(u),
\end{alignat*}
which will let us use the characteristic conditions
\begin{align*}
  \Phi(u+2 K ) &= \mu \Phi(u),
& \Phi(u+2iK') &=-\mu'\Phi(u),
\\
  \Phi_1(u+2 K ) &= \frac{1}{\mu} \Phi_1(u),
& \Phi_1(u+2iK') &=-\frac{1}{\mu'} \Phi_1(u),
\end{align*}
where I have put
\[
  \mu  = e^{2i\lambda K}, \qquad
  \mu' = e^{\frac{i\pi\omega}{K} - 2\lambda K'}.
\]
These conditions show, in fact, that the products $\Phi(u)\Phi_1(u)$, $D_u \Phi(u) D_u \Phi_1(u)$, and in general $D_u^m \Phi(u) D_u^n \Phi_1(u)$, for any $m$ and $n$, are doubly periodic functions with periods $2K$ and $2iK'$. In particular, we will consider the expression $D_u \Phi(u) D_u \Phi_1(u) = x'^2 + y'^2$, and then the \Pg{44} coefficients of $i$ in the following:
\begin{alignat*}{5}
  &D_u\Phi(u)\;\Phi_1(u)      &&= xx' &&+ yy' &&+ i(xy' &&- yx'), \\[1ex]
  &D^2_u\Phi(u)D_u\Phi_1(u) &&= x'x'' &&+y'y'' &&+ i(x'y'' &&-y'x'').
\end{alignat*}
By the usual formulas, these doubly periodic functions give the elements of the arc and of the sector, and the \Example{60}radius of curvature. To find them I will use the formula for decomposition into simple elements recalled at the beginning of this work (\S~\Go{\Here-2}{I}, p.~\Go{\Here-p-5}{5}); it will be easy to apply, since $\Phi(u)$ and $\Phi_1(u)$ have the single pole $u = iK'$. Since we thus have only one simple element to consider, $\frac{\Theta'(u)}{\Theta(u)}$, all we need are the expansions in increasing powers of $\varepsilon$ of $\Phi(iK'+ \varepsilon)$ and $\Phi_1(iK'+ \varepsilon)$. They are found as follows.

I note first that, by means of the function $\varphi_1(x,\omega)$ defined in \S~\Go{\Here-7}{VI}, p.~\Go{\Here-p-15}{15}, we can write
\[
\Phi(u) = C  \varphi_1(u,-\omega) e^{\frac{i\delta u}{n}}, \qquad
\Phi_1(u)=C_1\varphi_1(u, \omega)\Sic{28} e^{-\frac{i\delta u}{n}},
\]
with $C$ and $C_1$ denoting constants. To see this, add to the relations used earlier,
\[
  i\lambda
= \frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)}
= \frac{i \beta}{n} + \frac{\Theta_1'(\omega)}{\Theta_1(\omega)}
= \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)},
\]
the following one:
\[
  i\lambda = \frac{i\delta}{n} + \frac{H_1'(\omega)}{H_1(\omega)},
\]
which follows from the condition $\alpha-\delta = in\frac{\sn\omega\dn\omega}{\cn\omega}$ (\S~\Go{\Here-16}{XV}, p.~\Go{\Here-p-36}{36}) by putting it in the form
\[
  \frac{i\alpha}{n}-\frac{i\delta}{n} = D_{\omega} \log\cn\omega
  = \frac{H_1'(\omega)}{H_1(\omega)}
  - \frac{\Theta'(\omega)}{\Theta(\omega)}.
\]
This granted, the equation $i\varphi_1(u, \omega) = \chi(u, \omega+K+iK')$ shows that we have the expansion of $\varphi_1(iK'+\varepsilon, \omega)$ simply by changing $\omega$ to $\omega+K+iK'$ in the formula on page~\Go{\Here-p-13}{13}:
\[
  \chi(iK'+\varepsilon,\omega) = \frac{1}{\varepsilon}
  - \frac{1}{2}\Omega\varepsilon
  - \frac{1}{3}\Omega_1\varepsilon^2
  - \frac{1}{8}\Omega_2\varepsilon^3 + \ldots.
\]
This gives us, keeping only the terms we need,
\[
  i\varphi_1(iK'+\varepsilon,\omega) = \frac{1}{\varepsilon}
  - \left( \frac{k'^2}{\cn^2\omega}
    + \frac{2k^2-1}{3} \right) \frac{\varepsilon}{2}
  - \frac{k'^2 \sn\omega\dn\omega}{\cn^3\omega}
    \frac{\varepsilon^2}{3} - \ldots.
\]

For brevity, let $S_1$ denote the series on the right-hand side, and let $S$ denote \Pg{45} what it becomes when we change $i$ to $-i$, that is, $\omega$ to $-\omega$. Since $\omega = i\upsilon$, we will have the expressions
\[
  \Phi(iK'+\varepsilon) = R  S  e^{ \frac{i\delta\varepsilon}{n}}, \qquad
  \Phi_1(iK'+\varepsilon)=R_1S_1e^{-\frac{i\delta\varepsilon}{n}},
\]
where $R$ and $R_1$ denote two new constants whose meaning is apparent. For these quantities are clearly the residues of the functions $\Phi(u)$ and $\Phi_1(u)$ at $u=iK'$, so we immediately find the values
\[
  R=-ne^{ \frac{i\pi\omega}{2K}-\lambda K'+i\nu} ,\qquad
  R_1=+ne^{-\frac{i\pi\omega}{2K}+\lambda K'-i\nu},
\]
and hence the relation $RR_1=-n^2$. Here, now, are the applications of our formulas.

\setcounter{footnote}{0}\PaperStart{19}{§ XVIII. Sector, arc length and radius of curvature of the herpolhode}
\SectionHead{XVIII.}
I start from the following equations:
\begin{alignat*}{2}
&  D_{\varepsilon}\Phi(iK'+\varepsilon) D_{\varepsilon}\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S' + \frac{i\delta}{n} S \right) \left( S'_1-\frac{i\delta}{n} S_1\right), \\
&  D_{\varepsilon}\Phi(iK'+\varepsilon) \;\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S' + \frac{i\delta}{n} S \right) S_1, \\
&  D^2_{\varepsilon}\Phi(iK'+\varepsilon) D_{\varepsilon}\Phi_1(iK'+\varepsilon) &&=
    -n^2\left( S''+ \frac{2i\delta}{n} S' - \frac{\delta^2}{n^2} S \right) \left( S'_1-\frac{i\delta}{n} S_1\right).
\end{alignat*}
I will consider only the principal part of the expansions, leaving out the real terms in the last two. The calculation gives
\[
   \frac{P}{\varepsilon^2} - \frac{n^2}{\varepsilon^4}, \qquad
  -\frac{n\delta}{\varepsilon^2}, \qquad
  -\frac{Q}{n\varepsilon^2},
\]
if for brevity we write
\begin{align*}
  -P\Sic{29} &=
  \frac{n^2 k'^2}{\cn^2\omega} + \frac{n^2(2k^2-1)}{3} + \delta^2, \\
  Q &=
  \frac{2n^3 k'^2 \sn\omega \dn\omega}{i \cn^3\omega} +
  \frac{3\delta n^2 k'^2}{\cn^2\omega} +
  \delta n^2(2k^2-1) + \delta^3.
\end{align*}
Replacing $\frac{1}{\varepsilon^2}$ and $\frac{1}{\varepsilon^4}$ by $-D_{\varepsilon}\frac{1}{\varepsilon}$ and $-\frac{1}{6} D^3_{\varepsilon}\frac{1}{\varepsilon}$, then, we get, with \Pg{46} $C$, $C'$, $C''$ denoting constants,
\begin{align*}
x'^2 + y'^2 &= C - PD_u\frac{\Theta'(u)}{\Theta(u)} +\frac{1}{6}n^2 D^3_u\frac{\Theta'(u)}{\Theta(u)},\\
xy' - yx' &= C' + n\delta D_u\frac{\Theta'(u)}{\Theta(u)},\\
x'y'' - y'x'' &= C'' +\frac{Q}{n}D_u\frac{\Theta'(u)}{\Theta(u)}.
\end{align*}
Finally, let us use the relation $D_u\frac{\Theta'(u)}{\Theta(u)} = \frac{J}{K}-k^2\sn^2u$, and with a suitable change in the constants we arrive at the following expressions:
\begin{align*}
  x'^2 + y'^2
&= C
 + \left(n^2-\delta^2-\frac{n^2 k'^2}{\cn^2\omega}\right) k^2\sn^2u
 - n^2k^4\sn^4u,
\\
  xy'  - yx'  &= C'  - \delta n   k^2\sn^2u,\\
  x'y'' - y'x''\Sic{30} &= C'' - \frac{Q}{n}k^2\sn^2u.
\end{align*}
To determine $C$, $C'$, $C''$, I will take $u = 0$. It will thus suffice to know the values of the functions $\Phi(u)$, $\Phi_1(u)$ and of their first derivatives when we put $u = 0$. Now a simple calculation, of which I will give only the result, yields
\begin{align*}
e^{-i\nu}\Phi(u)
&= -in  \frac{\dn\omega}{\cn\omega}
 + \beta\frac{\dn\omega}{\cn\omega}u
 + i\frac{ n^2k^2\cn^2\omega + \beta^2\dn^2\omega }{ n\cn\omega\dn\omega }\,
   \frac{u^2}{2} + \ldots,
\\
e^{+i\nu}\Phi_1(u)
&= +in  \frac{\dn\omega}{\cn\omega}
 + \beta\frac{\dn\omega}{\cn\omega}u
 - i\frac{ n^2k^2\cn^2\omega + \beta^2\dn^2\omega }{ n\cn\omega\dn\omega }
   \frac{u^2}{2} + \ldots,
\end{align*}
from which we deduce
\[
C   =  \beta^2\frac{\dn^2\omega}{\cn^2\omega},\quad
C'  = n\beta  \frac{\dn^2\omega}{\cn^2\omega},\quad
C'' =  \beta\frac{n^2k^2\cn^2\omega+\beta^2\dn^2\omega}{n\cn^2\omega}.
\]
Let $S$, then, be the area of a sector, $s$ the length of the arc, and $R$ the radius of curvature of the herpolhode. We will have
\begin{align*}
   D_uS
&= n\left( \beta\frac{\dn^2\omega}{\cn^2\omega}
         - \delta k^2\sn^2u \right),
\\
   (D_us)^2
&= \beta^2\frac{\dn^2\omega}{\cn^2\omega}
 + \left(n^2 - \delta^2 - \frac{n^2k'^2}{\cn^2\omega}\right) k^2\sn^2u
 - n^2k^4\sn^4u,
\\
R &= \frac{ n\cn^2\omega
  \left[ \beta^2\frac{\dn^2\omega}{\cn^2\omega}
   + \left(n^2-\delta^2-\frac{n^2k'^2}{\cn^2\omega\Sic{31}}\right) k^2\sn^2u
   - n^2k^4\sn^4u \right]^{\frac{3}{2}} }
         { \beta(n^2k^2\cn^2\omega+\beta^2\dn^2\omega)
         - Qk^2\cn^2\omega\sn^2u }.
\end{align*}
These formulas give rise to a few remarks.

\leavevmode\Pg{47}I will observe first that the first formula gives, if we measure the area from $t = t_0$ or $u = 0$,
\begin{align*}
S &= n\beta\frac{\dn^2\omega}{\cn^2\omega}u
   - n\delta\left[\frac{J}{K}u-\frac{\Theta'(u)}{\Theta(u)}\right]\\
&= nu\left(\beta\frac{\dn^2\omega}{\cn^2\omega}-\delta\frac{J}{K}\right)
 + n\delta\frac{\Theta'(u)}{\Theta(u)}.
\end{align*}
It follows that when $u$ becomes $u + 2K$, the sector increases by the constant amount
\[
  2n\left(\beta\frac{\dn^2\omega}{\cn^2\omega}K - \delta J\right),
\]
or, in another form,
\[
  2\sqrt{\frac{\delta-\alpha}{\gamma-\beta}}
  [(\gamma-\delta)\beta K - (\gamma-\beta)\delta J ].
\]
I will then prove that the trinomial in $\sn u$ that occurs in the arc element, and whose roots are real and of opposite signs, has its positive root between $1$ and $\frac{1}{k}$. Indeed, setting $\sn u = 1$ and then $\sn u = \frac{1}{k}$ gives the quantities
\[
  \frac{\alpha^2(\gamma-\delta)(\delta-\beta)}{(\gamma-\beta)(\delta-\alpha)},
  \qquad
  \frac{\gamma^2(\beta-\delta)}{\gamma-\beta},
\]
of which the first is positive and the second negative. It is also easy to see that if we introduce $\dn u$ in place of $\sn u$, the trinomial takes the following rather simple form:
\[
  \frac{\gamma^2(\beta-\delta)}{\gamma-\beta}
- [\gamma(\alpha+\beta-2\delta) - \alpha\beta]\dn^2u
- (\gamma-\beta)(\delta-\alpha)\dn^4u.
\]
Finally, I will remark that the constants in the denominator of the radius of curvature can be written as follows:
\begin{gather*}
Q = -4\delta^3 + 4(\alpha+\beta+\gamma)\delta^2
  - 3(\alpha\beta+\alpha\gamma+\beta\gamma)\delta
 + 2\alpha\beta\gamma,
\\[0.7ex]
\frac{\beta(n^2k^2\cn^2\omega+\beta^2\dn^2\omega)}{\cn^2\omega}
= \frac{\beta(\gamma-\delta)(\beta\alpha+\beta\gamma-\alpha\gamma)}{\gamma-\beta}.
\end{gather*}
But despite this simplification, it seems difficult to deduce from the formula that determines the stationary points,
\[
  k^2\sn^2u
= \frac{\beta(n^2k^2\cn^2\omega + \beta^2\dn^2\omega)}{Q\cn^2\omega},
\]
the conditions under which these points are real or imaginary, and I will not pursue the matter.

\setcounter{footnote}{0}\PaperStart{20}{§ XIX. The spherical curve described by a point of the body}
\SectionHead{XIX.}
\leavevmode\Pg{48}After the herpolhode, I turn to the spherical curve traced by a given point of the body during rotation. Its equations are
\begin{alignat*}{3}
  x &= a  \xi &&+ b  \eta &&+ c  \zeta, \\
  y &= a' \xi &&+ b' \eta &&+ c' \zeta, \\
  z &= a''\xi &&+ b''\eta &&+ c''\zeta.
\end{alignat*}
I will first point out that the geometric elements that retain the same value when we pass from one system of rectangular coordinates to any other will be doubly periodic functions of time. Indeed, if we set
\begin{alignat*}{3}
  D^n_t x &= a  \xi_n &&+ b  \eta_n &&+ c\zeta_n, \\
  D^n_t y &= a' \xi_n &&+ b' \eta_n &&+ c'\zeta_n, \\
  D^n_t z &= a''\xi_n &&+ b''\eta_n &&+ c''\zeta_n,
\end{alignat*}
Poisson's equations readily give
\begin{alignat*}{3}
  \xi_{n+1}  &= D_t \xi_n   &&+ q\zeta_n &&- r\eta_n, \\
  \eta_{n+1} &= D_t \eta_n  &&+ r\xi_n   &&- p\zeta_n, \\
  \zeta_{n+1}&= D_t \zeta_n &&+ p\eta_n  &&- q\xi_n,
\end{alignat*}
and these relations let us express the quantities $\xi_n$, $\eta_n$, $\zeta_n$ step by step, for every value of $n$, as rational integral functions of $a''$, $b''$, $c''$. In particular, we find
\[
  \xi_1  = b''\beta\zeta - c''\gamma\eta, \quad
  \eta_1 = c''\gamma\xi  - a''\alpha\zeta, \quad
  \zeta_1= a''\alpha\eta - b''\beta\xi,
\]
and consequently, denoting the arc length of the curve by $s$, we have the formula
\[
(D_t s)^2 = \xi_1^2 + \eta_1^2 + \zeta_1^2.
\]
We then find the following expressions for the radius of curvature $R$ and the radius of torsion $R_1$:
\[
R^2 = \frac{(\xi_1^2 + \eta_1^2 + \zeta_1^2\Sic{32})^3}{u^2 + v^2 + w^2},
\qquad
R_1 = \frac{u^2 + v^2 + w^2}{\Delta},
\]
\Pg{49} where, for brevity, I have set
\begin{gather*}
  u =  \eta_1\zeta_2 - \zeta_1\eta_2,  \quad
  v = \zeta_1  \xi_2 - \zeta_2 \xi_1,  \quad
  w =   \xi_1 \eta_2 -   \xi_2\eta_1,
\\
  \Delta =
  \begin{vmatrix}
    \xi_1   & \xi_2   & \xi_3   \\
    \eta_1  & \eta_2  & \eta_3  \\
    \zeta_1 & \zeta_2 & \zeta_3
  \end{vmatrix}.
\end{gather*}
It is over the arc element that I will pause for a moment, to draw a few consequences from the remarkable analytical form of the quantity $\xi_1^2 + \eta_1^2 + \zeta_1^2$. Indeed, we have the relation
\[
  \xi\xi_1 + \eta\eta_1 + \zeta\zeta_1 = 0,
\]
which readily gives
\[
  (\xi^2 + \zeta^2) (D_t s)^2
= (\xi^2 + \eta^2 + \zeta^2)\eta_1^2 + (\zeta\xi_1 - \xi\zeta_1)^2,
\]
and hence the following decomposition into complex conjugate factors, in which I write $\rho^2 = \xi^2 + \eta^2 + \zeta^2$ for brevity:
\[
  (\xi^2 + \zeta^2) (D_t s)^2
= (\zeta\xi_1 - \xi\zeta_1 + i\rho\eta_1)
  (\zeta\xi_1 - \xi\zeta_1 - i\rho\eta_1).
\]
Now the values of $a''$, $b''$, $c''$, namely
\[
  a'' = -\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}} \cn u,  \quad
  b'' =  \sqrt{\frac{\gamma-\delta}{\gamma-\beta }} \sn u,  \quad
  c'' =  \sqrt{\frac{\delta-\alpha}{\gamma-\alpha}} \dn u,
\]
lead to the following expression:
\begin{multline*}
  \zeta\xi_1 - \xi\zeta_1 + i\rho\eta_1
= \alpha\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}}
   (\xi\eta + i\rho\zeta) \cn u \\
+ \beta \sqrt{\frac{\gamma-\delta}{\gamma-\beta }}
   (\xi^2 + \zeta^2)      \sn u
- \gamma\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}}
   (\eta\zeta - i\rho\xi) \dn u.
\end{multline*}
From this we will readily deduce the particular values of the coordinates $\xi$, $\eta$, $\zeta$ for which the arc of the spherical curve, instead of depending on a complicated transcendental function, is given in explicit finite form. For this I will rely on the observation that the product of two linear functions
\[
  \Pi(u) = (A\cn u + B\sn u + C\dn u) (A'\cn u + B'\sn u + C'\dn u)
\]
becomes the square of a single-valued function if
\[
  A^2 k'^2 + B^2  - C^2 k'^2 = 0, \qquad
  A'^2k'^2 + B'^2 - C'^2k'^2 = 0.
\]
\Pg{50} To see this, I observe that the formulas
\begin{align*}
  \sn 2u &= \frac{2\sn u \cn u \dn u          }{1 - k^2\sn^4 u},  \\
  \cn 2u &= \frac{1 - 2   \sn^2 u + k^2\sn^4 u}{1 - k^2\sn^4 u},  \\
  \dn 2u &= \frac{1 - 2k^2\sn^2 u + k^2\sn^4 u}{1 - k^2\sn^4 u}
\end{align*}
let us write
\begin{multline*}
  A\cn 2u + B\sn 2u + C\dn 2u  \\
= \frac{A+C - 2(A+Ck^2)\sn^2 u +
    (A+C)k^2\sn^4 u + 2B\sn u\cn u\dn u}{1 - k^2\sn^4 u}.
\end{multline*}
This being so, let us set, with $g$ and $h$ denoting two constants,
\begin{multline*}
  A+C - 2(A+Ck^2)\sn^2 u + (A+C)k^2\sn^4 u  \\
+ 2B\sn u\cn u\dn u = (g\sn u + h\cn u\dn u)^2.
\end{multline*}
We will see that the four equations found by equating coefficients reduce to the following three:
\[
  A + C = h^2,  \quad
  2(A+Ck^2) = h^2(1+k^2) - g^2,  \quad
  B = gh.
\]
Now eliminating $g$ and $h$ leads at once to the condition
\[
  A^2k'^2\Sic{33} + B^2 - C^2k'^2 = 0.
\]
Let us likewise set
\[
  A'\cn 2u + B'\sn 2u + C'\dn 2u
= \frac{(g'\sn u + h'\cn u\dn u)^2}{1 - k^2\sn^4 u},
\]
under the similar condition
\[
  A'^2k'^2\Sic{34} + B'^2 - C'^2 k'^2 = 0.
\]
We then infer the following expression for $\sqrt{\Pi(2u)}$:
\[
  \sqrt{\Pi(2u)} = \frac{(g \sn u + h \cn u\dn u)
                         (g'\sn u + h'\cn u\dn u)}{1 - k^2\sn^4 u},
\]
or, on expanding,
\begin{multline*}
  \sqrt{\Pi(2u)} = \\
  \frac{ gg'\sn^2 u + hh' \left[1 - (1+k^2)\sn^2 u + k^2\sn^4 u \right]
    + (gh'+hg')\sn u\cn u\dn u }{1 - k^2\sn^4 u}.
\end{multline*}
From this, on changing $u$ to $\frac{u}{2}$, we readily deduce
\[
  2\sqrt{\Pi(u)} = \frac{1}{k'^2} gg'(\dn u - \cn u)
                 + (gh'+hg')\sn u
                 + hh'(\dn u + \cn u).
\]
Here now is the application of the observation we have just established.

\setcounter{footnote}{0}\PaperStart{21}{§ XX. Points of the body whose curves have an arc length in finite form}
\SectionHead{XX.}
\leavevmode\Pg{51}Returning to the expression given earlier for the factors of $(D_t s)^2$, I set
\begin{align*}
   A &= \alpha\sqrt{ \dfrac{\gamma-\delta}{\gamma-\alpha\Sic{35} } }(\xi\eta + i\rho\zeta),
& A'&= \alpha\sqrt{ \dfrac{\gamma-\delta}{\gamma-\alpha\Sic{36} } }(\xi\eta - i\rho\zeta), \\
   B &= \beta \sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta } }(\xi^2  + \zeta^2),
& B'&= \beta \sqrt{ \dfrac{\gamma-\delta}{\gamma-\beta } }(\xi^2  + \zeta^2), \\
   C &=-\gamma\sqrt{ \dfrac{\delta-\alpha}{\gamma-\alpha} }(\eta\zeta - i\rho\xi\Sic{37}),
& C'&=-\gamma\sqrt{ \dfrac{\delta-\alpha}{\gamma-\alpha} }(\eta\zeta + i\rho\xi\Sic{38}),
\end{align*}
and I observe that, using the value $k'^2 = \frac{(\alpha-\gamma)(\beta -\delta)}{(\beta -\gamma)(\alpha-\delta)}$, we can write our conditions in the following form:
\begin{align*}
  \frac{\alpha^2}{\alpha-\delta} (\xi\eta   + i\rho\zeta)^2
+ \frac{ \beta^2}{ \beta-\delta} (\xi^2     + \zeta^2   )^2
+ \frac{\gamma^2}{\gamma-\delta} (\eta\zeta - i\rho\xi  )^2 &= 0,
\\
  \frac{\alpha^2}{\alpha-\delta} (\xi\eta   - i\rho\zeta)^2
+ \frac{ \beta^2}{ \beta-\delta} (\xi^2     + \zeta^2   )^2
+ \frac{\gamma^2}{\gamma-\delta} (\eta\zeta + i\rho\xi  )^2 &= 0.
\end{align*}
They give at once $\xi\eta\zeta = 0$; we will consequently set
\begin{align*}
\tag*{\primo}
  \xi   = 0, & \quad
  \left( \frac{\gamma^2}{\gamma-\delta}
       - \frac{\alpha^2}{\alpha-\delta} \right)\eta^2
+ \left( \frac{ \beta^2}{ \beta-\delta}
       - \frac{\alpha^2}{\alpha-\delta} \right)\zeta^2 = 0,
\\
\tag*{\secundo}
  \eta  = 0, & \quad
  \left( \frac{\alpha^2}{\alpha-\delta}
       - \frac{ \beta^2}{ \beta-\delta} \right)\zeta^2
+ \left( \frac{\gamma^2}{\gamma-\delta}
       - \frac{ \beta^2}{ \beta-\delta} \right)\xi^2 = 0,
\\
\tag*{\tertio}
  \zeta = 0, & \quad
  \left( \frac{ \beta^2}{ \beta-\delta}
       - \frac{\gamma^2}{\gamma-\delta} \right)\xi^2
+ \left( \frac{\alpha^2}{\alpha-\delta}
       - \frac{\gamma^2}{\gamma-\delta} \right)\eta^2 = 0.
\end{align*}

Let us put, for brevity,
\begin{align*}
  \mathrm{a} &= (\alpha-\delta)(\gamma-\beta )
       (\gamma\delta + \beta \delta - \gamma\beta ),
\\
  \mathrm{b} &= (\beta -\delta)(\alpha-\gamma)
       (\alpha\delta + \gamma\delta - \alpha\gamma),
\\
  \mathrm{c} &= (\gamma-\delta)(\beta -\alpha)
       (\beta \delta + \alpha\delta - \beta \alpha).
\end{align*}
These quantities, as is easy to see, satisfy the relations
\[
  \mathrm{a} + \mathrm{b} + \mathrm{c} = 0,  \qquad
  \frac{\mathrm{a}\alpha^2}{\alpha-\delta} +
  \frac{\mathrm{b} \beta^2}{\beta -\delta} +
  \frac{\mathrm{c}\gamma^2}{\gamma-\delta} = 0,
\]
and with their help we find the three sets of values
\begin{align*}
\tag*{\primo}
  \xi   &= 0, &  \eta^2 &= \mathrm{c}, & \zeta^2 &= \mathrm{b},
\\
\tag*{\secundo}
  \eta  &= 0, & \zeta^2 &= \mathrm{a}, &   \xi^2 &= \mathrm{c},
\\
\tag*{\tertio}
  \zeta &= 0, &   \xi^2 &= \mathrm{b}, &  \eta^2 &= \mathrm{a}.
\end{align*}
\Pg{52} I will now prove that, of these various solutions, the first alone is real and answers the question posed.

For this I recall that the constants $\alpha$, $\beta$, $\gamma$, $\delta$ satisfy the conditions
\[
\tag*{(I)}
\alpha < \beta < \delta < \gamma,
\]
or the following:
\[
\tag*{(II)}
\alpha > \beta > \delta > \gamma.
\]
I observe that in both cases we have
\[
(\alpha - \delta)(\gamma - \beta) < 0, \quad
(\beta  - \delta)(\alpha - \gamma) > 0, \quad
(\gamma - \delta)(\beta  - \alpha) > 0.
\]
To these results I add the following:
\[
\gamma\delta + \beta\delta - \gamma\beta > 0, \quad
\alpha\delta + \gamma\delta - \alpha\gamma > 0, \quad
\beta\delta  + \alpha\delta - \beta\alpha > 0,
\]
which, as we see, give
\[
\mathrm{a} < 0, \quad
\mathrm{b} > 0, \quad
\mathrm{c} > 0.
\]
Indeed, we can write
\begin{align*}
\gamma\delta + \beta \delta - \gamma\beta  &= \beta \delta + (\delta - \beta )\gamma, \\
\alpha\delta + \gamma\delta - \gamma\alpha &= \alpha\delta + (\delta - \alpha)\gamma, \\
\beta \delta + \alpha\delta - \beta \alpha &= \alpha\delta + (\delta - \alpha)\beta,
\end{align*}
and under the first set of conditions we see at once that the left-hand sides are all positive. Passing to the second set, we write
\begin{align*}
\gamma\delta + \beta \delta - \gamma\beta  &= \gamma\delta + (\delta - \gamma)\beta, \\
\alpha\delta + \gamma\delta - \alpha\gamma &= \gamma\delta + (\delta - \gamma)\alpha.
\end{align*}
But these easy transformations no longer suffice to show that the third quantity, $\beta\delta + \alpha\delta - \beta\alpha$, is always positive like the others. We must in fact introduce a new condition, $\frac{1}{\alpha} + \frac{1}{\beta} > \frac{1}{\gamma}$, which comes from the definition of the quantities $\frac{1}{\alpha}$, $\frac{1}{\beta}$, $\frac{1}{\gamma}$, proportional to the principal moments of inertia. In this case we will write
\[
\beta\delta + \alpha\delta - \alpha\beta = \alpha\beta\delta\Sic{39}
\left[\left(\frac{1}{\alpha} + \frac{1}{\beta} - \frac{1}{\gamma}\right) +
      \left(\frac{1}{\gamma} - \frac{1}{\delta}\right)\right],
\]
and this proves the last result that remained to be established. The real values thus found for the coordinates $\xi$, $\eta$, $\zeta$, namely $\xi = 0$, $\eta = \sqrt{\mathrm{b}}$, \Pg{53} $\zeta=\sqrt{\mathrm{c}}$, give, when we take the radicals with both signs, four points that trace \Example{10}rectifiable curves, or rather two remarkable lines, $\xi = 0$, $\eta = \pm \sqrt{\frac{\mathrm{b}}{\mathrm{c}}}\zeta$, all of whose points trace such curves during the rotation of the body. To form the expression for the arc length $s$, observe that by the equality $\mathrm{a}+\mathrm{b}+\mathrm{c} = 0$ we can write $i\rho = \sqrt{\mathrm{a}}$, which gives the following values:
\[
  A=\zeta\alpha\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}\mathrm{a}}, \quad
  B=\zeta\beta \sqrt{\frac{\gamma-\delta}{\gamma-\alpha}\mathrm{b}}, \quad
  C=\zeta\gamma\sqrt{\frac{\delta-\alpha}{\gamma-\alpha}\mathrm{c}}.
\]
Next we have
\[
  A'=-A,\quad B'=B,\quad C'=C,
\]
from which we infer
\begin{multline*}
(A\cn u + B\sn u + C\dn u)(A'\cn u + B'\sn u + C'\dn u) \\
= (B\sn u + C\dn u)^2 - A^2\cn^2 u.
\end{multline*}
The condition $A^2 k'^2 + B^2 - C^2 k'^2 = 0$ finally leads to this further transformation:
\begin{align*}
\lefteqn{  (B\sn u + C\dn u)^2 - A^2\cn^2 u} \\
&\qquad = (B\sn u+C\dn u)^2 - \frac{C^2 k'^2-B^2}{k'^2} (\dn^2 u-k'^2\sn^2 u) \\
&\qquad = \left(Ck'\sn u +\frac{B}{k'}\dn u \right)^2,
\end{align*}
and after a few reductions we arrive at the expression for the arc length of the spherical curve:
\[
  s=\gamma\sqrt{\dfrac{\beta-\delta}{\beta-\gamma}(\beta\delta+\alpha\delta-\beta\alpha)}
  \int k\sn u\,du
  + \beta\sqrt{\dfrac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}
  \int \dn u\, du.
\]
Carrying out the integrations then gives
\begin{align*}
  s&= \gamma\sqrt{\frac{\beta-\delta}{\beta-\gamma}(\beta\delta+\alpha\delta-\beta\alpha)}
  \log(\dn u-k\cn u) \\
  &{}+ \beta\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}
  \am u.
\end{align*}
It follows that when $u$ becomes $u+4K$, the arc length increases by the constant amount
\[
2\pi\beta\sqrt{\frac{\gamma-\delta}{\gamma-\alpha}(\alpha\delta+\gamma\delta-\alpha\gamma)}.
\]

\setcounter{footnote}{0}\PaperStart{22}{§ XXI. The equations of rotation in a symmetric form}
\SectionHead{XXI.}
\leavevmode\Pg{54}I will end this study of rotation by indicating one more point of view from which we can treat the question and avoid the lack of symmetry in the methods set out before: they give first the quantities $A$, $B$, $C$, and then, by a different calculation, the quantity $V$, thus separating expressions formed in the same way from Jacobi's four \Example{28}fundamental functions. Indeed, when we suppose in general that arbitrary forces act on the body, some easy algebraic transformations of the equations of rotation let us associate the components of the velocity with the nine cosines; they will be the starting point for the new procedure I am about to give for the case in which there are no accelerating forces. Before setting them out, I will first recall Euler's equations
\begin{align*}
  \mathrm{a}\,D_tp &= (\mathrm{b-c})qr + P,  \\
  \mathrm{b}\,D_tq &= (\mathrm{c-a})rp + Q,  \\
  \mathrm{c}\,D_tr &= (\mathrm{a-b})pq + R,
\end{align*}
where the moments of inertia are denoted by $\mathrm{a}$, $\mathrm{b}$, $\mathrm{c}$, and Poisson's equations, which I have already used,
\[
  D_ta'' = b''r - c''q,  \quad
  D_tb'' = c''p - a''r,  \quad
  D_tc'' = a''q - b''p,
\]
and then
\[
  D_tA = Br - Cq,  \quad
  D_tB = Cp - Ar,  \quad
  D_tC = Aq - Bp.
\]
This being so, let us put, as before,
\begin{alignat*}{4}
& v  &&= ap  &&+ bq   &&+ cr,\\
& v' &&= a'p &&+ b'q  &&+ c'r,\\
& v''&&= a''p&&+ b''q &&+ c''r,\\
& V  &&= Ap  &&+ Bq\Sic{40} &&+ Cr;
\end{alignat*}
if we write, for brevity,
\[
  \Delta = pD_tp + qD_tq + rD_tr
- (a''p + b''q + c''r) (a''D_tp + b''D_tq + c''D_tr),
\]
we will have as a consequence the following relations, which I will prove:
\begin{gather*}
\begin{array}{c@{\qquad}c}
\text{I.} & \text{II.} \\
  A\Delta = V(D_tp - a''D_tv'') + iD_tV \cntrdot D_ta'', &
  Va'' = Av'' + iD_tA,
\\
  B\Delta = V(D_tq - b''D_tv'') + iD_tV \cntrdot D_tb'', &
  Vb'' = Bv'' + iD_tB,
\\
  C\Delta = V(D_tr - c''D_tv'') + iD_tV \cntrdot D_tc''; &
  Vc'' = Cv'' + iD_tC;
\end{array}
\\
\Pg{55}
\begin{array}{c@{\qquad}c}
  \text{III.} & \text{IV.} \\
  iCD_t b'' = Br + ic'' D_t B,  &
  iBD_t c'' = Cq + ib'' D_t C,\\
  iAD_t c'' = Cp + ia'' D_t C,  &
  iCD_t a'' = Ar + ic'' D_t A,\\
  iBD_t a'' = Aq + ib'' D_t A;  &
  iAD_t b'' = Bp + ia'' D_t B.
\end{array}.
\end{gather*}

For this I observe that, if we write $\Delta$ in the form
\[
\Delta = \tfrac{1}{2} D_t(p^2+q^2+r^2) - v''D_tv'',
\]
the condition $p^2 + q^2 + r^2 = v^2 + v'^2 + v''^2$ gives at once
\[
\Delta = v D_t v + v'D_tv'.
\]
Notice also that from the equations
\[
v = ap + bq + cr, \qquad v' = a'p + b'q + c'r,
\]
using the equalities $ab' - ba' = c''$, $ca' - ac' = b''$, we get the following expression:
\[
a'v - av' = b''r - c''q = D_ta''.
\]
We also have immediately
\[
D_t p - a''D_t v'' = aD_tv + a' D_t v',
\]
and these results turn the equation
\[
A\Delta = V(D_tp - a''D_tv'') + i D_t V D_t a''
\]
into the following:
\begin{multline*}
(a + ia')(v D_t v + v' D_t v')\\
= (v + iv')(a D_tv + a'D_tv') + i(D_tv + i D_t v')(a'v - av'),
\end{multline*}
which is an identity.

Let us pass to the equality $Va'' = Av'' + i D_t A$. We need only replace the quantities $V$, $v''$, $D_t A$ by their expressions in terms of $A$, $B$, $C$, $p$, $q$, $r$, which gives
\[
(Ap + Bq + Cr) a'' = A(a''p + b''q + c''r) + i(Br - Cq),
\]
and hence another identity, when we write it as follows:
\[
q(Ba'' - Ab'' + iC) + r(Ca'' - Ac'' - iB) = 0.
\]
\Pg{56} Finally, the equations $iAD_t c'' = Cp+ iD_t Ca''$, $iAD_t b'' = Bp + iD_t Ba''$ of systems III and IV lead, by a similar calculation using the expressions for $D_tc''$ and $D_tb''$, to the same equalities
\[
Ab'' - Ba'' = iC,\qquad
Ac'' - Ca'' = - iB;
\]
so these equations too are verified. Now all the other equations in the four systems could be proved in the same way, or follow from those we have just established by a simple change of letters.

\setcounter{footnote}{0}\PaperStart{23}{§ XXII. The case without accelerating forces: twelve equations}
\SectionHead{XXII.}
I now apply these results to the case in which there are no accelerating forces. For this I set $p=\alpha a''$, $q=\beta b''$, $r=\gamma c''$, $v''=\delta$, which first gives
\[
\Delta = \alpha^2 a'' D_t a'' + \beta^2 b'' D_t b'' + \gamma^2 c'' D_t c''
  = (\alpha-\beta)(\beta-\gamma)(\gamma-\alpha) a'' b'' c''.
\]
Since we then have $D_t p - a'' D_t v'' = \alpha(\gamma-\beta)b''c''$, we see that on canceling the factor $(\gamma-\beta)b''c''$, the equation
\[
A\Delta = V (D_t p - a'' D_t v'') + i D_t V D_t a''
\]
simply becomes
\[
Aa'' (\alpha-\beta)(\alpha-\gamma) = V\alpha + i D_t V.
\]
In the other three systems the reductions are easier still, and we are thus led to the following relations:
\begin{gather*}
\begin{array}{c@{\qquad}c}
\text{I.} & \text{II.} \\
Aa''(\alpha -  \beta)(\alpha-\gamma) = V\alpha + iD_t V,
  & Va'' = A\delta + iD_t A, \\
Bb''\Sic{41}(\beta  - \gamma)(\beta -\alpha) = V\beta  + iD_t V,
  & Vb'' = B\delta + iD_t B, \\
Cc''\Sic{42}(\gamma - \alpha)(\gamma-\beta ) = V\gamma + iD_t V;
  & Vc'' = C\delta + iD_t C;
\end{array}
\\
\begin{array}{c@{\qquad}c}
\text{III.} & \text{IV.} \\
iCa'' (\alpha-\gamma) = B\gamma + iD_t B,
  &  iBa'' ( \beta -\alpha) = C\beta  + iD_t C, \\
iAb'' (\beta -\alpha) = C\alpha + iD_t C,
  &  iCb'' ( \gamma- \beta) = A\gamma + iD_t A, \\
iBc'' (\gamma-\beta ) = A\beta + iD_t A;
  &  iAc'' ( \alpha-\gamma) = B\alpha + iD_t B.
\end{array}.
\end{gather*}
\Pg{57} The question now is to find four functions $A$, $B$, $C$, $V$ that satisfy all twelve equations at once. We will take a first step toward our goal by changing the unknowns, setting
\[
A = \frac{i}{k\cn\omega}\mathfrak{a},
\quad
B = \frac{\dn\omega}{k\cn\omega}\mathfrak{b},
\quad
C =-\frac{\sn\omega}{\cn\omega} \mathfrak{c},
\quad
V = -in\mathfrak{v}.
\]
We will also take the quantity $u$ as the independent variable in place of $t$. Finally, using the expressions for $a''$, $b''$, $c''$, we find the following transformed equations:
\begin{align*}
  &\mspace{30mu}\text{I.}  &&\mspace{25mu}\text{II.}\Sic{43}
\\
  ik\cn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{v} - D_u\mathfrak{v},
& ik\cn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{a} - D_u\mathfrak{a},
\\
   k\sn u \,\mathfrak{b}
&= \frac{i\beta} {n}\mathfrak{v} - D_u\mathfrak{v},
&  k\sn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
  i \dn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{v} - D_u\mathfrak{v};
& i \dn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{c} - D_u\mathfrak{c};
\\[2ex]
  &\mspace{25mu}\text{III.}\Sic{44}  &&\mspace{25mu}\text{IV.}
\\
  ik\cn u \,\mathfrak{b}
&= \frac{i\beta} {n}\mathfrak{c} - D_u\mathfrak{c},
& ik\cn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
   k\sn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{a} - D_u\mathfrak{a},
&  k\sn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{c} - D_u\mathfrak{c},
\\
   i\dn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{b} - D_u\mathfrak{b};
& i \dn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{a} - D_u\mathfrak{a}.
\end{align*}

I will not pause over the easy calculations that give these results, but will point out at once that it is convenient to arrange them in this new order, namely:
\begin{align*}
  ik\cn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{v} - D_u\mathfrak{v},
&  k\sn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{c} - D_u\mathfrak{c},
& i \dn u \,\mathfrak{a}
&= \frac{i\alpha}{n}\mathfrak{b} - D_u\mathfrak{b},
\\
  ik\cn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{c} - D_u\mathfrak{c},
&  k\sn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{v} - D_u\mathfrak{v},
& i \dn u \,\mathfrak{b}
&= \frac{i\beta}{n}\mathfrak{a} - D_u\mathfrak{a},
\\
  ik\cn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{b} - D_u\mathfrak{b},
&  k\sn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{a} - D_u\mathfrak{a},
& i \dn u \,\mathfrak{c}
&= \frac{i\gamma}{n}\mathfrak{v} - D_u\mathfrak{v},
\\
  ik\cn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{a} - D_u\mathfrak{a},
&  k\sn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{b} - D_u\mathfrak{b},
& i \dn u \,\mathfrak{v}
&= \frac{i\delta}{n}\mathfrak{c} - D_u\mathfrak{c}.
\end{align*}
This brings out three remarkable substitutions, which \Pg{58} correspond to multiplying the four functions by $\cn u$, $\sn u$, $\dn u$, namely:
\[
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{v}, & \mathfrak{c}, & \mathfrak{b}, & \mathfrak{a}
\end{pmatrix},
\quad
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{c}, & \mathfrak{v}, & \mathfrak{a}, & \mathfrak{b}
\end{pmatrix},
\quad
\begin{pmatrix}
\mathfrak{a}, & \mathfrak{b}, & \mathfrak{c}, & \mathfrak{v} \\
\mathfrak{b}, & \mathfrak{a}, & \mathfrak{v}, & \mathfrak{c}
\end{pmatrix}.
\]
Their characteristic property is that they leave quantities of the form $(\mathfrak{a}-\mathfrak{b}) (\mathfrak{c}-\mathfrak{v})$ unchanged, and each of them, applied twice, gives the identity substitution. Let us represent the four letters $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{v}$ by $X_s$ for the values $0, 1, 2, 3$ of the index, with the convention that the index is taken \Example{69}modulo $4$. The substitutions can then be written as follows:
\[
\begin{pmatrix}
X_s \\ X_{3-s}
\end{pmatrix},
\quad
\begin{pmatrix}
X_s \\ X_{2+s}
\end{pmatrix},
\quad
\begin{pmatrix}
X_s \\ X_{1-s}
\end{pmatrix}.
\]

If we adopt another order, letting $Z_s$ stand for $\mathfrak{c}$, $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{v}$ for $s = 0, 1, 2, 3$, we find again, apart from a certain interchange, the same functions of the index, namely:
\[
\begin{pmatrix}
Z_s \\ Z_{2+s}
\end{pmatrix},
\quad
\begin{pmatrix}
Z_s \\ Z_{1-s}
\end{pmatrix},
\quad
\begin{pmatrix}
Z_s \\ Z_{3-s}
\end{pmatrix}.
\]
This is the arrangement we should keep, and similarly we will denote the constants $\frac{i\gamma}{n}$, $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\delta}{n}$ by $\varepsilon_s$ for $s = 0, 1, 2, 3$. This being so, we can put our system of twelve relations into just three equations:
\[
\tag*{\AtKey{\Here-e-xx1}(I)}
\left\{
\begin{array}{r}
ik\cn u Z_s = \varepsilon_s Z_{2+s} - D_u Z_{2+s}, \\
 k\sn u Z_s = \varepsilon_s Z_{1-s} - D_u Z_{1-s}, \\
 i\dn u Z_s = \varepsilon_s Z_{3-s} - D_u Z_{3-s}.
\end{array}\right.
\]

The result for the quantities $X_s$ differs from this one only in that $ik\cn u$, $k\sn u$, $i\dn u$ are replaced, in that order, by $i\dn u$, $ik\cn u$, $k\sn u$. Indeed, denoting $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\gamma}{n}$, $\frac{i\delta}{n}$ by $\eta_s$ for $s = 0, 1, 2, 3$, we have
\[
\tag*{\AtKey{\Here-e-xx2}(II)}
\left\{
\begin{array}{r}
ik\cn u X_s = \eta_s X_{3-s} - D_u X_{3-s}, \\
 k\sn u X_s = \eta_s X_{2+s} - D_u X_{2+s}, \\
 i\dn u X_s = \eta_s X_{1-s} - D_u X_{1-s}.
\end{array}\right.
\]
Before going further, I think I should show how these two systems \Pg{59} of equations can be reduced to one another by a very simple change of variable and constants.

For this I will use the formulas for the transformation of the first order:
\[
  \cn \left( iku, \frac{ik'}{k} \right) = \frac{  1    }{\dn u}, \quad
  \sn \left( iku, \frac{ik'}{k} \right) = \frac{ik\sn u}{\dn u}, \quad
  \dn \left( iku, \frac{ik'}{k} \right) = \frac{  \cn u}{\dn u},
\]
writing them as follows, with $l=\dfrac{ik'}{k}$ for brevity:
\begin{align*}
  k'\cn(iku, l) &= -\dn(u - K + 2iK'),\\
   l\sn(iku, l) &= +\cn(u - K + 2iK'),\\
    \dn(iku, l) &= -\sn(u - K + 2iK').
\end{align*}

Indeed, let us change $u$ to $u - K + 2iK'$ and denote by $Z'_s$ what $Z_s$ becomes under this change. Equations \Go{\Here-e-xx1}{(I)} then give the following:
\begin{align*}
  ikl \sn (iku, l)Z'_s &= \varepsilon_s Z'_{2+s} - D_u Z'_{2+s},\\
  -k \dn (iku, l)\Sic{45}Z'_s &= \varepsilon_s Z'_{1-s} - D_u Z'_{1-s},\\
 -ik' \cn (iku, l)Z'_s &= \varepsilon_s Z'_{3-s} - D_u Z'_{3-s}\Sic{46}.
\end{align*}
Now let $Z''_s$ be the result of substituting $\frac{u}{ik}$ for $u$. Noting that $il = -\frac{k'}{k}$, we find
\begin{align*}
  l \sn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{2+s} - D_u Z''_{2+s},\\
  i \dn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{1-s} - D_u Z''_{1-s},\\
 il \cn(u, l)Z''_s
&= \frac{\varepsilon_s}{ik} Z''_{3-s} - D_u Z''_{3-s}.
\end{align*}
We are thus brought back to equations \Go{\Here-e-xx2}{(II)}, with the constants $\eta_s$ replaced by $\frac{\varepsilon_s}{ik}$, which entails changing $k$ to $l$.

I will now show how the theory of elliptic functions gives the solution of these new equations to which the problem of rotation has led us.

\setcounter{footnote}{0}\PaperStart{24}{§ XXIII. The four functions Φs(u); solution of the twelve equations}
\SectionHead{XXIII.}
\leavevmode\Pg{60}In what follows I will represent the functions $\Theta(u)$, $H(u)$, $H_1(u)$, $\Theta_1(u)$ by $\theta_0(u)$, $\theta_1(u)$, $\theta_2(u)$, $\theta_3(u)$, adopting a notation first used by Jacobi in his lectures at the University of Königsberg and since used by several authors. Any one of the four fundamental functions will thus be denoted by $\theta_s(u)$, and I will make the further convention that the index is taken modulo $4$, so that I can give it any integer value. This granted, let $R_s$ be the residue of the quantity $\dfrac{\theta_s(u + a) e^{\lambda u}}{\theta_0 (u)}$ at the pole $u = iK'$, where $a$ and $\lambda$ are arbitrary constants, and let us set
\[
\Phi_s(u) = \frac{\theta_s(u + a) e^{\lambda u}}{R_s \theta_0 (u)}.
\]

We thus define a system of four functions that includes $\sn u$, $\cn u$, $\dn u$ as particular cases when we set $a = 0$, $\lambda = 0$, but in general these functions are not doubly periodic and are reproduced multiplied by constants when we change $u$ to $u + 2K$ and to $u + 2iK'$\footnote{Perhaps, for brevity, we might agree to call quantities of this nature \textit{doubly periodic functions of the second kind}, with periodic functions of the first kind corresponding to the case in which the multipliers are equal to one. Finally, quantities such as $\Theta(u)$, $H(u)$, \ldots, the intermediate functions of Messrs.~Briot and Bouquet, whose multipliers are exponentials, would by analogy be called \textit{periodic functions of the third kind}.}. Indeed, if we put $\mu = e^{2 \lambda K}$, $\mu' = e^{-\frac{i\pi a}{K} + 2i \lambda K'}$, we have the following relations:
\begin{alignat*}{2}
& \Phi_s(u + 2K) &&= \mu (-1)^{\frac{1}{2}s(s + 1)} \Phi_s (u), \\
& \Phi_s(u + 2iK') &&= \mu'(-1)^{\frac{1}{2}s(s - 1)} \Phi_s (u),
\end{alignat*}
and for the particular values of the index the multipliers are as follows:
\[
\begin{matrix}
\Phi_0 (u)\Sic{47}, & +\mu, & +\mu',\\
\Phi_1 (u)\Sic{48}, & -\mu, & +\mu',\\
\Phi_2 (u)\Sic{49}, & -\mu, & -\mu',\\
\Phi_3 (u)\Sic{50}, & +\mu, & -\mu'.
\end{matrix}.
\]

\leavevmode\Pg{61}The study of their properties might perhaps form a new chapter in the theory of elliptic functions, but for now I must confine myself to drawing from them the solution I have in view for the problem of rotation. I will start from the fact that the expressions $\Phi_s(u)$, having a single pole $u = iK'$ inside the rectangle of periods with residue one at that pole, can serve as simple elements for functions with the same multipliers. The quantities
\[
\cn u\, \Phi_s(u), \quad \sn u\, \Phi_s(u), \quad \dn u\, \Phi_s(u);
\]
are examples. Indeed, if we note that on putting $2+s$, $1-s$, $3-s$ in place of $s$, the factor $(-1)^{\frac{1}{2}s(s+1)}$ reappears multiplied in turn by $-1$, $-1$, $+1$, while $(-1)^{\frac{1}{2}s(s-1)}$ is multiplied in turn by $-1$, $+1$, $-1$, we see that they have, in that order, the multipliers of the functions
\[
\Phi_{2+s}(u), \quad \Phi_{1-s}(u), \quad \Phi_{3-s}(u).
\]

We also see that they have only the pole $u = iK'$ in the rectangle of periods, so that we can find their decomposition into simple elements at once from the principal parts of the three expansions
\[
\cn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon), \quad
\sn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon), \quad
\dn(iK' + \varepsilon) \Phi_s(iK' + \varepsilon).
\]
Now we have, with no constant term on the right-hand sides,
\[
ik \cn(iK' + \varepsilon) = \frac{1}{\varepsilon}, \quad
 k \sn(iK' + \varepsilon) = \frac{1}{\varepsilon}, \quad
 i \dn(iK' + \varepsilon) = \frac{1}{\varepsilon},
\]
and consequently we need only calculate the first two terms of the expansion of the other factor $\Phi_s(iK' + \varepsilon)$, that is, the term in $\frac{1}{\varepsilon}$ and the constant term. For this I use the relation, to which I will return in a moment,
\[
\theta_s(u+iK') = \sigma \theta_{1-s}(u) e^{-\frac{i\pi}{4K} (2u + iK')},
\]
\Pg{62} where $\sigma$ is equal to $i$ for $s = 0$, $s = 1$, and to one if we take $s = 2$, $s = 3$, so that we can set $\sigma = -e^{-\frac{i\pi}{4} (s+1)(s+2)(2s+1)}$. This gives the following expression:
\[
\Phi_s(iK' + \varepsilon) = A\frac{\theta_{1-s}(a + \varepsilon) e^{\lambda \varepsilon}}{\theta_1(\varepsilon)},
\]
where $A$ denotes a constant factor, and hence the following expansion, which I limit to its first two terms:
\[
\Phi_s(iK' + \varepsilon) = \frac{A\theta_{1-s}(a)}{\theta'_1(0)}
  \left[ \frac{1}{\varepsilon} + \lambda + D_a \log \theta_{1-s}(a) \right].
\]
But $A$ must be such that the coefficient of $\frac{1}{\varepsilon}$ is one. We therefore have simply
\[
\Phi_s(iK' + \varepsilon) = \frac{1}{\varepsilon} + \lambda + D_a \log \theta_{1-s}(a),
\]
and we see that the principal parts of the expansions of the functions
\begin{align*}
ik\cn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon), \\
 k\sn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon), \\
 i\dn(iK' + \varepsilon) &\Phi_s(iK' + \varepsilon)
\end{align*}
reduce to one and the same expression in all three cases, namely:
\[
\frac{1}{\varepsilon^2} + \left[\lambda + D_a \log \theta_{1-s}(a)\right] \frac{1}{\varepsilon}.
\]

The general formula for decomposition into simple elements consequently gives us the following relations:
\begin{align*}
ik \cn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{2+s}(u) - D_u \Phi_{2+s}(u),\\
 k \sn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{1-s}(u) - D_u \Phi_{1-s}(u),\\
 i \dn u\, \Phi_s(u) &= \left[\lambda + D_a \log \theta_{1-s}(a) \right] \Phi_{3-s}(u) - D_u \Phi_{3-s}(u).
\end{align*}
We see that we can make them coincide with equations \Go{\Here-e-xx1}{(I)}, found in the preceding section, by choosing the undetermined quantities $a$ and $\lambda$ so as to have
\[
\varepsilon_s = \lambda + D_a \log \theta_{1-s}(a).
\]

\leavevmode\Pg{63}For this, let us return to the equalities given on p.~\Go{\Here-p-36}{36}, \S~\Go{\Here-16}{XV},
\[
\alpha-\beta = in\frac{k^2\sn\omega\cn\omega}{\dn\omega},
  \quad \alpha-\delta = in\frac{\sn\omega\dn\omega}{\cn\omega},
  \quad \gamma-\alpha = in\frac{\cn\omega\dn\omega}{\sn\omega},
\]
and first write them in this form (see p.~\Go{\Here-p-37}{37}):
\[
\frac{i\alpha}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} =
  \frac{i\beta}{n} + \frac{\Theta'_1(\omega)}{\Theta_1(\omega)} =
  \frac{i\gamma}{n} + \frac{H'(\omega)}{H(\omega)} =
  \frac{i\delta}{n} + \frac{H'_1(\omega)}{H_1(\omega)}.
\]

Recall next that we denoted the constants $\frac{i\gamma}{n}$, $\frac{i\alpha}{n}$, $\frac{i\beta}{n}$, $\frac{i\delta}{n}$ by $\varepsilon_s$ for $s = 0, 1, 2, 3$. When we introduce the quantities $\theta_s(\omega)$, the equalities take this new form:
\begin{align*}
\varepsilon_1 + D_{\omega}\log\theta_0(\omega) &= \varepsilon_2 + D_{\omega}\log\theta_3(\omega) \\
  &= \varepsilon_0 + D_{\omega}\log\theta_1(\omega) = \varepsilon_3 + D_{\omega}\log\theta_2(\omega).
\end{align*}
It follows that the expression
\[
\varepsilon_s + D_{\omega}\log\theta_{1-s}(\omega)
\]
remains the same for every value of $s$; consequently we satisfy the stated condition at once by setting
\[
a = -\omega \quad\text{and}\quad \lambda = \varepsilon_s + D_{\omega}\log\theta_{1-s}(\omega).
\]

\setcounter{footnote}{0}\PaperStart{25}{§ XXIV. Return to Jacobi's formulas; addition of the indices of the θ functions}
\SectionHead{XXIV.}
The results we have just obtained show by yet another example how closely the question of rotation is bound up with the theory of elliptic functions. It was, in fact, the study of a problem in mechanics that led us to consider these new analytical elements $\Phi_s(u)$, which are very close to the functions $\varphi(x,\omega)$, $\varphi_1(x,\omega)$, $\chi(x,\omega)$, $\chi_1(x,\omega)$ used at the beginning of this work to integrate Lamé's equation, yet are distinct from them and have a set of properties of their own. For we must assign four particular values to the constant $\lambda$ to derive these latter \Pg{64} functions, and this gives essentially different values for the multipliers of each, whereas the essential property that brings the functions $\Phi_s(u)$ together in a single system is that they have the same multipliers apart from sign. I will confine myself to considering the differential equations these functions satisfy, in order to give the complete integral of those equations, which are linear and of the second order like Lamé's; but first I must show how Jacobi's formulas follow from the expression we have just reached, $Z_s=N\Phi_s(u)$, where $N$ denotes a constant. To this end I use the value of $R_s$, which is readily obtained in the form
\[
R_s = \frac{\sigma\theta_{1-s}(a) e^{-\frac{i\pi a}{2K}+i\lambda K'}}{i\theta'_1(0)}
\]
and in which we must put $a = -\omega$. Recalling how the factor $\sigma$ is determined and writing for a moment
\[
\Omega = \frac{e^{\frac{i\pi\omega}{2K}+i\lambda K'}}{i\theta'_1(0)}\Sic{51},
\]
we thus obtain
\[
R_0 = -i\Omega\theta_1(\omega),\quad
  R_1 = i\Omega\theta_0(\omega),\quad
  R_2 = \Omega\theta_3(\omega),\quad
  R_3 = \Omega\theta_2(\omega).
\]
Now we have
\[
A = \frac{i}{k\cn\omega}Z_1,\quad
  B = \frac{\dn\omega}{k\cn\omega}Z_2,\quad
  C = -\frac{\sn\omega}{\cn\omega}Z_0,\quad
  V = -inZ_3;
\]
whence, if we replace $N$ by $\Omega N$ and the quantities $\theta_s$ by $\Theta$, $H$, \ldots, we obtain the following values:
\begin{gather*}
\begin{alignedat}{2}
A &= \frac{iN}{k\cn\omega}\frac{H(u-\omega)e^{\lambda u}}{i\Theta(\omega)\Theta(u)\Sic{52}}
  &&= \frac{N}{\sqrt{kk'}}\frac{H(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)},\\
B &= \frac{\dn\omega N}{k\cn\omega}\frac{H_1(u-\omega)e^{\lambda u}}{\Theta_1(\omega)\Theta(u)}
  &&= \frac{N}{\sqrt{k}}\frac{H_1(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)},\\
C &= \frac{\sn\omega N}{\cn\omega}\frac{\Theta(u-\omega)e^{\lambda u}}{iH(\omega)\Theta(u)}
  &&= \frac{N}{\sqrt{k'}}\frac{\Theta(u-\omega)e^{\lambda u}}{iH_1(\omega)\Theta(u)},
\end{alignedat}\\
V = -inN\frac{\Theta_1(u-\omega)e^{\lambda u}}{H_1(\omega)\Theta(u)}.
\end{gather*}
\Pg{65} I will not stop to determine the constant $N$, which we find as we have already seen in \S~\Go{\Here-15}{XIV}, p.~\Go{\Here-p-31}{31}; its value is $H'(0)e^{i\nu}$, and we do indeed recover, apart from the change of $\lambda$ to $i\lambda$, the results we were to obtain.

I return for a moment to the notation $\theta_s(u)$ for Jacobi's four fundamental functions, to compare it with the notation that comes from the very definition of these functions by the series
\[
  \theta_{\mu,\nu}(u) =
  e^{-\frac{\mu\nu i\pi}{2}}
  \sum (-1)^{m\nu}
    e^{\frac{i\pi}{K}\left[ (2m+\mu)\frac{u}{2}\Sic{53} + \frac{1}{4}(2m+\mu)^2 iK' \right]}.
\]
Taking $\mu$ and $\nu$ to be zero or one, we thus have at the same time
\begin{align*}
  \Theta(u)  &= \theta_0 (u) = \theta_{0,1}(u), \\
   H    (u)  &= \theta_1 (u) = \theta_{1,1}(u), \\
   H_1  (u)  &= \theta_2 (u) = \theta_{1,0}(u)\Sic{54}, \\
  \Theta_1(u)&= \theta_3 (u) = \theta_{0,0}(u).
\end{align*}
I will observe first that the system of four fundamental equations
\begin{align*}
  \Theta(u+iK') &=
    iH(u)       e^{-\frac{i\pi}{4K}(2u+iK')} , \\
  H     (u+iK') &=
    i\Theta(u)  e^{-\frac{i\pi}{4K}(2u+iK')} , \\
  H_1   (u+iK'\Sic{55}) &=
    \Theta_1(u)e^{-\frac{i\pi}{4K}(2u+iK')} , \\
 \Theta_1(u+iK')&=
    H_1(u)     e^{-\frac{i\pi}{4K}(2u+iK')}
\end{align*}
can be replaced by the single relation I have already used, namely
\[
  \theta_s (u+iK') = \sigma\theta_{1-s}(u)
    e^{-\frac{i\pi}{4K}(2u+iK')}.
\]
To it we must add the following:
\begin{alignat*}{2}
  \theta_s(u+K) &=
    \sigma' &&\theta_{3-s}(u)\Sic{56} , \\
  \theta_s(u+K+iK') &=
    \sigma''&&\theta_{2+s}(u) e^{-\frac{i\pi}{4K}(2u+iK')},
\end{alignat*}
\Pg{66} the factors $\sigma$, $\sigma'$, $\sigma''$ having the values
\[
\sigma   = -e^{-\frac{i \pi}{4}(s + 1)(s + 2)(2s + 1)}, \quad
\sigma'  =  e^{ \frac{i \pi}{2} s (s^2 -1)}, \quad
\sigma'' =  e^{-\frac{i \pi}{4} s (s - 1)};
\]
then the following relations:
\begin{align*}
\theta_s(u + 2K)    &= \phantom{-}(-1)^{\frac{1}{2}s(s+1)} \theta_s(u), \\
\theta_s(u + 2iK')  &=           -(-1)^{\frac{1}{2}s(s-1)} \theta_s(u) e^{-\frac{i\pi}{K}(u + iK')}.
\end{align*}

Finally, I will point out that in passing from two indices to one we are led to express $s$ in terms of $\mu$ and $\nu$ in general. Keeping in mind our convention that $s$ is taken modulo $4$, we readily find the expression
\[
s \equiv - 1 - \mu + \nu + 2\mu\nu.
\]
This being so, let us likewise put
\[
s' \equiv -1 - \mu' + \nu' + 2\mu'\nu',
\]
and denote by $S$ the quantity corresponding to the sums $\mu+\mu'$ and $\nu+\nu'$. The admirable work of Mr. Weierstrass has shown how important the addition of indices in the $\theta$ functions of $n$ variables, which involve $2n$ quantities analogous to $\mu$ and $\nu$, is for the theory of Abelian functions. This leads us, in the simplest case of elliptic functions, to look for the expression for $S$ in terms of $s$ and $s'$. Mr. Lipschitz gave me the solution to this question in the elegant formula
\[
S \equiv -1 - s - s' - 2ss' \pmod{4},
\]
and here is how the eminent geometer proves it. Let us write the equality given earlier, $s\Sic{57} \equiv -1 - \mu + \nu + 2\mu\nu$, in the form
\[
2s + 1 \equiv (2\mu + 1)(2\nu - 1) \pmod{8},
\]
and note that, with $\mu$ and $\nu$ equal to zero or one, we can set
\[
2 \mu + 1 \equiv  3^{\mu}, \quad
2 \nu - 1 \equiv -7^{\nu} \pmod{8}.
\]
\Pg{67} From this we conclude
\[
2s + 1 \equiv -3^{\mu} 7^{\nu} \pmod{8}.
\]
Now the analogous relations
\[
2s'+1 \equiv -3^{\mu'}7^{\nu'},\quad 2S+1\equiv -3^{\mu+\mu'}7^{\nu+\nu'} \pmod{8}
\]
give at once
\[
2S+1 \equiv -(2s+1)(2s'+1)\pmod{8},
\]
from which we deduce the equation we set out to find.

\setcounter{footnote}{0}\PaperStart{26}{§ XXV. Linear equations of the second order satisfied by Φs(u)}
\SectionHead{XXV.}
We have seen that the system of four functions represented, for $s = 0, 1, 2, 3$, by the expression
\[
\Phi_s(u) = \frac{\theta_s(u+a)e^{\lambda u}}{R_s\theta_0(u)},
\]
where $a$ and $\lambda$ are arbitrary constants and $R_s$ is the residue of $\frac{\theta_s(u+a)e^{\lambda u}}{\theta_0(u)}$ at the pole $u = iK'$, leads to the following differential equations (\S~\Go{\Here-24}{XXIII}, p.~\Go{\Here-p-62}{62}):
\begin{align*}
ik\cn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{2+s}(u)-D_u\Phi_{2+s}(u),\\
k\sn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{1-s}(u)-D_u\Phi_{1-s}(u),\\
i\dn u\,\Phi_s(u) &= [\lambda+D_a\log\theta_{1-s}(a)]\Phi_{3-s}(u)-D_u\Phi_{3-s}(u).
\end{align*}
These relations seem to me to deserve attention, since they give, of themselves, linear equations of the second order whose complete solution, like that of Lamé's equation in the case $n = 1$, is given by \Example{25}doubly periodic functions of the second kind having the \Example{13}half-period $iK'$ as a \Example{36}simple infinity. An easy way to arrive at these equations is to denote the quantities $ik \cn u$, $k \sn u$, $i \dn u$ by $U_1$, $U_2$, $U_3$, so that we have, in entirely symmetric form,
\[
D_u U_1 = -U_2 U_3,\quad
D_u U_2 = -U_1 U_3,\quad
D_u U_3 = -U_1 U_2.
\]
\Pg{68} This being so, if we change $s$ in turn to $2+s$, $1-s$, $3-s$, and write, for brevity, $\Phi_s$ in place of $\Phi_s(u)$ and $\varepsilon_s$ for $\lambda+ D_a\log\theta_{1-s}(a)$, we get these three pairs of equations, namely:
\begin{gather*}
\left\{
\begin{alignedat}{5}
&U_1\Phi_s     &&= \varepsilon_s    &&\Phi_{2+s} && - D_u\Phi_{2+s},\\
&U_1\Phi_{2+s} &&= \varepsilon_{2+s}&&\Phi_s     && - D_u\Phi_s,
\end{alignedat}
\right.\\
\left\{
\begin{alignedat}{5}
&U_2\Phi_s     &&= \varepsilon_s    &&\Phi_{1-s} && - D_u\Phi_{1-s},\\
&U_2\Phi_{1-s} &&= \varepsilon_{1-s}&&\Phi_s     && - D_u\Phi_s,
\end{alignedat}
\right.\\
\left\{
\begin{alignedat}{5}
&U_3\Phi_s     &&= \varepsilon_s    &&\Phi_{3-s} && - D_u\Phi_{3-s},\\
&U_3\Phi_{3-s} &&= \varepsilon_{3-s}&&\Phi_s     && - D_u\Phi_s.
\end{alignedat}
\right.
\end{gather*}
Eliminating the quantities $\Phi_{2+s}$, $\Phi_{1-s}$, $\Phi_{3-s}$ in turn then gives
\begin{gather*}
\tag*{\AtKey{\Here-e-v1}(I)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{2+s}+D_u\log U_1)D_u\Phi_s \\ &+
  (\varepsilon_s\varepsilon_{2+s}+\varepsilon_{2+s}D_u\log U_1-U_1^2)\Phi_s=0,
\end{split} \\
\tag*{\AtKey{\Here-e-v2}(II)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{1-s}+D_u\log U_2)D_u\Phi_s \\ &+
  (\varepsilon_s\varepsilon_{1-s}+\varepsilon_{1-s}D_u\log U_2-U_2^2)\Phi_s=0,
\end{split} \\
\tag*{\AtKey{\Here-e-v3}(III)}
\begin{split}
D_u^2\Phi_s-(\varepsilon_s&+\varepsilon_{3-s}+D_u\log U_3)D_u\Phi_s \\&+
  (\varepsilon_s\varepsilon_{3-s}+\varepsilon_{3-s}D_u\log U_3-U_3^2)\Phi_s=0.
\end{split}
\end{gather*}
We thus have three equations of the second order for which the function $\Phi_s(u)$ is a \Example{65}particular solution. Here is how to integrate them completely.

In \Go{\Here-e-v1}{(I)}, \Go{\Here-e-v2}{(II)}, and~\Go{\Here-e-v3}{(III)} in turn, let us set
\begin{align*}
\Phi_s &= X_1e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{2+s})},\\
\Phi_s &= X_2e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{1-s})},\\
\Phi_s &= X_3e^{\frac{u}{2}(\varepsilon_s+\varepsilon_{3-s})}.
\end{align*}
We get the transformed equations
\begin{align*}
D_u^2X_1-D_u\log U_1D_uX_1-(\delta_1^2+\delta_1D_u\log U_1+U_1^2)X_1&=0,\\
D_u^2X_2-D_u\log U_2D_uX_2-(\delta_2^2+\delta_2D_u\log U_2+U_2^2)X_2&=0,\\
D_u^2X_3-D_u\log U_3D_uX_3-(\delta_3^2+\delta_3D_u\log U_3+U_3^2)X_3&=0,
\end{align*}
putting, for brevity,
\[
\delta_1 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{2+s}),\quad
  \delta_2 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{1-s}),\quad
  \delta_3 = \tfrac{1}{2}(\varepsilon_s-\varepsilon_{3-s}).
\]

I now observe that these equations do not change if, in replacing \Pg{69} $s$ by $2+s$, $1-s$, $3-s$ in the first, second, and third, we at the same time write $-u$ in place of $u$ in all of them. Consequently we can derive one solution from another: the first equation, for example, which is satisfied by taking
\[
X_1 = \Phi_s(u) e^{-\frac{u}{2}(\varepsilon_s + \varepsilon_{2+s})}, \]
is still satisfied if we set
\[
X_1 = \Phi_{2+s}(-u)e^{+\frac{u}{2}(\varepsilon_s + \varepsilon_{2+s})}.
\]
Using the formulas
\[
\varepsilon_s = \lambda + D_a \log \theta_{1-s}(a), \qquad
\varepsilon_{2+s} = \lambda + D_a \log \theta_{3-s}(a),
\]
and writing $\theta_s$ in place of $\theta_s(a)$ for brevity, we deduce the general integral
\[
X_1 = \frac{C \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2} D_a \log \theta_{1-s} \theta_{3-s} }
+     \frac{C'\theta_{2+s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2} D_a \log \theta_{1-s} \theta_{3-s} }.
\]
The solutions of the other two equations are, likewise,
\begin{align*}
X_2 &= \frac{C  \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2}D_a \log \theta_s \theta_{1-s} }
     + \frac{C' \theta_{1-s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2}D_a \log \theta_s \theta_{1-s} },\\
X_3 &= \frac{C  \theta_s     (u + a)}{\theta_0(u)} e^{-\frac{u}{2}D_a \log \theta_{1-s} \theta_{2+s}\Sic{58} }
     + \frac{C' \theta_{3-s} (u - a)}{\theta_0(u)} e^{ \frac{u}{2}D_a \log \theta_{1-s} \theta_{2+s}\Sic{59} }.
\end{align*}

\setcounter{footnote}{0}\PaperStart{27}{§ XXVI. Other equations of the second order for Φs(u)}
\SectionHead{XXVI.}
The relations we started from can be combined in other ways, yielding new equations of the second order like the preceding ones, and it is important to form them. For example, as is easy to see, we have
\[
U_1(\varepsilon_s \Phi_{1-s} - D_u \Phi_{1-s}) = U_2 ( \varepsilon_s \Phi_{2+s} - D_u \Phi_{2+s} ),
\]
and from this we conclude, on changing $s$ to $1-s$,
\[
U_1(\varepsilon_{1-s} \Phi_s - D_u \Phi_s) = U_2(\varepsilon_{1-s} \Phi_{3-s} - D_u \Phi_{3-s}).
\]

Let us join to this equation the following:
\[
U_3 \Phi_{3-s} = \varepsilon_{3-s} \Phi_s - D_u \Phi_s,
\]
\Pg{70} and by eliminating $\Phi_{3-s}$ we find
\begin{align*}
D_u^2 \Phi_s &- (\varepsilon_{1-s} + \varepsilon_{3-s} + D_u \log U_2 U_3) D_u \Phi_s \\
             &+ (\varepsilon_{1-s}\varepsilon_{3-s} + \varepsilon_{1-s} D_u \log U_2 + \varepsilon_{3-s} D_u \log U_3 ) \Phi_s = 0.
\end{align*}
Simple changes of letters then give
\begin{align*}
D_u^2 \Phi_s &- (\varepsilon_{3-s} + \varepsilon_{2+s} + D_u \log U_1 U_3) D_u \Phi_s \\
             &+ (\varepsilon_{3-s}\varepsilon_{2+s} + \varepsilon_{3-s} D_u \log U_3 + \varepsilon_{2+s} D_u \log U_1) \Phi_s = 0, \\
D_u^2 \Phi_s &- (\varepsilon_{1-s} + \varepsilon_{2+s} + D_u \log U_1 U_2) D_u \Phi_s \\
             &+ (\varepsilon_{1-s}\varepsilon_{2+s} + \varepsilon_{1-s} D_u \log U_2 + \varepsilon_{2+s} D_u \log U_1) \Phi_s = 0.
\end{align*}

This granted, I make the following substitutions in the first, second, and third of these equations:
\begin{align*}
\Phi_s &= Y_1\, e^{ \frac{u}{2} (\varepsilon_{1-s} + \varepsilon_{3-s})},\\
\Phi_s &= Y_2\, e^{ \frac{u}{2} (\varepsilon_{3-s} + \varepsilon_{2+s})},\\
\Phi_s &= Y_3\, e^{ \frac{u}{2} (\varepsilon_{1-s} + \varepsilon_{2+s})}.
\end{align*}

I also write, for brevity,
\[
\delta'_1 = \tfrac{1}{2}( \varepsilon_{1-s} - \varepsilon_{3-s}), \quad
\delta'_2 = \tfrac{1}{2}( \varepsilon_{2+s} - \varepsilon_{3-s}), \quad
\delta'_3\Sic{60}  = \tfrac{1}{2}( \varepsilon_{2+s} - \varepsilon_{1-s}).
\]
The resulting transformed equations, namely
\begin{align*}
D_u^2 Y_1 - D_u \log U_2 U_3 D_u Y_1 - \left( \delta_1'^2 - \delta_1' D_u \log \frac{U_2}{U_3} \right) Y_1 &= 0, \\
D_u^2 Y_2 - D_u \log U_1 U_3 D_u Y_2 - \left( \delta_2'^2 - \delta_2' D_u \log \frac{U_1}{U_3} \right) Y_2 &= 0, \\
D_u^2 Y_3 - D_u \log U_1 U_2 D_u Y_3 - \left( \delta_3'^2 - \delta_3' D_u \log \frac{U_2}{U_1} \right) Y_3 &= 0,
\end{align*}
are reproduced, like the equations in $X$, when we change $s$ to $2+s$, $1-s$, $3-s$ and $u$ to $-u$, the quantities $\delta$ and $\delta'$, as well as the logarithmic derivatives, changing sign. We infer at once the following formulas for the complete integrals:
\begin{alignat*}{2}
Y_1 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(u)\Sic{61} } e^{-\frac{u}{2} D_a \log \theta_s     \theta_{2+s}}
     &&+ \frac{ C' \theta_{2+s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_s     \theta_{2+s}} , \\
Y_2 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(u) } e^{-\frac{u}{2} D_a \log \theta_{2+s} \theta_{3-s}}
     &&+ \frac{ C' \theta_{1-s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_{2+s} \theta_{3-s}} , \\
Y_3 &= \frac{ C  \theta_s     (u + a) }{ \theta_0(u) } e^{-\frac{u}{2} D_a \log \theta_s     \theta_{3-s}}
     &&+ \frac{ C' \theta_{3-s} (u - a) }{ \theta_0(u) } e^{ \frac{u}{2} D_a \log \theta_s     \theta_{3-s}}.
\end{alignat*}

\leavevmode\Pg{71}It is therefore the same quotients of the $\theta$ functions that appear in the values of $X_1$ and $Y_1$, $X_2$ and $Y_2$, $X_3$ and $Y_3$; only the exponentials multiplying the quotients differ. This suggests that there are more general linear equations of the second order whose solution we would find by replacing, in the expressions $CA + C'B$ for the quantities $X$ and $Y$, the given functions $A$ and $B$ by $A e^{pu}$ and $B e^{-pu}$, where $p$ is an arbitrary constant. Here is how to obtain them.

\setcounter{footnote}{0}\PaperStart{28}{§ XXVII. More general equations, with an arbitrary constant p in the integral}
\SectionHead{XXVII.}
Consider a linear equation of the second order in general, which we will put in the following form:
\[
PX''-P'X'+QX = 0,
\]
where $P$ and $Q$ are arbitrary functions of the variable $u$, and whose integral is
\[
X = CA+C'B.
\]

I say that if we know the product of two particular solutions, and accordingly set
\[
AB = R,
\]
we can find the equation that would have the more general expression
\[
\mathfrak{X} = CA\, e^{pu} + C'B\, e^{-pu}.
\]
as its solution. For this I observe that the result of eliminating the constants $C$ and $C'$ is
\[
\begin{vmatrix}
\mathfrak{X}     & A                & B                  \\
\mathfrak{X}'    & Ap + A'          & -Bp + B'           \\
\mathfrak{X}''   & Ap^2 + 2A'p + A''  & Bp^2 - 2B'p + B''
\end{vmatrix}
= 0,
\]
so that expanding the determinant gives the equation we seek:
\[
\mathfrak{PX'' - P'X' + QX} = 0,
\]
\Pg{72} the new functions $\mathfrak{P}$ and $\mathfrak{Q}$ being given by the expressions
\begin{align*}
\mathfrak{P} &= AB'-BA'-2ABp,\\
\mathfrak{Q} &= A'B''-B'A''+(AB''-4A'B'+BA'')p-3(AB'-BA')p^2+2ABp^3.
\end{align*}
Now, whatever the particular solutions $A$ and $B$, we have the relation
\[
AB'-BA'=Pg,
\]
where $g$ denotes a constant that we determine as follows.

Give the variable a value $u = u_0$ that makes $B$ vanish in this equation and in the following one:
\[
AB'+BA'= R'.
\]
Let $P_0$ and $R'_0$ be the values that $P$ and $R$ take there. We find at once the condition
\[
P_0g=R'_0.
\]
Now that the constant $g$ is known, we already have the formula
\[
\mathfrak{P}=Pg-2Rp.
\]
To find $\mathfrak{Q}$, I first observe that we can write
\[
A'B''-B'A''=\frac{P'B'-QB}{P}A'-\frac{P'A'-QA}{P}B'=Qg,
\]
and likewise
\[
AB''+BA''=\frac{P'B'-QB}{P}A+\frac{P'A'-QA}{P}B=\frac{P'R'-2QR}{P}.
\]
We also have
\[
AB''+2A'B'+BA''=R'',
\]
and consequently
\[
AB''-4A'B'+BA''= -\frac{2PR''-3P'R'+6QR}{P},
\]
from which we deduce the value we sought:
\[
\mathfrak{Q}=Qg-\frac{2PR''-3P'R'+6QR}{P}p-3Pgp^2+2Rp^3.
\]

\leavevmode\Pg{73}With this established, I consider the expressions for the product $AB$ in the differential equations for $X_1$, $X_2$, $X_3$. I will denote them in turn by $R_1(u)$, $R_2(u)$, $R_3(u)$, setting
\begin{align*}
R_1(u) &= \frac{\theta'^2_1(0)\Sic{62} \theta_s(u + a) \theta_{2+s}(u - a)}{
                \theta_0^2(u) \theta_{1-s}(a) \theta_{3-s}(a)},  \\
R_2(u) &= \frac{\theta'^2_1(0) \theta_s(u + a) \theta_{1-s}(u - a)}{
                \theta_0^2(u) \theta_s(a)     \theta_{1-s}(a)},  \\
R_3(u) &= \frac{\theta'^2_1(0) \theta_s(u + a) \theta_{3-s}(u - a)}{
                \theta_0^2(u) \theta_{1-s}(a) \theta_{2+s}(a)}.
\end{align*}

The elementary formulas for the $\theta$ functions would give these quantities for each value of $s$, but I will take another route, keeping the index variable. First of all, from the relations
\begin{alignat*}{2}
&\theta_s(u + 2K)   &&= (-1)^{\frac{s(s+1)}{2}}    \theta_s(u), \\
&\theta_s(u + 2iK') &&= (-1)^{\frac{(s+1)(s+2)}{2}} \theta_s(u) e^{-\frac{i\pi}{K}(u + iK')} ,
\end{alignat*}
we get
\begin{align*}
R_1(u + 2K) &= -R_1(u), & R_1(u + 2iK') &= -R_1(u), \\
R_2(u + 2K) &= -R_2(u), & R_2(u + 2iK') &= +R_2(u), \\
R_3(u + 2K) &= +R_3(u), & R_3(u + 2iK') &= -R_3(u).
\end{align*}
The functions $R_1(u)$, $R_2(u)$, $R_3(u)$ thus have the same \Example{52}periodicity as $\cn u$, $\sn u$, $\dn u$. Consequently the proportional quantities $U_1$, $U_2$, $U_3$, which have only the pole $u = iK'$ inside the rectangle of periods $2K$, $2iK'$ and have residue one at that pole, can serve as simple elements for them. Let us now use the equation
\[
\theta_s(u + iK') = \sigma \theta_{1-s}(u) e^{- \frac{i\pi}{4K}(2u + iK')},
\]
where I have put
\[
\sigma = -e^{ -\frac{i\pi}{4} (s+1)(s+2)(2s+1) },
\]
and denote by $\sigma_1$, $\sigma_2$, $\sigma_3$ what $\sigma$ becomes on changing $s$ to $2+s$, $1-s$, $3-s$. We \Pg{74} find\footnote{It is easy to prove that
\[
\sigma\sigma_1 = -(-1)^{\frac{s(s-1)}{2}}i\Sic{64},  \quad
\sigma\sigma_2 =  1,  \quad
\sigma\sigma_3 = -i.
\]
}:
\begin{align*}
R_1(iK'+\varepsilon) &= -\sigma\sigma_1
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{3-s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{3-s}(a) },
\\
R_2(iK'+\varepsilon) &= -\sigma\sigma_2
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{  s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{  s}(a) },
\\
R_3(iK'+\varepsilon) &= -\sigma\sigma_3
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{2+s}(-a+\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{2+s}(a) }.
\end{align*}
This being so, since we may introduce a constant factor into the function $R$ at will, I take, in place of the preceding expressions, the following, which differ from them only in sign or by the factor $\pm i$, namely:
\begin{align*}
R_1(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
          \theta_{1-s}( a+\varepsilon)
          \theta_{3-s}( a-\varepsilon) }{
          \theta_1^2(\varepsilon)
          \theta_{1-s}(a)
          \theta_{3-s}(a) },
\\
R_2(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{  s}( a-\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{  s}(a) },
\\
R_3(iK'+\varepsilon) &=
\frac{ \theta_1'^2(0)
       \theta_{1-s}( a+\varepsilon)
       \theta_{2+s}( a-\varepsilon) }{
       \theta_1^2(\varepsilon)
       \theta_{1-s}(a)
       \theta_{2+s}(a) }.
\end{align*}
Expanding, then, in powers of $\varepsilon$ and using the quantities $\delta$ introduced earlier, which give
\begin{alignat*}{2}
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{3-s}(a)}{\theta_{3-s}(a)} &= 2\delta_1 ,
\\
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{  s}(a)}{\theta_{  s}(a)} &= 2\delta_2 ,
\\
\frac{\theta'_{1-s}(a)}{\theta_{1-s}(a)}
&- \frac{\theta'_{2+s}(a)}{\theta_{2+s}(a)} &= 2\delta_3,
\end{alignat*}
we find for the principal parts the quantities
\[
\frac{1}{\varepsilon^2} + \frac{2\delta_1}{\varepsilon}, \quad
\frac{1}{\varepsilon^2} + \frac{2\delta_2}{\varepsilon}, \quad
\frac{1}{\varepsilon^2} + \frac{2\delta_3}{\varepsilon},
\]
from which we deduce the values we set out to find:
\begin{align*}
R_1(u) &= 2\delta_1 U_1 - D_u U_1 , \\
R_2(u) &= 2\delta_2 U_2 - D_u U_2 , \\
R_3(u) &= 2\delta_3 U_3 - D_u U_3.
\end{align*}

\leavevmode\Pg{75}These results let us form the functions $\mathfrak P$ and $\mathfrak Q$; but for the second the calculation is rather long, and I will take from it only this conclusion: in all three cases, with $U$ denoting a quantity that is in turn $U_1$, $U_2$, $U_3$, we arrive at expressions of the form
\begin{align*}
  \mathfrak{P} &= \alpha U + \alpha' D_u U,  \\
  \mathfrak{Q} &= \beta  U + \beta'  D_u U + \beta'' D_u^2 U,
\end{align*}
where the coefficients $\alpha$ and $\beta$ are constants. What makes them complicated is that they are expressed in terms of the quantities $a$ and $p$ that appear explicitly in the integral, and we will see how introducing other elements leads to much simpler values.

\setcounter{footnote}{0}\PaperStart{29}{§ XXVIII. The equation with the integral CU+C'U1; apparently singular points}
\SectionHead{XXVIII.}
Let $U$ and $U_1$ be two doubly periodic functions of the second kind, each having a single pole $u = 0$ and represented by the formulas
\[
  U  = \frac{H(u+\alpha) e^{pu}}{H(u)} , \qquad
  U_1= \frac{H(u+\beta ) e^{qu}}{H(u)}.
\]
I propose to form, in general, the equation of the second order that has the expression
\[
  \mathfrak{X} = CU + C'U_1,
\]
as its integral. The equation is
\[
\begin{vmatrix}
  \mathfrak{X}  & U   & U_1 \\
  \mathfrak{X'} & U'  & U'_1 \\
  \mathfrak{X''}& U'' & U''_1\Sic{65}
\end{vmatrix}
= \mathfrak{PX'' - P'X' + Q X} = 0,
\]
on setting
\[
  \mathfrak{P} = UU'_1   - U_1U',  \qquad
  \mathfrak{Q} = U'U''_1 - U'_1U''.
\]

For a moment let $\mu$ and $\mu'$ denote the multipliers of $U\Sic{66}$, and $\nu$ and $\nu'$ those of $U_1\Sic{67}$. We see at once that the coefficients $\mathfrak P$ and $\mathfrak Q$ are functions of the second kind with multipliers $\mu\nu$ and $\mu'\nu'$, and likewise have $u = 0$ as their only pole, a double infinity for $\mathfrak P$ and a triple infinity for $\mathfrak Q$. The equation $\mathfrak P = 0$ thus has only two roots, $u = a$ and $u = b$, inside the rectangle of periods. Decomposing the functions of the first kind $\frac{\mathfrak{P'}}{\mathfrak{P}}$ and $\frac{\mathfrak{Q}}{\mathfrak{P}}$ into simple elements, we get the \Pg{76} following expressions:
\begin{alignat*}{4}
\mathfrak{ \frac{P'}{P} } &=  \frac{H'(u-a)}{H(u-a)}  &&+
    \frac{H'(u-b)}{H(u-b)} &&-
    2\frac{H'(u)}  {H(u)}   &&+ \lambda, \\
\mathfrak{ \frac{Q}{P}  } &=  \frac{PH'(u-a)}{H(u-a)} &&+
    \frac{QH'(u-b)}{H(u-b)} &&+
    \frac{RH'(u)}{H(u)}    &&+ S,
\end{alignat*}
where $P$, $Q$, \ldots\ are constants subject to the condition $P+Q+R=0$.

Thus, for the differential equation, the quantities $a$ and $b$ we have just introduced represent points that Mr. Weierstrass calls \textit{\Example{55}apparently singular}, $u = 0$ being the only singular point. These are the right elements to use in forming the differential equation, rather than the constants $\alpha$, $\beta$, $p$, $q$ that enter the functions $U\Sic{68}$ and $U_1\Sic{69}$. For this I will rely on the following lemma, from which an easy calculation will give the coefficients $P$, $Q$,~\ldots.

Consider the differential equation
\[
y'' - f(u)y' + g(u)y = 0,
\]
where the single-valued functions $f(u)$, $g(u)$ have only simple infinities, on the one hand at $u = 0$, and on the other at $u=a,b,c,$ \ldots. First, in expanding in increasing powers of~$\varepsilon$, let us put
\[
f(\varepsilon) = -\frac{2}{\varepsilon} + F + \ldots, \qquad
g(\varepsilon) =  \frac{G}{\varepsilon} + \ldots,
\]
and then, for the various quantities $a$, $b$, $c$, \ldots,
\[
f(a + \varepsilon) = \frac{1}  {\varepsilon} + f_a + \ldots, \qquad
g(a + \varepsilon) = \frac{g_a}{\varepsilon} + g_a^1 + \ldots.
\]
If we have, on the one hand,
\[
F+G = 0,
\]
and then, for all the quantities $a$, $b$, $c$, \ldots,
\[
g_a^1 = g_a(f_a - g_a),
\]
the integral of the proposed equation will be a single-valued function having $u=0$ as its only singular point, and \Example{11}in a neighborhood of that point the integrals Mr. Fuchs calls \textit{fundamental} will be of the form $\varphi_1(u)$ and $\frac{1}{u} + \varphi_2(u)$, where $\varphi_1(u)$ and $\varphi_2(u)$ represent series in increasing positive integral powers of the variable.

\setcounter{footnote}{0}\PaperStart{30}{§ XXIX. Conditions for the integral to be a single-valued function}
\SectionHead{XXIX.}
\leavevmode\Pg{77}It is these beautiful and important discoveries of Mr.~Fuchs in the general theory of linear differential equations that let us find in this way the necessary and sufficient conditions for the complete integral of the equation under consideration to be a single-valued function of the variable. It is not superfluous to note that these conditions are preserved, as we can easily verify, in the transformed equations to which the substitution $y = ze^{-\alpha u}\Sic{71}$ leads, namely
\[
z'' - \left[2\alpha + f(u)\right] z' + \left[\alpha^2 + \alpha f(u) + g(u)\right] z = 0.
\]
I observe also that we may suppose the functions $f(u)$ and $g(u)$ to be doubly periodic if we agree that the quantities $u = 0$, $u = a$, $u = b$, \ldots, instead of representing all their poles, will denote only those poles that lie inside the rectangle of periods. In this case, then, let
\[
f(u) = \frac{\mathfrak{P'}}{\mathfrak{P}}, \qquad
g(u) = \frac{\mathfrak{Q}}{\mathfrak{P}},
\]
or, in view of the observation just made,
\[
f(u) = 2\alpha  + \frac{\mathfrak{P'}}{\mathfrak{P}}, \qquad
g(u) = \alpha^2 + \alpha \frac{\mathfrak{P'}}{\mathfrak{P}} +
\frac{\mathfrak{Q}}{\mathfrak{P}},
\]
with $\alpha$ an arbitrary constant. I will choose this constant so that
\[
f(u) = \frac{H'(u-a)}{H(u-a)} +
       \frac{H'(u-b)}{H(u-b)} -
       2 \frac{H'(u)}{H(u)}   +
       \frac{\Theta'(a)}{\Theta(a)} +
       \frac{\Theta'(b)}{\Theta(b)},
\]
and consequently, by the known formulas,
\[
f(u) = \frac{ \sn a }{ \sn u \sn (u-a) } +
       \frac{ \sn b }{ \sn u \sn (u-b) }.
\]
\Pg{78} This being so, it is clear that we can write, with three undetermined quantities $A$, $B$, $C$,
\[
g(u) = \frac{ A\sn a }{ \sn u \sn(u-a) } +
       \frac{ B\sn b }{ \sn u \sn(u-b) } + C,
\]
and we deduce at once from these expressions the following values:
\begin{align*}
F     &= -\frac{ \cn a \dn a }{ \sn a } - \frac{ \cn b \dn b }{ \sn b },     \\
G     &= -A - B,                                                             \\
f_a   &= -\frac{ \cn a \dn a }{ \sn a } + \frac{ \sn b }{ \sn a \sn (a-b) }, \\
g_a   &= A,                                                                  \\
g_a^1 &= -\frac{ A\cn a \dn a }{ \sn a } + \frac{ B \sn b }{ \sn a \sn (a-b)} + C.
\end{align*}
Now the condition
\[
g_a^1 = g_a(f_a - g_a)
\]
leads to
\[
\frac{ \sn b (A-B) }{ \sn a \sn (a-b) } - A^2 - C = 0;
\]
the second pole $u = b$ similarly gives
\[
\frac{ \sn a (B-A) }{\sn b \sn (b-a)} - B^2 - C = 0,
\]
and finally we conclude from the equation $F+G=0$ that
\[
  \frac{ \cn a \dn a }{ \sn a } +
  \frac{ \cn b \dn b }{ \sn b } + A + B = 0.
\]

I observe at once that this last relation is not independent of the other two: it follows by subtracting them side by side and dividing by $A-B$. Using it with the first, we find, on eliminating $B$,
\[
A^2 - 2A\frac{ \sn b }{ \sn a \sn(a-b) }
    - \frac{ \sn^2 a - \sn^2 b }{ \sn^2 a \sn^2 (a-b) } + C = 0,
\]
or again
\[
\left[ A - \frac{ \sn b }{ \sn a \sn (a-b) } \right]^2
- \frac{1}{ \sn^2 (a-b) } + C = 0.
\]

If we now replace $C$ by $\dfrac{1}{ \sn^2 (a-b) } - C^2$, we see that we will have
\[
A = \frac{ \sn b }{ \sn a \sn (a-b)} + C,
\]
\Pg{79} and consequently
\[
B = \frac{ \sn a }{ \sn b \sn (b-a) } - C.
\]

These, then, are the very simple values of the constants $A$ and $B$, expressed in terms of the new undetermined quantity $C$, for which, by Mr. Fuchs's principles, the complete integral of the equation
\begin{align*}
y''  &- \left[ \frac{ \sn a }{ \sn u \sn (u-a) } +
                \frac{ \sn b }{ \sn u \sn (u-b) } \right] y' \\
     &+ \left[ \frac{ A \sn a }{ \sn u \sn (u-a) } +
                \frac{ B \sn b }{ \sn u \sn (u-b) } +
                \frac{ 1 }{ \sn^2 (a-b) } - C^2 \right] y = 0
\end{align*}
is a single-valued function of the variable with $u = 0$ as its only pole.

We are further assured, by a general proposition of Mr. Picard's (\textit{Comptes rendus}, July~21, 1879, p.~140, and January~19, 1880, p.~128), that the integral can then be expressed by two doubly periodic functions of the second kind. If, then, by making the substitution $y = ze^{\alpha u}\Sic{73}$ we restore an arbitrary constant that was fixed to simplify the calculations, the new differential equation will certainly contain all those previously discussed as particular cases. This is, indeed, what I will soon show; but first I want to confirm the young geometer's important theorem by integrating this equation directly, and in doing so give, before taking up more general cases, a new example of the procedure already used for Lamé's equation in the simplest case, when $n = 1$.

\setcounter{footnote}{0}\PaperStart{31}{§ XXX. Direct integration of this equation}
\SectionHead{XXX.}
Consider the most general doubly periodic function of the second kind having $u = 0$ as its only pole, namely
\[
f(u) = \frac{ H'(0)\Theta(u + \omega) }{ \Theta(\omega)H(u) }\Sic{74}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u },
\]
and let us determine $\omega$ and $\lambda$ so that it is a solution of the proposed equation. For this let $\Phi(u)$ be the result of substituting $f(u)$ into its left-hand side. Since the coefficients of the equation have periods $2K$ and $2iK'$, we see that this quantity is a function of the second kind with the same multipliers as $f(u)$, which can \Pg{80} consequently serve as a simple element for it. We also see that the poles of $\Phi(u)$ are $u = a$, $u = b$, $u = 0$, the first two being simple infinities and the third a triple infinity. We will therefore have
\[
\Phi(u) =
  \mathfrak{A}   f(u - a) +
  \mathfrak{B}   f(u - b) +
  \mathfrak{C}   f(u) +
  \mathfrak{C'}  f'(u) +
  \mathfrak{C''} f''(u),
\]
and the condition $\Phi(u) = 0$ implies the five equations
\[
\mathfrak{A}  = 0, \quad
\mathfrak{B}  = 0, \quad
\mathfrak{C}  = 0, \quad
\mathfrak{C'} = 0, \quad
\mathfrak{C''}= 0,
\]
which are easy to form, as we will see.

For this we have to decompose into simple elements the products of $f(u)$ and $f'(u)$ by two quantities of the same form $\frac{ \sn p }{ \sn u \sn (u-p) }$, that is, to find the principal parts of the expansions of these products, first in powers of $u$, and then, setting $u = p+\varepsilon$, in powers of $\varepsilon$. Now the expression for $f(u)$ gives
\[
f(u) = \chi( iK' + u ) e^{ \lambda u },
\]
where $\chi(u)$ denotes the function considered in \S~\Go{\Here-6}{V}, p.~\Go{\Here-p-12}{12}, and consequently
\begin{align*}
f(u) &= \left[ \frac{1}{u}
  - \frac{1}{2} \left( k^2 \sn^2 \omega - \frac{1 + k^2}{3} \right) u
  + \ldots \right] e^{\lambda u} \\
&= \frac{1}{u} + \lambda
  + \frac{1}{2} \left( \lambda^2 - k^2 \sn^2 \omega
  + \frac{1 + k^2}{3} \right) u + \ldots.
\end{align*}

We then find
\[
\frac{ \sn p }{ \sn u \sn (u-p) } =
  -\frac{1}{u} - \frac{ \cn p \dn p }{ \sn p }
  -\left( \frac{1}{ \sn^2 p } - \frac{1 + k^2}{3}\Sic{75} \right) u
  + \ldots,
\]
and without further calculation, on replacing $u$ by $-\varepsilon$,
\[
\frac{ \sn p }{ \sn ( p + \varepsilon ) \sn \varepsilon } =
  \frac{1}{\varepsilon}
  - \frac{ \cn p \dn p }{ \sn p }
  + \left( \frac{1}{ \sn^2 p } - \frac{1 + k^2}{3}\Sic{76} \right) \varepsilon
  + \ldots.
\]
These expansions give us the formulas
\begin{multline*}
\frac{ \sn p }{ \sn u \sn (u-p) } f(u)  = f(p)f(u-p)
  - \left( \lambda + \frac{ \cn p \dn p }{ \sn p } \right) f(u)
  + f'(u), \\
\shoveleft{\frac{ \sn p }{ \sn u \sn (u-p) } f'(u) = f'(p) f(u-p) }\\
  {}- \frac{1}{2} \left( \lambda^2 - k^2\sn^2 \omega - \frac{2}{\sn^2 p} + 1 + k^2 \right) f(u)
  -\frac{ \cn p \dn p }{ \sn p } f'(u) + \frac{1}{2} f''(u),
\end{multline*}
\Pg{81} and from them, setting $p=a$ and then $p=b$, we deduce the expressions sought:
\begin{align*}
\mathfrak{A}   &= Af(a) - f'(a), \\
\mathfrak{B}   &= Bf(b) - f'(b), \\
\mathfrak{C}   &= \lambda^2
               - A \left( \lambda + \frac{ \cn a \dn a }{ \sn a } \right)
               - B \left( \lambda + \frac{ \cn b \dn b }{ \sn b } \right)
               - C^2 + \frac{1}{ \sn^2(a-b) } \\
               &\quad - k^2 \sn^2 \omega\Sic{77}
                  - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2, \\
\mathfrak{C'}  &= A + B + \frac{ \cn a \dn a }{ \sn a }
                        + \frac{ \cn b \dn b }{ \sn b }, \\
\mathfrak{C''} &= 0.
\end{align*}

Having found these results, we observe first that $\mathfrak{C}'$ vanishes by one of the relations we found between $A$ and $B$. I add that the equation $\mathfrak{C} = 0$ is a consequence of the first two. Consequently the five conditions reduce, as they must, to just two, which will serve to determine $\omega$ and $\lambda$. To establish this, we will use the following transformation of the value of $\mathfrak{C}$. Let us put, for brevity,
\begin{align*}
G &= \left( \lambda - C + \frac{\cn b \dn b}{\sn b} \right)
     \left( \lambda + C + \frac{\cn a \dn a}{\sn a} \right), \\
H &= \left(       A - C + \frac{\cn b \dn b}{\sn b} \right)
     \left(       B + C + \frac{\cn a \dn a}{\sn a} \right).
\end{align*}
We have identically
\[
\mathfrak{C} = G - H + (A-C)(B+C)
             - k^2\sn^2 \omega + \frac{1}{\sn^2 (a-b)}
             - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b}\Sic{78} + 1 + k^2,
\]
or, more simply,
\[
\mathfrak{C} = G - H - k^2 \sn^2 \omega - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2,
\]
since the values of $A$ and $B$, which I recall here,
\[
A = \frac{ \sn b }{ \sn a \sn (a-b) } + C, \qquad
B = \frac{ \sn a }{ \sn b \sn (b-a) } - C,
\]
give
\[
(A-C)(B+C) = - \frac{1}{\sn^2 (a-b)}.
\]
Using these expressions, we then find
\begin{align*}
H &= \left[ \dfrac{ \sn b }{ \sn a \sn (a-b) } + \dfrac{ \cn b \dn b }{ \sn b } \right]
     \left[ \dfrac{ \sn a }{ \sn b \sn (b-a) } + \dfrac{ \cn a \dn a }{ \sn a } \right] \\
  &= -\dfrac{1}{\sn^2(a-b)} + \dfrac{1}{\sn (a-b)}
     \left( \dfrac{ \sn b \cn a \dn a }{ \sn^2 a }
           - \dfrac{ \sn a \cn b \dn b }{ \sn^2 b } \right)
     + \dfrac{ \cn a \dn a \cn b \dn b }{ \sn a \sn b }.
\end{align*}
\Pg{82} We also have
\begin{multline*}
\frac{1}{\sn(a-b)} \left( \frac{\sn b \cn a \dn a}{\sn^2 a}
                         - \frac{\sn a \cn b \dn b}{\sn^2 b} \right) \\
\begin{aligned}
&= \left( \frac{ \sn a \cn b \dn b + \sn b \cn a \dn a }{
                  \sn^2 a - \sn^2 b } \right)
   \left( \frac{ \sn^3 b \cn a \dn a - \sn^3 a \cn b \dn b }{
                  \sn^2 a \sn^2 b } \right) \\
&= -\frac{ \sn^2 a + \sn^2 b }{ \sn^2 a \sn^2 b }
   -\frac{ \cn a \dn a \cn b \dn b }{ \sn a \sn b } + 1 + k^2,
\end{aligned}
\end{multline*}
and the resulting value of $H$, namely
\[
H = -\frac{1}{\sn^2 (a-b)} - \frac{1}{\sn^2 a} - \frac{1}{\sn^2 b} + 1 + k^2,
\]
gives this further reduction:
\[
\mathfrak{C} = G - k^2 \sn^2 \omega + \frac{1}{\sn^2 (a-b) }.
\]

Now we must introduce the conditions $\mathfrak{A} = 0$, $\mathfrak{B} = 0$, that is,
\[
A = \frac{f'(a)}{f(a)},\qquad
B = \frac{f'(b)}{f(b)}.
\]
Using the values of $A$ and $B$ and the expression
\begin{align*}
\frac{f'(x)}{f(x)}
&= \frac{\Theta'(x + \omega)}{\Theta(x+\omega)}
  -\frac{H'(x)}{H(x)} - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda \\
&= - k^2 \sn x \sn \omega \sn ( x + \omega ) - \frac{\cn x \dn x}{\sn x} + \lambda,
\end{align*}
we deduce
\begin{alignat*}{3}
\lambda - C &= \frac{\sn b}{\sn a \sn (a-b)} &&+ \frac{\cn a \dn a}{\sn a}
  &&+ k^2 \sn a \sn \omega \sn ( a + \omega ), \\
\lambda + C &= \frac{\sn a}{\sn b \sn (b-a)} &&+ \frac{\cn b \dn b}{\sn b}
  &&+ k^2 \sn b \sn \omega \sn ( b + \omega ).
\end{alignat*}

This being so, an easy reduction gives
\begin{alignat*}{3}
\lambda - C &+ \frac{ \cn b \dn b }{\sn b} &&= \frac{\sn a}{\sn b \sn (a-b)}
&&  + k^2 \sn a \sn \omega \sn (a + \omega), \\
\lambda + C &+ \frac{ \cn a \dn a }{\sn a} &&= \frac{\sn b}{\sn a \sn (b-a)}
&&  + k^2 \sn b \sn \omega \sn (b + \omega),
\end{alignat*}
and we can consequently write
\begin{multline*}
G =  \left[ \frac{ \sn a }{ \sn b \sn (a-b) } + k^2 \sn a \sn \omega \sn (a+\omega) \right]\\
             \times \left[ \frac{ \sn b }{ \sn a \sn (b-a) } + k^2 \sn b \sn \omega \sn (b+\omega) \right].
\end{multline*}

\leavevmode\Pg{83}I will consider this expression as a doubly periodic function of $\omega$, with simple infinities at $\omega = iK' - a$, $\omega = iK' - b$, and a double infinity at $\omega = iK'$. Here a circumstance presents itself: the residues corresponding to the simple infinities are zero. Indeed, of the two factors that make up the expression, the first vanishes when we put $\omega = iK' - b$ and the second when we put $\omega = iK' - a$. It follows that the residue at the third pole $\omega = iK'$ is zero as well, so that on decomposing into simple elements we find
\[
G = -D_{\omega} \frac{\Theta'(\omega)}{\Theta(\omega)} + \textrm{const.}
  = k^2 \sn^2 \omega + \textrm{const.}.
\]

To determine the constant, let us set $\omega = 0$. We finally find
\[
G = k^2 \sn^2 \omega - \frac{1}{\sn^2 (a-b)},
\]
and from this it follows, as it was essential to prove, that the equation $\mathfrak{C} = 0$ is a consequence of the relations $\mathfrak{A} = 0$ and $\mathfrak{B} = 0$.

\setcounter{footnote}{0}\PaperStart{32}{§ XXXI. Calculation of the constants ω and λ}
\SectionHead{XXXI.}
The constants $\omega$ and $\lambda$ are determined by means of the two equations
\begin{align*}
\lambda - C &= \frac{\sn b}{\sn a \sn (a-b)} + \frac{\cn a \dn a}{\sn a}
               + k^2 \sn a \sn \omega \sn (a+\omega), \\
\lambda + C &= \frac{\sn a}{\sn b \sn (b-a)} + \frac{\cn b \dn b}{\sn b}
               + k^2 \sn b \sn \omega \sn (b+\omega),
\end{align*}
which we now have to treat. On subtracting one from the other and making a simplification that readily suggests itself, we first find
\begin{multline*}
k^2 \sn \omega \left[ \sn b \sn (b+\omega) - \sn a \sn (a + \omega) \right] \\
-2 \frac{\sn a \cn a \dn a + \sn b \cn b \dn b}{\sn^2 a - \sn^2 b} - 2C = 0,
\end{multline*}
and we will prove at once, the left-hand side being a doubly periodic function, that there will be only two values for the unknown in the rectangle of periods $2K$ and $2iK'$. Indeed, the function, which at \Pg{84} first sight seems to have the three poles $\omega = iK' - a$, $\omega = iK' - b$, $\omega = iK'$, in fact has only the first two, since the residue at the third, a simple infinity, is zero, as is easily checked. This point settled, we will give the equation another form, to avoid lengthy calculations, using the following identity
\begin{multline*}
\sn b \sn (b + \omega) - \sn a \sn(a + \omega) \\
   = \sn (b - a) \sn (a + b + \omega)
     \left[ 1 - k^2 \sn a \sn b \sn (a + \omega) \sn (b + \omega) \right],
\end{multline*}
which I will pause over for a moment. It is an immediate consequence of the memorable relation Jacobi found in an article entitled \textit{Formulæ novæ in theoria transcendentium ellipticarum fundamentales} (\textit{Journal de Crelle}, vol.~XV, p.~201), namely
\begin{multline*}
E(u) + E(a) + E(b) - E(u + a + b) \\
  = k^2 \sn(u+a) \sn(u+b) \sn(a+b)
    \left[1 + k^2 \sn u \sn a \sn b \sn (u+a+b)\Sic{79} \right].
\end{multline*}

Indeed, if we change $a$ to $- a$ and then $u$ to $a + \omega$, we have
\begin{multline*}
E(a+\omega) - E(a) + E(b) - E(b+\omega) \\
   = k^2 \sn \omega \sn(b-a) \sn(a+b+\omega)
     \left[1 - k^2 \sn a \sn b \sn(a+\omega) \sn(b+\omega) \right].
\end{multline*}
We need only note that the left-hand side, being the difference of the quantities $E(a + \omega) - E(a) - E(\omega)$, $E(b + \omega) - E(b) - E(\omega)$, can be replaced by $k^2 \sn \omega \left[\sn b \sn(b + \omega) - \sn a \sn(a + \omega)\right]$.

We can also arrive at it in another way, by using the relation proved earlier,
\begin{multline*}
G =      \left[ \frac{\sn a}{\sn b \sn(a-b)} + k^2 \sn a \sn \omega \sn(a+\omega) \right] \\
  \times \left[ \frac{\sn b}{\sn a \sn(b-a)} + k^2 \sn b \sn \omega \sn(b+\omega) \right]
   = k^2 \sn^2 \omega - \frac{1}{\sn^2 (a-b)}.
\end{multline*}
For from it we deduce
\begin{multline*}
\sn b \sn(a+\omega) - \sn a \sn(b+\omega) \\
  = \sn \omega \sn(b-a) \left[ 1 - k^2 \sn a \sn b \sn(a+\omega) \sn(b+\omega) \right],
\end{multline*}
which gives the proposed formula on changing $a$ to $-a$, $b$ to $-b$, and $\omega$ to $\omega + a + b$.

\leavevmode\Pg{85}This granted, let $\upsilon=\omega+\frac{a+b}{2}$; also set, for brevity, $\alpha=\frac{a+b}{2}$, $\beta=\frac{a-b}{2}$. By this formula we find
\begin{multline*}
\sn\omega \left[\sn b\sn(b+\omega)-\sn a\sn(a+\omega) \right] =
{} -\sn 2\beta\sn(\upsilon+\alpha)\sn(\upsilon-\alpha) \\\times
  \left[1-k^2\sn(\alpha+\beta)\sn(\alpha-\beta)\sn(\upsilon+\beta)
      \sn(\upsilon-\beta) \right].
\end{multline*}

Now we see that the right-hand side thus becomes a rational function of $\sn^2\upsilon$. We can also cancel the factor $1-k^2\sn^2\upsilon\sn^2\alpha$ in the numerator and denominator, so that it reduces to the expression
\[
-\frac{\sn2\beta(1-k^2\sn^4\beta)(\sn^2\upsilon-\sn^2\alpha)}{
  (1-k^2\sn^2\alpha\sn^2\beta)(1-k^2\sn^2\upsilon\sn^2\beta)}.
\]

Noting also that we have
\[
\sn2\beta(1-k^2\sn^4\beta)=2\sn\beta\cn\beta\dn\beta,
\]
we will put, to simplify the notation,
\[
L=\frac{1-k^2\sn^2\alpha\sn^2\beta}{k^2\sn\beta\cn\beta\dn\beta}
  \left(\frac{\sn a\cn a\dn a+\sn b\cn b\dn b}{\sn^2a-\sn^2b}+C\right),
\]
and the equation in $\sn\upsilon$ will simply be
\[
\frac{\sn^2\upsilon-\sn^2\alpha}{1-k^2\sn^2\upsilon\sn^2\beta}=-L.
\]
From this we deduce
\begin{gather*}
\sn^2\upsilon=\frac{\sn^2\alpha-L}{1-k^2\sn^2\beta L},\qquad
  \cn^2\upsilon=\frac{\cn^2\alpha+\dn^2\beta L}{1-k^2\sn^2\beta L},\\
  \dn^2\upsilon=\frac{\dn^2\alpha+k^2\cn^2\beta L}{1-k^2\sn^2\beta L},
\end{gather*}
and if we set
\[
\mathfrak{L}= \left(\sn^2\alpha-L \right)
  \left(\cn^2\alpha+\dn^2\beta L \right)
  \left(\dn^2\alpha+k^2\cn^2\beta L \right)
  \left(1-k^2\sn^2\beta L \right),
\]
these values give
\[
\sn\upsilon\cn\upsilon\dn\upsilon =\frac{\sqrt{\mathfrak{L}}}{(1-k^2\sn^2\beta L)^2}.
\]

We will use this expression to calculate $\lambda$, which remains to be determined. For this, so as to add them side by side, I return to the equations
\begin{alignat*}{3}
\lambda-C &= \frac{\sn b}{\sn a\sn(a-b)} &&+\frac{\cn a\dn a}{\sn a}
  &&+ k^2\sn a\sn\omega\sn(a+\omega),\\
\lambda+C &= \frac{\sn a}{\sn b\sn(b-a)} &&+\frac{\cn b\dn b}{\sn b}
  &&+ k^2\sn b\sn\omega\sn(b+\omega),
\end{alignat*}
\Pg{86} and, as is easy to see, I get
\[
2\lambda = k^2 \left[\sn a \sn \omega \sn(a+\omega) + \sn b \sn \omega \sn(b+\omega) \right],
\]
or again
\[
2\lambda = k^2 \left[\sn(\alpha+\beta) \sn(\upsilon-\alpha) \sn(\upsilon+\beta)
              +\sn(\alpha-\beta) \sn(\upsilon-\alpha) \sn(\upsilon-\beta) \right].
\]

Now a straightforward calculation first gives the expression
\begin{multline*}
\lambda
= \frac{k^2 \sn\alpha \cn\alpha \dn\alpha\Sic{80} \left(\sn^2 \upsilon - \sn^2 \beta \right)}{
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \alpha \right)
    \left(1 - k^2 \sn^2 \alpha   \sn^2 \beta \right)} \\
+ \frac{k^2 \sn\upsilon\cn\upsilon\dn\upsilon\Sic{81}
    \left(\sn^2\beta - \sn^2\alpha \right)}{
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \alpha \right)
    \left(1 - k^2 \sn^2 \upsilon \sn^2 \beta \right)},
\end{multline*}
and from it we then deduce the value we sought, namely
\begin{multline*}
\lambda = \frac{k^2 \sn \alpha \cn \alpha \dn \alpha \left[\sn^2 \alpha - \sn^2 \beta - (1 - k^2 \sn^4 \beta)L\right]}{
                \left(1-k^2 \sn^2 \alpha \sn^2 \beta\right) \left[1 - k^2 \sn^4 \alpha + k^2 \left(\sn^2 \alpha - \sn^2 \beta\right)L\right]} \\
        + \frac{k^2 \left(\sn^2 \beta - \sn^2 \alpha \right) \sqrt{\mathfrak{L}}}{
                \left(1-k^2 \sn^2 \alpha \sn^2 \beta\right) \left[1 - k^2 \sn^4 \alpha + k^2 (\sn^2 \alpha - \sn^2 \beta)L \right]}.
\end{multline*}

This expression fails when we first suppose that
\[
1 - k^2 \sn^2 \alpha \sn^2 \beta = 0,
\]
that is, $\alpha + \beta = a = iK'$ or $\alpha - \beta = b = iK'$, and then when we set
\[
1 - k^2 \sn^4 \alpha + k^2 (\sn^2 \alpha - \sn^2 \beta)L = 0.
\]

The first condition must be ruled out, since it makes the coefficients of the differential equation infinite; but the second calls for our attention, and I will linger over it for a moment to find the new analytical form the integral takes in this singular case.

\setcounter{footnote}{0}\PaperStart{33}{§ XXXII. A singular case of the integral}
\SectionHead{XXXII.}
Let us first note that this condition is found by setting
\[
\sn^2 \upsilon = \frac{\sn^2 \alpha - L}{1 - k^2 \sn^2 \beta L}
  = \frac{1}{ k^2 \sn^2 \alpha},
\]
that is, $\upsilon = \alpha + iK'$, and consequently gives $\omega = iK'$. This being so, in the solution represented by the formula
\[
\frac{\Theta(u + \omega)}{H(u)}\,
e^{\left[\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}\right]u},
\]
I set $\omega = iK' + \varepsilon$, with $\varepsilon$ infinitely small, and expand the difference $\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}$ in increasing powers of $\varepsilon$. Now the expression \Pg{87} used earlier,
\[
2 \lambda = k^2 \left[ \sn a \sn \omega \sn(a + \omega) + \sn b \sn \omega \sn(b+\omega) \right],
\]
readily gives
\[
\lambda = \frac{1}{\varepsilon} - \frac{\cn a \dn a}{2 \sn a} - \frac{\cn b \dn b}{2 \sn b} + \ldots.
\]
We also have
\[
\frac{\Theta'(\omega)}{\Theta (\omega)}
  = \frac{H'(\varepsilon)}{H (\varepsilon)} - \frac{i\pi}{2K}
  = \frac{1}{\varepsilon} - \frac{i\pi}{2K} + \ldots,
\]
and from this we deduce, for $\varepsilon = 0$, the finite limit
\[
\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}
  = \frac{i\pi}{2K} - \frac{\cn a\dn a}{2 \sn a} - \frac{\cn b \dn b}{2 \sn b}.
\]
Replacing $\Theta(u + iK')$ by $iH(u)e^{-\frac{i\pi}{4K}(2u+iK')}$, we see that instead of the doubly periodic function of the second kind we get the exponential
\[
e^{-\left( \tfrac{\cn a \dn a}{2\sn a} + \tfrac{\cn b\dn b}{2\sn b}\right) u},
\]
which thus becomes one of the solutions of the differential equation. We arrive at the other solution by using, in place of $\upsilon = \alpha + iK'$, the value equal in magnitude and opposite in sign, $\upsilon = -\alpha - iK'$, which gives $\omega = -2\alpha - iK' = -a-b-iK'$, and consequently
\[
\lambda = \frac{\sn^2 a + \sn^2 b}{2\sn (a+b)\sn a\sn b}, \qquad
\frac{\Theta'(\omega)}{\Theta(\omega)} = -\frac{H'(a + b)}{H(a + b)} + \frac{i\pi}{2K}.
\]

The formula
\[
\frac{H'(a + b)}{H(a + b)} = \frac{H'(a)}{H(a)}
                           + \frac{H'(b)}{H(b)}
                           - \frac{\sn b}{\sn a \sn(a+b)}
                           - \frac{\cn b\dn b}{\sn b}
\]
then suggests some immediate reductions, which give
\[
\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}
  = \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)}
  - \frac{\cn a \dn a}{2\sn a} - \frac{\cn b \dn b}{2\sn b}
  - \frac{i\pi}{2K}\Sic{82}.
\]

The second integral therefore becomes
\[
\frac{H(u - a - b)}{H(u)}\Sic{83}\,
  e^{\textstyle\left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)} -
    \frac{\cn a \dn a}{2\sn a} - \frac{\cn b \dn b}{2\sn b}\right] u},
\]
and we see that, in the singular case under consideration, the general solution is represented by the following relation:
\[
y\, e^{ \textstyle\left( \frac{\cn a \dn a}{2\sn a} + \frac{\cn b\dn b}{2\sn b} \right) u}
  = C + C'\frac{H(u-a-b)}{H(u)} \,
    e^{\textstyle\left[ \frac{H'(a)}{H(a)} + \frac{H'(b)}{H(b)}\right] u}.
\]

\setcounter{footnote}{0}\PaperStart{34}{§ XXXIII. The equations of §§ XXV and XXVI as particular cases}
\SectionHead{XXXIII.}
\leavevmode\Pg{88}One last point now remains for me to deal with: I still have to show how the differential equations obtained in \S\S~\Go{\Here-26}{XXV} and \Go{\Here-27}{XXVI} follow as particular cases of the equation we have just considered, or rather of the one we obtain if we change $u$ to $u + iK'$, namely
\[
\begin{split}
y'' &- \left[k^2 \sn u \sn a \sn (u-a) + k^2 \sn u \sn b \sn(u-b) \right]y' \\
    &+\left[Ak^2 \sn u \sn a \sn (u-a) \vphantom{\frac{1}{\sn^2(a-b)}} \right. \\
    & \left. \qquad {} + Bk^2 \sn u \sn b \sn (u-b) + \frac{1}{\sn^2(a-b)} - C^2 \right] y = 0.
\end{split}
\]

For this I use the fact that the two values of the quantity $\upsilon = \omega + \frac{a+b}{2}$ can be taken equal in magnitude and opposite in sign, so that, denoting by $\omega$ and $\omega'$ the corresponding values of $\omega$, we have the condition $\omega + \omega' = -a-b$. Let us now return to the expressions given in \S~\Go{\Here-26}{XXV}, p.~\Go{\Here-p-69}{69}:
\begin{alignat*}{2}
X_1 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_{1-s} \theta_{3-s}}
&&     + \frac{C'\theta_{2+s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_{1-s} \theta_{3-s}}, \\
X_2 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_s     \theta_{1-s}}
&&     + \frac{C'\theta_{1-s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_s     \theta_{1-s}}, \\
X_3 &= \frac{C \theta_s    (u+a)}{\theta_0(u)}\, e^{-\frac{u}{2}D_a \log \theta_{1-s}     \theta_{2+s}}\Sic{86}
&&     + \frac{C'\theta_{3-s}(u-a)}{\theta_0(u)}\, e^{ \frac{u}{2}D_a \log \theta_{1-s}     \theta_{2+s}}\Sic{87}.
\end{alignat*}
It is easy to see that the quantities that play the role of the constants $\omega$ and $\omega'$ have for their sum, in turn, $K + iK'$, $iK'$, $K$. This follows, indeed, from the relations already noted:
\begin{alignat*}{2}
\theta_s(u + iK') &= \sigma  &&\theta_{1-s}(u)\,
  e^{-\frac{i\pi}{4K}(2u+iK')},\\
\theta_s(u +  K ) &= \sigma' &&\theta_{3-s}(u)\Sic{88},\\
\theta_s(u+K+iK') &= \sigma'' &&\theta_{2+s}(u)\,
  e^{-\frac{i\pi}{4K}(2u+iK')}.
\end{alignat*}

Accordingly I will set $a + b = K + iK'$, $iK'$, $K$ in turn. I will also put, \Pg{89} changing the unknown in each of these cases,
\[
y =
  ze^{-\frac{u}{2}D_a \log \cn a}, \quad
  ze^{-\frac{u}{2}D_a \log \sn a}, \quad
  ze^{-\frac{u}{2}D_a \log \dn a}.
\]
Now, considering only the first case for brevity, here is the calculation and the result to which it leads. The assumed condition $b = K + iK' -a$ first gives
\[
\sn     b =  \frac{\dn a}{k\cn a}    , \quad
\sn (u-b) = -\frac{\dn(u+a)}{k\cn (u+a)}, \quad
\sn (a-b) = -\frac{\dn 2a}{k\cn 2a},
\]
and we get the following transformed equation in $z$:
\[
\begin{split}
z'' &- \left[ k^2 \sn u \sn a \sn(u-a)
              - \frac{\sn u\dn a\dn(u+a)}{\cn a\cn(u+a)}
              - \frac{\sn a\dn a}{\cn a} \right] z' \\
    &+ \left[ Pk^2 \sn u \sn a \sn(u-a)
              - Q\frac{\sn u\dn a\dn(u+a)}{\cn a\cn(u+a)}
              + R \right] z = 0,
\end{split}
\]
where, for brevity, I have set
\begin{gather*}
P = A - \frac{\sn a\dn a}{2\cn a}, \qquad
Q = B - \frac{\sn a\dn a}{2\cn a}, \\
R = \frac{\sn^2 a \dn^2 a}{4\cn^2 a} + \frac{k^2\cn^2 2a}{\dn^2 2a} - C^2.
\end{gather*}

Now let
\[
\mathfrak{P} = \cn(u+a) \left( 1-k^2\sn^2 u \sn^2 a \right)
  = \cn a \cn u - \sn a \dn a \sn u \dn u.
\]
We find first that the coefficient of $z'$ is simply $D_u \log \mathfrak{P} = \frac{\mathfrak{P'}}{\mathfrak{P}}$.

Next, let us represent the coefficient of $z$ by $\frac{\mathfrak{Q}}{\mathfrak{P}}$. Using the elementary formula
\[
\sn(u-a)\cn(u+a) = \frac{\sn u\cn u\dn a - \dn u\sn a\cn a}
                        {1 - k^2\sn^2 u\sn^2 a},
\]
we get
\[
\begin{split}
\mathfrak{Q} &= P k^2 \sn u \sn a \left(\sn u \cn u \dn a - \dn u \sn a \cn a \right) \\
             &\qquad {} - Q\frac{\sn u\dn a}{\cn a}\Sic{89} \left(\dn u\dn a - k^2\sn u\cn u\sn a\cn a \right)\\
             &\qquad {} + R \left(\cn u \cn a - \sn u \dn u \sn a \dn a \right),
\end{split}
\]
or, on collecting like terms,
\begin{multline*}
\mathfrak{Q} = (P+Q) k^2 \sn a \dn a \sn^2 u \cn u \\
     -\left( Pk^2 \sn^2 a \cn a + Q\frac{\dn^2 a}{\cn a}\Sic{90} + R\sn a\dn a \right)
        \sn u \dn u + R \cn a \cn u.
\end{multline*}

\leavevmode\Pg{90}Now let $C = \delta - \frac{\sn a\dn a}{2\cn a}$. This new form of the constant gives, after a few reductions,
\begin{multline*}
\mathfrak{Q} = -k^2\cn a \sn^2 u \cn u
  +\left[ \sn a \dn a \, \delta^2\Sic{91}  \vphantom{\frac{k^2}{\dn^2}} \right.\\
  \left. + \cn a \left(1 - 2k^2\sn^2 a\right) \delta  + k^2 \sn^3 a \dn a
    - \frac{ k^2 \cn^2 2a }{\dn^2 2a} \sn a \dn a \right] \sn u \dn u \\
  -\left[ \cn a \, \delta^2 - \sn a \dn a \, \delta
         - \frac{k^2 \cn^2 2a}{\dn^2 2a}\cn a \right] \cn u.
\end{multline*}

Now, on setting $a = 0$ and then $a = K\Sic{92}$, we deduce the equations
\begin{gather*}
\cn u \, z'' - D_u \cn u \, z' - \left[k^2 \sn^2 u \cn u - \sn u \dn u \, \delta
  + (\delta^2 - k^2)\cn u\right] z = 0, \\
\sn u \dn u \, z'' - D_u \sn u \dn u \, z'
  - \left[ \cn u \, \delta + \sn u \dn u \, \delta^2 \right] z = 0.
\end{gather*}
These are precisely the relations for $X_1$ and $Y_1$ in \S\S~\Go{\Here-26}{XXV} and \Go{\Here-27}{XXVI}, if in the first we take $\delta = \delta_1$ and in the second $\delta = -\delta'_1$.

\setcounter{footnote}{0}\PaperStart{35}{§ XXXIV. The equilibrium shape of a spring: the plane elastica}
\SectionHead{XXXIV.}
Doubly periodic functions of the second kind with a simple pole, which we might call \textit{\Example{71}unipolar}, give, as we have seen, the solution Jacobi discovered for the problem of the rotation of a body about a fixed point when there are no accelerating forces. These same quantities present themselves in another important problem in mechanics: finding the equilibrium shape of a spring subject to arbitrary forces, a problem I will treat briefly. We know that Binet was the first to succeed in reducing to \Example{59}quadratures the expression for the \Example{17}coordinates of the elastica in the most general case, when the \Example{9}curve is of double curvature (\textit{Comptes rendus}, vol.~XVIII, p.~1115, and vol.~XIX, p.~1). His analysis and his results were at once greatly simplified by Wantzel\footnote{Wantzel, taken from Science by an untimely death in 1849, at the age of thirty-seven, has left excellent works, among them an extremely remarkable memoir on incommensurable numbers, published in the \textit{Journal de l'École Polytechnique} (vol.~XV, p.~151), and a note on integrating the equations of the elastic curve of double curvature (\textit{Comptes rendus}, vol.~XVIII, p.~1197).}, and I will follow the eminent geometer's approach, with the aim \Pg{91} of carrying the question through to the end and finding the coordinates of the curve explicitly as functions of the arc length. First, however, I think I should consider the particular case in which we suppose the elastica to be plane and in which, denoting the arc length by $s$, we have (Poisson's \textit{Mécanique}, vol.~I, p.~598)
\[
ds = \frac{2c^2 \: dx}{\sqrt{4c^4 - (2ax - x^2)^2}}, \qquad
dy = \frac{(2ax - x^2)\: dx}{\sqrt{4c^4 - (2ax - x^2)^2}}.
\]

Let us then set
\[
x   = a - \sqrt{2c^2 + a^2}\sqrt{1 - X^2}, \qquad
k^2 = \frac{1}{2} + \frac{a^2}{4c^2}.
\]
We readily find
\[
ds = \frac{ c \: dX }{ \sqrt{ (1 - X^2)(1 - k^2 X^2) } },
\]
so we can take $X = \sn \left( \frac{s-s_0}{c} \right)$, with $s_0$ an arbitrary constant. But it is better to set $X = \sn \left(\frac{s-s_0}{c} + K \right)$. We will thus arrive at expressions better suited to the important case considered by Poisson, in which $c$ is taken to be a line whose length is very large compared with $a$, $s$, and $x$. First, the formulas
\[
\cn(z+K) = -k' \frac{\sn z}{\dn z}, \qquad
k'^2 = \frac{1}{2} - \frac{a^2}{4c^2}\Sic{93}
\]
give for the abscissa
\[
x = a + \frac{ \sqrt{4c^4-a^4} }{2c}
  \frac{ \sn \left( \frac{s-s_0}{c} \right) }{ \dn \left( \frac{s-s_0}{c} \right) }.
\]

Next, the value of the ordinate, namely
\[
2c^2y = \int \left(2ax - x^2 \right) ds
      = \int \left[a^2 - (2c^2+a^2)\cn^2 \left( \dfrac{s-s_0}{c} + K \right) \right] ds,
\]
follows at once from the relation
\[
\int^z_0 k^2 \cn^2 (z+K)\, dz = k^2 z + D_z \log \Al(z)_3.
\]

Now these formulas lead to expansions of $x$ and $y$ in decreasing powers of $c$ as follows. For this I use the series
\[
\frac{\sn z}{\dn z} = z + \frac{k^2 - k'^2}{6}z^3 + \frac{1 - 16k^2 k'^2}{120}z^5 + \ldots,
\]
and I observe that, denoting by $F_n(k)$ the coefficient of $z^{2n+1}$, which is a \Pg{92} polynomial of degree $n$ in $k^2$, we have the following relation:
\[
F_n(k') = (-1)^n F_n(k).
\]
We readily deduce from this, for $n$ even, the expression
\[
F_n(k) = \alpha_0 + \alpha_1 (kk')^2 + \alpha_2 (kk')^4 + \ldots + \alpha_{\frac{1}{2}n} (kk')^n,
\]
and for $n$ odd,
\[
F_n(k) = (k^2 - k'^2) \left[ \beta_0 + \beta_1 (kk')^2 + \ldots + \beta_{\frac{n-1}{2}} (kk')^{n-1} \right].
\]
This being so, the formulas
\[
k^2 k'^2 = \frac{1}{4} - \frac{a^4}{16c^4} \quad \text{and} \quad
     k^2 - k'^2 = \frac{a^2}{2c^2}
\]
show that, when $z$ is replaced by $\frac{s-s_0}{c}$, the general term $F_n(k)z^{2n+1}$, which is of order $\frac{1}{c^{2n+1}}$, becomes of order $\frac{1}{c^{2n+3}}$ if $n$ is odd. We can therefore write, neglecting $\frac{1}{c^8}$ in the parentheses,
\[
x = a + \frac{\sqrt{4c^4 - a^4}}{2c^2}
  \left[s-s_0+\frac{a^2(s-s_0)^3}{12c^4}\Sic{94}
   - \frac{(s-s_0)^5}{40c^4}\Sic{95} \right].
\]
Finally, let us replace the factor $\frac{\sqrt{4c^4-a^4}}{2c^2}$ by $1 - \frac{a^4}{8c^4}$ and take $s_0 = a$. We then find, to the same order of approximation,
\[
x = s - \frac{s-a}{120c^4} \left[ 3 (s-a)^4 - 10a^2(s-a)^2 + 15a^4 \right].
\]
The expansion of $c^2 y$ then follows from the equation
\begin{multline*}
\int_0^z k^2 \cn^2(z+K) \,dz \\
  = \frac{k^2 k'^2}{3}z^3
    + \frac{k^2 k'^2(k^2-k'^2)}{3 \cntrdot 5}z^5
    + \frac{k^2 k'^2 (2 - 17k^2 k'^2)}{3 \cntrdot 5 \cntrdot 7} z^7
    + \ldots.
\end{multline*}
Putting $\frac{s-a}{c}$ in place of $z$ and fixing the constant introduced by integration so that $y = 0$ for $s = a$, we deduce, by an easy calculation,
\[
2 c^2 y = as^2 - s^3 + \frac{(s-a)^3}{420c^4}
\left[ 9(s-a)^4 - 14a^2(s-a)^2 + 140a^4 \right].
\]
The right-hand side of this expression for the ordinate is accurate up to terms of order $\frac{1}{c^8}$, like the value found for the abscissa.

\setcounter{footnote}{0}\PaperStart{36}{§ XXXV. The elastica of double curvature: explicit coordinates}
\SectionHead{XXXV.}
\leavevmode\Pg{93}The differential equations of the elastica, in the most general case, where the curve is of double curvature, can be reduced by a suitable choice of coordinates, as Wantzel observed, to the following form:
\begin{align*}
y'z'' - y''z' &= \alpha x' + \beta y, \\
z'x'' - z''x' &= \alpha y' - \beta x, \\
x'y'' - x''y' &= \alpha z' + \gamma,
\end{align*}
where $x'$, $y'$, $z'$, $x''$, $y''$, $z''$ denote the derivatives of $x$, $y$, $z$ with respect to the arc length $s$, and $\alpha$, $\beta$, $\gamma$ are constants, the first two of which are necessarily positive.

This being so, I will first observe that if we add the equations after multiplying them in order, first by $x'$, $y'$, $z'$, and then by $x''$, $y''$, $z''$, we get
\begin{align*}
\alpha(x'^2  + y'^2  + z'^2)  + \beta(x'y  - xy')  + \gamma z' &= 0, \\
\alpha(x'x'' + y'y'' + z'z'') + \beta(x''y - xy'') + \gamma z''&= 0.
\end{align*}
Now differentiating the first of these relations gives
\[
2\alpha(x'x'' + y'y'' + z'z'') + \beta(x''y - xy'') + \gamma z'' = 0.
\]
We therefore have
\[
x'x'' + y'y'' + z'z'' = 0,
\]
whence
\[
x'^2 + y'^2 + z'^2 = \textrm{const.},
\]
and we see that by taking the constant equal to one, we meet the condition that the arc length $s$ be the independent variable, as we have assumed.

This granted, after writing the preceding equations in the form
\[
\beta(xy' - x'y) = \gamma z' + \alpha, \qquad
\beta(xy''-x''y) = \gamma z'',
\]
I deduce from them
\[
\beta \left[ (xy'-x'y)z'' - (xy'' - x''y)z' \right] = \alpha z''.
\]
But the left-hand side, written as
\[
\beta \left[ (y'z'' - y''z')x + (z'x'' - z''x')y \right],
\]
reduces to
\[
\beta \left[ (\alpha x' + \beta y)x + (\alpha y' - \beta x)y \right] =
   \alpha \beta (xx' + yy'),
\]
\Pg{94} so that we have
\[
\beta(xx' + yy') = z'',
\]
and then, on integrating and denoting an arbitrary constant by $\delta$,
\[
\beta(x^2 + y^2) = 2(z' - \delta).
\]

Now let $z' = \zeta$; we will replace the system of equations to be integrated by the following:
\begin{align*}
\beta(x^2 + y^2) &= 2(\zeta - \delta), \\
\beta(xx' + yy') &= \zeta', \\
     x'^2 + y'^2 &= 1 - \zeta^2, \\
\beta(xy' - x'y) &= \gamma\zeta + \alpha.
\end{align*}
Now the identity
\[
(x^2 + y^2)(x'^2 + y'^2) = (xx' + yy')^2 + (xy' - x'y)^2
\]
first gives
\[
\zeta'^2 = 2\beta(\zeta - \delta)(1 - \zeta^2) - (\gamma\zeta + \alpha)^2,
\]
and we then readily find
\[
\frac{x' + iy'}{x + iy} = \frac{\zeta' + i(\gamma\zeta + \alpha)}
                               {2(\zeta - \delta)}.
\]
With these results we can deduce the expressions for the coordinates as functions of the arc length as follows.

Let $a$, $b$, $c$ be the roots of the equation
\[
2 \beta (\zeta - \delta)(1 - \zeta^2) - (\gamma\zeta + \alpha)^2 = 0,
\]
so that
\[
\zeta'^2 = -2\beta(\zeta - a)(\zeta - b)(\zeta - c).
\]
Let us also denote by $\zeta_0$ one of the values of $\zeta$, which, by the condition $x'^2 + y'^2 + \zeta^2 = 1$, we must take to lie between $+1$ and $-1$. Since the factor $\beta$ is positive, as we said, the polynomial $2\beta(\zeta-a)(\zeta-b)(\zeta-c)$ will be negative when we set $\zeta = \zeta_0$. But at $\zeta=+1$ and $\zeta=-1$ it takes the positive values $(\gamma + \alpha)^2$ and $(\gamma-\alpha)^2$. Consequently the roots $a$, $b$, $c$ are real, and if we take them in decreasing order, $a$ lies between $+1$ and $\zeta_0$, $b$ between $\zeta_0$ and $-1$, and $c$ between $-1$ and $-\infty$. Note also that, since we get a positive result for $\zeta = \delta\Sic{96}$, the constant $\delta$ must be greater than $a$ or lie between $b$ and $c$. But the relation $\beta(x^2 + y^2) = 2(\zeta-\delta)\Sic{97}$ shows that only the second assumption is \Pg{95} possible, since in the first $x^2+y^2$ would be negative. This granted, since the limits of $\zeta$ are $a$ and $b$, we set
\[
\zeta = a - (a - b) U^2.
\]
Let us also put
\[
k^2 = \frac{a-b}{a-c}, \qquad k'^2 = \frac{b-c}{a-c}.
\]
We then have
\[
(\zeta - a)(\zeta - b)(\zeta - c) = -(a - b)^2(a - c)U^2(1 - U^2)(1 - k^2U^2),
\]
and from the equation
\[
\zeta'^2 = -2\beta(\zeta - a)(\zeta - b)(\zeta - c)\Sic{98}
\]
we deduce
\[
U'^2 = \frac{(a - c)\beta}{2}(1 - U^2)(1 - k^2U^2).
\]

Let us therefore put $n = \sqrt{ \frac{(a-c)\beta}{2} }$. Then, denoting a constant by $s_0$, for $u = n(s - s_0)$ we have
\[
U = \sn u, \qquad
\zeta = a - (a - b)\sn^2 u,
\]
and consequently
\[
n(z - z_0) = \int^u_0 \zeta \,du = \left[ a - (a - c)\frac{J}{K} \right] u
  + (a - c) \frac{ \Theta'(u) }{ \Theta(u) },
\]
where $z_0$ is the arbitrary value of $z$ for $u = 0$.

To find the value of $x+iy$, consider the expression $\frac{\zeta' + i(\gamma\zeta + \alpha)}{2(\zeta - \delta)}$, which gives its logarithmic derivative. It is a doubly periodic function of the variable $u$ with poles, on the one hand, at $u = iK'$ and, on the other, at the roots of the equation $\zeta-\delta=0$. But of the two solutions $u=\pm \omega$ given by that equation, only one is actually a pole, as the relation $\zeta'^2 + (\gamma\zeta + \alpha)^2 = 2\beta(\zeta - \delta)(1 - \zeta^2)$ shows. From it we deduce
\[
\zeta' = \pm i(\gamma\delta + \alpha),
\]
on setting $\zeta = \delta$. It follows that if for $u = \omega$ we take the value $\zeta' = +i(\gamma\delta + \alpha)$, we will have $\zeta' = -i(\gamma\delta + \alpha)$ for $u=-\omega$, since the derivative changes sign with the variable. At the same time we see that the residue of the function at the pole $u = \omega$ is $+n$. The residue at the other pole $u = iK'$ is therefore $-n$, and by decomposition into simple elements we get
\[
\frac{ \zeta' + i(\gamma\zeta + \alpha) }
     { 2(\zeta - \delta) } =
  \frac{1}{n} \left[ \lambda - \frac{\Theta'(u)}{\Theta(u)}
                      + \frac{H'(u - \omega)}{H(u - \omega)} \right].
\]
\Pg{96} The constant $\lambda$ is determined by setting $u = 0$ or $\zeta=a$, which gives at once
\[
\lambda = \frac{in(a\gamma + \alpha)}{a - \delta}+\frac{H'(\omega)}{H(\omega)}.
\]
From the relation
\[
D_s\log(x+iy) = \tfrac{1}{n}D_u\log(x+iy)
  = \frac{1}{n}\left[\lambda-\frac{\Theta'(u)}{\Theta(u)}+\frac{H'(u-\omega)}{H(u-\omega)}\right]
\]
we deduce the expression sought, in terms of a doubly periodic function of the second kind:
\[
x+iy = (x_0+iy_0) \frac{\Theta(0)H(\omega-u)e^{\lambda u}}{\Theta(u)H(\omega)}.
\]
In this formula, $x_0$ and $y_0$ denote the values of $x$ and $y$ at $u = 0$. They are linked by the equation
\[
\beta(x_0^2+y_0^2)=2(a-\delta)
\]
and consequently contain only one undetermined quantity. Adding the constants $z_0$, $s_0$, and $\delta$, we therefore have four arbitrary quantities in the general expression for the coordinates of the elastica. As for $\delta$, we have seen that its value must remain between $b$ and $c$. It follows that $\sn^2 \omega$, determined by the formula $\sn^2\omega=\frac{a-\delta}{a-b}$, has limits 1 and $\frac{1}{k^2}$. We can therefore write $\omega=K+i\upsilon$, with $\upsilon$ real, and set
\[
x+iy = (x_0+iy_0)\frac{\Theta(0)H_1(i\upsilon-u)e^{\lambda u}}{\Theta(u)H_1(i\upsilon)}.
\]
Change $i$ to $-i$, which changes $\lambda$ to $-\lambda$, and we have
\[
x-iy = (x_0-iy_0)\frac{\Theta(0)H_1(i\upsilon+u)e^{-\lambda u}}{\Theta(u)H_1(i\upsilon)}.
\]
These relations, together with the one found earlier, namely
\[
n(z-z_0) = \left[a-(a-c)\frac{J}{K}\right]u + (a-c)\frac{\Theta'(u)}{\Theta(u)},
\]
give the complete solution of the proposed problem.

\setcounter{footnote}{0}\PaperStart{37}{§ XXXVI. Radii of curvature and torsion of the elastica}
\SectionHead{XXXVI.}
\leavevmode\Pg{97}The expressions for the radius of curvature $R$ and the radius of torsion $r$ are easy to calculate, without using the values of the coordinates, as an immediate consequence of the differential equations
\begin{align*}
  y'z'' - y''z' &= \alpha x' + \beta y,\\
  z'x'' - z''x' &= \alpha y' - \beta x,\\
  x'y'' - x''y' &= \alpha z' + \gamma.
\end{align*}

Indeed, after the reductions that suggest themselves, we find
\begin{align*}
  \frac{1}{R^2} &= (\alpha x' + \beta y)^2 +
                   (\alpha y' - \beta x)^2 +
                   (\alpha z' + \gamma)^2       \\
  &= 2\beta(\zeta - \delta) + \gamma^2 - \alpha^2 =
     2\beta \left[a - \delta - (a - b) \sn^2 u \right] + \gamma^2 - \alpha^2,
\end{align*}
then
\[
  \begin{vmatrix}
    x' & x'' & x''' \\
    y' & y'' & y''' \\
    z' & z'' & z'''
  \end{vmatrix}
  = \alpha\beta(\zeta-\delta)-\beta(\alpha\delta+\gamma)+\alpha(\gamma^2-\alpha^2),
\]
and consequently
\[
  \frac{1}{r} = \frac{\alpha\beta(\zeta-\delta)-\beta(\alpha\delta+\gamma)+\alpha(\gamma^2-\alpha^2)}
                {2\beta(\zeta-\delta)+\gamma^2-\alpha^2}.
\]
This expression for the radius of torsion naturally leads us to consider the particular case in which it becomes independent of $\zeta$ and has the constant value $r=\frac{2}{\alpha}$. The condition to be satisfied for this being
\[
  2\beta(\alpha\delta+\gamma)-\alpha(\gamma^2-\alpha^2)=0,
\]
I observe that on replacing the undetermined quantity $\zeta$ by $-\frac{\gamma}{\alpha}$ in the equality
\[
  2\beta(\zeta-\delta)(1-\zeta^2)-(\gamma\zeta+\alpha)^2 =
    -2\beta(\zeta-a)(\zeta-b)(\zeta-c),
\]
the result can be written as follows:
\[
  (\gamma^2-\alpha^2)\left[2\beta(\alpha\delta+\gamma)-\alpha(\gamma^2-\alpha^2)\right] =
    2\beta(\gamma+a\alpha)(\gamma+b\alpha)(\gamma+c\alpha).
\]
From this we see that one of the roots $a$, $b$, $c$ is then equal to $-\frac{\gamma}{\alpha}$. But our condition gives
\[
  \delta + \frac{\alpha^2-\gamma^2}{2\beta} = -\frac{\gamma}{\alpha},
\]
\Pg{98} so we must put
\[
\delta + \frac{\alpha^2-\gamma^2}{2\beta} = a, b \text{ or } c,
\]
and here is the remarkable consequence. We found a moment ago that
\[
\frac{1}{R^2}=2\beta\left[a-\delta-(a-b)\sn^2 u\right]+\gamma^2-\alpha^2,
\]
or rather
\[
\frac{1}{R^2}=2\beta\left(a-\delta-\frac{\alpha^2-\gamma^2}{2\beta}\right)
  - 2\beta(a-b)\sn^2 u.
\]
Now this expression shows that the first case, in which we suppose
\[
\delta + \frac{\alpha^2-\gamma^2}{2\beta} = a,
\]
must be rejected, since it leads to a negative value for $R^2$. But the other two can occur and give, in turn, using the value of the modulus $k^2=\frac{a-b}{a-c}$,
\begin{align*}
  \frac{1}{R^2} &= 2\beta(a-b)\cn^2u, \\
  \frac{1}{R^2} &= 2\beta(a-c)\dn^2u.
\end{align*}

The radius of curvature thus becomes, like the coordinates themselves, a single-valued function of the arc length, while the radius of torsion takes a constant value. These remarkable circumstances seem to me to call attention to the curve in which they appear, but it would take me too far to try to follow their consequences, and I return to my principal object with one last remark on how to form linear equations of any order whose integrals are unipolar doubly periodic functions of the second kind\footnote{We owe to Mr. de Saint-Venant an important work on large deflections of elastic rods, which the eminent geometer published in Mr. Liouville's \textit{Journal de Mathématiques} (vol.~IX, 1844) and to which I must refer the reader; I will also cite, on the same question, a memoir recently published by Mr. Adolph Steen under the title \textit{Der elastike Kurve, og dens anvendelse i böjningstheorien}. Copenhagen, 1879.}.

\setcounter{footnote}{0}\PaperStart{38}{§ XXXVII. Linear equations of order n analogous to Lamé's}
\SectionHead{XXXVII.}
\leavevmode\Pg{99}As in \S~\Go{\Here-31}{XXX} (p.~\Go{\Here-p-79}{79}), let
\[
f(u)=\frac{H'(0)\Theta(u+\omega)}{H(u)\Theta(\omega)}\,
  e^{\left[\lambda-\frac{\Theta'\omega}{\Theta\omega}\right]u};
\]
let $f_i(u)$ denote the function we get by replacing the quantities $\omega$, $\lambda$ by $\omega_i$, $\lambda_i$, and finally let $\mu_i$ and $\mu'_i$ denote its multipliers. If we put
\[
y = C_1 f_1(u)+C_2 f_2(u)+\ldots+C_n f_n(u),
\]
the linear differential equation of order $n$ that has this analytical expression as its integral takes the following form:
\[
\begin{vmatrix}
  y     & f_1(u)   & f_2(u)   & \ldots & f_n(u)   \\
  y'    & f'_1(u)  & f'_2(u)  & \ldots & f'_n(u)  \\
  \ldots & \ldots    & \ldots    & \ldots & \ldots    \\
  y^n   & f^n_1(u) & f^n_2(u) & \ldots & f^n_n(u)
\end{vmatrix} = 0.
\]

From this I observe that, when the determinant is written in the form
\[
\Phi_0(u)y^n+\Phi_1(u)y^{n-1}+\ldots+\Phi_n(u)y,
\]
the coefficients $\Phi_i(u)$ are functions of the second kind with multipliers $\mu_1\mu_2\ldots\mu_n$, $\mu'_1\mu'_2\ldots\mu'_n$, and have a pole at $u = 0$ of \Example{48}order of multiplicity $n + 1$, except for the first, $\Phi_0(u)$, for which the order of multiplicity is $n$. We see this immediately by subtracting the second column of the determinant from each column that follows it, since the differences $f_2(u)-f_1(u)$, $f_3(u)-f_1(u)$, \ldots, and their derivatives are no longer infinite at $u = 0$. We can therefore put, as I have shown elsewhere (\textit{Sur l'intégration de l'équation différentielle de Lamé}, in the \textit{Journal de M.~Borchardt}, vol.~LXXXIX, p.~10),
\[
\Phi_0(u)=\frac{G_0H(u-a_1)H(u-a_2)\ldots H(u-a_n)e^{g_0u}}{H^n(u)},
\]
where the quantities $G_0$, $g_0$, $a_i$ are constants, and then, similarly, for the following coefficients,
\[
\Phi_i(u)=\frac{G_iH(u-a^i_1)H(u-a^i_2)\ldots H(u-a^i_{n+1})e^{g_iu}}{H^{n+1}(u)}.
\]
It follows that if we decompose the quotients $\frac{\Phi_i(u)}{\Phi_0(u)}$, \Pg{100} which are doubly periodic functions of the first kind, into simple elements, we will have
\begin{multline*}
\frac{\Phi_i(u)}{\Phi_0(u)} = \text{const.} +
\frac{A_1 H'(u-a_1) }{ H(u-a_1) } \\ {}+
\frac{A_2 H'(u-a_2) }{ H(u-a_2) } + \ldots +
\frac{A_n H'(u-a_n) }{ H(u-a_n) } +
\frac{A_0 H'(u    ) }{ H(u    ) },
\end{multline*}
with the condition
\[
  A_0 = -(A_1 + A_2 + \ldots + A_n).
\]
This, then, generalizes the result found in \S~\Go{\Here-29}{XXVIII} (p.~\Go{\Here-p-76}{76}) for equations of the second order, and it is clear that we can also write
\[
\frac{\Phi_i(u)}{\Phi_0(u)}\Sic{100} = \text{const.} +
\frac{A_1 \sn a_1 }{\sn u \sn(u-a_1) } +
\frac{A_2 \sn a_2 }{\sn u \sn(u-a_2) } + \ldots +
\frac{A_n \sn a_n }{\sn u \sn(u-a_n) }.
\]

Determining the constants $A_1$, $A_2$, \ldots, that enter these expressions for the coefficients of the linear equation, by requiring the solutions to be single-valued functions, is a difficult and important question, which I have not taken up beyond the simplest case, $n = 2$; I will confine myself to giving the general analytical form of these coefficients and noting that, since each of the functions $f_i(u)$ contains two arbitrary quantities, the differential equation contains $2n$ in all. My remarks have a different object, as we will see. I have fixed on this circumstance about Lamé's equation, $y'' = (2k^2 \sn^2 u + h)y$, that it contains no apparently singular point; this seemed to me to indicate a special type to be distinguished and characterized, so that we may have its analogues, if I may say so, for any order whatever. Let us therefore introduce the condition $\Phi_0(u)=\textrm{const.}$ to make the apparently singular points $u=a_1, a_2, \ldots, a_n$ disappear, and to this end impose the $n + 1$ conditions
\[
  a_1=0, \quad a_2=0, \quad \ldots, \quad a_n=0, \quad g_0=0.
\]

I will observe, first, that in this particular type of equation the number of arbitrary quantities is reduced to $2n-(n+1)$, that is, to $n-1$. Next I note that, since the functions $\Phi_i(u)$ all have the same multipliers, those multipliers must equal one, because one of the functions, $\Phi_0(u)$, is a constant. In other words, they become doubly periodic functions of the first kind with a single pole at $u=0$ whose order of multiplicity is at most $n+1$. We consequently have the expression
\[
  \Phi_i(u) = a + b\, \frac{1}{\sn^2 u} + c\, D_u \frac{1}{\sn^2 u}
    + \ldots + h\, D^{n-1}_u \frac{1}{\sn^2 u},
\]
which the following consideration will let us simplify still further.

\leavevmode\Pg{101}And first, it follows from the determinant expressions for $\Phi_0(u)$ and $\Phi_1(u)$ that, in general,
\[
\Phi_1(u) = -D_u\Phi_0(u).
\]
The condition $\Phi_0(u) = \textrm{const.}$ therefore gives
\[
\Phi_1(u) = 0,
\]
and we see that the equation of order $n$ analogous to Lamé's equation has the form
\[
y^n + \Phi_2(u)y^{n-2} + \ldots + \Phi_n(u)y = 0.
\]

I will now take another step by applying one of the beautiful theorems given by Mr.~Fuchs, namely, that the actual singular point $u = 0$ must, in the coefficient $\Phi_i(u)$, be a pole whose order of multiplicity does not exceed $i$ if the integral of the differential equation is to be a single-valued function of the variable. Consequently, on replacing $u$ by $u + iK'$ to come as close as possible to Lamé's equation, we have the following expressions for the coefficients:
\begin{align*}
  \Phi_2(u) &= \alpha_0 + \alpha_1 \sn^2 u, \\
  \Phi_3(u) &= \beta_0 + \beta_1 \sn^2 u + \beta_2 D_u \sn^2 u, \\
  \Phi_4(u) &= \gamma_0 + \gamma_1 \sn^2 u + \gamma_2 D_u \sn^2 u +
    \gamma_3 D^2_u \sn^2 u,\\
\dotfillalign.
\end{align*}

Finding the constants $\alpha_0$, $\alpha_1$, \ldots, in such a way as to meet in full the condition that the integral be a single-valued function is, as we see, a question of great interest. It has been the subject of research by a young geometer of the most distinguished talent, Mr.~Mittag-Leffler, a professor at the University of Helsingfors, and I will set out the results he obtained.

\setcounter{footnote}{0}\PaperStart{39}{§ XXXVIII. Equations of the third and fourth order (Picard, Mittag-Leffler)}
\SectionHead{XXXVIII.}
Let us first consider the equations of the third order, which we know must contain two arbitrary constants. They present two distinct types, and one of them, discovered earlier by Mr.~Picard, gave the first and memorable example of integrating by means of elliptic functions a differential equation of order higher than the \Pg{102} second\footnote{\textit{Sur une classe d'équations différentielles} (\textit{Comptes rendus}, vol.~XC, p.~128).}. This is the equation
\[
y''' + \left(\alpha - 6 k^2 \sn^2 u \right) y' + \beta y = 0,
\]
which we satisfy as follows.

Let
\[
y = \frac{H(u + \omega)}{\Theta(u)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u},
\]
and put, as in \S~\Go{\Here-6}{V} (p.~\Go{\Here-p-13}{13}),
\begin{alignat*}{2}
&\Omega   &&= k^2 \sn^2 \omega - \dfrac{1 + k^2}{3},  \\
&\Omega_1 &&= k^2 \sn \omega \cn \omega \dn \omega, \\
&\Omega_2 &&= k^4 \sn^4 \omega\Sic{101} - \frac{2(k^2 + k^4)}{3} \sn^2 \omega - \frac{ 7 - 22k^2 + 7k^4 }{45}, \\
\dotfillalignat,
\end{alignat*}
so that for $u = iK' + \varepsilon$ we have
\[
y = Ce^{\lambda \varepsilon} \left( \frac{1}{\varepsilon}
    - \frac{1}{2} \Omega   \varepsilon
    - \frac{1}{3} \Omega_1 \varepsilon^2
    - \frac{1}{8} \Omega_2 \varepsilon^3 - \ldots \right),
\]
where $C$ denotes a constant factor. The quantities $\omega$ and $\lambda$ are determined by the relations
\begin{align*}
3(\lambda^2 - \Omega) + \alpha - 2(1 + k^2)     &= 0,  \\
2\lambda^3 - 6\lambda\Omega - 4\Omega_1 - \beta &= 0,
\end{align*}
and Mr.~Picard has proved that these admit three pairs of values, giving three particular integrals and consequently the complete integral of the equation under consideration.

The second type, which must be added to the preceding one to give all the third-order equations analogous to Lamé's equation, is
\[
y''' + (\alpha - 3k^2 \sn^2 u)y' +
  (\beta + \gamma k^2 \sn^2 u - 3k^2 \sn u \cn u \dn u) y = 0,
\]
with the condition
\[
3(\alpha - 1 - k^2) + \gamma^2 = 0.
\]
It has this very remarkable feature: the constant $\lambda$ has the same value in all three particular integrals, namely $\lambda = -\frac{\gamma}{3}$. \Pg{103} This being so, we find $\omega$ from the relation
\[
2\lambda^3-\lambda(3\Omega-1-k^2)-\Omega_1-\beta = 0.
\]

Passing now to the fourth order, we get four equations, A, B, C, D, with three arbitrary constants, and for each of them the constants $\omega$ and $\lambda$ are determined as I will indicate.

\begin{gather*}
\text{A.} \\
y^{\textsc{IV}} + (\alpha-12k^2 \sn^2 u)y'' + \beta y' + (\gamma+\delta k^2\sn^2 u)y = 0,
\end{gather*}
with the condition
\[
2\alpha - 8(1+k^2)+\delta = 0.
\]
The relations between $\omega$ and $\lambda$ are
\begin{gather*}
4\lambda^3-\lambda(12\Omega+\delta)-8\Omega_1+\beta = 0, \\
\begin{split}
18\lambda^4-3\lambda^2(36\Omega + \delta\Sic{102})-144\lambda\Omega_1-54\Omega_2+3\delta\Omega\Sic{103} \\
{}-6\gamma-2\delta(1+k^2)+16(1-k^2+k^4) &= 0.
\end{split}
\end{gather*}

\begin{gather*}
\text{B.} \\
\begin{split}
y^{\textsc{IV}}+(\alpha-8 k^2 \sn^2 u)y''
   &+ (\beta  + \gamma      k^2 \sn^2 u - 8      k^2 \sn u \cn u \dn u)y'  \\
   &+ (\delta + \varepsilon k^2 \sn^2 u - \gamma k^2 \sn u \cn u \dn u)y  = 0,
\end{split}
\end{gather*}
under the conditions
\[
4\varepsilon=\gamma^2, \qquad \gamma^3+8\gamma(\alpha-2-2k^2)+16\beta = 0.
\]
We then have
\begin{gather*}
48(\lambda^2-\Omega)+12\lambda\gamma+24\alpha+3\gamma^2-64(1+k^2)=0, \\
\begin{split}
120\lambda^4 - 720\lambda^2\Omega - 960\lambda\Omega_1 - 360\Omega_2
       - 60(\lambda^3 - 3\lambda\Omega - 2\Omega_1) \gamma \\
  {} -15(\lambda^2-\Omega)\gamma^2-120\delta-10(1+k^2)\gamma^2+64(1-k^2+k^4)&=0.
\end{split}
\end{gather*}

\begin{gather*}
\text{C.} \\
y^{\textsc{IV}} + (\alpha-6k^2 \sn^2 u) y''+(\beta-12 k^2 \sn u \cn u \dn u)y'+(\gamma+\delta k^2 \sn^2 u)y = 0,
\end{gather*}
with the relation
\[
12\gamma-\delta^2-2\delta [ \alpha-4(1+k^2) ] = 0.
\]
The equations in $\omega$ and $\lambda$ are
\begin{align*}
6(\lambda^2-\Omega) + 2\alpha + \delta - 4(1+k^2)        &=0, \\
2\lambda^3 - \lambda(6\Omega-\delta\Sic{104}) - 4\Omega_1 - \beta &=0.
\end{align*}

\Pg{104}
\begin{gather*}
\text{D.} \\
\begin{split}
  y^{\textsc{IV}} + (\alpha - 4k^2 \sn^2 u)y'' +
    (\beta + \gamma k^2 \sn^2 u - 8k^2 \sn u \cn u \dn u) y' &\\
{} + (\delta + \varepsilon k^2 \sn^2 u - 8k^4 \sn ^4 u +
    \gamma k^2 \sn u \cn u \dn u) y &= 0.
\end{split}
\end{gather*}
The constants satisfy the two conditions
\begin{align*}
8\alpha - 32(1 + k^2) + 4\varepsilon + \gamma ^2 &= 0, \\
4\beta + \gamma \left[ \varepsilon - 4(1 + k^2 ) \right] &= 0.
\end{align*}

This last case gives a second example of the remarkable circumstance that arose in one of the third-order equations: the quantity $\lambda$ has the same value in all the particular integrals, namely $\lambda = -\frac{\gamma}{4}$. The equation in $\omega$ is then
\begin{align*}
  90\lambda^4 - 15(\lambda^2 - \Omega) \left[3\varepsilon - 16(1+k^2)\Sic{105} \right]
    -360\lambda^2\Omega - 360\lambda\Omega_1 &\\
{} -90\Omega_2 - 90\delta - 30\varepsilon(1+k^2) +
    16(11 + 4k^2 + 11k^4) &= 0.
\end{align*}

\setcounter{footnote}{0}\PaperStart{40}{§ XXXIX. Lamé's equation for n=2}
\SectionHead{XXXIX.}
The investigations whose first results I have just briefly stated have been extended by Mr.~Mittag-Leffler to linear equations of any order, in a work that will appear shortly. It will thus be established that the theory of elliptic functions leads to the first general types for which the solution is known in explicit form, after the type of equations with constant coefficients. Having been the origin and starting point of these investigations, Lamé's equation
\[
D_x^2 y = \left[ n(n+1)k^2 \sn^2 x + h \right]y,
\]
has all the more claim on our attention, and I return to it to take up a second case, that of $n=2$, with the aim of applying it to the theory of the pendulum. I will treat this case by a special method, which I will set out before coming to the general case in which the number $n$ is arbitrary, so as to bring together several points of view from which the same question can be treated. For this purpose, let us take up again the equation considered in \S~\Go{\Here-31}{XXX} (p.~\Go{\Here-p-79}{79}), for which we found the complete solution, namely:
\begin{align*}
  D_u^2 y &- \left[ \frac{\sn a}{\sn u \sn(u-a)} +
         \frac{\sn b}{\sn u \sn(u-b)} \right] D_u y \\
    &+ \left[ \frac{A\sn a}{\sn u \sn(u-a)} +
         \frac{B\sn b}{\sn u \sn(u-b)} +
         \frac{1}{\sn^2(a-b)} - C^2 \right] y = 0.
\end{align*}

\leavevmode\Pg{105}Let $u = x + iK'$, and change $a$ and $b$ to $a + iK'$ and $b + iK'$ as well, so that the constants $A$ and $B$ become
\begin{align*}
A &= \frac{\sn a}{\sn b \sn(a - b)} + C, \\
B &= \frac{\sn b}{\sn a \sn(b - a)} - C.
\end{align*}
The equation will take the following form:
\[
\begin{split}
D^2_x y &- \left[ \frac{  \sn x}{\sn a \sn(x-a)}
                 + \frac{  \sn x}{\sn b \sn(x-b)} \right] D_x y \\
        &+ \left[ \frac{A \sn x}{\sn a \sn(x-a)}
                 + \frac{B \sn x}{\sn b \sn(x-b)}
                 + \frac{1}{\sn^2 (a-b)} - C^2 \right] y = 0,
\end{split}
\]
and will have as a solution the function of the second kind
\[
y = \frac{H(x + \omega)}{\Theta(x)}\,
  e^{ \left[\lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x},
\]
where the quantities $\omega$ and $\lambda$ are now determined by the conditions
\begin{align*}
\lambda - C &= \frac{\sn a}{\sn b \sn(a-b)}
  - \frac{\cn a \dn a}{\sn a} + \frac{\sn \omega}{\sn a \sn (a+\omega)}, \\
\lambda + C &= \frac{\sn b}{\sn a \sn(b-a)}
  - \frac{\cn b \dn b}{\sn b} + \frac{\sn \omega}{\sn b \sn (b+\omega)}.
\end{align*}

This granted, let us consider the case where $b =-a$; on clearing the denominator $\sn^2 x - \sn^2 a$, we easily find the equation
\begin{multline*}
(\sn^2 x - \sn^2 a) D^2_x y - 2\sn x \cn x \dn x\, D_x y \\
   + \left[ \frac{2A \cn a \dn a}{\sn a} \sn^2 x
           + \left( \frac{1}{\sn^2 2a} - C^2 \right) (\sn^2 x - \sn^2 a)
   \right] y = 0.
\end{multline*}

Let us specialize still further and, noting that
\[
A = -\frac{1}{\sn 2a} + C,
\]
make the term in $\sn^2 x$ in the coefficient of $y$ disappear by putting
\[
\frac{2 \cn a \dn a}{\sn a} = \frac{1}{\sn 2a} + C.
\]
With this coefficient reduced to a constant, the preceding equation becomes
\begin{multline*}
(\sn^2 x - \sn^2 a) D^2_x y - 2 \sn x \cn x \dn x\, D_x y \\
  + 2\left[3 k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1 \right] y = 0.
\end{multline*}

\leavevmode\Pg{106}Let us therefore put, for the moment,
\[
\Phi(x) = \sn^2 x - \sn^2 a;
\]
we see that we can write the equation as
\[
\Phi(x) D^2_x y - \Phi'(x) D_x y + \Phi''(a) y = 0,
\]
whence by differentiation we infer
\[
\Phi(x) D^3_x y - \left[ \Phi''(x) - \Phi''(a) \right] D_x y = 0.
\]

This remarkable result gives, on replacing $D_x y$ by $z$,
\[
D^2_x z = \left[ \frac{ \Phi''(x) - \Phi''(a) }{ \Phi(x) } \right] z
  = \left( 6k^2 \sn^2 x + 6k^2 \sn^2 a - 4 - 4k^2\right) z \colon:
\]
this is precisely Lamé's equation in the case $n = 2$, the constant that appears in it being $h = 6k^2 \sn^2 a - 4 - 4k^2$. To reach our goal, then, we have only to form the integral of the equation in $y$, that is, to determine the quantities $\omega$ and $\lambda$ from the equations recalled above. For this purpose, let us introduce the conditions
\[
b = -a,\qquad
C = \frac{2 \cn a \dn a}{\sn a} - \frac{1}{\sn 2a};
\]
by subtracting and adding the equations in turn, we find
\begin{align*}
\frac{\sn^2 \omega}{\sn^2 a- \sn^2 \omega} &= \frac{\sn^2 a \left(2k^2 \sn^2 a - 1 - k^2 \right)}{\cn^2 a \dn^2 a}, \\
\lambda &= \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}.
\end{align*}
From this we first infer the following expressions for $\omega$:
\begin{align*}
\sn^2 \omega &=\phantom{-}\frac{\sn^4 a \left(2k^2 \sn^2 a - 1 - k^2 \right)}{
    3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1}, \\
\cn^2 \omega &= -         \frac{\cn^4 a \left(2k^2 \sn^2 a - 1\right)}{
    3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1}, \\
\dn^2 \omega &= -         \frac{\dn^4 a \left(2\sn^2 a - 1\right)}{
    3 k^2 \sn^4 a - 2(1+k^2)\sn^2 a + 1}.
\end{align*}
We then have
\[
\lambda^2 = \frac{\sn^2 \omega \cn^2 \omega \dn^2 \omega}{ (\sn^2 a - \sn^2 \omega)^2 }
   = \frac{ (2 k^2 \sn^2 a - 1 - k^2)(2 k^2 \sn^2 a - 1)(2 \sn^2 a - 1) }
          { 3k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1},
\]
and we see that the constants $\sn^2 \omega$ and $\lambda^2$ are rational functions of $\sn^2 a$ or of $h$. We note at the same time that since $\sn \omega$, and consequently $\omega$, has two values equal in magnitude and opposite in sign, \Pg{107} the sign of $\lambda$ is given by that of $\omega$, by virtue of the relation $\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}$. There is therefore no ambiguity in the formula
\[
y = C \frac{H(x + \omega)}{\Theta(x)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }
  + C'\frac{H(x - \omega)}{\Theta(x)}
    e^{-\left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x },
\]
and we infer, for the integral of Lamé's equation
\[
D^2_x y = \left(6k^2 \sn^2 x + 6k^2 \sn^2 a - 4 - 4k^2 \right) y,
\]
the expression
\[
y = C D_x \frac{H(x+\omega)}{\Theta(x)}
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x } +
    C'D_x \frac{H(x-\omega)}{\Theta(x)}
    e^{-\left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }.
\]
Here are the remarks it calls for.

\setcounter{footnote}{0}\PaperStart{41}{§ XL. The cases in which λ is zero or infinite, for n=2}
\SectionHead{XL.}
We will suppose that the quantity $\lambda$ is zero or infinite, and see what happens then to the solution of the differential equation.

First, we see from the expression for $\lambda^2$ that the first case occurs when we impose the conditions
\begin{align*}
2 k^2 \sn^2 a - 1 - k^2 &= 0, \\
      2 k^2 \sn^2 a - 1 &= 0, \\
          2 \sn^2 a - 1 &= 0,
\end{align*}
which give in turn $\sn \omega = 0$, $\cn \omega = 0$, $\dn \omega = 0$. The resulting values of $\omega$, namely $\omega = 0$, $\omega = K$, $\omega = K + iK'$, lead to the solutions considered by Lamé, which are doubly periodic functions of the variable with the characteristic periodicity of $\sn x$, $\cn x$, $\dn x$. Indeed, for $\omega = 0$ and $\omega = K$ we have $y = D_x \sn x$, $y = D_x \cn x$. We need only use the relations
\begin{align*}
H(x + K + iK') &= \Theta_1(x) e^{ -\frac{i\pi}{4K}(2x + iK') }, \\
\frac{ \Theta'(K + iK') }{ \Theta(K + iK') } &= - \frac{i\pi}{2K},
\end{align*}
to infer from the value $\omega = K + iK'$ the expression $y = D_x \dn x$.

\leavevmode\Pg{108}Suppose now that $\lambda$ is infinite, and for this purpose put
\[
3 k^2 \sn^4 a - 2(1 + k^2) \sn^2 a + 1 = 0;
\]
denoting a solution of this equation by $a = \alpha$, I will put $a = \alpha + \eta$, $\omega = iK' + \varepsilon$, where the quantities $\eta$ and $\varepsilon$ are infinitesimal. From the relation
\[
\sn^2 \omega = \frac{ \sn^4 a \left(2k^2 \sn^2 a - 1 - k^2 \right) }{
  3 k^2 \sn^4 a - 2(1+k^2) \sn^2 a + 1},
\]
we see first that, on expanding in series, we will have
\[
\varepsilon^2 = p\eta + q\eta^2 + \ldots,
\]
where $p$ and $q$ are constants. This being so, we will also expand $\lambda$ in increasing powers of $\varepsilon$, using the expression
\[
\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega}
  = \frac{\cn \varepsilon \dn \varepsilon}{\sn \varepsilon}\,
    \frac{1}{1 - k^2 \sn^2 (\alpha + \eta) \sn^2 \varepsilon}.
\]

Now, since
\begin{align*}
\frac{\cn \varepsilon \dn \varepsilon}{\sn \varepsilon}
  &= \frac{1}{\varepsilon} - \frac{1+k^2}{3}\varepsilon + \ldots,\\
\frac{1}{1 - k^2 \sn^2 (\alpha + \eta) \sn^2 \varepsilon}
  &= 1 + k^2 \sn^2 \alpha \cntrdot \varepsilon^2 + \ldots,
\end{align*}
we infer
\[
\lambda = \frac{1}{\varepsilon} +
    \left( k^2 \sn^2 \alpha - \frac{1+k^2}{3} \right)\Sic{106} \varepsilon + \ldots.
\]

Let us now use the equation
\[
\frac{\Theta'(iK' + \varepsilon)}{\Theta (iK' + \varepsilon)}
  = \frac{H'(\varepsilon)}{H (\varepsilon)} - \frac{i\pi}{2K}
  = \frac{1}{\varepsilon} - \frac{i\pi}{2K}
    + \left( \frac{J}{K} - \frac{1+k^2}{3} \right) \varepsilon + \ldots;
\]
we get the following expression, which is finite at $\varepsilon = 0$, namely
\[
\lambda - \frac{\Theta'(iK' + \varepsilon)}{\Theta(iK' + \varepsilon)}
  = \frac{i\pi}{2K} + \left( k^2 \sn^2 \alpha - \frac{J}{K} \right) \varepsilon + \ldots.
\]

Finally, I replace the quantity $H(x + iK' + \varepsilon)\Sic{107}$ in the solution of the differential equation by
\[
i\Theta(x + \varepsilon) e^{ -\frac{i\pi}{4K} (2x + 2\varepsilon + iK')};
\]
this gives
\[
\frac{H(x + \omega)}{\Theta(x)} \,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x }
= ie^{ \frac{\pi K'}{4K} } \,\frac{\Theta(x + \varepsilon)\,
  e^{g\varepsilon} }{\Theta(x)},
\]
\Pg{109} where, for brevity, we put
\[
g = -\frac{i\pi}{2K} + \left( k^2 \sn^2 \alpha - \frac{J}{K} \right) x.
\]

Now, on expanding in powers of $\varepsilon$, we get, if we keep only the first two terms,
\[
\frac{\Theta(x + \varepsilon) e^{g\varepsilon}}{\Theta(x)}
   = 1 + \left[ \frac{\Theta'(x)}{\Theta(x)} + g \right] \varepsilon\,;
\]
it will therefore suffice to replace the arbitrary constant $C$ by $\frac{C}{\varepsilon}$ to get the desired limit when we set $\varepsilon = 0$. We thus find
\[
\frac{1}{\varepsilon} D_x \left[ \frac{\Theta(x+\varepsilon) e^{g\varepsilon}}{\Theta(x)} \right]
   = D_x \left[ \frac{\Theta'(x)}{\Theta(x)} + g \right]
   = k^2 (\sn^2 \alpha - \sn^2 x),
\]
where the constant $\sn^2 \alpha$ is determined by the equation
\[
3 k^2 \sn^4 \alpha - 2(1+k^2) \sn^2 \alpha + 1 = 0.
\]

These two solutions of the differential equation, together with those obtained earlier, complete the set of Lamé's five solutions, which are doubly periodic functions, the last two having, as we see, the periodicity of $\sn^2 x$.

\setcounter{footnote}{0}\PaperStart{42}{§ XLI. The spherical pendulum: reduction to Lamé's equation for n=2}
\SectionHead{XLI.}
The theory of the conical pendulum, or of the motion of a \Example{54}heavy particle on a sphere, leads to an immediate application of the equation we have just been considering. Mr.~Tissot was the first to treat this important question, by an analysis like Jacobi's in the problem of rotation, and to give the coordinates of the moving particle explicitly as functions of time (\textit{Thèse de Mécanique}, \textit{Journal de M.~Liouville}, vol.~XVII, p.~88). By taking a different course, we find another analytical form of the solution, a form I indicated without proof in a letter to Mr. H.~Gyldén published in the \textit{Journal de Borchardt}, vol.~85, p.~246. Here is how these results are established.

Let $x$, $y$, $z$ be the rectangular coordinates of a heavy particle constrained to remain on a sphere of unit radius. The equations of motion, \Pg{110} if we denote gravity by $g$ and the accelerating force by $N$, will be\footnote{\textit{Traité de Mécanique} by Poisson, vol.~I, p.~386.}
\begin{align*}
\frac{d^2x}{dt^2} + Nx &= 0,\\
\frac{d^2y}{dt^2} + Ny &= 0,\\
\frac{d^2z}{dt^2} + Nz &= g,
\end{align*}
\[
x^2 + y^2 + z^2 = 1.
\]
First, as we know, they give, with $c$ and $l$ denoting constants,
\begin{gather*}
\left( \frac{dx}{dt} \right)^2 +
\left( \frac{dy}{dt} \right)^2 +
\left( \frac{dz}{dt} \right)^2 = 2g(z + c), \\
y \frac{dx}{dt} - x \frac{dy}{dt} = l.
\end{gather*}
This being so, I use the following combination:
\[
(x + iy) \left( \frac{dx}{dt} - i\frac{dy}{dt} \right)
   = x\frac{dx}{dt} + y\frac{dy}{dt} + i\left( y\frac{dx}{dt} - x\frac{dy}{dt}\right)
   = -z \frac{dz}{dt} + il,
\]
and I note that the square of the modulus of the left-hand side,
\[
(x^2 + y^2) \left[ \left( \frac{dx}{dt} \right)^2
                  + \left( \frac{dy}{dt} \right)^2 \right],
\]
can be expressed as
\[
(1 - z^2) \left[ 2g(z+c) - \left( \frac{dz}{dt} \right)^2 \right],
\]
so that by equating it to the square of the modulus of the right-hand side, we get
\[
(1-z^2) \left[ 2g (z+c) - \left( \frac{dz}{dt} \right)^2 \right]
  = z^2 \left( \frac{dz}{dt} \right)^2 + l^2,
\]
or else
\[
\left( \frac{dz}{dt} \right)^2 = 2g(z+c)(1-z^2) - l^2.
\]
Once the variable $z$ is determined by this relation, a first way to find the other two coordinates is to divide the equations side by \Pg{111} side:
\begin{gather*}
(x + iy)\left( \frac{dx}{dt} - i\frac{dy}{dt} \right)
= -z \frac{dz}{dt} + il,  \\
x^2 + y^2 = 1 - z^2.
\end{gather*}

In this way we readily find the expressions that lead to Mr. Tissot's results, namely
\[
x - iy = e^{\textstyle-\int \frac{z \,dz - il \,dt}{1 - z^2}},
\]
and then, on changing $i$ to $-i$,
\[
x + iy = e^{\textstyle-\int \frac{z \,dz + il \,dt}{1 - z^2}}.
\]
But I will proceed differently. From the differential equations, by multiplying them by $x$, $y$, $z$ and adding them, I first infer
\[
x\frac{d^2x}{dt^2} + y\frac{d^2y}{dt^2} + z\frac{d^2z}{dt^2} + N = gz,
\]
and then, from the equation of the sphere differentiated twice,
\[
x\frac{d^2x}{dt^2} + y\frac{d^2y}{dt^2} + z\frac{d^2z}{dt^2}
  = -\left( \frac{dx}{dt} \right)^2
    -\left( \frac{dy}{dt} \right)^2
    -\left( \frac{dz}{dt} \right)^2
  = -2g(z+c).
\]
We therefore have
\[
N = g(3z+2c),
\]
and consequently
\[
\frac{d^2(x+iy)}{dt^2} = -g(3z+2c)(x+iy);
\]
now this leads to Lamé's equation in the case $n = 2$, as we will see.

Let us find the expression for $z$. For this purpose, put
\[
2g(z+c)(1-z^2) - l^2 = -2g(z-\alpha)(z-\beta)(z-\gamma),
\]
which gives the following relations:
\begin{align*}
\alpha + \beta + \gamma &= -c, \\
\alpha\beta + \beta\gamma + \gamma\alpha &= -1, \\
\alpha\beta\gamma\Sic{109} &= c - \frac{l^2}{2g}.
\end{align*}

As we know, the roots $\alpha$, $\beta$, $\gamma$ are necessarily real, and when we \Pg{112} arrange them in decreasing order, $\alpha$ will be positive, $\beta$ positive or negative, both less than one in absolute value, while $\gamma$ will be negative and greater than one in absolute value. Let us therefore put
\begin{align*}
k^2 &= \frac{\alpha - \beta}{\alpha - \gamma}, \\
  u &= n(t - t_0), \\
  n &= \sqrt{ \frac{ g(\alpha - \gamma) }{2} };
\end{align*}
we will have
\[
z = \alpha - (\alpha - \beta) \sn^2 (u, k),
\]
where $t_0$ is a constant and the coefficient $n$ is taken positive. Let us now introduce the variable $u$ into the equation of the second order. It becomes
\[
D_u^2(x+iy) = \frac{g}{n^2} \left[3(\alpha - \beta)\sn^2 u - 3\alpha - 2c\Sic{110} \right](x + iy)
\]
and, on simplifying,
\[
D_u^2(x+iy) = \left( 6k^2\sn^2 u - 2\frac{\alpha - 2\beta - 2\gamma}{\alpha - \gamma} \right) (x+iy).
\]

This, then, is Lamé's equation, for which we gave the complete solution in terms of two doubly periodic functions of the second kind with \Example{47}reciprocal multipliers. Now only one of these functions is to appear in the expression for $x+iy$, as the formula we found a moment ago shows:
\[
x + iy = e^{\textstyle -\int \frac{z \,dz + il \,dt}{1 - z^2\Sic{111}}};
\]
consequently, we can write at once
\[
x + iy = CD_u \frac{H(u+\omega)}{\Theta(u)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u},
\]
or, in another form, by changing the arbitrary constant,
\[
x + iy = AD_u \frac{H'(0) H(u + \omega)}{\Theta(\omega)\Theta(u)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u}.
\]
We must now determine this constant, as well as the quantities $\omega$ and $\lambda$.

\setcounter{footnote}{0}\PaperStart{43}{§ XLII. Determination of the constants for the pendulum}
\SectionHead{XLII.}
\leavevmode\Pg{113}If we impose the condition
\[
6k^2 \sn^2 a - 4 - 4k^2 = -2 \frac{\alpha - 2\beta - 2\gamma}{\alpha - \gamma},
\]
and use the expression for the modulus $k^2 = \frac{\alpha-\beta}{\alpha-\gamma}$, we first find
\[
\sn^2 a = \frac{\alpha}{\alpha-\beta}.
\]
Then, after a few easy simplifications in which we use the relation
\[
\alpha\beta + \beta\gamma + \gamma\alpha = -1,
\]
we get the following formulas:
\begin{align*}
\sn^2 \omega &= -\frac{\alpha^2 (\beta  + \gamma)}
                      {\alpha - \beta}, \\
\cn^2 \omega &= +\frac{\beta^2  (\alpha + \gamma)}
                      {\alpha - \beta}, \\
\dn^2 \omega &= +\frac{\gamma^2 (\alpha + \beta)}
                      {\alpha - \gamma},\\
\lambda^2 &= -\frac{(\alpha + \beta)(\beta + \gamma)(\gamma + \alpha)}
                   {\alpha - \gamma}.
\end{align*}

This being so, we note first that the bounds on the quantities $\alpha$, $\beta$, $\gamma$ give positive values for $\sn^2 \omega$ and $\dn^2 \omega$, while $\cn^2 \omega$ is negative. It follows that $\sn^2 \omega$ is greater than one and less than $\frac{1}{k^2}$, so that we must suppose
\[
\omega = \pm K + i\upsilon,
\]
where $\upsilon$ is real and given by the following expressions:
\begin{align*}
\sn^2(\upsilon, k')
&= \frac{\beta^2 (\gamma^2 - \alpha^2)}{\alpha^2(\gamma^2 - \beta^2)}, \\
\cn^2(\upsilon, k')
&= \frac{\gamma^2(\beta^2  - \alpha^2)}{\alpha^2(\beta^2 - \gamma^2)}, \\
\dn^2(\upsilon, k')
&= \frac{\beta - \alpha}{\alpha^2(\beta + \gamma)}.
\end{align*}

\leavevmode\Pg{114}I then note that since $n^2 = \frac{g(\alpha - \gamma)}{2}$, we can write the value of $\lambda^2$ as follows:
\[
\lambda^2 = -\frac{g(\alpha + \beta)(\beta + \gamma)(\gamma + \alpha)}{2n^2},
\]
whence we easily infer
\[
\lambda^2 = -\frac{l^2}{4n^2}.
\]
The constants $\omega$ and $\lambda$ are thus determined, but only up to sign, and two more relations are needed to remove all ambiguity. The first comes from the condition already given for the general solution of Lamé's equation, namely
\[
\lambda = \frac{\sn \omega \cn \omega \dn \omega}{\sn^2 a - \sn^2 \omega},
\]
and we get from it at once
\[
\lambda = -\frac{(\alpha - \beta)\sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma}.
\]
We will get the second in a moment as a consequence of the equation considered above:
\[
(x + iy)\left( \frac{dx}{dt} - i\frac{dy}{dt} \right) = -z\frac{dz}{dt} + il.
\]
But first let us determine the constant $A$ in the formula
\[
x + iy = AD_u\frac{H'(0) H(u + \omega)}{\Theta(\omega) \Theta(u)}\,
         e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] u }.
\]
For brevity, let
\[
F(u) = \frac{H'(0) H(u + \omega)}{\Theta(\omega)\Theta(u)}\,
       e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)}\Sic{112} \right] u }.
\]
Let $F_1(u)$ denote the function we get on changing $i$ to $-i$, and $A_1$ the conjugate of $A$, so that we have
\begin{align*}
x + iy &= AF'(u),\\
x - iy &= A_1 F'_1(u),
\end{align*}
and consequently
\[
x^2 + y^2 = A A_1 F'(u) F'_1(u).
\]

\leavevmode\Pg{115}We will set $u=0$, which gives $z=\alpha$, in the equation $x^2+y^2{+z^2=1}$; we will then have
\[
A A_1 F'(0) F'_1(0) = 1 - \alpha^2,
\]
or, using the condition $\alpha\beta + \beta\gamma + \gamma\alpha\Sic{113} = -1$,
\[
A A_1 F'(0) F'_1(0) = -(\alpha + \beta)(\alpha + \gamma).
\]

I now set $u = 0$ in the relation
\[
\frac{F'(u)}{F(u)} = \frac{H'(u+\omega)}{H(u+\omega)}
    - \frac{\Theta'(u)}{\Theta(u)}
    - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda;
\]
from this we first get
\[
\frac{F'(0)}{F(0)} = \frac{\cn \omega \dn \omega}{\sn \omega} + \lambda,
\]
then, using the value of $\lambda$ given above,
\[
\frac{F'(0)}{F(0)} = \frac{\cn \omega \dn \omega}{\sn \omega}
 - \frac{\alpha - \beta}{\alpha\beta\gamma}\sn \omega \cn \omega \dn \omega
 = \frac{\cn \omega \dn \omega}{\sn \omega}
   \left( 1 - \frac{\alpha - \beta}{\alpha\beta\gamma}\sn^2 \omega \right),
\]
and finally
\[
\frac{F'(0)}{F(0)} = -\frac{\cn \omega \dn \omega}{\beta \gamma \sn \omega},
\]
as a consequence of the formula
\[
\sn^2 \omega = -\frac{\alpha^2 (\beta + \gamma)}{\alpha-\beta}.
\]
But the expression for $F(u)$ gives at once
\[
F(0) = \frac{H'(0) H(\omega)}{\Theta(0)\Theta(\omega)} = k\sn \omega,
\]
and we infer the expression we were looking for, namely
\[
F'(0) = -\frac{k \cn \omega \dn \omega}{\beta\gamma}.
\]

Finally, let us change $i$ to $-i$; the constant $\omega = \pm K + i\upsilon$ becomes
\[
\omega' = \pm K - i\upsilon.
\]
We therefore have
\[
\sn \omega' = \sn \omega, \qquad
\cn \omega' \dn \omega' = -\cn \omega \dn \omega,
\]
and hence
\[
F'(0) F'_1(0) = -\frac{k^2 \cn^2 \omega \dn^2 \omega}{\beta^2 \gamma^2}
              = -\frac{(\alpha + \beta)(\alpha + \gamma)}{(\alpha - \gamma)^2}.
\]

\leavevmode\Pg{116}From this expression we get
\begin{align*}
  A A_1          &= (\alpha - \gamma)^2, \\
\intertext{so that we can write}
  A &= (\alpha - \gamma) e^{i \varphi},
\end{align*}
where $\varphi$ denotes an arbitrary angle.

With this settled, I return to the equation
\[
(x + iy)\left( \frac{dx}{dt} - i \frac{dy}{dt} \right) = -z \frac{dz}{dt} + il.
\]
If we introduce the variable $u$ in place of $t$, it becomes
\[
(x + iy)\left( \frac{dx}{du} - i\frac{dy}{du} \right) = -z\frac{dz}{du} + \frac{il}{n},
\]
and I set $u = 0$ in it. Noting that $\frac{dz}{du}$ then vanishes, we find
\[
(\alpha - \gamma)^2 F'(0) F''_1(0) = \frac{il}{n},
\]
which leads us to look for the value of $F''_1 (0)$. To do so, I deduce from the relation used a moment ago,
\[
\frac{F'(u)}{F(u)} = \frac{H'(u + \omega)}{H(u + \omega)}
    - \frac{\Theta'(u)}{\Theta(u)}
    - \frac{\Theta'(\omega)}{\Theta(\omega)} + \lambda,
\]
the following:
\[
\frac{F''(u)}{F(u)} - \frac{F'^2(u)}{F^2(u)} = -\frac{1}{\sn^2(u+\omega)} + k^2\sn^2 u.
\]
From this I first get
\[
\frac{F''(0)}{F(0)} = \frac{F'^2(0)}{F^2(0)} - \frac{1}{\sn^2 \omega}
   = \frac{\cn^2 \omega \dn^2 \omega}{\beta^2 \gamma^2 \sn^2 \omega} - \frac{1}{\sn^2 \omega},
\]
and then, after an easy simplification and using the value we found for $F(0)$,
\[
F''(0) = -\frac{2k\sn \omega}{\alpha(\alpha - \gamma)}.
\]

Since this expression stays the same when we change $i$ to $-i$, we can write
\[
F''_1(0) = -\frac{2k\sn \omega}{\alpha(\alpha - \gamma)},
\]
\Pg{117} and, as we have already found
\[
F'(0) = -\frac{k\cn \omega \dn \omega}{\beta \gamma},
\]
we infer
\[
F'(0) F''_1(0) = \frac{2k^2\sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma(\alpha-\gamma)},
\]
and, using the value of $k^2$, the following equation:
\[
(\alpha - \gamma)^2 F'(0) F''_1(0) = \frac{2(\alpha - \beta) \sn \omega \cn \omega \dn \omega}{\alpha \beta \gamma} = \frac{il}{n}.
\]

If we now go back to the relation already given,
\[
\lambda = -\frac{(\alpha - \beta)\sn \omega \cn \omega \dn \omega}{\alpha \beta \gamma},
\]
we find at once
\[
\lambda = -\frac{il}{2n};
\]
this is the result I chiefly had in mind, for it settles the exact value of the constant $\lambda$, which until now was known only up to sign.

Finally, as for $\omega$, note that the function $F(u)$ merely changes sign or stays the same when we put $\omega + 2K$ and $\omega + 2iK'$ in place of $\omega$. And since we can bring about such a change of sign in the value of $x+iy$ by replacing $\varphi$ by $\varphi + \pi$ in the argument of the constant factor $A$, we may set $\omega = K + i\upsilon$ instead of $\omega = \pm K + i\upsilon$ and determine a value of $\upsilon$ between $-K'$ and $+K'$.

Now the relation
\[
\sn^2(\upsilon, k') = \frac{\beta^2 (\gamma^2 - \alpha^2)}{\alpha^2 (\gamma^2 - \beta^2)},
\]
gives two values of this quantity, equal in magnitude and opposite in sign, and we still have to choose between them. We do so by means of the condition
\[
\frac{il}{2n} = \frac{(\alpha - \beta) \sn \omega \cn \omega \dn \omega}{\alpha\beta\gamma},
\]
which, if we set $\omega = K + i\upsilon$ in it, takes the following form:
\[
\frac{l}{2n}
= -\frac{(\alpha-\beta)k'^2 \sn(\upsilon, k')\Sic{114} \cn(\upsilon, k')}{
    \alpha\beta\gamma \dn^3(\upsilon, k')};
\]
\Pg{118} now, since $\gamma$ is negative, we see that $\upsilon$ will have the sign of $l$ or the opposite sign according as the middle root $\beta$ is positive or negative. In the case $\beta = 0$, we therefore have
\[
  \omega = K,
\]
and hence
\[
  F'(u) = kD_u e^{-\frac{ilu}{2n}} \cn u\Sic{115} \colon:
\]
this is an example of the particular functions of the second kind considered by Mr. Mittag-Leffler in an article entitled \textit{Sur les fonctions doublement périodiques de seconde espèce} (\textit{Comptes rendus}, vol.~XC, p.~177).

\setcounter{footnote}{0}\PaperStart{44}{§ XLIII. Condition for x and y to be reproduced up to sign}
\SectionHead{XLIII.}
I will end with a remark on the equation
\[
  \frac{il}{n} + \frac{\Theta'(\omega)}{\Theta(\omega)} = 0,
\]
which expresses that the coordinates $x$ and $y$ recur up to sign when we change $u$ to $u + 2K$. Let $\omega = K + i\upsilon$ and put
\[
  i\,\Pi(\upsilon) = \frac{il}{n} + \frac{\Theta'(K+i\upsilon)}{\Theta(K+i\upsilon)};
\]
this function $\Pi(\upsilon)$, plainly real, finite, and continuous for every real value of $\upsilon$, has the derivative
\[
  \Pi'(\upsilon) = \frac JK - k^2 \sn^2(K+i\upsilon),
\]
which is always negative. Indeed, we have
\[
  J < k^2 K,
\]
as a consequence of the formulas
\[
  K = \int_0^1 \frac{        dx}{\sqrt{(1-x^2)(1-k^2x^2)}},  \quad
  J = \int_0^1 \frac{k^2x^2\,dx}{\sqrt{(1-x^2)(1-k^2x^2)}},
\]
and we know, moreover, that $\sn^2(K + i\upsilon)$ is greater than one. Since the function $\Pi(\upsilon)$ is decreasing, it can vanish only once; now, denoting an integer by $a$, we have
\[
  \frac{ \Theta'(K+2i aK') }{ \Theta(K+2i aK') } = -\frac{ia\pi}{K},
\]
\Pg{119} and consequently
\[
\Pi(0) = \frac{l}{n},\qquad \Pi(2aK')=\frac{l}{n}-\frac{a\pi}{K}.
\]
We thus establish that a root exists, since we can choose $a$ so that $\frac{l}{n} - \frac{a\pi}{K}$ has the opposite sign to $\frac{l}{n}$. But what would matter most is to find the cases in which the pendulum's motion is periodic by determining the quantities $c$ and $l$, since these constants are the essential elements of the question. Having been unable to overcome the difficulties that arise at this point, I will confine myself to giving a transformed version of the preceding equation in which these constants appear more explicitly. For this purpose, let
\[
R(z) = 2g(z+c)(1-z^2)-l^2;
\]
first we will have
\[
K = \int_{\beta}^{\alpha} \frac{n\,dz}{\sqrt{R(z)}},\qquad
J = \int_{\beta}^{\alpha} \frac{n(\alpha-z)\,dz}{(\alpha-\gamma)\sqrt{R(z)}}.
\]
We then find
\[
z=\alpha - (\alpha-\beta)\sn^2\omega = -\alpha\beta\gamma,
\]
whence
\[
\omega=\int_{-\alpha\beta\gamma}^{\alpha} \frac{n\,dz}{\sqrt{R(z)}},
\qquad
\int_0^{\omega} k^2\sn^2 x\,dx =
\int_{-\alpha\beta\gamma}^{\alpha} \frac{n(\alpha-z)\,dz}{(\alpha-\gamma)\sqrt{R(z)}}.
\]
Finally, by dividing the interval between the limits into two parts, one from $-\alpha\beta\gamma$ to $\beta$, and the other from $\beta$ to $\alpha$, we find, after an easy simplification, that the equation takes the following form:
\[
\frac{2l}{g} \int_{\beta}^{\alpha} \frac{dz}{\sqrt{R(z)}} =
  \int_{\beta}^{\alpha} \frac{z\,dz}{\sqrt{R(z)}}
  \int_{-\alpha\beta\gamma}^{\beta} \frac{dz}{\sqrt{-R(z)}} -
  \int_{\beta}^{\alpha} \frac{dz}{\sqrt{R(z)}}
  \int_{-\alpha\beta\gamma}^{\beta} \frac{z\,dz}{\sqrt{-R(z)}}.
\]

The question we have just treated brings to a close the applications to mechanics that I announced at the beginning of this work, and I now come to consider in all its generality the equation
\[
D_x^2 y = \left[ n(n+1)k^2\sn^2x+h \right] y,
\]
whose solution we have so far found only for $n=1$ and $n = 2$. Mr.~Fuchs's methods let us see that the integral is a single-valued function of the variable, and Mr.~Picard's important proposition tells us that it is then a doubly periodic \Pg{120} function of the second kind; the solution of Lamé's equation thus follows directly from general principles that apply to linear equations of any order. I will nevertheless set out a method independent of these principles; I will then devote myself, and this will be my principal aim, to the difficult question of finding the elements of the solution in fully explicit form. The study of the expansion in series that we derive from the proposed equation by setting $x=iK'+\varepsilon$ will be of great importance in what follows; here, first, is how we find it.

\setcounter{footnote}{0}\PaperStart{45}{§ XLIV. Expansions in series obtained from Lamé's equation}
\SectionHead{XLIV.}
For brevity, let
\[
\frac{1}{\sn^2\varepsilon} = \frac{1}{\varepsilon^2} + s_0 + s_1 \varepsilon ^2
  + \ldots + s_i \varepsilon^{2i} + \ldots,
\]
the first coefficients being given by
\begin{align*}
  s_0 &= \frac{1+k^2}{3}, \\
  s_1 &= \frac{1-k^2+k^4}{15}, \\
  s_2 &= \frac{2-3k^2-3k^4+2k^6}{189},\\
  s_3 &= \frac{(1-k^2+k^4)^2}{675}\Sic{116}.
\end{align*}
I say that the equation
\[
D_{\varepsilon}^2y = \left[\frac{n(n+1)}{\sn^2\varepsilon}+h\right]y,
\]
is satisfied if we put
\[
y = \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} + \ldots + \frac{h_i}{\varepsilon^{n-2i}} + \ldots.
\]
Substitution indeed gives the conditions
\begin{align*}
  (n-1)(n-2)h_1 &= h\phantom{h_1} + n(n+1)(h_1+s_0), \\
  (n-3)(n-4)h_2 &= hh_1 + n(n+1)(h_2+s_0h_1+s_1), \\
\dotfillalign,
\end{align*}
and we will see that they determine the coefficients $h_1$, $h_2$, \ldots, one after another. Let us first put them in a simpler form. On eliminating \Pg{121} the quantity $h$ by using the first condition, we will have, after an easy simplification,
\[
i(2n-2i+1)h_i = (2n-1)h_1h_{i-1}-m(s_1h_{i-2}+s_2h_{i-3}+\ldots+s_{i-1})\Sic{117},
\]
where for brevity I have written $n(n+1) = 2m$.

Now, since the factor $2n-2i+1$ can never be zero, we see that for any index the coefficient $h_i$ can be found from the preceding ones, $h_{i-1}$, $h_{i-2}$, \ldots. In particular, we find
\begin{align*}
  h_2 &= \frac{(2n-1)h_1^2}{2(2n-3)} - \frac{ms_1}{2(2n-3)},\\
  h_3 &= \frac{(2n-1)^2h_1^3}{6(2n-3)(2n-5)} -
         \frac{m(6n-7)s_1h_1}{6(2n-3)(2n-5)} -
         \frac{ms_2}{3(2n-5)}.
\end{align*}

Having found this first expansion, we immediately infer a second. Indeed, the coefficient $n(n+1)$ does not change if we replace $n$ by $-(n + 1)$, so that if we denote by $h'_1$, $h'_2$, \ldots\ what $h_1$, $h_2$, \ldots\ become under this change, the differential equation is likewise satisfied if we take
\begin{align*}
y &= \varepsilon^{n+1}+h'_1\varepsilon^{n+3}+h'_2\varepsilon^{n+5}+\ldots,
\\
\intertext{or equivalently}
y &= \varepsilon^{n+1}(1+h'_1\varepsilon^2+h'_2\varepsilon^4+\ldots).
\end{align*}
Finally, I note that if we substitute into the expression
\[
D_{\varepsilon}^2 y - \left[\frac{n(n+1)}{\sn^2\varepsilon}+h\right]y
\]
the part of the first series represented by
\[
y=\frac{1}{\varepsilon^n}+\frac{h_1}{\varepsilon^{n-2}}\Sic{118} +\ldots+\frac{h_i}{\varepsilon^{n-2i}},
\]
all the terms in $\frac{1}{\varepsilon^{n+2}}$, $\frac{1}{\varepsilon^n}$, \ldots, $\frac{1}{\varepsilon^{n-2i+2}}$ disappear, so that when the result is arranged in increasing powers of $\varepsilon$, it begins with a term in $\frac{1}{\varepsilon^{n-2i}}$. We conclude that if we suppose $n$ even and equal to $2\nu$, or else $n=2\nu-1$, there will be no term in $\frac{1}{\varepsilon}$ if in the first case we take
\[
y = \frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}}+\ldots +\frac{h_{\nu-1}}{\varepsilon^2}+h_{\nu},
\]
\Pg{122} and in the second
\[
y = \frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}}
  + \ldots + \frac{h_{\nu-1}}{\varepsilon} + h_{\nu} \varepsilon.
\]
With this settled, we can easily find the general solution of Lamé's equation, as we are about to see.

\setcounter{footnote}{0}\PaperStart{46}{§ XLV. General solution for arbitrary n}
\SectionHead{XLV.}
I consider the simple element of doubly periodic functions of the second kind, taking it in the following form:
\[
f(x) = e^{\lambda(x - iK')}\chi(x),
\]
where, as in \S~\Go{\Here-6}{V}, we have
\[
\chi(x) = \frac{H'(0)H(x + \omega)}{\Theta(\omega)\Theta(x)} \,
    e^{-\frac{\Theta'(\omega)}{\Theta(\omega)} (x - iK')
      + \frac{i\pi\omega}{2K} }.
\]

The residue at the single pole $x = iK'$ will thus be equal to one, and we can write
\[
f(iK' + \varepsilon) = \frac{1}{\varepsilon} + H_0 + H_1\varepsilon + \ldots + H_i\varepsilon^i + \ldots.
\]
This granted, I say that the expressions
\begin{align*}
F(x) &= -   \frac{D_x^{2\nu-1} f(x)}{\Gamma(2\nu    )}
    -h_1\frac{D_x^{2\nu-3} f(x)}{\Gamma(2\nu - 2)}
    - \ldots - h_{\nu-1} D_x f(x), \\
F(x) &= +   \frac{D_x^{2\nu-2} f(x)}{\Gamma(2\nu - 1)}
    +h_1\frac{D_x^{2\nu-4}\Sic{119}   f(x)}{\Gamma(2\nu - 3)}
    + \ldots + h_{\nu-1} f(x)
\end{align*}
will satisfy the differential equation in the cases $n = 2\nu$ and $n = 2\nu - 1$, respectively, if we choose the constants $\omega$ and~$\lambda$ suitably.

To prove this, I note that if we put $x = iK' + \varepsilon$, the principal parts of their expansions will come from the term $\frac{1}{\varepsilon}$ alone in $f(iK' + \varepsilon)$, and will consequently be
\[
\frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots + \frac{h_{\nu-1}}{\varepsilon^2}
\]
and
\[
\frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots + \frac{h_{\nu-1}}{\varepsilon}.
\]

\leavevmode\Pg{123}Let us now choose $\omega$ and $\lambda$ so that in the first case the constant term is equal to $h_{\nu}$ and the coefficient of $\varepsilon$ in the next term is zero. For this we impose the conditions
\begin{align*}
H_{2\nu-1} + h_1 H_{2\nu-3} + h_2 H_{2\nu-5} + \ldots + h_{\nu-1} H_1 + h_{\nu} &= 0, \\
2\nu H_{2\nu} + (2\nu-2) h_1 H_{2\nu-2} + (2\nu-4) h_2 H_{2\nu-4} + \ldots + 2 h_{\nu-1} H_2 &= 0.
\end{align*}
Similarly, in the second case, let us make the constant term zero and the coefficient of $\varepsilon$ equal to $h_{\nu}$ by writing
\begin{align*}
H_{2\nu-2} + h_1 H_{2\nu-4} + h_2 H_{2\nu-6} + \ldots + h_{\nu-1} H_0 &= 0,\\
(2\nu-1) H_{2\nu-1} + (2\nu-3) h_1 H_{2\nu-3} + \ldots + h_{\nu-1} H_1 - h_{\nu} &= 0.
\end{align*}
We thus have these two expansions, namely
\[
F(iK' + \varepsilon) = \frac{1}{\varepsilon^{2\nu}}
    + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots
    + \frac{h_{\nu-1}}{\varepsilon^2} + h_{\nu} + \ldots,
\]
and then
\[
F(iK' + \varepsilon) = \frac{1}{\varepsilon^{2\nu-1}}
    + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
    + \frac{h_{\nu-1}}{\varepsilon}\Sic{120} + h_{\nu} \varepsilon + \ldots.
\]
It follows that the two doubly periodic functions of the second kind
\[
D_x^2 F(x) - \left[n(n+1) k^2 \sn^2 x + h \right] F(x),
\]
being finite at $x=iK'$, are consequently zero. We have thus proved that the equation is satisfied on setting $y=F(x)$, so that the expression
\[
y = CF(x) + C'F(-x)
\]
gives its general integral.

\setcounter{footnote}{0}\PaperStart{47}{§ XLVI. Algebraic equations in snω and λ}
\SectionHead{XLVI.}
The question that now presents itself is how to find $\omega$ and $\lambda$ from the preceding relations, which are algebraic in $\sn\omega$ and $\lambda$. Now this brings us to a problem in algebra whose difficulty is plain at first sight and comes from the complexity of the coefficients $H_0$, $H_1$, \ldots.

Let us return, then, to the expansion already given in \S~\Go{\Here-6}{V}, namely
\[
\chi(iK' + \varepsilon) = \frac{1}{\varepsilon} -
\frac{1}{2}\Omega\varepsilon
    - \frac{1}{3} \Omega_1\varepsilon^2
    - \frac{1}{8} \Omega_2\varepsilon^3
    - \frac{1}{30}\Omega_3\varepsilon^4 - \ldots,
\]
\Pg{124} where we have
\begin{alignat*}{2}
  &\Omega &&= k^2 \sn^2 \omega - \frac{1+k^2}{3}, \\
  &\Omega_1 &&= k^2 \sn \omega \cn \omega \dn \omega, \\
  &\Omega_2 &&= k^4 \sn^4 \omega -
              \frac{2(k^2+k^4)}{3} \sn^2\omega -
              \frac{7-22k^2+7k^4}{45}, \\
  &\Omega_3 &&= k^2 \sn \omega \cn \omega \dn \omega
              \left( k^2 \sn^2 \omega - \frac{1+k^2}{3}\right),\\
\dotfillalignat.
\end{alignat*}

The coefficients $H_0$, $H_1$, \ldots\ that follow from the identity
\[
\frac{1}{\varepsilon} + H_0 + H_1\varepsilon\Sic{121} + \ldots =
  \left( 1+\lambda\varepsilon + \frac{\lambda^2\varepsilon^2}{2}\Sic{122} + \ldots\right)
  \left( \frac{1}{\varepsilon}-\frac{1}{2}\Omega\varepsilon - \ldots\right)
\]
are
\begin{align*}
H_0 &= \lambda, \\
H_1 &= \tfrac{1}{2}(\lambda^2 - \Omega), \\
H_2 &= \tfrac{1}{6}(\lambda^3 - 3\Omega\lambda - 2\Omega_1), \\
H_3 &= \tfrac{1}{24}(\lambda^4 - 6\Omega\lambda^2 - 8\Omega_1\lambda - 3\Omega_2), \\
\dotfillalign,
\end{align*}
and we see that, since $H_n$ is of degree $n+1$ in $\lambda$, one of our two equations is of degree $n$ in this quantity and the second is of degree $n+1$. For $\sn\omega$, a new complication arises from the irrational factor $\cn\omega\dn\omega$ entering into $\Omega_1$, $\Omega_3$, $\Omega_5$, \ldots; it therefore seems impossible to conclude from the equations in their present form that they give one and only one determination for $\lambda^2$ and $\sn^2\omega$. And if we consider these quantities as coordinates, taking the geometrical point of view, we will readily see that the curves represented by our two equations have no point of intersection independent of the constant $h$, which enters the coefficients in \Example{67}rational and integral form. We cannot therefore use the very simple methods of Clebsch and Chasles, which allow us to recognize, \emph{a priori} and without calculation, that the points of a locus can be determined individually as functions of a parameter. The case $n = 3$, which I will treat shortly, will indeed show that all but one of the intersections of the two curves are pushed out to infinity. But before getting there I will make one more observation: we can add infinitely many other equations to the ones we have already found, and here is how they arise.

\leavevmode\Pg{125}We saw in \S~\Go{\Here-45}{XLIV} that Lamé's equation, on setting $x=iK'\Sic{123}+\varepsilon$, gives these two expansions, namely
\begin{align*}
y &= \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
  \frac{h_2}{\varepsilon^{n-4}} + \ldots, \\
y &= \varepsilon^{n+1} + h'_1\varepsilon^{n+3} +
  h'_2\varepsilon^{n+5} + \ldots.
\end{align*}
It follows that if we likewise put $x=iK'+\varepsilon$ in the solution represented by $F(x)$, we will have, with $C$ denoting a constant whose value we will soon find,
\[
  F(iK'+\varepsilon) = \frac{1}{\varepsilon^n} +
    \frac{h_1}{\varepsilon^{n-2}} +
    \frac{h_2}{\varepsilon^{n-4}}\Sic{124} + \ldots
  + C\left(\varepsilon^{n+1} + h'_1\varepsilon^{n+3} + h'_2\varepsilon^{n+5} + \ldots\right).
\]
We can therefore identify this expansion with the one given by either of the two formulas
\begin{align*}
  F(x) &=   -\frac{D_x^{2\nu-1}f(x)}{\Gamma(2\nu)} -
          h_1\frac{D_x^{2\nu-3}f(x)}{\Gamma(2\nu-2)} - \ldots -
          h_{\nu-1}D_xf(x), \\
  F(x) &=   +\frac{D_x^{2\nu-2}f(x)}{\Gamma(2\nu-1)} +
          h_1\frac{D_x^{2\nu-4}f(x)}{\Gamma(2\nu-3)} + \ldots +
          h_{\nu-1}f(x)
\end{align*}
when we set $x=iK'+\varepsilon$. For brevity, let us restrict ourselves to the case $n=2\nu$, and represent the part that runs in positive powers of $\varepsilon$ by
\[
\sum_{0}{}_{i} \mathfrak{H}_i\varepsilon^i.
\]
If we write
\[
m_i = \frac{m(m-1)\ldots(m-i+1)}{1\cntrdot 2\ldots i},
\]
we easily find the expression
\begin{align*}
  \mathfrak{H}_i =& -(i+2\nu-1)_i H_{i+2\nu-1} - (i+2\nu-3)_i h_1\Sic{126}H_{i+2\nu-3} \\
  & - (i+2\nu-5)_i h_2H_{i+2\nu-5} - \ldots - (i+1)h_{\nu-1}H_{i+1}.
\end{align*}
We will therefore have, for $i = 1, 3, 5, \ldots, 2\nu-1$, the equations
\[
\mathfrak{H}_i = 0.
\]
Then for the even values of the index we will find
\[
\mathfrak{H}_{2i} = h_{i+\nu},
\]
\Pg{126} and finally, for the odd values greater than $2\nu - 1$,
\[
\mathfrak{H}_{2i+2\nu+1} = Ch'_i.
\]
These are the relations, unlimited in number, that must all follow from the two we gave first, namely
\[
\mathfrak{H}_1 = 0, \qquad \mathfrak{H}_0 = h_{\nu}\Sic{127}.
\]
This leads us to ask whether their left-hand sides, $\mathfrak{H}_i$, $\mathfrak{H}_{2i} - h_{i+\nu}$, $\mathfrak{H}_{2i+2\nu+1} - Ch'_i$, might be expressible as rational integral expressions in the functions $\mathfrak{H}_1$ and $\mathfrak{H}_0-h_{\nu}$. But I will leave this difficult question entirely aside and go straight to solving the equations for the case $n = 3$.

\setcounter{footnote}{0}\PaperStart{48}{§ XLVII. Solution for n=3; reduction of a hyperelliptic integral}
\SectionHead{XLVII.}
These equations were given in \S~\Go{\Here-46}{XLV}, and are
\begin{align*}
 H_2 + h_1 H_0 &= 0, \\
3H_3 + h_1 H_1 &= h_2.
\end{align*}

If we write them in terms of the quantities $\Omega$ and set $h_1 = \frac{l}{2}$, which gives
\begin{align*}
h &= -4(1 + k^2) - 5l,\\
h_2 &= \frac{5l^2}{24} - s_1,
\end{align*}
they take the following form:
\begin{align*}
\lambda^3 - 3\Omega\lambda   - 2\Omega_1 + 3l\lambda &= 0, \\
\lambda^4 - 6\Omega\lambda^2 - 8\Omega_1\lambda - 3\Omega_2 + 2l\lambda^2 - 2l\Omega\Sic{129} &= \frac{5l^2}{3} - 8s_1.
\end{align*}

This being so, I use the identities
\begin{align*}
\Omega^2 - \Omega_2 &= 4s_1, \\
\Omega\Omega_2 - \Omega_1^2 &= \Omega s_1 + 7s_2,
\end{align*}
and note that by eliminating $\Omega_1$ and $\Omega_2$ we get two quadratic equations in $\Omega$. But it is convenient to introduce $H_1$ in place of $\Omega$; \Pg{127} setting, for the moment,
\begin{align*}
a &= 1 - k^2 + k^4, \\
b &= 2 - 3k^2 - 3k^4 + 2k^6,
\end{align*}
we can write these relations as
\begin{align*}
36H_1^2 - 12l H_1 + 36l\lambda^2 + 5l^2 - 4a      &= 0, \\
72l H_1^2 - 6(5l^2 - a) H_1 + 72l^2 \lambda^2 + b\Sic{130} &= 0.
\end{align*}

Let us eliminate $\lambda^2$. The equations immediately give
\[
H_1 = -\frac{10l^3 - 8al - b}{6(l^2-a)}\Sic{131};
\]
we then get
\[
\lambda^2 = -\frac{4(l^2 - a)^3 + (11 l^3 - 9al - b)^2}{36 l (l^2-a)^2},
\]
or else
\[
\lambda^2 = -\frac{\varphi(l)}{36 l(l^2 -a)^2},
\]
if for brevity we put
\[
\varphi(l) = 125l^6 - 210al^4 - 22bl^3 + 93a^2l^2 + 18abl + b^2 - 4a^3.
\]
Let us also put
\begin{align*}
\psi(l) &= 5l^6 + 6al^4 - 10bl^3 - 3a^2l^2 + 6abl + b^2 - 4a^3 \\
        &= \varphi(l) - 12l(l^2 - a)(10l^3 - 8al - b).
\end{align*}
From the relation $\lambda^2 - 2H_1 = \Omega$ we infer
\[
\Omega = k^2 \sn^2 \omega - \frac{1+k^2}{3} = -\frac{\psi(l)}{36l(l^2 - a)^2}.
\]

Finally, I note that from the given equations we get the value of $\Omega_1$ in terms of $\Omega$ and $\lambda$ by the formula
\[
2\Omega_1 = (\lambda^2 - 3\Omega + 3l) \lambda.
\]
Putting
\[
\chi(l) = l^6 - 6al^4 + 4bl^3 - 3a^2l^2 - b^2 + 4a^3\Sic{132},
\]
then, we arrive at this further relation:
\[
\Omega_1 = k^2 \sn \omega \cn \omega \dn \omega = -\frac{\chi(l)\lambda}{36l(l^2-a)^2}.
\]

The sign of $\lambda$ is thus determined by that of $\omega$, and the \Pg{128} complete solution of Lamé's equation in the case $n = 3$ is found without any ambiguity by means of the function
\[
\frac{H(x + \omega)}{\Theta(x)}\,
  e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right] x}.
\]

The preceding formulas do not, however, bring out the values of the constant $l$ that give the doubly periodic solutions, or Mr.~Mittag-Leffler's particular functions of the second kind, as we did in the case $n = 2$.

Here, for that purpose, are the new expressions we deduce from them.

First, let us put
\begin{align*}
P &= 5l^2 - 2(1+k^2)l - 3(1-k^2)^2, \\
Q &= 5l^2 - 2(1-2k^2)l - 3,\\
R &= 5l^2 - 2(k^2-2)l - 3k^4,\\
S &= 36l,
\end{align*}
and also
\begin{align*}
A &= l^2 - (1+k^2)l - 3k^2,\\
B &= l^2 - (1-2k^2)l + 3(k^2-k^4),\\
C &= l^2 - (k^2-2)l - 3(1-k^2),\\
D &= l^2 - 1 + k^2 - k^4.
\end{align*}
We will then have
\begin{align*}
\lambda^2        &= -\frac{PQR}{SD^2},  \\
k^2 \sn^2 \omega &= -\frac{PA^2}{SD^2}, \\
k^2 \cn^2 \omega &= +\frac{QB^2}{SD^2}, \\
\dn^2 \omega     &= +\frac{RC^2}{SD^2},
\end{align*}
and, finally, to establish how the signs of $\omega$ and $\lambda$ correspond, the equation
\[
k^2 \sn \omega \cn \omega \dn \omega = -\frac{ABC \lambda}{SD^2}.
\]

This being so, it is the conditions $P = 0$, $Q = 0$, $R = 0$, $S = 0$ that give the doubly periodic solutions, seven in number, while the functions of Mr.~Mittag-Leffler are found by setting $A = 0$, $B = 0$, $C = 0$, $D = 0$. But I will leave a detailed study of these formulas aside and \Pg{129} confine myself to the following remark, to which I will return later. Let us express the quantities $k^2\sn^2\omega$, $k^2\cn^2\omega$, $\dn^2\omega$, starting from the equation
\[
k^2\sn^2\omega - \frac{1+k^2}{3} = -\frac{\psi(l)}{36l(l^2-a)^2},
\]
in this new way, namely
\begin{align*}
  k^2\sn^2\omega &= \frac{12l(l^2-a)^2(1+k^2)-\psi(l)}{36l(l^2-a)^2},\\
  k^2\cn^2\omega &= \frac{12l(l^2-a)^2(2k^2-1)+\psi(l)}{36l(l^2-a)^2\Sic{133}},\\
  \dn^2\omega &= \frac{12l(l^2-a)^2(2-k^2)+\psi(l)}{36l(l^2-a)^2}.
\end{align*}
We easily infer from the equality
\[
k^4\sn^2\omega\cn^2\omega\dn^2\omega =
  -\frac{\varphi(l)\chi^2(l)}{\left[36l(l^2-a)^2\right]^3}\Sic{134}
\]
the following relation:
\[
\psi^3(l) - 3\cntrdot 12^2al^2(l^2-a)^4\psi(l)+12^3bl^3(l^2-a)^6 = \varphi(l)\chi^2(l).
\]
Now this leads to the consequence that, on putting
\[
y = \frac{\psi(l)}{12l(l^2-a)^2},
\]
we have
\[
\int\frac{dy}{\sqrt{y^3-3ay+b}} =
  2\sqrt{3}\int\frac{(5l^2-a)\,dl}{\sqrt{l\varphi(l)}};
\]
this is therefore an example of the reduction of a \Example{40}hyperelliptic integral of the second class to an elliptic integral of the first kind.

\setcounter{footnote}{0}\PaperStart{49}{§ XLVIII. The products F(x)F(-x) and F'(x)F'(-x)}
\SectionHead{XLVIII.}
The general method I am now going to set out for determining the constants $\omega$ and $\lambda$ rests chiefly on considering the product of the solutions of Lamé's equation that we have just represented by $F(x)$ and $F(-x)$. And first, note that, since we have
\begin{alignat*}{2}
& F(x+2K)   &&= \mu F(x),\\
& F(x+2iK') &&= \mu'F(x)
\end{alignat*}
\Pg{130} and hence
\begin{alignat*}{2}
& F(-x-2K)   &&= \frac{1}{\mu} F(-x),\\
& F(-x-2iK') &&= \frac{1}{\mu'}F(-x),
\end{alignat*}
this product is a doubly periodic function of the first kind with a single pole at $x = iK'$. Here, then, is how we find its expression in fully explicit form.

Let
\[
\Phi(x) = (-1)^n \mu' F(x) F(-x),
\]
where the factor $\mu'$ has been introduced so that we can write
\begin{align*}
\Phi(iK' + \varepsilon) &= (-1)^n \mu' F(iK' + \varepsilon) F(-iK'-\varepsilon) \\
                        &= (-1)^n      F(iK' + \varepsilon) F( iK'-\varepsilon).
\end{align*}
This being so, if we put, for brevity,
\begin{align*}
S   &= \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
  \frac{h_2}{\varepsilon^{n-4}} + \ldots,\\
S_1 &= C \left(\varepsilon^{n+1} + h'_1 \varepsilon^{n+3} +
  h'_2 \varepsilon^{n+5} + \ldots\right),
\end{align*}
we will have
\begin{align*}
F(iK' + \varepsilon) &= S + S_1, \\
F(iK' - \varepsilon) &= (-1)^n (S - S_1),
\end{align*}
whence it follows that
\[
\Phi(iK' + \varepsilon) = S^2 - S_1^2.
\]
We thus see that the principal part of the expansion in increasing powers of $\varepsilon$ is given by the first term $S^2$, and does not depend on the constant $C$, which appears in the second term and which we do not yet know. Let us therefore put
\[
S^2 = \frac{1}{\varepsilon^{2n}}
    + \frac{A_1}{\varepsilon^{2n-2}}
    + \frac{A_2}{\varepsilon^{2n-4}} + \ldots
    + \frac{A_{n-1}}{\varepsilon^2} + \ldots;
\]
the coefficients $A_1$, $A_2$, \ldots\ will be
\begin{align*}
A_1 &= 2h_1, \\
A_2 &= 2h_2 + h^2_1, \\
A_3 &= 2h_3 + 2h_1h_2, \\
\dotfillalign,
\end{align*}
and we conclude that since $h_i$ is a polynomial of degree $i$ in $h_1$, the same is \Pg{131} generally true of a coefficient $A_i$ of any index. The expression we want now follows from the formula for decomposition into simple elements given in \S~\Go{\Here-3}{II}. We thus find
\begin{align*}
\Phi(x) = -   \frac{D_x^{2n-1} \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n)}
    &-A_1\frac{D_x^{2n-3}\Sic{136}   \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n-2)}
     -A_2\frac{D_x^{2n-5}\Sic{137}   \left[ \frac{\Theta'(x)}{\Theta(x)} \right]}{\Gamma(2n-4)} -\ldots \\
    &-A_{n-1} D_x         \left[ \frac{\Theta'(x)}{\Theta(x)} \right] + \textrm{const.}.
\end{align*}
The elementary relation
\[
D_x\frac{\Theta'(x)}{\Theta(x)}\Sic{138} = \frac{J}{K} - k^2 \sn^2 x
\]
will then give, in another form, with $A$ denoting a new constant,
\begin{align*}
\Phi(x) =     \frac{D_x^{2n-2} (k^2 \sn^2 x)}{\Gamma(2n)}
    &+ A_1 \frac{D^{2n-4}   (k^2 \sn^2 x)}{\Gamma(2n-2)}
     + A_2 \frac{D^{2n-6}   (k^2 \sn^2 x)}{\Gamma(2n-4)} + \ldots\\
    &+ A_{n-1}              (k^2 \sn^2 x) + A.
\end{align*}
To determine it, we will use not only the principal part of the series $S^2$, but also the term independent of $\varepsilon$, which we will denote by $A_n$. Finding this same term from the expression for $\Phi(x)$, and recalling that we put
\[
\frac{1}{\sn^2 \varepsilon} = \frac{1}{\varepsilon^2}
  + s_0 + s_1 \varepsilon^2 + \ldots + s_i \varepsilon^{2i} + \ldots,
\]
we immediately find
\[
A = A_n - A_{n-1} s_0 - A_{n-2} \frac{s_1}{3} - \ldots
  - A_1\frac{s_{n-2}}{2n-3} - \frac{s_{n-1}}{2n - 1}.
\]

By a similar process we can find many other expressions as linear functions of successive derivatives of $k^2 \sn^2 x$, for example
\[
D_x^{\alpha} F(x) \cntrdot D_x^{\beta} F(-x),
\]
which I will consider in the particular case $\alpha = 1$, $\beta = 1$.

Then let
\[
\Phi_1(x) = (-1)^{n+1} \mu' F'(x) F'(-x),
\]
and denote by $S'$ and $S'_1$ the derivatives of the series $S$ and $S_1$ with respect to $\varepsilon$, so that we have
\begin{align*}
F'(iK' + \varepsilon) &= S' + S'_1, \\
F'(iK' - \varepsilon) &= (-1)^{n+1}(S' - S'_1).
\end{align*}
\Pg{132} From the relation
\[
\Phi_1(iK' + \varepsilon) = (-1)^{n+1} F'(iK' + \varepsilon) F'(iK' - \varepsilon),
\]
we infer the following expression, namely
\[
\Phi_1(iK' + \varepsilon) = S'^2 - S'^2_1.
\]
Putting, as before,
\[
S'^2 = \frac{n^2}{\varepsilon^{2n+2}} + \frac{B_1}{\varepsilon^{2n}}
     + \frac{B_2}{\varepsilon^{2n-2}} + \ldots + \frac{B_n}{\varepsilon^2}
     + B_{n+1} + \ldots,
\]
where the coefficient $B_i$ is again a polynomial in $h_1$ of degree $i$, we will have
\begin{align*}
\Phi_1(x) = n^2 \frac{D_x^{2n}  (k^2 \sn^2 x)}{\Gamma(2n + 2)}
& + B_1 \frac{D_x^{2n-2}(k^2 \sn^2 x)}{\Gamma(2n)}
  + B_2 \frac{D_x^{2n-4}\Sic{139}  (k^2 \sn^2 x)}{\Gamma(2n - 2)} + \ldots\\
& + B_n                 (k^2 \sn^2 x) + B,
\end{align*}
and the constant is given by the formula
\[
B = B_{n+1} - B_n s_0 - B_{n-1} \frac{s_1}{3} - \ldots
  - B_1\frac{s_{n-1}}{2n-1} - n^2\frac{s_n}{2n+1}.
\]

Finally, I consider the \Example{15}functional determinant formed from the solutions $F(x)$ and $F(-x)$ of Lamé's equation, and put
\[
\Phi_2(x) = (-1)^{n+1} \mu' \left[ F(x) F'(-x) + F'(x) F(-x) \right].
\]

The following relation, which is easy to obtain and whose right-hand side contains only terms integral in $\varepsilon$, namely
\[
\Phi_2(iK' + \varepsilon) = 2(SS'_1 - S'S_1) = 2(2n + 1)C + \ldots,
\]
gives, as we see, the well-known proposition that this function is constant; we will find its value by putting it in the form
\[
(2n + 1)C = \sqrt{N},
\]
which we will keep from now on.

\setcounter{footnote}{0}\PaperStart{50}{§ XLIX. The condition N=0; statement of the result for sn²ω}
\SectionHead{XLIX.}
To this end, I note that from the identity
\[
(SS' - S_1 S'_1)^2 = (SS'_1 - S_1 S')^2 + (S^2 - S_1^2)(S'^2 - S'^2_1)
\]
we immediately infer, between the functions just considered, \Pg{133} the following relation:
\[
\frac{1}{4}\Phi'^2(iK'+\varepsilon) =
  \frac{1}{4}\Phi_2^2(iK'+\varepsilon) +
  \Phi(iK'+\varepsilon)\Phi_1(iK'+\varepsilon),
\]
and consequently
\[
\tfrac{1}{4}\Phi'^2(x) = N + \Phi(x)\Phi_1(x).
\]

It shows that by giving the variable a particular value, say $x = 0$, we get $N$ as a polynomial in $h_1$ of degree $2n + 1$, since, as we saw, this quantity occurs to degree $n$ in $\Phi(x)$ and to degree $n + 1$ in $\Phi_1(x)$. With this settled, we note that if we impose the condition $N = 0$, the functional determinant $\Phi_2(x)$ vanishes, so that the quotient $\frac{F(x)}{F(-x)}$ then reduces to a constant. Let us denote it for a moment by $A$. We see that changing $x$ to $-x$ gives $A = \frac{1}{A}$; we therefore have $A = \pm1$, and consequently
\[
F(-x) = \pm F(x).
\]

Let us then replace $x$ by $x + 2K$ and $x + 2iK'$: the quotient is multiplied in turn by $\mu^2$ and $\mu'^2$, so we must have $\mu^2 = 1$, $\mu'^2 = 1$, that is, $\mu = \pm1$, $\mu' = \pm1$.

Thus the condition $N = 0$ determines the values of $h$ for which Lamé's equation is satisfied by doubly periodic functions. These are the solutions to which the name of the great geometer is attached forever, and whose properties enabled him to treat for the first time the difficult problem of determining the temperatures in an ellipsoid when the temperature is given at every point of its surface. They present themselves here as a singular case of the differential equation, in which the integral ceases to be represented by the formula
\[
y = CF(x) + C'F(-x)
\]
and takes a different analytical form. I will merely point them out in this light, since I will soon come back to them, and to draw a new consequence I return to the equation
\[
\tfrac{1}{4}\Phi'^2(x) = N + \Phi(x)\Phi_1(x).
\]

Let us take $\sn^2x$ as the variable by putting $\sn^2x = t$; we see that $\Phi(x)$ and $\Phi_1(x)$, containing only even-order derivatives of de $\sn^2x$, become polynomials in $t$ of degrees $n$ and $n + 1$, which I will denote \Pg{134} by $\Pi(t)$ and $\Pi_1(t)$. Also let
\[
R(t) = t(1-t)(1-k^2t).
\]
The relation in question takes this form:
\[
R(t)\Pi'^2(t) = N + \Pi(t)\Pi_1(t),
\]
and it suggests the following remark, which is important for our purpose.

Let us expand the rational function $\frac{\Pi'(t)}{\Pi(t)}$ in a \Example{32}continued fraction and single out, in the sequence of convergents, the one whose denominator has degree $\nu$, in both cases $n=2\nu$ and $n=2\nu-1$. If we represent it by $\frac{\theta(t)}{\varphi(t)}$, the expansion of the difference
\[
\frac{\Pi'(t)}{\Pi(t)}\varphi(t)-\theta(t),
\]
in decreasing powers of $t$ will begin with a term in $\frac{1}{t^{\nu+1}}$, and on putting
\[
\Pi'(t)\varphi(t) - \Pi(t)\theta(t) = \psi(t),
\]
we see that in the first case $\psi(t)$ is a polynomial of degree $\nu - 1$, and in the second, of degree $\nu - 2$. This being so, I consider the following expression:
\[
N\varphi^2(t) - R(t)\psi^2(t).
\]
We first find easily, by using the given relation and the value of $\psi(t)$, that it becomes
\[
\Pi(t) \left[-\varphi^2(t)\Pi_1(t) + 2\varphi(t)\theta(t)R(t)\Pi'(t)
  - \theta^2(t)R(t)\Pi(t) \right],
\]
and consequently has the polynomial $\Pi(t)$ as a factor. We then check that it has degree $n+1$ in $t$ in both cases $n = 2\nu$ and $n = 2\nu-1$; we can thus put
\[
N\varphi^2(t)-R(t)\psi^2(t)=\Pi(t)(gt-g'),
\]
and we will see that $\omega$ is given by the formula
\[
\sn^2\omega = \frac{g'}{g},
\]
whose right-hand side is a rational function of $h$.

\setcounter{footnote}{0}\PaperStart{51}{§ L. Proof; sn²ω and λ expressed in terms of h}
\SectionHead{L.}
\leavevmode\Pg{135}For this purpose, let us consider a new doubly periodic function defined as follows:
\[
\Psi(x) = -\mu' f(-x)F(x),
\]
putting, as before,
\[
f(x) = e^{\lambda(x-iK')}\chi(x),
\]
so that the two factors $f(-x)$ and $F(x)$ are again functions of the second kind with reciprocal multipliers. First we will have
\[
\Psi(x)\Psi(-x) = \mu'^2 f(x)f(-x)F(x)F(-x),
\]
and, using the equality that is easy to establish,
\[
\mu'f(x)f(-x) = -k^2(\sn^2x - \sn^2\omega),
\]
we arrive at the relation
\[
\Psi(x)\Psi(-x) = (-1)^{n+1}k^2
  \left(\sn^2x-\sn^2\omega\right) \Phi(x),
\]
whose importance we are about to see. To that end, let us find the expression for $\Psi(x)$, which we can write as a linear function of successive derivatives of $k^2\sn^2 x$, since this function, like those introduced previously, has a single pole at $x = iK'$. For this we will deduce an expansion in increasing powers of $\varepsilon$ from the equation
\begin{align*}
\Psi(iK'+\varepsilon) &= -f(iK'-\varepsilon)F(iK'+\varepsilon) \\
  &= \left( \frac{1}{\varepsilon}-H_0+H_1\varepsilon-H_2\varepsilon^2+\ldots\right)
     \left( \frac{1}{\varepsilon^n} + \frac{h_1}{\varepsilon^{n-2}} +
            \frac{h_2}{\varepsilon^{n-4}} + \ldots \right),
\end{align*}
an expansion that I will represent by the formula
\[
\Psi(iK'+\varepsilon) = \frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n} +
  \frac{\alpha_1}{\varepsilon^{n-1}} + \ldots + \frac{\alpha_i}{\varepsilon^{n-i}} + \ldots,
\]
putting
\[
\alpha_0 = -H_0, \quad \alpha_1 = H_1 + h_1\Sic{140}, \quad \ldots.
\]
And we note immediately that this series contains no term $\frac{\alpha_{n-1}}{\varepsilon}$. Indeed, for $n = 2\nu$ we have
\[
\alpha_{n-1} = H_{2\nu-1} + h_1H_{2\nu-3} + h_2H_{2\nu-5} +
  \ldots + h_{\nu-1}H_1+h_{\nu},
\]
and then, if we suppose $n = 2\nu-1$,
\[
\alpha_{n-1} = -(H_{2\nu-2} + h_1H_{2\nu-4} + h_2H_{2\nu-6} + \ldots + h_{\nu-1}H_0).
\]
\Pg{136} Now we see from the equations found for determining $\omega$ and $\lambda$ in \S~\Go{\Here-46}{XLV} that the coefficient $\alpha_{n-1}$ is zero in both cases. The principal part of the expansion of $\Psi(iK'+\varepsilon)$, to which we will add the term independent of $\varepsilon$, is therefore
\[
\frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n}
  +\frac{\alpha_1}{\varepsilon^{n-1}} + \ldots +
  \frac{\alpha_{n-2}}{\varepsilon^2} + \alpha_n.
\]
We infer, when $n = 2\nu$,
\begin{align*}
  \Psi(x) = &-\frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)} +
            \alpha_0\frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)} \\
            &-\alpha_1\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} + \ldots +
            \alpha_{2\nu-2}(k^2\sn^2x)+ \alpha,
\end{align*}
the constant having the value
\[
\alpha = \alpha_{2\nu} - \alpha_{2\nu-2}s_0 - \alpha_{2\nu-4}\frac{s_1}{3}
         - \ldots - \alpha_0\frac{s_{\nu-1}}{2\nu-1},
\]
and then, in the case $n = 2\nu-1$,
\begin{align*}
  \Psi(x) = & + \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)} -
            \alpha_0\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} \\
            & + \alpha_1\frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-2)\Sic{141}} - \ldots +
            \alpha_{2\nu-3}(k^2\sn^2x) + \alpha,
\end{align*}
on putting
\[
\alpha = \alpha_{2\nu-1} - \alpha_{2\nu-3}s_0 - \alpha_{2\nu-5}\frac{s_1}{3}
         - \ldots - \alpha_1\frac{s_{\nu-2}}{2\nu-3} - \frac{s_{\nu-1}}{2\nu-1}.
\]
Now let $\sn^2x=t$; the expressions we have just reached take the following new form, namely
\[
\Psi(x) = G(t) + \sqrt{R(t)}G_1(t),
\]
where $G(t)$ and $G_1(t)$ are polynomials in $t$ of degrees $\nu$ and $\nu-1$ in the first case, and $\nu$ and $\nu-2$ in the second. Note also that, since the radical $\sqrt{R(t)}$ changes sign with $x$ by the condition
\[
\sqrt{R(t)} = \sn x\cn x\dn x,
\]
we will have
\[
\Psi(-x) = G(t) - \sqrt{R(t)}G_1(t).
\]
We therefore infer from the equality given above,
\[
\Psi(x)\Psi(-x) = (-1)^{n+1}k^2
  \left(\sn^2x-\sn^2\omega\right) \Phi(x),
\]
\Pg{137} the following:
\[
G^2(t) - R(t)G_1^2(t) = (-1)^{n+1}k^2
  \left(t-\sn^2\omega\right) \Pi(t).
\]
This form of relation is well known from Abel's theorem on the addition of elliptic integrals, and we know that the polynomials $G(t)$, $G_1(t)$, of the degrees given a moment ago, are determined up to a constant factor by the condition that the expression
\[
G^2(t) - R(t)G_1^2(t)
\]
be divisible by $\Pi(t)$. It is therefore enough to go back to the equation found in \S~\Go{\Here-50}{XLIX}, namely
\[
N\varphi^2(t) - R(t)\psi^2(t) = \Pi(t) \left(gt-g'\right),
\]
to infer the result we announced:
\[
\sn^2\omega = \frac{g'}{g}.
\]
But we see, in addition, that we can put
\[
\rho\left[G(t) + \sqrt{R(t)}G_1(t)\right] =
  \sqrt{N}\varphi(t) + \sqrt{R(t)}\psi(t),
\]
with $\rho$ denoting a constant. Here are the consequences to draw from this relation.

I will suppose that $n = 2\nu$; the polynomials $\varphi(t)$ and $\psi(t)$, whose coefficients we are to treat as known and, if we wish, express as polynomials in $h$, then have degrees $\nu$ and $\nu-1$. This being so, let us return to the original variable by putting $t=\sn^2x$. We can write $\sqrt{R(t)}\psi(t)$ and $\varphi(t)$ in the following form, namely
\begin{align*}
  \sqrt{R(t)}\psi(t) &= {}- a \frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)}
                        - a' \frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} - \ldots \\
          \varphi(t) &= {}+ b \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)}
                        + b' \frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-2)} + \ldots.
\end{align*}
We will therefore have this expression for the function $\Psi(x)$:
\begin{multline*}
\rho\Psi(x) =
  - a \frac{D_x^{2\nu-1}(k^2\sn^2x)}{\Gamma(2\nu+1)}
  - a'\frac{D_x^{2\nu-3}(k^2\sn^2x)}{\Gamma(2\nu-1)} - \ldots \\
+ \sqrt{N}\left[
    b \frac{D_x^{2\nu-2}(k^2\sn^2x)}{\Gamma(2\nu)}
  + b'\frac{D_x^{2\nu-4}(k^2\sn^2x)}{\Gamma(2\nu-2)} + \ldots
\right],
\end{multline*}
where the constants $a$, $a'$, \ldots, $b$, $b'$, \ldots\ are determined linearly by the coefficients of $\varphi(t)$ and $\psi(t)$.

\leavevmode\Pg{138}Now, by putting $x=iK'+\varepsilon$ and recalling that we supposed $n = 2\nu$, we infer the following equality:
\[
\rho\left( \frac{1}{\varepsilon^{n+1}} + \frac{\alpha_0}{\varepsilon^n} +
  \frac{\alpha_1}{\varepsilon^{n-1}} + \ldots \right) =
  \frac{a}{\varepsilon^{n+1}} + \frac{a'}{\varepsilon^{n-1}} + \ldots + \sqrt{N}
  \left( \frac{b}{\varepsilon^n} + \frac{b'}{\varepsilon^{n-2}} + \ldots\right),
\]
whence we get
\begin{alignat*}{2}
  & \rho &&= a, \\
  & \rho \alpha_0 &&= b \rlap{$\sqrt{N},$} \\
  & \rho \alpha_1 &&= a', \\
\dotfillalignat.
\end{alignat*}
Let us eliminate the undetermined quantity $\rho$ and replace the coefficients $\alpha_0$, $\alpha_1$, \ldots\ by their values (\S~\Go{\Here-51}{L}, p.~\Go{\Here-p-135}{135}); we then have the relations
\begin{gather*}
\lambda = - \frac{b\sqrt{N}}{a}, \\
h_1 + \tfrac{1}{2}(\lambda^2 - \Omega) = \frac{a'}{a},\\
\dotfillgather.
\end{gather*}
The first gives the expression for $\lambda$, and by this route we see that it contains no irrationality other than $\sqrt{N}$. We would reach the same conclusion in the case $n = 2\nu-1$, and this is the result I chiefly meant to establish, after proving that $\sn^2\omega$ is a rational function of $h$. As we will see, studying the solutions of Lamé's equation that correspond to the roots of the equation $N = 0$ will let us go further and look still more closely at the nature of these expressions for $\lambda$ and $\sn^2\omega$.

\setcounter{footnote}{0}\PaperStart{52}{§ LI. The four kinds of doubly periodic solutions}
\SectionHead{LI.}
We saw in \S~\Go{\Here-50}{XLIX} (p.~\Go{\Here-p-133}{133}) that when $N = 0$, the general integral of the differential equation is no longer represented by the formula
\[
y = CF(x) + C'F(-x),
\]
since the ratio $\frac{F(x)}{F(-x)}$ then reduces to a constant, and we established, as a consequence, that the multipliers of the function of the second kind become equal to one up to sign. Depending on the various combinations of the signs of $\mu$ and $\mu'$, we can thus have particular solutions \Pg{139} of four kinds, characterized by the following relations:
\begin{align*}
\tag*{(I)}  F(x+2K) &= -F(x),  & F(x+2iK') &= +F(x), \\
\tag*{(II)} F(x+2K) &= -F(x),  & F(x+2iK') &= -F(x), \\
\tag*{(III)}F(x+2K) &= +F(x),  & F(x+2iK') &= -F(x), \\
\tag*{(IV)} F(x+2K) &= +F(x),  & F(x+2iK') &= +F(x).
\end{align*}
All four do indeed occur, and the first three, in which $F(x)$ has in turn the periodicity of $\sn x$, $\cn x$, $\dn x$, are found by putting $\lambda = 0$ in the general expression in that formula, together with $\omega=0$, $\omega=K$, $\omega=K+iK'$. To show this, we note that the values of the simple element
\[
f(x) = e^{\lambda(x-iK')} \chi(x)
\]
are then $f(x) = k\sn x, ik\cn x, i\dn x$ in these three cases, so that the expansions in series of $f(iK'+ \varepsilon)$ contain only odd powers of $\varepsilon$, and all the coefficients denoted by $H_i$ vanish for even values of the index. Of the two conditions found in \S~\Go{\Here-46}{XLV} (p.~\Go{\Here-p-123}{123}) for determining $\omega$ and $\lambda$, namely
\begin{align*}
H_{2\nu-1} + h_1 H_{2\nu-3} + h_2 H_{2\nu-5} + \ldots + h_{\nu-1} H_1 + h_{\nu} &= 0,\\
2\nu H_{2\nu} + (2\nu - 2)h_1 H_{2\nu-2} + (2\nu-4)h_2 H_{2\nu-4} + \ldots + 2h_{\nu-1} H_2 &= 0,
\end{align*}
in the case $n=2\nu$, and then, if we suppose $n=2\nu - 1$,
\begin{align*}
H_{2\nu-2} + h_1 H_{2\nu-4} + h_2 H_{2\nu-6} + \ldots + h_{\nu-1} H_0 &= 0,\\
(2\nu-1) H_{2\nu-1} + (2\nu-3) h_1 H_{2\nu-3} + \ldots + h_{\nu-1} H_1 - h_{\nu} &= 0,
\end{align*}
we thus see that only one remains and determines the constant $h$, the other being satisfied automatically.

But to be more precise, let
\begin{align*}
k\sn(iK' + \varepsilon)  &= \frac{1}{\varepsilon} + p_1 \varepsilon + p_2 \varepsilon^3 + \ldots + p_i \varepsilon^{2i-1} + \ldots,\\
ik\cn(iK' + \varepsilon) &= \frac{1}{\varepsilon} + q_1 \varepsilon + q_2 \varepsilon^3 + \ldots + q_i \varepsilon^{2i-1} + \ldots,\\
i\dn(iK' + \varepsilon)  &= \frac{1}{\varepsilon} + r_1 \varepsilon + r_2 \varepsilon^3\Sic{142} + \ldots + r_i \varepsilon^{2i-1} + \ldots;
\end{align*}
I will put, in the case $n = 2\nu$,
\begin{alignat*}{5}
P &= p_{\nu} &&+ h_1 p_{\nu-1} &&+ h_2 p_{\nu-2} &&+ \ldots + h_{\nu-1} p_1 &&+ h_{\nu},\\
Q &= q_{\nu} &&+ h_1 q_{\nu-1} &&+ h_2 q_{\nu-2} &&+ \ldots + h_{\nu-1} q_1 &&+ h_{\nu},\\
R &= r_{\nu} &&+ h_1 r_{\nu-1} &&+ h_2 r_{\nu-2} &&+ \ldots + h_{\nu-1} r_1 &&+ h_{\nu},
\end{alignat*}
\Pg{140} and then, if we suppose $n=2\nu - 1$,
\begin{alignat*}{4}
P &= (2\nu-1) p_{\nu} &&+ (2\nu-3) h_1 p_{\nu-1} &&+ \ldots + h_{\nu-1} p_1 &&- h_{\nu},\\
Q &= (2\nu-1) q_{\nu} &&+ (2\nu-3) h_1 q_{\nu-1} &&+ \ldots + h_{\nu-1} q_1 &&- h_{\nu},\\
R &= (2\nu-1) r_{\nu} &&+ (2\nu-3) h_1 r_{\nu-1} &&+ \ldots + h_{\nu-1} r_1 &&- h_{\nu}.
\end{alignat*}
This being so, the equations
\[
P=0, \quad Q=0, \quad R=0
\]
determine the particular values of $h$ to which the three kinds of solutions we have considered correspond, and we see that in both cases they are all of degree $\nu$.

All that now remains for us is to find the solutions of the fourth kind, whose periodicity is that of $\sn^2x$, but they follow less immediately from the general expression for $F(x)$ than the preceding ones. Indeed, we must then suppose the constant $\lambda$ and $\sn \omega$ to be infinite; I will first give a more direct and easier way to find them.

Let us first take $n=2\nu$; I note that every solution of the differential equation by a doubly periodic function of the first kind comes from the expansion
\[
y = \frac{1}{\varepsilon^{2\nu}} + \frac{h_1}{\varepsilon^{2\nu-2}} + \ldots + \frac{h_{\nu-1}}{\varepsilon^2} + h_{\nu},
\]
and is given by the expression
\begin{multline*}
F(x) =     \frac{D_x^{2\nu-2} (k^2\sn^2 x)}{\Gamma(2\nu)}
     + h_1 \frac{D_x^{2\nu-4} (k^2\sn^2 x)}{\Gamma(2\nu-2)} + \ldots
     + h_{\nu-1}              (k^2\sn^2 x) \\
     + h_{\nu} - h_{\nu-1} s_0 - h_{\nu-2} \frac{s_1}{3} - \ldots
     - h_1\frac{s_{\nu-2}}{2\nu-3} - \frac{s_{\nu-1}}{2\nu-1}.
\end{multline*}

This being so, let us choose $h$ so that
\[
F(iK' + \varepsilon) = \frac{1}        {\varepsilon^{2\nu}}
                     + \frac{h_1}      {\varepsilon^{2\nu-2}} + \ldots
                     + \frac{h_{\nu-1}}{\varepsilon^{2}} + h_{\nu}
                     + h_{\nu+1} \varepsilon^2,
\]
which gives the condition
\[
\nu s_{\nu} + (\nu-1)h_1 s_{\nu-1} + (\nu-2)h_2 s_{\nu-2} + \ldots + h_{\nu-1} s_1 = h_{\nu+1};
\]
I say that the doubly periodic function
\[
D_x^2 F(x) - \left[n(n+1)k^2 \sn^2 x + h\right] F(x)
\]
\Pg{141} is necessarily zero. Indeed, if, after setting $x=iK'+\varepsilon$, we expand it in increasing powers of $\varepsilon$, not only the principal part but also the \Example{70}independent term will disappear, as we saw in \S~\Go{\Here-45}{XLIV}, p.~\Go{\Here-p-121}{121}. Since there is no principal part, we conclude that the function is constant; finally, the constant itself is zero, since it is a homogeneous linear expression in the term independent of $\varepsilon$ and the coefficients of the various terms in $\frac{1}{\varepsilon}$.

Next let $n=2\nu-1$; since the expansion we get from the differential equation, namely
\[
y = \frac{1}{\varepsilon^{2\nu-1}} + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-1}}{\varepsilon} + \ldots,
\]
contains a term in $\frac{1}{\varepsilon}$, we must first make it disappear by setting $h_{\nu-1} = 0$ if we are to deduce a doubly periodic function of the first kind. It will thus be
\[
F(x) =  -\frac{D_x^{2\nu-3} (k^2 \sn^2 x)}{\Gamma(2\nu-1)}
  -h_1\frac{D_x^{2\nu-5} (k^2 \sn^2 x)}{\Gamma(2\nu-3)} - \ldots
  -h_{\nu-2}D_x          (k^2 \sn^2 x).
\]
This being so, if we confine ourselves to the principal part, we will have
\[
F(iK' + \varepsilon) =
    \frac{1}{\varepsilon^{2\nu-1}}
  + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-2}}{\varepsilon^3}.
\]
It follows that if we leave the constant $h$ undetermined, the expansion of the expression
\[
D_x^2 F(x) - \left[ n(n+1)k^2 \sn^2 x + h \right] F(x),
\]
after setting $x=iK'+\varepsilon$, will begin with a term in $\frac{1}{\varepsilon^3}$. But let us set $h_{\nu-1} = 0$; since we can then write
\[
F(iK' + \varepsilon) =
    \frac{1}{\varepsilon^{2\nu-1}}
  + \frac{h_1}{\varepsilon^{2\nu-3}} + \ldots
  + \frac{h_{\nu-2}}{\varepsilon^3}
  + \frac{h_{\nu-1}}{\varepsilon},
\]
we see that this expansion will begin with a term in $\frac{1}{\varepsilon}$, which itself must necessarily vanish. This proves that under the stated condition the result of substituting the function $F(x)$ into the left-hand side of the differential equation can only be a constant. I add that this constant is zero, since the result of the substitution, like $F(x)$, is a function that changes sign with the variable. Let us \Pg{142} therefore put, in the case $n = 2\nu$,
\[
S = \nu s_{\nu} + (\nu-1) h_1 s_{\nu-1} + (\nu-2) h_2 s_{\nu-2} + \ldots
  + h_{\nu-1} s_1 - h_{\nu+1},
\]
and then, if we suppose $n = 2\nu-1$,
\[
S = h_{\nu-1}.
\]
We see that the equations
\[
P = 0, \quad Q = 0, \quad R = 0, \quad S=0
\]
determine the values of $h$ to which the four kinds of doubly periodic solutions discovered by Lamé correspond. These solutions are now distinguished not by their algebraic expression, as the illustrious author distinguished them, but by the nature of their periodicity. We also see that the condition $N = 0$, from which they were derived, takes the form
\[
PQRS = 0,
\]
and we immediately check that the product of the four factors, in both cases $n = 2\nu$ and $n = 2\nu-1$, is indeed of degree $2n+1$ in $h$, as we established for $N$ in \S~\Go{\Here-50}{XLIX}, page~\Go{\Here-p-133}{133}.

Here now is the procedure I announced for deducing the solutions of the fourth kind from the general solution.

\setcounter{footnote}{0}\PaperStart{53}{§ LII. Solutions of the fourth kind deduced from the general solution}
\SectionHead{LII.}
I return to the simple element
\[
f(x) = \frac{H'(0) H(x+\omega)}{\Theta(x)\Theta(\omega)} \,
    e^{ \left[ \lambda - \frac{\Theta'(\omega)}{\Theta(\omega)} \right]
        (x-iK') + \frac{i\pi\omega}{2K} },
\]
where $\lambda$ and $\sn\omega$ are determinate functions of $h$; I suppose that both become infinite for a certain value of this constant, and I propose to see what the expression for $f(x)$ becomes when we give $h$ this value. For this purpose, suppose that $\lambda$ is expressed in terms of $\omega$. I will put
\[
\omega = iK' + \delta,
\]
which, after an easy simplification, gives
\[
f(x) = \frac{H'(0) \Theta(x+\delta)}{\Theta(x) H(\delta)} \,
    e^{ \left[ \lambda - \frac{H'(\delta)}{H(\delta)} \right]
       (x-iK') + \frac{i\pi\delta}{2K}\Sic{144} }.
\]
\Pg{143} Now, expanding in increasing powers of~$\delta$, we have
\[
\frac{H'(\delta)}{H(\delta)} = \frac{1}{\delta} - \left( s_0 - \frac{J}{K} \right) \delta
  - \frac{s_1 \delta^3}{3} - \frac{s_2 \delta^5}{5} - \ldots.
\]
This being so, for the exponential
\[
e^{\left[ \lambda - \frac{H'(\delta)}{H(\delta)} \right] (x-iK') }
\]
to be finite when we set $\delta = 0$, we see that $\lambda$ must be expressed in terms of $\omega$ in such a way that, on supposing $\omega = iK' + \delta$, we have
\[
\lambda = \frac{1}{\delta} + \lambda_0 + \lambda_1\delta + \ldots.
\]
Indeed, this form of expansion gives
\[
\lambda - \frac{H'(\delta)}{H(\delta)} = \lambda_0
      + \left( \lambda_1 + s_0 - \frac{J}{K} \right) \delta + \ldots.
\]
We also have at once
\begin{gather*}
\frac{H'(0)}{H(\delta)} = \frac{1}{\delta}
  + \left( s_0 - \frac{J}{K} \right) \frac{\delta}{2} + \ldots,\\
\frac{\Theta(x+\delta)}{\Theta(x)} = 1 + \frac{\Theta'(x)}{\Theta(x)} \delta + \ldots,
\end{gather*}
and we infer the expression
\[
f(x) = e^{\lambda_0 (x-iK')}
\left( \frac{1}{\delta} + X + X_1 \delta + \ldots \right),
\]
where the term independent of $\delta$, the only one we will consider, is
\[
X = \left( \lambda_1 + s_0 - \frac{J}{K} \right) (x-iK')
  + \frac{i\pi}{2K} + \frac{\Theta'(x)}{\Theta(x)}.
\]
It shows that the formulas for $n = 2\nu$ and $n = 2\nu-1$,
\begin{align*}
F(x) &= -   \frac{D_x^{2\nu-1} f(x)}{\Gamma(2\nu)}
       -h_1\frac{D_x^{2\nu-3}\Sic{146} f(x)}{\Gamma(2\nu-2)} - \ldots
       -h_{\nu-1} D_x f(x),
\intertext{then}
F(x) &= +\frac{D_x^{2\nu-2} f(x)}{\Gamma(2\nu-1)}
       +h_1 \frac{D_x^{2\nu-4}\Sic{147} f(x)}{\Gamma(2\nu-3)} + \ldots
       +h_{\nu-1} f(x),
\end{align*}
each contain a term in $\frac{1}{\delta}$, which for the first is
\[
-e^{\lambda_0 (x-iK')}
  \left[ \frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu)}
    + h_1 \frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots + h_{\nu-1} \lambda_0 \right],
\]
\Pg{144} and in the second
\[
e^{\lambda_0 (x-iK')}\left[ \frac{\lambda_0^{2\nu-2}}{\Gamma(2\nu-1)}
                         +h_1\frac{\lambda_0^{2\nu-4}}{\Gamma(2\nu-3)} + \ldots
                         +h_{\nu-1} \right].
\]
So, in order to get finite quantities when we set $\delta = 0$, it is necessary that $\lambda_0$ satisfy the equations
\begin{align*}
\frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu)}
  + h_1\frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots + h_{\nu-1}\lambda_0 &= 0,\\
\frac{\lambda_0^{2\nu-2}}{\Gamma(2\nu-1)} + h_1\frac{\lambda_0^{2\nu-4}}{\Gamma(2\nu-3)}
  + \ldots + h_{\nu-1} &= 0.
\end{align*}
This being so, the expressions for $F(x)$ are transformed as follows.

Let, in general,
\[
f(x) = e^{\lambda x} X,
\]
where $\lambda$ and $X$ denote an arbitrary constant and an arbitrary function. We see easily that the quantity
\[
AD^n_x f(x) + A_1 D_x^{n-1} f(x) + \ldots + A_n f(x),
\]
if we assume the relation
\[
A \lambda^n + A_1 \lambda^{n-1} + \ldots + A_n = 0,
\]
can be expressed in terms of the new function
\[
f_1(x) = e^{\lambda x} D_x X,
\]
by the formula
\begin{align*}
AD_x^{n-1} f_1(x) &+ (A\lambda + A_1) D_x^{n-2} f_1(x) + \ldots\\
  &+(A \lambda^{n-1} + A_1 \lambda^{n-2} + \ldots + A_{n-1}) f_1(x).
\end{align*}

In the case we have been led to, the value of $X$ immediately gives the expression
\[
f_1(x) = e^{\lambda_0 (x-iK')} (\lambda_1 + s_0 - k^2 \sn^2 x),
\]
and consequently we obtain $F(x)$ as the product of the exponential $e^{\lambda_0 x}$ and a doubly periodic function of the first kind, formed linearly from the derivatives of $\sn^2x$. The preceding analysis, in establishing the existence of solutions of this kind to the differential equation, connects them with the values of $h$ that make the constants $\lambda$ and $\sn\omega$ both infinite; we also see that, in the particular case where $\lambda_0$ is zero, these solutions do indeed give the functions I set out to deduce from the \Pg{145} general solution. But let us return to the first form, which we found using the function
\[
f(x) = e^{\lambda_0 (x-iK')} \left( \frac{1}{\delta} + X + X_1\delta + \ldots \right).
\]

Since the term $\frac{e^{\lambda_0(x-iK')}}{\delta}$ disappears, as we saw, from the expression for $F(x)$, we can more simply take at the limit, for $\delta = 0$,
\[
f(x) = e^{\lambda_0(x-iK')} X.
\]

This function therefore plays the role of the simple element. When we put $x = iK'+\varepsilon$, we can easily find its expansion and thus get the quantities that replace, in the present case, the coefficients generally denoted by $H_0$, $H_1$, etc. Indeed, for $x = iK'+\varepsilon$ we have
\[
X = \left( \lambda_1 + s_0 - \frac{J}{K} \right) \varepsilon
  + \frac{H'(\varepsilon)}{H(\varepsilon)} = \frac{1}{\varepsilon}
  + \lambda_1 \varepsilon - \frac{s_1 \varepsilon^3}{3} - \frac{s_2 \varepsilon^5}{5}
  - \ldots.
\]
Let us multiply both sides by $e^{\lambda_0 \varepsilon}$ and put
\[
e^{\lambda_0\varepsilon} X = \tfrac{1}{\varepsilon}\Sic{148} + S_0 + S_1\varepsilon + \ldots + S_i\varepsilon^i;
\]
we will find
\begin{align*}
S_0 &= \lambda_0,    \\
S_1 &= \frac{\lambda^2_0}{1 \cntrdot 2} + \lambda_1,\\
S_2 &= \frac{\lambda^3_0}{1 \cntrdot 2 \cntrdot 3} + \lambda_1 \lambda_0, \\
S_3 &= \frac{\lambda^4_0}{1\cntrdot 2\cntrdot 3\cntrdot 4}
     + \lambda_1\frac{\lambda^2_0}{1 \cntrdot 2} - \frac{s_1}{3},\\
\dotfillalign,
\end{align*}
where $S_i$ is, in general, a polynomial of degree $i + 1$ in $\lambda_0$ containing only odd powers or only even powers, according as the index is even or odd. The conditions given in \S~\Go{\Here-46}{XLV} (p.~\Go{\Here-p-123}{123}), when we add the equation in $\lambda_0$ found before, therefore lead, in the two cases $n=2\nu$, $n = 2\nu-1$, to these three relations:
\begin{align*}
     \frac{\lambda_0^{2\nu-1}}{\Gamma(2\nu  )}
+ h_1\frac{\lambda_0^{2\nu-3}}{\Gamma(2\nu-2)} + \ldots
   + h_{\nu-1} \lambda_0 &= 0, \\
S_{2\nu-1} + h_1 S_{2\nu-3} + h_2 S_{2\nu-5} + \ldots + h_{\nu-1}S_1\Sic{149} + h_{\nu} &= 0,\\
2\nu S_{2\nu} + (2\nu-2)h_1 S_{2\nu-2} + (2\nu-4)h_2 S_{2\nu-4} + \ldots
  + 2h_{\nu-1} S_2 &=0,
\end{align*}
\Pg{146} when we suppose $n=2\nu$, and then
\begin{gather*}
         \frac{\lambda^{2\nu-2}_0}{\Gamma(2\nu-1)}
   + h_1 \frac{\lambda^{2\nu-4}_0}{\Gamma(2\nu-3)} + \ldots + h_{\nu-1} = 0, \\
S_{2\nu-2} + h_1 S_{2\nu-4} + h_2 S_{2\nu-6} + \ldots + h_{\nu-1} S_0 = 0,\\
(2\nu-1)S_{2\nu-1} + (2\nu-3)h_1 S_{2\nu-3} + \ldots + h_{\nu-1} S_1 - h_{\nu} = 0
\end{gather*}
for $n = 2\nu-1$. They give us a way to find the three quantities $\lambda_0$, $\lambda_1$ and $h$ directly, without assuming we know the general solution. They also show that we have in particular the value $\lambda_0=0$, to which Lamé's solutions correspond. Indeed, when $\lambda_0$ is taken to be zero, we get
\[
S_{2i} = 0, \quad S_1 = \lambda_1, \quad S_{2i+1} = -\frac{s_i}{2i+1}.
\]
This being so, in the case $n = 2\nu$, the first and third equations are satisfied automatically; the second, which becomes
\[
-\frac{s_{\nu-1}}{2\nu-1} - h_1\frac{s_{\nu-2}}{2\nu-3} - h_2\frac{s_{\nu-3}}{2\nu-5}
  + \ldots + h_{\nu-1} \lambda_1 + h_{\nu} = 0,
\]
determines only $\lambda_1$. We must therefore turn to one of the infinitely many relations that were given in \S~\Go{\Here-47}{XLVI} (p.~\Go{\Here-p-125}{125}) in the following forms:
\[
\mathfrak{H}_i = 0, \quad \mathfrak{H}_{2i} = h_{i+\nu}, \quad
   \mathfrak{H}_{2i+2\nu+1} = Ch'_i.
\]

The simplest is
\[
\mathfrak{H}_2 = h_{\nu+1},
\]
or, in other words,
\begin{multline*}
\nu(2\nu+1) H_{2\nu+1}\Sic{150} + (\nu-1)(2\nu-1) h_1 H_{2\nu-1} \\
+ (\nu-2)(2\nu-3) h_2 H_{2\nu-3} + \ldots + 3h_{\nu-1} H_3 + h_{\nu+1} = 0,
\end{multline*}
and we immediately infer
\[
-\nu s_{\nu} - (\nu-1)h_1 s_{\nu-1} - (\nu-2)h_2 s_{\nu-2} - \ldots - h_{\nu-1} s_1
   +h_{\nu+1} = 0,
\]
which is the equation in $h$ found before.

Finally, in the case $n = 2\nu-1$, our three relations are satisfied if we set $h_{\nu-1}=0$; so in this way, too, we recover the result we had reached earlier by an entirely different method.

\LastLine{End of the first part.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{French–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{French--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{addition des arguments}{addition of arguments}{the addition theorem of the elliptic functions}
\TermRow{2}{affixe}{complex coordinate}{our rendering; no established English word was found; the complex number that belongs to a point of the plane}
\TermRow{3}{axe instantané}{instantaneous axis}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{4}{axes principaux d'inertie}{principal axes of inertia}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{5}{constante arbitraire}{arbitrary constant}{\Go{ref-3}{Goursat I}, \Go{ref-2}{Forsyth}, \Go{ref-1}{Baker}}
\TermRow{6}{corps solide}{rigid body}{\Go{ref-10}{Routh}; in the theory of heat: “solid body”}
\TermRow{7}{cosinus de direction}{direction cosines}{\Go{ref-10}{Routh}, \Go{ref-3}{Goursat I}}
\TermRow{8}{couple d'impulsion}{impulsive couple}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{9}{courbe à double courbure}{curve of double curvature}{\Go{ref-10}{Routh}; a curve that does not lie in a plane}
\TermRow{10}{courbe rectifiable}{rectifiable curve}{\Go{ref-3}{Goursat I}; a curve whose arc length is found in finite form}
\TermRow{11}{dans le domaine de}{in a neighborhood of}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{12}{décomposition en éléments simples}{decomposition into simple elements}{\Go{ref-4}{Goursat II}}
\TermRow{13}{demi-période}{half-period}{\Go{ref-1}{Baker}, \Go{ref-7}{Harkness--Morley 1893}, \Go{ref-4}{Goursat II}}
\TermRow{14}{dérivée logarithmique}{logarithmic derivative}{\Go{ref-3}{Goursat I}, \Go{ref-6}{Hancock}, \Go{ref-1}{Baker}}
\TermRow{15}{déterminant; déterminant fonctionnel}{determinant; functional determinant}{\Go{ref-3}{Goursat I}, \Go{ref-6}{Hancock}; of two solutions of a linear equation: now “Wronskian”}
\TermRow{16}{développement suivant les puissances croissantes}{expansion in increasing powers}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}}
\TermRow{17}{élastique (courbe)}{elastica}{\Go{ref-9}{Greenhill}, \Go{ref-5}{Whittaker--Watson}; the equilibrium shape of a bent elastic rod}
\TermRow{18}{élément simple}{simple element}{\Go{ref-2}{Forsyth}, \Go{ref-4}{Goursat II}; the function with one simple pole and residue 1 from which the others are built}
\TermRow{19}{ellipsoïde central}{central ellipsoid}{\Go{ref-10}{Routh}; Poinsot's ellipsoid}
\TermRow{20}{équation aux différences partielles}{partial differential equation}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}, \Go{ref-10}{Routh}; the older French name}
\TermRow{21}{équation de Lamé}{Lamé's equation}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-2}{Forsyth}, \Go{ref-9}{Greenhill}}
\TermRow{22}{équation différentielle linéaire du second ordre}{linear differential equation of the second order}{\Go{ref-5}{Whittaker--Watson}}
\TermRow{23}{erpoloïde; poloïde}{herpolhode; polhode}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{24}{fonction doublement périodique}{doubly periodic function}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{25}{fonction doublement périodique de seconde, de troisième espèce}{doubly periodic function of the second, of the third kind}{\Go{ref-2}{Forsyth}, \Go{ref-6}{Hancock}; adding a period gives a constant factor (second kind) or an exponential factor (third kind); the names are proposed on p.~60}
\TermRow{26}{fonction elliptique}{elliptic function}{\Go{ref-6}{Hancock}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{27}{fonctions de Lamé}{Lamé functions}{in common use}
\TermRow{28}{fonctions fondamentales de Jacobi}{fundamental functions of Jacobi}{the four functions \(\Theta, H, H_1, \Theta_1\)}
\TermRow{29}{fonctions sphériques}{spherical harmonics}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-8}{Harkness--Morley 1898}}
\TermRow{30}{fonction uniforme}{single-valued function}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}, \Go{ref-7}{Harkness--Morley 1893}; never “uniform function” in this translation}
\TermRow{31}{forces accélératrices}{accelerating forces}{\Go{ref-10}{Routh}; “without accelerating forces”: without a turning moment of outer forces}
\TermRow{32}{fraction continue; réduite}{continued fraction; convergent}{in common use}
\TermRow{33}{fractions simples}{partial fractions}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}, \Go{ref-9}{Greenhill}}
\TermRow{34}{géomètre}{geometer}{a mathematician}
\TermRow{35}{imaginaires conjugués}{complex conjugate}{\Go{ref-3}{Goursat I}, \Go{ref-4}{Goursat II}}
\TermRow{36}{infini simple; infini double}{simple infinity; double infinity}{\Go{ref-2}{Forsyth}; a point where the function becomes infinite: a simple or a double pole}
\TermRow{37}{intégrale abélienne; fonction abélienne}{Abelian integral; Abelian function}{\Go{ref-2}{Forsyth}, \Go{ref-7}{Harkness--Morley 1893}, \Go{ref-1}{Baker}}
\TermRow{38}{intégrale elliptique de première, de troisième espèce}{elliptic integral of the first, of the third kind}{\Go{ref-6}{Hancock}, \Go{ref-5}{Whittaker--Watson}, \Go{ref-9}{Greenhill}}
\TermRow{39}{intégrale générale; intégrale complète}{general integral; complete integral}{\Go{ref-3}{Goursat I}, \Go{ref-2}{Forsyth}, \Go{ref-6}{Hancock}; both mean the solution with all its arbitrary constants}
\TermRow{40}{intégrale hyperelliptique}{hyperelliptic integral}{\Go{ref-4}{Goursat II}, \Go{ref-3}{Goursat I}, \Go{ref-1}{Baker}}
\TermRow{41}{membre à membre}{side by side}{of adding or dividing two equations}
\TermRow{42}{module}{modulus}{\Go{ref-6}{Hancock}, \Go{ref-9}{Greenhill}, \Go{ref-5}{Whittaker--Watson}; the constant \(k\) of the elliptic functions; also the absolute value of a complex number}
\TermRow{43}{moment d'impulsion}{moment of impulse}{our rendering; no established English word was found; now “angular momentum”}
\TermRow{44}{moments d'inertie}{moments of inertia}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{45}{mouvement moyen}{mean motion}{\Go{ref-10}{Routh}}
\TermRow{46}{multiplicateur}{multiplier}{\Go{ref-2}{Forsyth}, \Go{ref-9}{Greenhill}, \Go{ref-6}{Hancock}; the factor that a function takes with a period}
\TermRow{47}{multiplicateurs réciproques}{reciprocal multipliers}{in common use}
\TermRow{48}{ordre de multiplicité}{order of multiplicity}{\Go{ref-2}{Forsyth}, \Go{ref-4}{Goursat II}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{49}{partie principale}{principal part}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}; the terms with negative powers}
\TermRow{50}{partie réelle}{real part}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{51}{pendule sphérique; pendule conique}{spherical pendulum; conical pendulum}{\Go{ref-9}{Greenhill}; in this book the two names mean the same}
\TermRow{52}{périodicité}{periodicity}{\Go{ref-2}{Forsyth}, \Go{ref-6}{Hancock}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{53}{plan invariable}{invariable plane}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\TermRow{54}{point pesant}{heavy particle}{\Go{ref-10}{Routh}}
\TermRow{55}{point singulier; points à apparence singulière}{singular point; apparently singular points}{\Go{ref-4}{Goursat II}, \Go{ref-8}{Harkness--Morley 1898}, \Go{ref-5}{Whittaker--Watson}; the French phrase renders a name of Weierstrass; now “apparent singular points”}
\TermRow{56}{pôle; pôle unique}{pole; single pole}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{57}{polynôme entier}{polynomial}{\Go{ref-4}{Goursat II}, \Go{ref-3}{Goursat I}}
\TermRow{58}{premier membre; second membre}{left-hand side; right-hand side}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{59}{quadratures}{quadratures}{\Go{ref-3}{Goursat I}; integrals}
\TermRow{60}{rayon de courbure; rayon de torsion}{radius of curvature; radius of torsion}{\Go{ref-3}{Goursat I}}
\TermRow{61}{rayon vecteur}{radius vector}{\Go{ref-10}{Routh}, \Go{ref-3}{Goursat I}}
\TermRow{62}{rectangle des périodes}{rectangle of periods}{with the corners \(0, 2K, 2K+2iK', 2iK'\)}
\TermRow{63}{résidu}{residue}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{64}{rotation d'un corps autour d'un point fixe}{rotation of a body about a fixed point}{in common use}
\TermRow{65}{solution particulière; solution complète}{particular solution; complete solution}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-9}{Greenhill}}
\TermRow{66}{sous forme finie explicite}{in explicit finite form}{without a sign of integration or an infinite series}
\TermRow{67}{sous forme rationnelle et entière}{in rational and integral form}{\Go{ref-2}{Forsyth}, \Go{ref-9}{Greenhill}}
\TermRow{68}{substitution}{substitution}{\Go{ref-3}{Goursat I}, \Go{ref-1}{Baker}}
\TermRow{69}{suivant le module}{modulo}{in common use}
\TermRow{70}{terme indépendant}{independent term}{in common use}
\TermRow{71}{unipolaire}{unipolar}{our rendering; no established English word was found; said of a doubly periodic function with one simple pole in the rectangle of periods}
\TermRow{72}{vitesse; vitesse angulaire}{velocity; angular velocity}{\Go{ref-10}{Routh}, \Go{ref-9}{Greenhill}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep the notation of the book. The entries below explain the signs that recur, and those that a reader of today could misread. The links on the right open the printed page on which the sign stands with this meaning. Many letters have a new meaning in another section.\par
\Subhead{Conventions of this edition}
\noindent The print sets the capital letters of the formulas upright and the small letters in italics; here both are in italics, except where the book itself opposes an upright small letter to an italic one. The numbers of formulas and cases (1), (I), 1\textsuperscript{o} stand on the right, in the print on the left. The footnotes are numbered through each section. The numbers in the outer margin are the page numbers of the print. A small circle marks a \Go{misprints}{misprint}; it is no part of the formula. “§~VI, p.~15” means section and page of this book. Rows of dots stand for formulas that the author leaves out.\par\smallskip
\noindent The German letters are \(\mathfrak a, \mathfrak b, \mathfrak c, \mathfrak v\)~(a, b, c, v) and the capitals \(\mathfrak A, \mathfrak B, \mathfrak C, \mathfrak H, \mathfrak L, \mathfrak P, \mathfrak Q, \mathfrak X\)~(A, B, C, H, L, P, Q, X).\par
\Subhead{Elliptic functions and theta functions}
\Sym{1}{\(\operatorname{sn} x,\ \operatorname{cn} x,\ \operatorname{dn} x\)}{The elliptic functions of Jacobi for the modulus~\(k\), in Gudermann's notation. \(\operatorname{sn}^2 x\) is the square of \(\operatorname{sn} x\), and \(\operatorname{cn} x \operatorname{dn} x\) is a product. Another modulus is written behind the argument, as in \(\operatorname{sn}(\upsilon, k')\).}
\Sym{15}{\(k'\)}{The complementary modulus: \(k^2 + k'^2 = 1\).}
\Sym{118}{\(K,\ J\)}{\(K\) is the complete elliptic integral of the first kind. \(J\) is the integral of \(\frac{k^2x^2\,dx}{\sqrt{(1-x^2)(1-k^2x^2)}}\) from 0 to~1. With the complete integral \(E\) of the second kind, \(J = K - E\).}
\Sym{2}{\(2K,\ 2iK'\)}{The two periods. \(K'\) is the integral~\(K\) for the modulus~\(k'\). The “rectangle of periods” has the sides \(2K\) and~\(2iK'\).}
\Sym{2}{\(\Theta(x),\ H(x)\)}{Jacobi's theta functions; \(H\) is a capital eta. In the numbering now usual, \(\Theta(x) = \vartheta_4\) and \(H(x) = \vartheta_1\), both for the argument \(\frac{\pi x}{2K}\). One has \(\sqrt k \operatorname{sn} x = \frac{H(x)}{\Theta(x)}\).}
\Sym{15}{\(\Theta_1(x),\ H_1(x)\)}{\(\Theta_1(x) = \Theta(x+K)\) and \(H_1(x) = H(x+K)\); now \(\vartheta_3\) and \(\vartheta_2\).}
\Sym{60}{\(\theta_0(u),\ \theta_1(u),\ \theta_2(u),\ \theta_3(u)\)}{\(\Theta(u)\), \(H(u)\), \(H_1(u)\), \(\Theta_1(u)\), in this order. The index~\(s\) is taken modulo~4.}
\Sym{65}{\(\theta_{\mu,\nu}(u)\)}{The same four functions with two indices that are 0 or~1: \(\theta_{0,1} = \Theta\), \(\theta_{1,1} = H\), \(\theta_{1,0} = H_1\), \(\theta_{0,0} = \Theta_1\).}
\Sym{8}{\(\operatorname{Al}(x)_1\)}{A power series of Weierstrass that converges for every value of~\(x\). It differs from \(H(x)\) by a constant and an exponential factor (p.~9). \(\operatorname{Al}(z)_3\) on p.~91 is another function of the same family.}
\Sym{21}{\(q\)}{\(q = e^{-\frac{\pi K'}{K}}\), as in Jacobi.}
\Sym{53}{\(\operatorname{am} u\)}{The amplitude of~\(u\): \(\operatorname{sn} u = \sin \operatorname{am} u\).}
\Sym{84}{\(E(u)\)}{Jacobi's function of the second kind, the integral of \(\operatorname{dn}^2 u\,du\) from 0 to~\(u\).}
\Sym{40}{\(\Pi(u, i\sigma)\)}{In Siacci's letter: Jacobi's elliptic integral of the third kind. On pp.~8, 49, 118 and 134 the letter \(\Pi\) is the name of other functions.}
\Subhead{Operations}
\Sym{2}{\(D_x,\ D_x^{n}\)}{The first and the \(n\)th derivative with respect to~\(x\). \(D_x \log \chi(x)\) is the logarithmic derivative. \(D_\omega\) and \(D_a\) differentiate with respect to a parameter (p.~13, 62).}
\Sym{99}{\(y^{n},\ y^{n-1},\ f_1^{n}(u)\)}{In § XXXVII, derivatives of the order \(n\) and \(n-1\), not powers. In the constants \(a_1^i, a_2^i, \dots\) of the same page the upper letter is an index.}
\Sym{103}{\(y^{\textsc{iv}}\)}{The fourth derivative.}
\Sym{5}{\(\sum\)}{In § I to § III, the sum over all poles of the function in the rectangle of periods. In § VIII and § IX, a sum over all positive and negative integers~\(n\), or all odd integers~\(m\).}
\Sym{122}{\(\Gamma(2\nu)\)}{The gamma function at an integer: \(\Gamma(n) = 1 \cdot 2 \cdots (n-1)\).}
\Sym{125}{\(m_i\)}{In § XLVI, the binomial coefficient \(\frac{m(m-1)\cdots(m-i+1)}{1\cdot 2\cdots i}\), as in \((i+2\nu-1)_i\).}
\Sym{125}{\(\sum_{0}{}_{i}\)}{The sum over \(i\) from 0 on.}
\Sym{5}{\(1\mathbin{.}2\)}{A full stop between two numbers or factors is a sign of multiplication.}
\Sym{40}{\(m_3^2 \gtrless a_2\)}{Greater or less than. The two signs belong to two cases, which are kept apart by \(\pm\) and \(\mp\) in the formulas.}
\Sym{40}{\(\operatorname{arc\,tang}\)}{The inverse tangent, arctan.}
\Subhead{Functions with constant multipliers}
\Sym{2}{\(\mu,\ \mu'\)}{The multipliers: the constant factors that a function takes when \(2K\) or \(2iK'\) is added to its argument.}
\Sym{4}{\(f(x)\)}{The simple element: the function with given multipliers that has one simple pole with the residue~1. It is written down for different poles on pp.~4, 79 and 122.}
\Sym{8}{\(\varphi(x),\ \chi(x)\)}{Simple elements with the pole \(iK'\). They depend on the constants \(\omega\) and~\(\lambda\); \(\varphi(x, \omega)\) and \(\chi(x, \omega)\) are the special case of p.~12.}
\Sym{15}{\(\varphi_1(x, \omega),\ \chi_1(x, \omega)\)}{The same functions with \(\omega + K\) in place of~\(\omega\), divided by~\(i\).}
\Sym{13}{\(\Omega,\ \Omega_1,\ \Omega_2\)}{Coefficients in the expansion of \(\chi(iK'+\varepsilon)\). They are functions of~\(\omega\), and \(\Omega_1\) is not a derivative of~\(\Omega\).}
\Sym{6}{\(\mathrm a,\ \mathrm a_1\)}{Upright letters: the values of \(A, A_1\) for \(\omega = 0\), as against the pole~\(a\) in italics. On p.~28 the upright \(\mathrm a, \mathrm b, \mathrm c\) are factors of \(A, B, C\), on p.~51 three constants with the sum~0, and on p.~54 the moments of inertia.}
\Sym{60}{\(\Phi_s(u)\)}{Four functions with the same multipliers up to sign, divided by the residue~\(R_s\).}
\Sym{67}{\(U_1,\ U_2,\ U_3\)}{\(ik \operatorname{cn} u\), \(k \operatorname{sn} u\), \(i \operatorname{dn} u\).}
\Sym{71}{\(\mathfrak P,\ \mathfrak Q,\ \mathfrak X\)}{The coefficients and the integral of the new equation, formed from \(P, Q, X\).}
\Subhead{Rotation and spherical pendulum}
\Sym{23}{\(a,\ a',\ a'';\ b,\ b',\ b'';\ c,\ c',\ c''\)}{The nine cosines of the angles between the fixed and the moving axes. The primes tell the three fixed axes apart. They are not derivatives.}
\Sym{27}{\(A,\ B,\ C\)}{From § XII on, \(A = a + ia'\), \(B = b + ib'\), \(C = c + ic'\). On p.~24 the same letters are the constants of Jacobi's memoir.}
\Sym{24}{\(\alpha,\ \beta,\ \gamma,\ \delta\)}{Constants of the motion; \(\alpha, \beta, \gamma\) are proportional to the reciprocals of the principal moments of inertia (p.~52). In § XLI and § XLII \(\alpha, \beta, \gamma\) are the three roots of the equation for the height~\(z\) of the pendulum.}
\Sym{24}{\(p,\ q,\ r\)}{The components of the angular velocity along the moving axes. Along the fixed axes they are \(v, v', v''\), with \(V = v + iv'\) (p.~34, 35).}
\Sym{25}{\(n\)}{In the sections on rotation, \(n^2 = (\delta-\alpha)(\gamma-\beta)\), and \(u = n(t-t_0)\) is the variable (p.~27). It is not the integer~\(n\) of Lamé's equation. Other values of this factor stand on pp.~95 and~112.}
\Sym{27}{\(\upsilon\)}{The Greek letter upsilon, a real quantity: \(\omega = i\upsilon\). For the elastica and the pendulum, \(\omega = K + i\upsilon\).}
\Sym{58}{\(Z_s,\ X_s,\ \varepsilon_s,\ \eta_s\)}{\(\mathfrak a, \mathfrak b, \mathfrak c, \mathfrak v\) and the constants that belong to them, numbered in two ways. The index is taken modulo~4.}
\Subhead{Elastica}
\Sym{93}{\(x',\ x''\)}{Derivatives of the coordinates with respect to the arc length~\(s\). From p.~94 on, \(\zeta = z'\).}
\Sym{97}{\(R,\ r\)}{The radius of curvature and the radius of torsion.}
\Subhead{Lamé's equation for any \(n\)}
\Sym{120}{\(s_0,\ s_1,\ s_2;\ h_1,\ h_2\)}{\(s_i\) are the coefficients in the expansion of \(\frac{1}{\operatorname{sn}^2\varepsilon}\), \(h_i\) those in the expansion of a solution. \(h\) without an index is the constant of the equation.}
\Sym{121}{\(h_1',\ h_2'\)}{What \(h_1, h_2\) become when \(n\) is replaced by \(-(n+1)\). They are not derivatives.}
\Sym{121}{\(\nu\)}{\(n = 2\nu\) for even and \(n = 2\nu - 1\) for odd~\(n\).}
\Sym{122}{\(H_0,\ H_1,\ H_2\)}{From § XLV on, coefficients in the expansion of \(f(iK'+\varepsilon)\). Without an argument, \(H_1\) is not the theta function \(H_1(x)\).}
\Sym{125}{\(\mathfrak H_i\)}{Coefficients of the positive powers in the expansion of \(F(iK'+\varepsilon)\).}
\Sym{132}{\(N\)}{A polynomial of degree \(2n+1\) in \(h\); \(\sqrt N = (2n+1)C\). On p.~31 \(N\) is a constant factor, and on p.~110 an accelerating force.}
\Sym{133}{\(t\)}{\(t = \operatorname{sn}^2 x\). In the sections on mechanics \(t\) is the time.}
\Sym{140}{\(P,\ Q,\ R,\ S\)}{Polynomials in~\(h\) whose zeros give the four kinds of doubly periodic solutions; \(S\) is on p.~142. For \(n = 3\) the same letters have the values of p.~128.}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, including the Theory of the Theta Functions}. Cambridge: University Press, 1897; and \emph{An Introduction to the Theory of Multiply Periodic Functions}. Cambridge: University Press, 1907.}{\Go{g-5}{5}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-68}{68}}
\GRef{2}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.}{\Go{g-5}{5}, \Go{g-18}{18}, \Go{g-21}{21}, \Go{g-25}{25}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-39}{39}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-52}{52}, \Go{g-67}{67}}
\GRef{3}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-5}{5}, \Go{g-7}{7}, \Go{g-10}{10}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-20}{20}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-68}{68}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-30}{30}, \Go{g-35}{35}, \Go{g-40}{40}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-63}{63}}
\GRef{5}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-17}{17}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-33}{33}, \Go{g-38}{38}, \Go{g-42}{42}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-65}{65}}
\GRef{6}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.}{\Go{g-11}{11}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-30}{30}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-46}{46}, \Go{g-52}{52}, \Go{g-63}{63}}
\GRef{7}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.}{\Go{g-11}{11}, \Go{g-13}{13}, \Go{g-24}{24}, \Go{g-30}{30}, \Go{g-37}{37}, \Go{g-48}{48}}
\GRef{8}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.}{\Go{g-29}{29}, \Go{g-55}{55}}
\GRef{9}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-8}{8}, \Go{g-17}{17}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-33}{33}, \Go{g-38}{38}, \Go{g-42}{42}, \Go{g-44}{44}, \Go{g-46}{46}, \Go{g-51}{51}, \Go{g-53}{53}, \Go{g-65}{65}, \Go{g-67}{67}, \Go{g-72}{72}}
\GRef{10}{Edward John Routh, \emph{The Advanced Part of a Treatise on the Dynamics of a System of Rigid Bodies}, fifth edition. London: Macmillan, 1892.}{\Go{g-3}{3}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-31}{31}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-61}{61}, \Go{g-72}{72}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The French text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading, and in its formulas the circle stands at the same place. The notes say what the correction rests on. A page or section named in a note is one of this book.\par\par\medskip
\MisHead
\Mis{1}{2}{des Anziehung und der Warme}{der Anziehung und der Wärme}{title of a German paper}
\Mis{2}{2}{ou}{où}{the accent is missing}
\Mis{3}{9}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\sqrt{\mu'}} \Pi(\varepsilon)$}{\rule[-12pt]{0pt}{24pt}$\Pi_1(\varepsilon)$}{\(\Pi_1\) is the product of the \(H\) (p.~8); recalculated}
\Mis{4}{9}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\sqrt{\mu'}} \Pi_1(\varepsilon)$}{\rule[-12pt]{0pt}{24pt}$\Pi(\varepsilon)$}{\(\Pi\) is the product of the \(\Theta\) (p.~8); recalculated}
\Mis{5}{12}{$\Theta(\varpi+\varepsilon)$}{$\Theta(\omega+\varepsilon)$}{wrong letter}
\Mis{6}{16}{$\omega C_0F_2(x)$}{$\omega^2 C_0F_2(x)$}{the line above has the square}
\Mis{7}{17}{\rule[-12pt]{0pt}{24pt}$D_{\omega} = \dfrac{H'_1 (\omega)}{H_1 (\omega)}$}{\rule[-12pt]{0pt}{24pt}$D_{\omega} \dfrac{H'_1 (\omega)}{H_1 (\omega)}$}{superfluous sign of equality}
\Mis{8}{17}{$H (\omega)$}{$H_1 (\omega)$}{definition on p.~15}
\Mis{9}{17}{$\Theta (\omega)$}{$\Theta_1 (\omega)$}{definition on p.~15}
\Mis{10}{17}{\rule[-12pt]{0pt}{24pt}$\dfrac{\pi x}{K}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\pi x}{2K}$}{p.~20 has odd multiples of \(\frac{\pi x}{2K}\)}
\Mis{11}{18}{ou}{où}{the accent is missing}
\Mis{12}{19}{$e^{\frac{i\pi mx}{K}}$}{$e^{\frac{i\pi mx}{2K}}$}{series recalculated; p.~20 has \(2K\)}
\Mis{13}{20}{$K$}{$\omega$}{\(\omega\) is replaced by \(\omega+K\)}
\Mis{14}{21}{$q^{\frac{1}{2}b} - q^{-\frac{1}{2}b}$}{$-q^{\frac{1}{2}b} + q^{-\frac{1}{2}b}$}{recalculated}
\Mis{15}{24}{aux mobiles}{aux axes mobiles}{a word is missing in the print}
\Mis{16}{29}{$(\beta-\gamma)$}{$(\beta-\alpha)$}{follows from the product above; the next formula has it}
\Mis{17}{29}{$(\beta-\gamma)$}{$(\beta-\alpha)$}{follows from the product above; the next formula has it}
\Mis{18}{32}{$\dn\omega\sn u$}{$\sn\omega\dn u$}{recalculated; the print repeats the line above}
\Mis{19}{32}{$H_1(0)$}{$\Theta_1(0)$}{the third product above has it; recalculated}
\Mis{20}{35}{$a''-1$}{$a''^2-1$}{the exponent is missing}
\Mis{21}{35}{$\sn u\cn u\dn\omega + \sn\omega\cn\omega\dn u$}{$\sn u\dn u\cn\omega + \sn\omega\dn\omega\cn u$}{recalculated}
\Mis{22}{38}{$a = 0$}{$u = 0$}{the equation is taken for \(u=0\) and \(u=\omega\)}
\Mis{23}{38}{secundo}{secondo}{title of an Italian paper}
\Mis{24}{40}{$\gamma_1$}{$\lambda_1$}{wrong letter}
\Mis{25}{40}{$c\pm a_3$}{$c\pm a_2$}{recalculated with the values of p.~41}
\Mis{26}{41}{$a_1-\lambda$}{$a_1-\lambda_1$}{the index is missing}
\Mis{27}{44}{\S~III, p.~8}{\S~VI, p.~15}{\(\varphi_1\) is defined on p.~15}
\Mis{28}{44}{$\varphi_1(x, \omega)$}{$\varphi_1(u, \omega)$}{wrong letter}
\Mis{29}{45}{$P$}{$-P$}{recalculated; p.~46 requires this sign}
\Mis{30}{46}{$xy'' - yx''$}{$x'y'' - y'x''$}{the group above has it}
\Mis{31}{46}{$\cn^2\omega^2$}{$\cn^2\omega$}{superfluous exponent}
\Mis{32}{48}{$\zeta_1$}{$\zeta_1^2$}{the exponent is missing}
\Mis{33}{50}{$Ak'^2$}{$A^2k'^2$}{elimination recalculated; so on pp.~49 and~53}
\Mis{34}{50}{$A'k'^2$}{$A'^2k'^2$}{so on p.~49}
\Mis{35}{51}{$\gamma-\beta$}{$\gamma-\alpha$}{so on pp.~49 and~53}
\Mis{36}{51}{$\gamma-\beta$}{$\gamma-\alpha$}{so on p.~49}
\Mis{37}{51}{$\eta\zeta + i\rho\xi$}{$\eta\zeta - i\rho\xi$}{so on p.~49 and in the condition below}
\Mis{38}{51}{$\eta\zeta - i\rho\xi$}{$\eta\zeta + i\rho\xi$}{so in the condition below}
\Mis{39}{52}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\alpha\beta\delta}$}{\rule[-12pt]{0pt}{24pt}$\alpha\beta\delta$}{recalculated}
\Mis{40}{54}{$Bb$}{$Bq$}{so on p.~55}
\Mis{41}{56}{$Ab''$}{$Bb''$}{equation for \(B\) on p.~54}
\Mis{42}{56}{$Ac''$}{$Cc''$}{equation for \(C\) on p.~54}
\Mis{43}{57}{$\text{III.}$}{$\text{II.}$}{the headings II and III are interchanged}
\Mis{44}{57}{$\text{II.}$}{$\text{III.}$}{the headings II and III are interchanged}
\Mis{45}{59}{$-k' \dn (iku, l)$}{$-k \dn (iku, l)$}{recalculated; the next formula needs \(k\)}
\Mis{46}{59}{$D_u Z''_{3-s}$}{$D_u Z'_{3-s}$}{one prime too many}
\Mis{47}{60}{$\Phi_0 (s)$}{$\Phi_0 (u)$}{\(s\) is the index, \(u\) the variable}
\Mis{48}{60}{$\Phi_1 (s)$}{$\Phi_1 (u)$}{\(s\) is the index, \(u\) the variable}
\Mis{49}{60}{$\Phi_2 (s)$}{$\Phi_2 (u)$}{\(s\) is the index, \(u\) the variable}
\Mis{50}{60}{$\Phi_3 (s)$}{$\Phi_3 (u)$}{\(s\) is the index, \(u\) the variable}
\Mis{51}{64}{\rule[-12pt]{0pt}{24pt}$\sigma\dfrac{e^{\frac{i\pi\omega}{2K}+i\lambda K'}}{i\theta'_1(0)}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{e^{\frac{i\pi\omega}{2K}+i\lambda K'}}{i\theta'_1(0)}$}{\(\sigma\) depends on \(s\) and stands already in \(R_0, \dots, R_3\)}
\Mis{52}{64}{$\Theta(\omega)\Theta(\omega)$}{$\Theta(\omega)\Theta(u)$}{wrong letter}
\Mis{53}{65}{\rule[-12pt]{0pt}{24pt}$(2m+\mu)u$}{\rule[-12pt]{0pt}{24pt}$(2m+\mu)\dfrac{u}{2}$}{series recalculated}
\Mis{54}{65}{$\theta_{0,1}(u)$}{$\theta_{1,0}(u)$}{recalculated}
\Mis{55}{65}{$u+K'$}{$u+iK'$}{the \(i\) has fallen out}
\Mis{56}{65}{$\theta_{3-s}(u) e^{-\frac{i\pi}{4K}(2u+iK')}$}{$\theta_{3-s}(u)$}{no exponential factor for the real quarter period; recalculated}
\Mis{57}{66}{$2s$}{$s$}{the equation above is that for \(s\)}
\Mis{58}{69}{$\theta_s \theta_{2+s}$}{$\theta_{1-s} \theta_{2+s}$}{recalculated; so in \(R_3\) on p.~73}
\Mis{59}{69}{$\theta_s \theta_{2+s}$}{$\theta_{1-s} \theta_{2+s}$}{recalculated; so in \(R_3\) on p.~73}
\Mis{60}{70}{$\delta''$}{$\delta'_3$}{the third quantity is meant}
\Mis{61}{70}{$\theta_0(a)$}{$\theta_0(u)$}{wrong letter}
\Mis{62}{73}{$R_1(u) = \dfrac{\theta'^2(0)\, \cdots}{\cdots}$}{$R_1(u) = \dfrac{\theta'^2_1(0)\, \cdots}{\cdots}$}{the index 1 is missing; it stands in the two lines below}
\Mis{63}{73}{et, changeant}{en changeant}{needed for the sense}
\Mis{64}{74}{$(-1)i^{\frac{s(s-1)}{2}}$}{$(-1)^{\frac{s(s-1)}{2}}i$}{the exponent belongs to \(-1\); recalculated}
\Mis{65}{75}{$U'_1$}{$U''_1$}{a prime is missing}
\Mis{66}{75}{$A$}{$U$}{the functions are called \(U\) and \(U_1\) here}
\Mis{67}{75}{$B$}{$U_1$}{the functions are called \(U\) and \(U_1\) here}
\Mis{68}{76}{$A$}{$U$}{as on p.~75}
\Mis{69}{76}{$B$}{$U_1$}{as on p.~75}
\Mis{70}{77}{Füchs}{Fuchs}{so on p.~76}
\Mis{71}{77}{$e^{-\alpha x}$}{$e^{-\alpha u}$}{the variable is \(u\)}
\Mis{72}{79}{Füchs}{Fuchs}{so on p.~76}
\Mis{73}{79}{$e^{\alpha x}$}{$e^{\alpha u}$}{the variable is \(u\)}
\Mis{74}{79}{\rule[-12pt]{0pt}{24pt}$\dfrac{ H'(0)\Theta(u + \omega) }{ H(u) }$}{\rule[-12pt]{0pt}{24pt}$\dfrac{ H'(0)\Theta(u + \omega) }{ \Theta(\omega)H(u) }$}{the residue has to be~1; so on p.~99}
\Mis{75}{80}{\rule[-12pt]{0pt}{24pt}$\dfrac{1 + k^2}{2}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{1 + k^2}{3}$}{recalculated; the second formula below needs~3}
\Mis{76}{80}{\rule[-12pt]{0pt}{24pt}$\dfrac{1 + k^2}{2}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{1 + k^2}{3}$}{recalculated; the second formula below needs~3}
\Mis{77}{81}{$+ k^2 \sn^2 \omega$}{$- k^2 \sn^2 \omega$}{recalculated; so in the forms that follow}
\Mis{78}{81}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\sn^2 a} - \dfrac{1}{\sn^2 a}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\sn^2 a} - \dfrac{1}{\sn^2 b}$}{the print has \(a\) twice}
\Mis{79}{84}{$1 - k^2 \sn u \sn a \sn b$\newline $\cdot \sn (u+a+b)$}{$1 + k^2 \sn u \sn a \sn b$\newline $\cdot \sn (u+a+b)$}{recalculated; the next formula follows from it}
\Mis{80}{86}{$\sn\alpha \cn\alpha \dn\alpha$}{$k^2 \sn\alpha \cn\alpha \dn\alpha$}{recalculated; so in the formulas before and after}
\Mis{81}{86}{$\sn\upsilon\cn\upsilon\dn\upsilon$}{$k^2 \sn\upsilon\cn\upsilon\dn\upsilon$}{recalculated; so in the formulas before and after}
\Mis{82}{87}{\rule[-12pt]{0pt}{24pt}$+ \dfrac{i\omega}{2K}$}{\rule[-12pt]{0pt}{24pt}$- \dfrac{i\pi}{2K}$}{recalculated; the term cancels in the formula below}
\Mis{83}{87}{\rule[-12pt]{0pt}{24pt}$\dfrac{H(u - a - b)}{H(a)}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{H(u - a - b)}{H(u)}$}{so in the general solution below}
\Mis{84}{88}{\S\S~XVII et XVIII}{\S\S~XXV et XXVI}{the equations stand there; so named on p.~90}
\Mis{85}{88}{au \S~XXV, p.~69):}{au \S~XXV, p.~69:}{a bracket too many}
\Mis{86}{88}{$e^{-\frac{u}{2}D_a \log \theta_s \theta_{2+s}}$}{$e^{-\frac{u}{2}D_a \log \theta_{1-s} \theta_{2+s}}$}{recalculated; compare \(R_3\) on p.~73}
\Mis{87}{88}{$e^{ \frac{u}{2}D_a \log \theta_s \theta_{2+s}}$}{$e^{ \frac{u}{2}D_a \log \theta_{1-s} \theta_{2+s}}$}{recalculated; compare \(R_3\) on p.~73}
\Mis{88}{88}{$\theta_{3-s}(u)\, e^{-\frac{i\pi}{4K}(2u+iK')}$}{$\theta_{3-s}(u)$}{adding \(K\) gives no exponential factor}
\Mis{89}{89}{\rule[-12pt]{0pt}{24pt}$\dfrac{\sn a\dn a}{\cn a}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\sn u\dn a}{\cn a}$}{recalculated from the equation in \(z\)}
\Mis{90}{89}{\rule[-12pt]{0pt}{24pt}$\dfrac{\sn a}{\cn a}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\dn^2 a}{\cn a}$}{recalculated from the line before}
\Mis{91}{90}{$\sn a \cn a \, \delta^2$}{$\sn a \dn a \, \delta^2$}{recalculated; the second equation below needs it}
\Mis{92}{90}{$a = k$}{$a = K$}{this value gives the second equation}
\Mis{93}{91}{\rule[-12pt]{0pt}{24pt}$k^2 = \dfrac{1}{2} - \dfrac{a^2}{4c^2}$}{\rule[-12pt]{0pt}{24pt}$k'^2 = \dfrac{1}{2} - \dfrac{a^2}{4c^2}$}{\(k^2\) is \(\frac12+\frac{a^2}{4c^2}\) above}
\Mis{94}{92}{\rule[-12pt]{0pt}{24pt}$s-c+\dfrac{a^2(s-c)^3}{12c^4}$}{\rule[-12pt]{0pt}{24pt}$s-s_0+\dfrac{a^2(s-s_0)^3}{12c^4}$}{\(z=\frac{s-s_0}{c}\) is put in}
\Mis{95}{92}{\rule[-12pt]{0pt}{24pt}$\dfrac{(s-c)^5}{40c^4}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{(s-s_0)^5}{40c^4}$}{\(z=\frac{s-s_0}{c}\) is put in}
\Mis{96}{94}{$z = \zeta$}{$\zeta = \delta$}{for \(\zeta=\delta\) the polynomial is a square, with the sign meant}
\Mis{97}{94}{$x^2 + y^2 = 2(\zeta-\delta)$}{$\beta(x^2 + y^2) = 2(\zeta-\delta)$}{the first equation of the system above}
\Mis{98}{95}{$(\zeta - b)(\zeta - b)$}{$(\zeta - b)(\zeta - c)$}{the print has \(b\) twice}
\Mis{99}{100}{\S~XXI (p.~106)}{\S~XXVIII (p.~76)}{the result stands on p.~76}
\Mis{100}{100}{\rule[-12pt]{0pt}{24pt}$\dfrac{\Phi_i(u)}{\Phi_0(a)}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\Phi_i(u)}{\Phi_0(u)}$}{wrong letter}
\Mis{101}{102}{$k^2 \sn^4 \omega$}{$k^4 \sn^4 \omega$}{so on pp.~13 and~124}
\Mis{102}{103}{$36\Omega + \gamma$}{$36\Omega + \delta$}{recalculated from the expansion at \(iK'\)}
\Mis{103}{103}{$-3\delta\Omega$}{$+3\delta\Omega$}{recalculated from the expansion at \(iK'\)}
\Mis{104}{103}{$6\Omega+\delta$}{$6\Omega-\delta$}{recalculated from the expansion at \(iK'\)}
\Mis{105}{104}{$8(1+k^2)$}{$16(1+k^2)$}{recalculated from the expansion at \(iK'\)}
\Mis{106}{108}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\varepsilon} \left( +k^2 \sn^2 \alpha - \dfrac{1+k^2}{3} \right)$}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\varepsilon} + \left( k^2 \sn^2 \alpha - \dfrac{1+k^2}{3} \right)$}{the plus sign has slipped into the bracket}
\Mis{107}{108}{$H(x + iK + \varepsilon)$}{$H(x + iK' + \varepsilon)$}{\(\omega = iK'+\varepsilon\)}
\Mis{108}{111}{et les ajoutant}{en les ajoutant}{needed for the sense}
\Mis{109}{111}{$a\beta\gamma$}{$\alpha\beta\gamma$}{the print has a Latin~a}
\Mis{110}{112}{$- 3\alpha + 2c$}{$- 3\alpha - 2c$}{recalculated; the next formula follows from it}
\Mis{111}{112}{$1 + z^2$}{$1 - z^2$}{so on p.~111}
\Mis{112}{114}{\rule[-12pt]{0pt}{24pt}$\dfrac{\Theta'(\omega)}{\Theta'(\omega)}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\Theta'(\omega)}{\Theta(\omega)}$}{the print has a prime in the denominator too}
\Mis{113}{115}{$\gamma d$}{$\gamma\alpha$}{the print has a Latin~d}
\Mis{114}{117}{$\sn(\upsilon, k)$}{$\sn(\upsilon, k')$}{the prime has fallen out}
\Mis{115}{118}{$F(u) = kD_u e^{\frac{ilu}{2n}} \cn u$}{$F'(u) = kD_u e^{-\frac{ilu}{2n}} \cn u$}{for \(\omega=K\), with \(\lambda=-\frac{il}{2n}\) (p.~117)}
\Mis{116}{120}{\rule[-12pt]{0pt}{24pt}$\dfrac{2(1-k^2+k^4)^2}{675}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{(1-k^2+k^4)^2}{675}$}{recalculated: \(s_3 = \frac13 s_1^2\)}
\Mis{117}{121}{$+m(s_1h_{i-2}+s_2h_{i-3}$\newline $+\ldots+s_{i-1})$}{$-m(s_1h_{i-2}+s_2h_{i-3}$\newline $+\ldots+s_{i-1})$}{recalculated; so in \(h_2\) and \(h_3\) below}
\Mis{118}{121}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_2}{\varepsilon^{n-2}}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_1}{\varepsilon^{n-2}}$}{the first series has \(h_1\)}
\Mis{119}{122}{$D^{2\nu-4}$}{$D_x^{2\nu-4}$}{the index \(x\) is missing}
\Mis{120}{123}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_{\nu-2}}{\varepsilon}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_{\nu-1}}{\varepsilon}$}{so on p.~122}
\Mis{121}{124}{$H_0\varepsilon$}{$H_1\varepsilon$}{so on p.~122}
\Mis{122}{124}{\rule[-12pt]{0pt}{24pt}$\dfrac{\lambda^2\varepsilon}{2}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{\lambda^2\varepsilon^2}{2}$}{series of the exponential function}
\Mis{123}{125}{$iR$}{$iK'$}{so in § XLIV}
\Mis{124}{125}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_2}{\varepsilon^{n+4}}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{h_2}{\varepsilon^{n-4}}$}{wrong sign in the exponent}
\Mis{125}{125}{-Bornonsnous}{Bornons-nous}{the hyphen has slipped to the front}
\Mis{126}{125}{$(i+2\nu-3)h_1$}{$(i+2\nu-3)_i h_1$}{binomial coefficient, as in the terms beside it}
\Mis{127}{126}{$\mathfrak{H}_0 = -h_{\nu}$}{$\mathfrak{H}_0 = h_{\nu}$}{from the first condition of p.~123}
\Mis{128}{126}{\S~XXXV}{\S~XLV}{the conditions stand on p.~123}
\Mis{129}{126}{$\lambda^4 - 8\Omega\lambda^2 - 8\Omega_1\lambda$\newline $- 3\Omega_2 + 2l\lambda^2$}{$\lambda^4 - 6\Omega\lambda^2 - 8\Omega_1\lambda$\newline $- 3\Omega_2 + 2l\lambda^2 - 2l\Omega$}{recalculated from \(H_1\) and \(H_3\) (p.~124)}
\Mis{130}{127}{$72l^2 \lambda^2 - b$}{$72l^2 \lambda^2 + b$}{recalculated; the value of \(H_1\) follows from it}
\Mis{131}{127}{\rule[-12pt]{0pt}{24pt}$\dfrac{10l^3 - 3al - b}{6(l^2-a)}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{10l^3 - 8al - b}{6(l^2-a)}$}{recalculated; so in the formula for \(\psi(l)\)}
\Mis{132}{127}{$4a^2$}{$4a^3$}{so by the degree, and by \(\chi(l) = ABC\) (p.~128)}
\Mis{133}{129}{$36l(l^2-a)^3$}{$36l(l^2-a)^2$}{wrong exponent}
\Mis{134}{129}{\rule[-12pt]{0pt}{24pt}$\dfrac{\varphi(l)\chi^2(l)}{\left[36l(l^2-a)^2\right]^3}$}{\rule[-12pt]{0pt}{24pt}$-\dfrac{\varphi(l)\chi^2(l)}{\left[36l(l^2-a)^2\right]^3}$}{from the values of \(\Omega_1\) and \(\lambda^2\) on p.~127}
\Mis{135}{130}{partie principale de développement}{partie principale du développement}{grammar}
\Mis{136}{131}{$D^{2n-3}$}{$D_x^{2n-3}$}{the index \(x\) is missing}
\Mis{137}{131}{$D^{2n-5}$}{$D_x^{2n-5}$}{the index \(x\) is missing}
\Mis{138}{131}{\rule[-12pt]{0pt}{24pt}$\dfrac{\Theta'(x)}{\Theta(x)}$}{\rule[-12pt]{0pt}{24pt}$D_x\dfrac{\Theta'(x)}{\Theta(x)}$}{so on p.~12}
\Mis{139}{132}{$D^{2n-4}$}{$D_x^{2n-4}$}{the index \(x\) is missing}
\Mis{140}{135}{$\alpha_1 = H_1$}{$\alpha_1 = H_1 + h_1$}{from the product above; so used on p.~138}
\Mis{141}{136}{$\Gamma(2\nu-3)$}{$\Gamma(2\nu-2)$}{recalculated: the derivative of the order \(2\nu-4\)}
\Mis{142}{139}{$r_2 \varepsilon^2$}{$r_2 \varepsilon^3$}{wrong exponent}
\Mis{143}{142}{et}{en}{needed for the sense}
\Mis{144}{142}{\rule[-12pt]{0pt}{24pt}$\dfrac{i\pi\delta}{K}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{i\pi\delta}{2K}$}{the 2 has fallen out}
\Mis{145}{143}{ou}{où}{the accent is missing}
\Mis{146}{143}{$D^{2\nu-3}$}{$D_x^{2\nu-3}$}{the index \(x\) is missing}
\Mis{147}{143}{$D^{2\nu-4}$}{$D_x^{2\nu-4}$}{the index \(x\) is missing}
\Mis{148}{145}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{2}$}{\rule[-12pt]{0pt}{24pt}$\dfrac{1}{\varepsilon}$}{the series of \(X\) begins so}
\Mis{149}{145}{$2h_{\nu-1}S_1$}{$h_{\nu-1}S_1$}{so in the first condition of p.~123}
\Mis{150}{146}{$-\nu(2\nu+1) H_{2\nu+1}$}{$\nu(2\nu+1) H_{2\nu+1}$}{from the formula of p.~125; the next display follows from it}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Charles Hermite's \emph{Sur quelques applications des fonctions elliptiques}, published in Paris by Gauthier-Villars in 1885. It is a reprint of papers that had appeared in the \emph{Comptes rendus} of the Academy of Sciences from 1877 on. The book ends with the words “Fin du premier fascicule”, end of the first part.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each of the 52~sections in both languages. The sections have no titles in the print; the descriptions in the contents are ours. The letters at the head of a page and the link beside each section number open the same section in the other language. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References such as § XXX (p.~79) lead to the section and to the page. Where the print names a wrong section or page, the link leads to the one that is meant.\par

\Subhead{The printed text}
\noindent The French text goes back to the \LaTeX{} transcription that K.~F.~Greiner, Joshua Hutchinson and the Online Distributed Proofreading Team made for \href{https://www.gutenberg.org/ebooks/25227}{Project Gutenberg} in 2008, from page images of the Cornell University Library. For this edition the whole of it was compared with a \href{https://archive.org/details/surquelquesappl00hermgoog}{scan of the print}, page by page and formula by formula, and 45~errors were corrected. Full stops and commas at the end of displayed formulas were not compared. The scanned copy has corrections in ink by a former owner. They are not part of the print and were not taken over. 150~misprints of the book are kept and \Go{misprints}{listed}; the volunteers had already corrected 41 of these places. Guillemets at the beginning of some paragraphs, left over in the print from the \emph{Comptes rendus}, are left out, as in the transcription. The page and line breaks follow the layout of this reader.\par\smallskip
\noindent The English text is an AI translation of the whole book. The formulas were carried over from the French by a program. The English was read whole beside the French.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-6.2 Sol at reasoning effort max translated the book in December 2026 (Batch API). On 22~December 2026 three readers, Anthropic Claude Opus 5.6 at effort high, compared the French with the scan. Two further readers, the same model at the same effort, judged their findings on the scan and recalculated the supposed misprints. Two others, the same model at the same effort, read the whole English text beside the French. Claude Opus 5.6 at effort max corrected both texts and made the glossary's list of sources. Claude Opus 5.6 at effort high compiled the printed glossary, the notation guide and this reader. On 23~December 2026 GPT-6.2 Sol at reasoning effort max translated the prose in which the author speaks anew (the opening, the history and the remarks between the calculations, 44 paragraphs), with a description of the author's way of writing, and Claude Opus 5.6 at effort xhigh read the new paragraphs beside the French. On 24~December 2026 it translated all other paragraphs anew as well, 258 in number, and three readers, Claude Opus 5.6 at effort medium, read them beside the French. Every paragraph of the English is thus the second translation.\par\smallskip
\noindent Charles Hermite died in 1901, and the book appeared in 1885. It is in the public domain in the European Union and in the United States. The transcription of Project Gutenberg is in the public domain as well. The project dedicates its rights in the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}